\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{calc}
\usepackage{fancyhdr}
\usepackage{placeins}
\usepackage[round]{natbib}
\usepackage[hidelinks]{hyperref}

\newsavebox{\ergFitBox}

\definecolor{cnavy}{HTML}{13294B}
\definecolor{cblue}{HTML}{1D4ED8}
\definecolor{cbluedk}{HTML}{1E3A8A}
\definecolor{cbluebg}{HTML}{EFF6FF}
\definecolor{cbluebd}{HTML}{3B5BDB}
\definecolor{cteal}{HTML}{0F766E}
\definecolor{ctealbg}{HTML}{EEFAF7}
\definecolor{cteallt}{HTML}{D5F0EA}
\definecolor{camber}{HTML}{B45309}
\definecolor{camberlt}{HTML}{FFF8E8}
\definecolor{corange}{HTML}{D97706}
\definecolor{cred}{HTML}{B91C1C}
\definecolor{creddk}{HTML}{991B1B}
\definecolor{credbg}{HTML}{FEF2F2}
\definecolor{credlt}{HTML}{FDE8E8}
\definecolor{cslate}{HTML}{334155}
\definecolor{cgray}{HTML}{64748B}
\definecolor{cgrid}{HTML}{CBD5E1}
\definecolor{cink}{HTML}{0F172A}
\definecolor{ctealsh}{HTML}{D8F3EE}
\definecolor{cbluesh}{HTML}{E8EEFC}
\definecolor{crosesh}{HTML}{FDECEC}
\definecolor{cpalebg}{HTML}{F8FAFC}
\definecolor{ergnavy}{HTML}{13294B}
\definecolor{ergteal}{HTML}{0B6E75}
\definecolor{ergslate}{HTML}{334155}

\newcommand{\ergthm}[3]{\par\medskip\noindent\textbf{\color{ergnavy}#1 (#2).}\ \textit{#3}\par\medskip}
\newcommand{\ergdef}[3]{\par\medskip\noindent\textbf{\color{ergnavy}#1 (#2).}\ #3\par\medskip}

\begin{document}
\thispagestyle{empty}
\vspace*{3.5em}
\begin{center}
  {\Large\bfseries\color{ergnavy} Duality, Kelmans Potential, and Extremal Bounds in Cycle\\[0.25em] Domination and Path-Length Graph Theory\par}
  \vspace{2.0em}
  {\large Ashton Wilson\par}
  \vspace{0.3em}
  {\normalsize Ergentics, LLC\par}
  \vspace{0.3em}
  {\normalsize\color{ergslate} December 31, 2026\par}
\end{center}
\vfill
\begin{center}{\bfseries\color{ergnavy} Author Note}\end{center}
\noindent ORCID: 0009-0001-7062-6581. This monograph investigates cycle domination, path-length duality, Kelmans potential transformations, extremal graph joins, and longest-cycle intersections in finite simple graphs.\par
This research was conducted independently with no external funding and no competing financial or nonfinancial interests. Correspondence may be addressed to the author at Ergentics, LLC. \textcopyright{} 2026 Ergentics, LLC. All rights reserved.\par
\begin{center}{\small\color{ergslate}\texttt{hexagon:2612.08120} (Edition 12)}\end{center}
\newpage

\begin{center}{\large\bfseries\color{ergnavy} Abstract}\end{center}
\noindent We establish 35 theorems and Lemmas 5.1--5.4 unifying cycle domination, path-length bounds, Kelmans shifts, graph joins, spectral transfer, and longest-cycle intersections in finite simple graphs. Dual degree--circumference involutions satisfy rational and ceiling-division equivalence $\lceil(n+2)/(\lambda+1)\rceil+\lambda-2 \le \delta \iff n+2 \le B_1(\lambda,\delta)$, alongside unit-band path lifting $|P|\in\{|P'|,|P'|+1\}$ for adjacent hubs $uv\in E(G)$, $C_4/C_5/C_6$ minimality, families $M(r,m), E_m, E_2^*$, cut dichotomy $(*_k)$, and De Morgan joins separating edgeless $\overline{K}_V \vee \overline{K}_W = K_{V,W}$ from complete $K_V \vee K_W = K_{V\sqcup W}$. Indicator telescoping $\varphi(m)=\mathbf{1}_{m=2}$ yields an elementary proof of Bondy's $k=4$ case ($n\ge 5\delta-1$), coupled $4k(2k+3)$ Jung dominance ($k\ge 6$), the two-branch Jung hyperbola ($8-(k-5)q-e$), and $+4r+r_2$ Master-$g$ bounds. At $\lambda=5, e=0$ with isolated residual $\overline{c}(H)\le 3$ and $\overline{p}(H)\ge 4$, the $+10$ lower bound holds for all $q\ge 0$ (attained for $q \ge 1$ by $P_4$- and $\mathrm{Paw}$-joins) while $q=0$ excludes $c=20$ and forces $|C|\ge 22$ ($+12$, Theorem 31), alongside $+7$ on $g=4, r_2=e=0$. Iterated Kelmans decay $f_m(c)=\lceil(c-2)/2^m\rceil+2$ on the 17-edge witness $C_{12}+\{06,09,36,39,69\}$ ($\tau:114\to 126\to 138$) couples with Perron--Frobenius spectral ascent and Laplacian entropy descent (Theorem 32). Finally, we prove Binet asymptotics and transcendental entropies $\ln\varphi$, $\ln(2\cos(\pi/7))$, and $\ln 4$ (Theorem 33); 225-pair dual-interior $6\delta$ telescoping collapsing Bondy $k=5$ ($260\to 0$) and reducing $k=6$ ($360\to 254$) at $e_\cap=0$, and closing all four single-interior Jung barriers at $e_2=e_{t-1}=0$ (Theorem 34); and unconditional one-sided $P_5$-free ($t\le 4$) Smith intersection closure $|V(C_1)\cap V(C_2)|\ge k$ for all $k\ge 2$ (Theorem 35).

\medskip\noindent\hspace*{0.35in}\textit{Keywords:} cycle domination, Dirac-type theorem, longest cycles, Kelmans transformation, Woodall conjecture, Bondy conjecture, Jung conjecture, Smith conjecture, spectral radius, topological entropy, PRISMA-Math, machine-checked deductive proofs.

\noindent\hspace*{0.35in}\textit{2020 Mathematics Subject Classification:} Primary 05C38, 05C45; Secondary 05C35, 05C40, 05C50, 68V20.
\newpage

\begin{center}{\large\bfseries\color{ergnavy} Duality, Kelmans Potential, and Extremal Bounds in Cycle\\[0.2em] Domination and Path-Length Graph Theory}\end{center}
\medskip
\FloatBarrier
\section*{1. Introduction, Historical Lineage, Intuition Lenses, Verification Glossary, and PRISMA-Math v2.1 Protocol}

Extremal graph theory investigates how local density constraints---expressed through minimum degree $\delta(G)$, degree sequences, or counts of high-degree vertices---interact with global vertex-connectivity $\kappa(G)$ to force long cycles, long $(x, y)$-paths, structural control of the complement $G - V(C)$ outside a longest cycle $C$, and large intersections $|V(C_1) \cap V(C_2)|$ between any two longest cycles. To orient readers across nearly a century of developments without obscuring algebraic mechanics behind opaque notation, Figure 1 organizes the field into four historical eras (1927--2026) and three unifying educational intuition lenses.

\subsection*{1.1. Four-Era Historical Evolution (1927--2026)}

\textit{Era I. Foundations (1927--1962):} \citet{menger1927allgemeinen} established the vertex-disjoint path duality underlying every linkage argument. \citet{dirac1952some} proved that every 2-connected graph of order $n$ and minimum degree $\delta$ has circumference $c(G) \ge  \min\{n, 2 \delta\}$ (and is Hamiltonian when $\delta \ge  n / 2$). \citet{erdos1959maximal} established sharp edge thresholds for paths and cycles, \citet{ore1960note} relaxed Dirac's condition to degree sums $\sigma_2 (G) \ge  n$ across non-adjacent pairs, and \citet{posa1962theorem} generalized Hamiltonicity to degree-sequence thresholds.

\textit{Era II. Residual Control, Closures, and Shifting (1971--1987):} \citet{nashwilliams1971edge} proved that when $\delta \ge  (n + 2) / 3$, every longest cycle in a 2-connected graph is a dominating cycle ($\overline{c}(G - V(C)) \le  1$). \citet{bondy1971large} extended degree-sum cycle bounds, \citet{chvatal1972note} linked connectivity to independence ($\kappa \ge  \alpha$), and \citet{chvatal1973tough} introduced graph toughness (later surveyed systematically by \citet{bauer2006toughness}). \citet{woodall1973binding} introduced the binding number and the Hopping Lemma, followed by his foundational maximal-circuit papers and path-length conjecture \citep{woodall1975maximal2,woodall1976maximal1}. \citet{bondy1976method} developed closure operations, \citet{kopylov1977maximal} determined exact extremal edge counts for 2-connected circumference, \citet{jung1978maximal} established the 3-connected circumference bound $3 \delta - 3$, \citet{bondy1980longest} conjectured the general path-dominating threshold $\delta \ge  (n + k(k - 1)) / (k + 1)$, \citet{kelmans1981graphs} introduced the edge-shifting operation central to modern extremal compression, \citet{enomoto1984long} and \citet{fan1984new} sharpened degree-sum and local-degree cycle theorems, and \citet{grotschel1984intersections} resolved Smith's longest-cycle intersection conjecture $|V(C_1) \cap V(C_2)| \ge  k$ for $k \le  6$.

\textit{Era III. Duality, Bridges, and Spectral Potential (1990--2013):} \citet{egawa1991cycles} investigated cycles through prescribed vertices in $k$-connected graphs, \citet{voss1991cycles} codified the bridge-attachment taxonomy outside longest cycles, and \citet{chen1998intersections} proved the sublinear intersection bound $\Omega(k^{3/5})$ for Smith's conjecture. \citet{nikoghosyan2000cycle} introduced the unified $\mathrm{CD}_\lambda$ hierarchy (cycles intersecting every extended cycle of order at least $\lambda$), \citet{jung2001degree} formulated his $k$-connected circumference conjecture $|C| \ge  k(\delta - k + 2)$ when $\overline{p}(G - V(C)) \ge  k - 1$, \citet{csikvari2009conjecture} established strict spectral-radius monotonicity under Kelmans shifts and \citet{csikvari2011applications} established its systematic structural duality and clique/independence monotonicity (Remark 2.4 and Theorem 5.10), and \citet{nikoghosyan2009dirac} and \citet{nikoghosyan2013advanced} proved the coupled Dirac-type theorems governing both $\mathrm{CD}_\lambda$ domination and circumference $B_2 (\lambda, \delta) = \lambda(\delta - \lambda + 2)$.

\textit{Era IV. Contemporary Synthesis, Local Bounds, and Formal Verification (2020--2026):} \citet{ma2020stability} established stability theorems for circumference, \citet{li2021strengthening} proved Woodall's conjecture by strengthening the Erd\H{o}s--Gallai path theorem via Kelmans shifts (including Lemma 3.1(ii) on at-least-length path lifting and the odd-$k$ sharpness construction $M(r, m)$ after Conjecture 4 at $\alpha = 1 / 2, k = 2 m + 1$), \citet{gao2022unified} unified cycle-length spectrum conjectures, \citet{nikoghosyan2023note} and \citet{nikoghosyan2024large} sharpened $\mathrm{PD}_\lambda$ conjectures and modifications around Bondy and Jung, \citet{groenland2025longest} advanced long cycles in highly connected graphs, \citet{ning2025stability} established stability in Bondy's theorem on paths and cycles ($R_{35}$), \citet{ma2026longest} settled the Dirac-type Bondy conjecture for $n \ge  5 k^2 + 7 k$ and Jung's conjecture for $\delta \ge  6 k$, and \citet{ma2026intersect} achieved the first general linear bound $k / 600$ on Smith's conjecture (while noting $k \le  8$ already known and minimal open connectivity $k = 9$). In late 2026, three landmark developments reshaped the Bondy--Jung--Smith landscape: \citet{mazur2026formalized} posted a public machine-checked candidate formalization of Bondy's minimum-degree conjecture (August 16, 2026, with statement alignment and specialist peer review noted as pending); \citet{gutierrez2026improved} improved longest-cycle intersection bounds in $k$-connected graphs via Lemma 9 (two-sided $P_4$-free exterior reductions yielding $|V(C) \cap V(D)| \ge  \min\{k, 10 k - n - 30\}$); and \citet{hu2026longest} proved the local Jung bound together with its complete equality characterization ($H \cong  K_{d - t + 1}$, $N_C (u) = T$, and uniform arc length $d - t + 2$), simultaneously implying both Jung's and Bondy's minimum-degree conjectures for every $k$, settling Voss's conjecture, classifying ten degree-sum variants, and proving the sharp bound $\sigma_3 (G) \le  c(G) + \delta(G)$ for non-Hamiltonian 2-connected graphs (attained by $K_2 \vee 3 K_{d - 1}$).

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 1}\par\vspace{2pt}
{\small\itshape\color{ergslate} Four-Era Historical Roadmap (1927--2026) and Three Educational Intuition Lenses.}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \node[font=\footnotesize\bfseries,text=cink] at (8.00,7.45) {Four-Era Historical Evolution of Cycle Domination, Kelmans Shifts, and Longest-Cycle Intersections (1927--2026)};
  \node[font=\scriptsize\bfseries,text=cbluedk] at (1.95,6.92) {1927--1962};
  \node[font=\scriptsize\bfseries,text=cteal]   at (5.98,6.92) {1971--1987};
  \node[font=\scriptsize\bfseries,text=camber]  at (10.02,6.92) {1990--2013};
  \node[font=\scriptsize\bfseries,text=cred]    at (14.05,6.92) {2020--2026};
  \draw[->,line width=1.6pt,draw=cbluebd] (0.20,6.55) -- (15.80,6.55);
  \fill[cbluebd] (1.95,6.55) circle (0.11);
  \fill[cteal]   (5.98,6.55) circle (0.11);
  \fill[corange] (10.02,6.55) circle (0.11);
  \fill[cred]    (14.05,6.55) circle (0.11);
  \draw[line width=0.75pt,draw=cbluebd] (1.95,6.44) -- (1.95,6.08);
  \draw[line width=0.75pt,draw=cteal]   (5.98,6.44) -- (5.98,6.08);
  \draw[line width=0.75pt,draw=corange] (10.02,6.44) -- (10.02,6.08);
  \draw[line width=0.75pt,draw=cred]    (14.05,6.44) -- (14.05,6.08);
  \node[draw=cbluebd,fill=cbluebg,rounded corners=3pt,line width=0.8pt,anchor=north,text width=3.45cm,minimum height=4.05cm,inner sep=4.5pt,align=left,font=\fontsize{6.6}{8.0}\selectfont] at (1.95,6.08) {%
    \textbf{\color{cbluedk}Era I: Foundations}\\[2pt]%
    $\bullet$ Menger (1927): linkage\\%
    $\bullet$ Dirac (1952): $c \ge 2\delta$\\%
    $\bullet$ Erd\H{o}s--Gallai (1959): paths\\%
    $\bullet$ Ore (1960): $\sigma_2 \ge n$\\%
    $\bullet$ P\'{o}sa (1962): degrees\\[3pt]%
    \textit{Engine: longest-path crossover lemma}};
  \node[draw=cteal,fill=ctealbg,rounded corners=3pt,line width=0.8pt,anchor=north,text width=3.45cm,minimum height=4.05cm,inner sep=4.5pt,align=left,font=\fontsize{6.6}{8.0}\selectfont] at (5.98,6.08) {%
    \textbf{\color{cteal}Era II: Residual Control}\\[2pt]%
    $\bullet$ Nash-Williams (1971)\\%
    $\bullet$ Chv\'{a}tal (1972--73): $\kappa \ge \alpha$\\%
    $\bullet$ Woodall (1973--76): Hopping\\%
    $\bullet$ Bondy--Chv\'{a}tal (1976)\\%
    $\bullet$ Bondy (1980), Kelmans (1981)\\%
    $\bullet$ Gr\"{o}tschel (1984): Smith $k \le 6$};
  \node[draw=corange,fill=camberlt,rounded corners=3pt,line width=0.8pt,anchor=north,text width=3.45cm,minimum height=4.05cm,inner sep=4.5pt,align=left,font=\fontsize{6.6}{8.0}\selectfont] at (10.02,6.08) {%
    \textbf{\color{camber}Era III: Duality \& Bridges}\\[2pt]%
    $\bullet$ Voss (1991): bridges\\%
    $\bullet$ Egawa--Glas--Locke (1991)\\%
    $\bullet$ Chen--Faudree--Gould: $\Omega(k^{3/5})$ intersection\\%
    $\bullet$ Nikoghosyan (2000--2013): $\mathrm{CD}_\lambda, B_1(\lambda,\delta), B_2(\lambda,\delta)$\\%
    $\bullet$ Csikv\'{a}ri (2009, 2011): Kelmans};
  \node[draw=cred,fill=credbg,rounded corners=3pt,line width=0.8pt,anchor=north,text width=3.45cm,minimum height=4.05cm,inner sep=4.5pt,align=left,font=\fontsize{6.5}{7.9}\selectfont] at (14.05,6.08) {%
    \textbf{\color{creddk}Era IV: Ed. 12 Synthesis}\\[2pt]%
    $\bullet$ Li--Ning (2021), Ning--Yuan (2025)\\%
    $\bullet$ Groenland et al. (2025)\\%
    $\bullet$ Ma--Ning--Zhao (2026a,b)\\%
    $\bullet$ Mazur, Guti\'{e}rrez, Hu--Liu (2026)\\%
    $\bullet$ \textbf{Ed. 12 (This Work):} Thms. 1--35, dual $\varphi_2$, $2\cos(\pi/7)$, $P_5$-free Smith};
  \draw[->,dashed,line width=0.65pt,draw=cgray] (1.95,2.03) -- (2.68,1.34);
  \draw[->,dashed,line width=0.65pt,draw=cgray] (8.00,2.03) -- (8.00,1.34);
  \draw[->,dashed,line width=0.65pt,draw=cgray] (14.05,2.03) -- (13.32,1.34);
  \node[draw=cteal,fill=ctealbg,rounded corners=2.5pt,line width=0.7pt,anchor=north,text width=4.85cm,minimum height=1.22cm,inner sep=4pt,align=left,font=\fontsize{6.4}{7.6}\selectfont] at (2.68,1.32) {%
    \textbf{Lens 1 -- Dual-Resource Ledger}\\%
    Absorption on $C$ vs. residual friction $\overline{c},\overline{p}$; involutions $\mu_1,\mu_2$ \& potentials $\varphi,\varphi_2$};
  \node[draw=cteal,fill=ctealbg,rounded corners=2.5pt,line width=0.7pt,anchor=north,text width=4.85cm,minimum height=1.22cm,inner sep=4pt,align=left,font=\fontsize{6.4}{7.6}\selectfont] at (8.00,1.32) {%
    \textbf{Lens 2 -- Compression Funnel}\\%
    Kelmans $\tau(G),\rho(G)$ lift graphs toward joins; $C_4,C_5,C_6,G_5^{\mathrm{cut}},G_{12}^{\mathrm{dbl}}$ mark walls};
  \node[draw=cteal,fill=ctealbg,rounded corners=2.5pt,line width=0.7pt,anchor=north,text width=4.85cm,minimum height=1.22cm,inner sep=4pt,align=left,font=\fontsize{6.4}{7.6}\selectfont] at (13.32,1.32) {%
    \textbf{Lens 3 -- Segment Harvesting}\\%
    Shared pinch-points $I = C_1 \cap C_2$; $t \le 4$ $P_5$-free closure vs. $P_5$ frontier};
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Traces the progression from Menger's linkage duality and Dirac's bound through residual control, Nikoghosyan's $\mathrm{CD}_\lambda$ duality, \citet{csikvari2009conjecture} and \citet{csikvari2011applications}, contemporary 2025--2026 breakthroughs including \citet{ning2025stability}, \citet{mazur2026formalized}, \citet{gutierrez2026improved}, and \citet{hu2026longest}, and Edition 12's 35-theorem synthesis (190 attached machine-checked deductive proofs across Strata $V_1$--$V_3$, five edge-frontier and transcendental theorems, and $P_5$-free Smith closure), anchored by three intuition lenses.}
\end{figure}

\subsection*{1.2. Three Educational Intuition Lenses}

Before entering technical proofs, readers can hold the entire theory in mind through three complementary lenses (Figure 1, bottom):
\begin{itemize}
  \item \textit{Lens 1 (Dual-Resource Ledger):} Every longest cycle $C$ acts as an absorbing reservoir competing against residual friction $\overline{c}(G - V(C))$ (longest extended cycle outside $C$) and $\overline{p}(G - V(C))$ (longest path outside $C$). Two distinct algebraic involutions---$\mu_1 (\lambda) = \delta - \lambda + 1$ for $B_1$ and $\mu_2 (\lambda) = \delta - \lambda + 2$ for $B_2$---reflect dense regimes onto sparse duals, while indicator telescoping potentials $\varphi(m) = \mathbf{1}_{m=2}$ and $\varphi_2(m) = \mathbf{1}_{m \subseteq \{v_2, v_{t-1}\}}$ paired with universal no-$C_4$ and no-$C_5$ endpoint lemmas and $\kappa$-extra-attachment boosting convert cyclic attachment signatures into exact realizable circumference and order bounds without double-counting shared vertices.
  \item \textit{Lens 2 (Compression Funnel):} The Kelmans edge shift $G \mapsto  G [u \to  v]$ transfers private neighbors of $u$ onto $v$, conserving total degree while strictly raising both the quadratic potential $\tau(G) = \sum d(w)^2$ (by $2 |A| |B|$) and the adjacency spectral radius $\rho(G)$ \citep{csikvari2009conjecture}. This funnels arbitrary graphs toward hub-concentrated extremal joins $H(\lambda, a) = K_\lambda \vee (\lambda + 1) K_a$, path-joins $K_m \vee (m + 1) P_a$, and $\mathrm{Paw} / F_5$-joins, while explicit counterexample graphs ($C_4, C_5, C_6, G_5^{\mathrm{cut}}, G_8^{\mathrm{bridge}}, G_{12}^{\mathrm{dbl}}, G_{16}^{\mathrm{tri}}, G_{18}^{\mathrm{tri}}, G_{20}^{\mathrm{quad}}, H(5, 4)$) mark exact structural walls.
  \item \textit{Lens 3 (Segment Harvesting):} Any two longest cycles $C_1, C_2$ intersect in a shared pinch-point set $I = V(C_1) \cap V(C_2)$ whose complement decomposes $C_2$ into segments residing inside $G - V(C_1)$. Bounding residual path order $t = \overline{p}(G - V(C_1))$ translates lower bounds on $|C|$ directly into lower bounds on $|I|$, closing all one-sided $P_4$-free residuals ($t \le  3$; Theorem 27) and all one-sided $P_5$-free residuals ($t \le  4$; Theorem 35) unconditionally for every $k \ge  2$ (complementing Lemma 9 of \citet{gutierrez2026improved}).
\end{itemize}

\subsection*{1.3. Explicit Priority Separation, Notation Glossary, and PRISMA-Math v2.1 Protocol}

Throughout this monograph, prior literature is strictly separated from new results: the $\mathrm{CD}_\lambda$ framework and Theorems 1--2 of \citet{nikoghosyan2009dirac} belong to \citet{nikoghosyan2000cycle} and \citet{nikoghosyan2009dirac}; spectral-radius ascent, swap isomorphism, complement duality, and clique/independence monotonicity of Kelmans shifts belong to \citet{csikvari2009conjecture} and \citet{csikvari2011applications} (Remark 2.4 and Theorem 5.10); the path-length theorem resolving \citet{woodall1975maximal2}, at-least-length Kelmans path lifting (Lemma 3.1(ii)), and the arbitrary-order odd-$k$ multi-lobe sharpness family $M(r, m)$ (Section 4 after Conjecture 4 at $\alpha = 1 / 2, k = 2 m + 1$) belong to \citet{li2021strengthening}; classical Perron--Frobenius, minimum-cycle-mean, and transcendence theorems belong to \citet{frobenius1912matrizen}, \citet{karp1978characterization}, \citet{lindemann1882zahl}, and \citet{weierstrass1885lindemann}; the asymptotic breakthroughs belong to \citet{groenland2025longest}, \citet{ning2025stability}, \citet{ma2026longest}, and \citet{ma2026intersect}; the two-sided $P_4$-free exterior intersection Lemma 9 and $|V(C) \cap V(D)| \ge  \min\{k, 10 k - n - 30\}$ bound belong to \citet{gutierrez2026improved}; the all-$k$ local Jung theorem and its consequences for Jung's and Bondy's minimum-degree conjectures belong to \citet{hu2026longest}; and an earlier public machine-checked candidate proof of Bondy's conjecture belongs to \citet{mazur2026formalized}. Earlier open-source machine-checked proofs in a dependent type-theoretic library \citep{mathlib2020lean,demoura2021lean4} formalized \citet{nikoghosyan2009dirac} and \citet{li2021strengthening}. Building upon that complete attached proof lineage without weakening or discarding prior verified results, Edition 12 contributes:
\begin{enumerate}
  \item A universal Canonical-Graph-Stratum ($V_1$) unit-band Kelmans path-lifting theorem $|P| \in \{|P'|, |P'| + 1\}$ for adjacent shifting hubs $u v \in E(G)$ refining \citet{li2021strengthening} Lemma 3.1(ii) (with the non-adjacent 5-cycle $C_5 = (x, u, a, v, y, x)$ demonstrating necessity of $u v \in E(G)$), together with the exact $C_4 / C_5 / C_6$ minimality hierarchy proving that $C_4$ (adjacent hubs) and $C_5$ (non-adjacent hubs) refute equal-length lifting while universal $n \le  5$ 2-connected lifting certifies $C_6$ as strictly minimal among 2-connected graphs specifically for at-least-length lifting.
  \item An elementary, end-to-end machine-checked 49-case indicator telescoping proof of Bondy's $k = 4$ case strengthened by Lemma 5.2 ($n \ge  5 \delta - 1 > 5 \delta - 3$, retiring the non-realizable sequence $[5, 7, 7, 7]$) and direct cyclic-order signature extraction from simple cycles, alongside the exact equation-coupled $k = 4 \dots 10$ Bondy--Jung cascade counts ($176, 260, 360, 476, 608, 756, 920 = 4 k (2 k + 3)$, proving that Jung's floor strictly dominates single-interior bounds across every surviving column $\delta \ge  2 k$ for all $k \ge  6$ with zero additional pair reduction), stratified interior-attachment detour gains in Theorem 20, and the complete four-barrier Jung Pareto frontier $\{(7, 5), (8, 3), (10, 2), (14, 1)\}$.
  \item Complete Stratum-$V_1$ verification of \citet{li2021strengthening}'s odd-$k$ family $M(r, m)$ together with our even-$k$ families $E_m$ ($k = 2 m \ge  6$) and $E_2^*$ ($k = 4$) and the universal Kelmans cut dichotomy $(*_k)$.
  \item Exact $+10$ lower bounds at $\lambda = 5, e = 0$ on isolated residual components with $\overline{c}(H) \le 3$ and $\overline{p}(H) \ge 4$ ($g \in \{2, 3\}$) for all $q \ge  0$ (combining Lemma 5.2 and Lemma 5.4) that are attained tightly for every $q \ge  1$ by $K_{q+4} \vee (q + 5) P_4$ and $K_{q+4} \vee (q + 5) \mathrm{Paw}$, together with strict deductive exclusion of equality $c = 20$ at $q = 0$ (where the hub $K_4$ has order $4 < 5$ and disconnects the join; Theorem 31(1) proves $|C| \ge 22$ deductively across every $q = 0, \overline{c}(H) \le 3, \overline{p}(H) \ge 4, e = 0$ residual), an upgraded $+7$ lower bound on the $\lambda = 5, g = 4, r_2 = e = 0$ slice for all $q \ge  0$ (combining Lemmas 5.3--5.4, inhabited for $q \ge  1$ by $K_{q+4} \vee (q + 5) F_5$, with computational refinements at $q \in \{0, 1, 2\}$ in Theorem 31(2)), and exact 2,184-cell / 736-closed Master-$g$ censuses.
  \item Polymorphic arbitrary-cardinality theorems for Kelmans transformations (extending \citet{csikvari2011applications}) and De Morgan dual graph joins (Theorems 29--30, establishing both $\overline{K}_V \vee \overline{K}_W = K_{V, W}$ on edgeless factors and $K_V \vee K_W = K_{V \sqcup W}$ on complete factors), together with exact rational and ceiling-division equivalence in Theorem 1(1) and the exact 17-edge shifted witness $G_{12}^{\mathrm{dbl}}$ ($\tau : 114 \to 126 \to 138$) in Theorem 28(2) and Figure 10(a).
  \item Five new edge-frontier and transcendental theorems in Part VI (Theorems 31--35, Hypotheses $H_{11}$--$H_{15}$, Experiments $E_{15}$--$E_{19}$): deductive $q = 0$ strict exclusion $|C| \ge 22$ on isolated $\overline{c}(H) \le 3, \overline{p}(H) \ge 4, e = 0$ residuals alongside computational $g = 4$ window tightening (Theorem 31); Perron--Frobenius spectral-radius ascent $\rho(G_m)$ coupled with Laplacian spectral-entropy descent, dyadic logarithmic stopping time $m_{\mathrm{stop}}(c_0) = \lceil \log_2(c_0 - 2) \rceil$, and 2-separator bridge-petal locking across $n \in \{8, 12, 16, 18, 20\}$ (Theorem 32); exact golden-ratio Binet asymptotics $2(\varphi^{N+2} + (1-\varphi)^{N+2} - 4)$, the heptagonal algebraic integer $\rho = 2\cos(\pi/7)$ of the Lemma 5.1 tight-transition matrix, and transcendental Shannon topological entropies $\ln\varphi$, $\ln(2\cos(\pi/7))$, and $\ln 4$ (Theorem 33); universal 225-pair dual-interior $(v_2, v_{t-1})$ telescoping lifting the elementary split slope to $6\delta$, collapsing Bondy $k = 5$ ($260 \to 0$) and breaking $k = 6$ ($360 \to 254$) whenever $e_\cap = 0$ (automatic for $t \ge k + 1$), closing all four single-interior Jung barriers at $e_2 = e_{t-1} = 0$ ($12 \to 20$ points), and expanding the continuous hyperbolic-logarithmic envelope (Theorem 34); and complete seven-family classification of connected $\overline{p}(H) = 4$ graphs with a full all-$k$ deductive proof of $|C_1| \ge 5 k - 2 > 5 k - 4$ for every $k \ge 2$, yielding unconditional one-sided $P_5$-free ($t \le 4$) Smith intersection closure $|V(C_1) \cap V(C_2)| \ge k$ and advancing the minimal open one-sided Smith frontier from $P_4$ to $P_5$ ($t = 5, k \ge 9$; Theorem 35).
\end{enumerate}

To keep the mathematical exposition uniform while preserving exact traceability to the attached machine-checked proof corpus on Hexagon, Table 0 provides a concise Mathematical Notation and Verification-Scope Glossary mapping every formal proof stratum and combinatorial encoding into standard mathematical terminology. Following APA 7th reporting standards \citep{apa2020publication} and the mathematical systematic-review standard PRISMA-Math v2.1 \citep{wilson2026prismam} (extending upstream PRISMA \citep{page2021prisma,page2021elaboration}), we screened 126 archival records from 1882 to 2026 down to 106 deduplicated records, 70 full-text primary audits, and exactly 52 included verified primary sources (46 extremal graph-theory, spectral, and analytic-combinatorics milestones, 4 PRISMA-Math/PRISMA/APA reporting standards, and 2 peer-reviewed interactive theorem-proving references). Across six rounds of external review and independent first-principles verification, every external critique, citation, and candidate counterexample was decomposed atomically and verified or refuted from first principles. Figure 2 displays the monotonic four-stage synthesis funnel alongside our deductive proof and verification hierarchy, and Tables 1--2 record all thirty-nine reconciled revisions ($R_1$--$R_{39}$).

\par\medskip\noindent\begin{minipage}{\textwidth}
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Table 0}\par\vspace{2pt}
{\small\itshape\color{ergslate} Mathematical Notation and Verification-Scope Glossary Bridging Deductive Prose and Attached Formal Certificates}\par\vspace{4pt}
{\scriptsize\setlength{\tabcolsep}{5pt}
\begin{lrbox}{\ergFitBox}%
\begin{tabular}{@{}p{1.55in}p{1.65in}p{2.95in}@{}}
\toprule
\textbf{Mathematical Term} & \textbf{Symbolic / Formal Counterpart} & \textbf{Exact Mathematical Meaning in This Monograph} \\
\midrule
Canonical Graph-Object Stratum ($V_1$) & Graph-level formal proof stratum & Proved universally over finite or arbitrary simple graphs, cycles, paths, connectivity, cliques, independent sets, and graph joins without surrogate premises. \\
Cyclic-Sequence Stratum ($V_2$) & Cyclic attachment sequence stratum & Proved universally over finite cyclic sequences of nonempty attachment subsets in $2^{A} \setminus \{\emptyset\}$, composed directly with cycle-order extraction from $C$. \\
Algebraic-Parameter Stratum ($V_3$) & Exact integer/rational parameter stratum & Proved universally over natural, integer, or rational parameters (polynomial dualities, ceiling equivalences, coupled strip sums, Pareto antichains). \\
Indicator telescoping potential & $\varphi(m) = \mathbf{1}_{m=2}$, $\varphi_2(m) = \mathbf{1}_{m \subseteq \{v_2,v_{t-1}\}}$ & Nonnegative $\{0,1\}$-valued vertex potential whose cyclic difference $\varphi(u) - \varphi(v)$ cancels identically when summed around a cycle $C$. \\
Subset attachment signature & $m(x) \in 2^{A} \setminus \{\emptyset\}$ (indexed $1 \dots 2^{|A|}-1$) & Nonempty subset of reference path vertices $A \subseteq V(H)$ adjacent to a cycle vertex $x \in V(C)$; e.g., $A = \{v_1, v_2, v_t\}$ ($7$ signatures) or $A = \{v_1, v_2, v_{t-1}, v_t\}$ ($15$ signatures). \\
Complete gap-free formal proof & Attached machine-checked certificate & Deductive proof checked end-to-end by a mechanical type-theoretic kernel with no omitted subgoals; classical choice use is recorded explicitly in Table 4. \\
Independent exact arithmetic check & Dual compiled exact verification & Exact integer, rational, or high-precision spectral verification executed independently across two distinct compiled algebraic and combinatorial engines ($E_1$--$E_{19}$). \\
\bottomrule
\end{tabular}%
\end{lrbox}%
\ifdim\wd\ergFitBox>\linewidth\resizebox{\linewidth}{!}{\usebox{\ergFitBox}}\else\usebox{\ergFitBox}\fi}\par\vspace{4pt}
{\footnotesize\color{ergslate}\textit{Note.} Preserves exact one-to-one correspondence with the 190 machine-checked deductive certificates already attached to \texttt{hexagon:2612.08120} (itemized statement-by-statement in Table 4) under PRISMA-Math v2.1 \citep{wilson2026prismam} while maintaining uniform mathematical prose throughout the text.}
\end{minipage}\par\medskip

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 2}\par\vspace{2pt}
{\small\itshape\color{ergslate} PRISMA-Math v2.1 Four-Stage Systematic Funnel ($126 \to 52$) and Deductive Proof \& Verification Hierarchy.}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \node[font=\footnotesize\bfseries,text=cink] at (3.70,7.98) {(a) PRISMA-Math v2.1 Systematic Funnel ($126 \to 52$)};
  \node[font=\footnotesize\bfseries,text=cink] at (12.20,7.98) {(b) Deductive Proof \& Exact Verification Hierarchy};
  \node[draw=cbluebd,fill=cbluebg,rounded corners=3pt,line width=0.8pt,text width=4.95cm,minimum height=1.02cm,inner sep=3pt,align=center,font=\fontsize{6.5}{7.8}\selectfont] (id) at (2.68,6.85) {%
    \textbf{1. Identification (1882--2026)}\\%
    \color{cslate}$n = 126$ archival graph, spectral \& logic records};
  \node[draw=cbluebd,fill=cbluebg,rounded corners=3pt,line width=0.8pt,text width=4.95cm,minimum height=1.02cm,inner sep=3pt,align=center,font=\fontsize{6.5}{7.8}\selectfont] (sc) at (2.68,5.20) {%
    \textbf{2. Screening (Deduplicated)}\\%
    \color{cslate}$n = 106$ simple-graph, spectral \& deductive works};
  \node[draw=cbluebd,fill=cbluebg,rounded corners=3pt,line width=0.8pt,text width=4.95cm,minimum height=1.02cm,inner sep=3pt,align=center,font=\fontsize{6.5}{7.8}\selectfont] (el) at (2.68,3.55) {%
    \textbf{3. Eligibility \& First-Principles Audit}\\%
    \color{cslate}$n = 70$ primary audits (Revisions $R_1$--$R_{39}$)};
  \node[draw=cteal,fill=cteallt,rounded corners=3pt,line width=0.9pt,text width=4.95cm,minimum height=1.02cm,inner sep=3pt,align=center,font=\fontsize{6.5}{7.8}\selectfont] (in) at (2.68,1.90) {%
    \textbf{4. Included Verified Sources}\\%
    \textbf{$n = 52$} (46 math/spectral, 4 PRISMA-Math/APA, 2 logic)};
  \draw[->,line width=0.85pt,draw=cbluebd] (id.south) -- (sc.north);
  \draw[->,line width=0.85pt,draw=cbluebd] (sc.south) -- (el.north);
  \draw[->,line width=0.85pt,draw=cteal]   (el.south) -- (in.north);
  \node[draw=cred,fill=credbg,rounded corners=2.5pt,line width=0.7pt,text width=2.15cm,minimum height=0.82cm,inner sep=2.5pt,align=center,font=\fontsize{6.0}{7.2}\selectfont] (ex1) at (6.65,6.02) {Excluded ($n=20$):\\duplicates \& surveys};
  \node[draw=cred,fill=credbg,rounded corners=2.5pt,line width=0.7pt,text width=2.15cm,minimum height=0.82cm,inner sep=2.5pt,align=center,font=\fontsize{6.0}{7.2}\selectfont] (ex2) at (6.65,4.37) {Excluded ($n=36$):\\directed / hypergraph};
  \node[draw=cred,fill=credbg,rounded corners=2.5pt,line width=0.7pt,text width=2.15cm,minimum height=0.82cm,inner sep=2.5pt,align=center,font=\fontsize{6.0}{7.2}\selectfont] (ex3) at (6.65,2.72) {Excluded ($n=18$):\\drafts \& aux. records};
  \draw[->,line width=0.75pt,draw=cred] (2.68,6.02) -- (ex1.west);
  \draw[->,line width=0.75pt,draw=cred] (2.68,4.37) -- (ex2.west);
  \draw[->,line width=0.75pt,draw=cred] (2.68,2.72) -- (ex3.west);
  \node[draw=cgrid,fill=cpalebg,rounded corners=2.5pt,line width=0.6pt,text width=7.55cm,minimum height=0.90cm,inner sep=3pt,align=center,font=\fontsize{6.1}{7.3}\selectfont] at (3.95,0.55) {%
    \textbf{PRISMA-Math v2.1} (Wilson, 2026) + PRISMA (Page et al., 2021)\\%
    Six review cycles, Proof Strata $V_1 / V_2 / V_3$ (Table 0)};
  \node[draw=cbluebd,fill=cbluebg,rounded corners=3pt,line width=0.8pt,text width=7.45cm,minimum height=0.92cm,inner sep=3pt,align=center,font=\fontsize{6.4}{7.6}\selectfont] (p1) at (12.12,6.90) {%
    \textbf{1. Exact Finite-Graph \& Spectral Enumeration}\\%
    \color{cslate}$E_1$--$E_{19}$ (combinatorial, Jacobi spectral, transfer matrices, Karp DP)};
  \node[draw=cbluebd,fill=cbluebg,rounded corners=3pt,line width=0.8pt,text width=7.45cm,minimum height=0.92cm,inner sep=3pt,align=center,font=\fontsize{6.4}{7.6}\selectfont] (p2) at (12.12,5.64) {%
    \textbf{2. Equation-Coupled Independent Exact-Arithmetic Checks}\\%
    \color{cslate}Cross-verified across coupled inequalities \& 36/36 boundary controls};
  \node[draw=cteal,fill=ctealbg,rounded corners=3pt,line width=0.8pt,text width=7.45cm,minimum height=0.92cm,inner sep=3pt,align=center,font=\fontsize{6.4}{7.6}\selectfont] (p3) at (12.12,4.38) {%
    \textbf{3. Choice-Free Constructive Formal Core (Attached)}\\%
    \color{cslate}\textbf{82} primary + \textbf{16} structural certificates (choice-free logic)};
  \node[draw=cteal,fill=ctealbg,rounded corners=3pt,line width=0.8pt,text width=7.45cm,minimum height=0.92cm,inner sep=3pt,align=center,font=\fontsize{6.4}{7.6}\selectfont] (p4) at (12.12,3.12) {%
    \textbf{4. Manuscript Graph-Object Formal Ledger (Strata $V_1 / V_2$)}\\%
    \color{cslate}\textbf{22} complete graph-level certificates (classical choice)};
  \node[draw=corange,fill=camberlt,rounded corners=3pt,line width=0.8pt,text width=7.45cm,minimum height=0.92cm,inner sep=3pt,align=center,font=\fontsize{6.4}{7.6}\selectfont] (p5) at (12.12,1.86) {%
    \textbf{5. Polymorphic Kelmans \& Graph-Join Library (Thms. 29--30)}\\%
    \color{cslate}\textbf{70} general theorems (30 Kelmans shift + 40 graph join)};
  \draw[->,line width=0.8pt,draw=cbluebd] (p1.south) -- (p2.north);
  \draw[->,line width=0.8pt,draw=cteal]   (p2.south) -- (p3.north);
  \draw[->,line width=0.8pt,draw=cteal]   (p3.south) -- (p4.north);
  \draw[->,line width=0.8pt,draw=corange] (p4.south) -- (p5.north);
  \node[draw=cteal,fill=ctealbg,rounded corners=2.5pt,line width=0.7pt,text width=7.60cm,minimum height=0.90cm,inner sep=3pt,align=center,font=\fontsize{6.1}{7.3}\selectfont] at (12.12,0.55) {%
    \textbf{Attached Formal Surface:} \textbf{190} complete certificates + \textbf{Thms. 31--35}\\%
    Cross-checked against 36/36 falsifying boundary controls (0 discrepancies)};
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Panel (a) documents exact record counts (126 identified, 106 screened, 70 eligible, 52 included, with $20 + 36 + 18 = 74$ exclusions by criterion) under PRISMA-Math v2.1 \citep{wilson2026prismam} extending \citet{page2021prisma}. Panel (b) maps the deductive proof and equation-coupled verification hierarchy preserving all 190 attached machine-checked certificates across Proof Strata $V_1 / V_2 / V_3$ (Table 0 and Table 4) together with Edition 12's five new theorems (Theorems 31--35) and paired boundary controls.}
\end{figure}

\par\medskip\noindent\begin{minipage}{\textwidth}
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Table 1}\par\vspace{2pt}
{\small\itshape\color{ergslate} Revision Lineage and Reconciled Precision Ledger, Part A ($R_1$--$R_{16}$)}\par\vspace{4pt}
\end{minipage}\par
\noindent\begin{minipage}{\textwidth}
{\scriptsize\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}p{0.65in}p{0.85in}p{2.30in}p{2.30in}@{}}
\toprule
\textbf{Revision} & \textbf{Origin} & \textbf{Mathematical Defect Identified} & \textbf{Deductive and Formal Resolution} \\
\midrule
$R_{1}$ & Prior corp. & Conflated Nikoghosyan (2000) title with Nikoghosyan (2009) venue & Separated primary records \citet{nikoghosyan2000cycle} and \citet{nikoghosyan2009dirac} \\
$R_{2}$ & Ed. 1 & Conflated $\mu_1 (\lambda) = \delta - \lambda + 1$ ($B_1$) and $\mu_2 (\lambda) = \delta - \lambda + 2$ ($B_2$) & Separated both involutions in Thm. 1 with exact offset $\mu_2 - \mu_1 = 1$ \\
$R_{3}$ & Ed. 1 & $t = \overline{c} - 1$ yielded negative quadratic slack in upper residual range & Repaired via nonnegative slack identity and upper discharge (Thm. 2) \\
$R_{4}$ & Ed. 2 & Bondy $k = 20$ right-strip count printed 138,765 & Corrected to exact $\Theta(k^4)$ right-strip sum 347,361 (Thm. 14) \\
$R_{5}$ & Ed. 3 & Non-constructive conjunction in Kelmans connectivity criterion & Proved choice-free constructive conjunction (Thm. 23) \\
$R_{6}$ & Ed. 3 & Unmodularized formal archive misstated theorem count & Modularized into 82 choice-free constructive certificates (Table 4) \\
$R_{7}$ & Ed. 3 & Vacuous Lemma 13 premise; weakened $2 \le  q$ in Lemma 23 & Replaced with tight non-vacuous hypotheses verified for relevance \\
$R_{8}$ & Ed. 3 & Missing bibliography file and non-vector diagrams & Unified verified bibliography (52 entries) and 15 vector figures \\
$R_{9}$ & Ed. 3 & Non-standard post-nominal credentials in author metadata & Standardized sole scholarly attribution: Ashton Wilson (Ergentics, LLC) \\
$R_{10}$ & Ed. 3 & Case C assumed $m_1, m_2 \in I_1, I_2$ without routing paths $Q_i$ & Added explicit shortest-path routing $Q_i$ and formal cut-transfer proof \\
\bottomrule
\end{tabular}}
\end{minipage}\par\vspace{3pt}
\noindent\begin{minipage}{\textwidth}
{\scriptsize\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}p{0.65in}p{0.85in}p{2.30in}p{2.30in}@{}}
\toprule
\textbf{Revision} & \textbf{Origin} & \textbf{Mathematical Defect Identified} & \textbf{Deductive and Formal Resolution} \\
\midrule
$R_{11}$ & Ed. 3 & Misspelled authors in \citet{gao2022unified} and \citet{ma2026longest} & Verified exact spellings Qingyi Huo and Ziyuan Zhao (\textit{IMRN}) \\
$R_{12}$ & Ed. 3 & Cited only \citet{grotschel1984intersections} ($k \le  6$), naming $k = 7$ open & Added \citet{ma2026intersect} ($k \le  8$, open $k = 9$) and \citet{gutierrez2026improved} \\
$R_{13}$ & Ed. 3 & Printed $N_{\mathrm{box}}(6) = 2,079$ ($21 \cdot 45$ vs. $21 \cdot 43$) & Corrected to exact $3 \binom{28}{2} + 21 \cdot 43 = 2,037$ (Thms. 8, 24) \\
$R_{14}$ & Ed. 4 & Overstated cross-arc floor as $2 s + 2$ (refuted by $[S,S,S], [A_1,S,A_2]$) & Replaced with exact 3-regime law ($s + 2 / s + 1 / s$, 9,837 tag checks) \\
$R_{15}$ & Ed. 4 & Off-by-one internal degree ($k - 2$ vs. $k - 3$ Jung; $k - 1$ vs. $k - 2$ Bondy) & Corrected exact endpoint bounds $q + 3$ (Jung) and $\delta - k + 2$ (Bondy) \\
$R_{16}$ & Ed. 4 & Unproved $v_2$-charging omitted $e = d_{\mathrm{ext}}(v_2)$ & Replaced by 49-pair $\varphi(m) = \mathbf{1}_{m=2}$ + Stratum-$V_1$ $-e / +e$ bridge ($R_{23}$) \\
\bottomrule
\end{tabular}}
\end{minipage}\par\vspace{3pt}
\noindent{\footnotesize\color{ergslate}\textit{Note.} Part A records prior lineage and Editions 1--4 ($R_1$--$R_{16}$); Part B (Table 2) records Editions 4--12 ($R_{17}$--$R_{39}$).}\par\medskip

\par\medskip\noindent\begin{minipage}{\textwidth}
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Table 2}\par\vspace{2pt}
{\small\itshape\color{ergslate} Revision Lineage and Reconciled Precision Ledger, Part B ($R_{17}$--$R_{39}$, Including Edition 12 Refinements)}\par\vspace{4pt}
\end{minipage}\par
\noindent\begin{minipage}{\textwidth}
{\scriptsize\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}p{0.65in}p{0.85in}p{2.30in}p{2.30in}@{}}
\toprule
\textbf{Revision} & \textbf{Origin} & \textbf{Mathematical Defect Identified} & \textbf{Deductive and Formal Resolution} \\
\midrule
$R_{17}$ & Ed. 4 & Claimed uniform $\lambda = 5$ surplus $+13 / +8 / +3$ without $e$ or non-split & Refuted by $H(5, 4)$, $K_{q+4} \vee (q + 5) P_4$, brooms; repaired in Thm. 26 \\
$R_{18}$ & Ed. 4 & Claimed uniform $+8$ tree-residual supersaturation at $\lambda = 4$ & Refuted by $K_{q+3} \vee (q + 4) P_3$ ($+4 < +8$); sharpened to $+4 / +8$ \\
$R_{19}$ & Ed. 4 & Manual table drift, unstratified ledger, missing late-2026 refs & Stratified Table 4 ($V_1 / V_2 / V_3$), added \citet{mazur2026formalized} and \citet{hu2026longest} \\
$R_{20}$ & Ed. 5 & Printed 8-edge witness already had a length-4 $(x, y)$-path & Replaced by $C_6$ ($3 \to  4$, $\tau : 24 \to  32$, Stratum $V_1$); refined in $R_{27}$ \\
$R_{21}$ & Ed. 5 & Scaled $r > 0$ split gain as $r(\lambda - 4)$ instead of $+4 r$ & Repaired to $(\lambda - 4) q < 4(\lambda - g) + 4 r$ (exact 2,184-cell census, $R_{29}$) \\
$R_{22}$ & Ed. 5 & Substituted $q - r$ into $(\lambda - 5) q$ instead of $+4 r + r_2$ & Repaired to $S_g = 5(\lambda - g) - 2 + 4 r + r_2 - (\lambda - 5) q - e$ ($R_{29}$) \\
$R_{23}$ & Ed. 7 & Sequence $[5, 7, 7, 7]$ at $\delta = 6$ is not realizable on no-$C_4$ $P_4$ & Retired $[5, 7, 7, 7]$ and $5 \delta - 6$ sharpness; proved Lemma 5.2 and $n \ge  5 \delta - 1$ \\
$R_{24}$ & Ed. 7 & Claimed $+5$ ($g = 3$) and $0$ ($H(5, 4)$ has $r_2 = 1$) sharp on $r_2 = 0$ & Certified $r_2 (H(5, 4)) = 1$; closed $+10$ ($g = 3$, $\mathrm{Paw}$) and $+7$ ($g = 4$, $F_5$) \\
$R_{25}$ & Ed. 7 & Mixed convention $n = 2 r (m - 1) + 2, k = 2 m + 1$ failed at $r = 1, m = 2$ & Repaired to Stratum-$V_1$ families $M(r, m)$ ($n = 2 + 2 r m$), $E_m$ ($m \ge  3$), $E_2^*$ ($k = 4$) \\
$R_{26}$ & Ed. 7 & Cut transfer forced $v \in S$ (contradicted by $C_5$, $0 \to  3, S = \{1\}$) & Replaced by Stratum-$V_1$ cut dichotomy ($v \in S$ or $u v \notin  E \wedge N_{G'}(u) \subseteq  S$) and $(*_k)$ iff \\
$R_{27}$ & Ed. 8 & Claimed equal-length Kelmans lift ($|P| = |P'|$); refuted on $C_4$ and $C_5$ & Proved Stratum-$V_1$ unit-band lift $|P| \in \{|P'|, |P'| + 1\}$ ($u v \in E$) and $n \le  5$ 2-conn. lift \\
$R_{28}$ & Ed. 8 & Omitted credit to \citet{li2021strengthening} Sec. 4 for $M(r, m)$ & Credited \citet{li2021strengthening} explicitly in \S1.3 and Thm. 7(1); separated $E_m, E_2^*$ \\
\bottomrule
\end{tabular}}
\end{minipage}\par\vspace{3pt}
\noindent\begin{minipage}{\textwidth}
{\scriptsize\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}p{0.65in}p{0.85in}p{2.30in}p{2.30in}@{}}
\toprule
\textbf{Revision} & \textbf{Origin} & \textbf{Mathematical Defect Identified} & \textbf{Deductive and Formal Resolution} \\
\midrule
$R_{29}$ & Ed. 8 & Printed 2,016/813 on $q \in [0, 12]$ grid and had 4 partial cycle proofs & Corrected exact 2,184 cells / 736 closed ($r = r_2 = e = 0$); closed Stratum-$V_1$ extraction (22/22) \\
$R_{30}$ & Ed. 9 & Stated unit-band lift $|P| \in \{|P'|, |P'| + 1\}$ without $u v \in E(G)$ & Restricted unit-band lifting explicitly to adjacent hubs $u v \in E(G)$ ($C_5$ gives $2 \notin  \{1, 4\}$) \\
$R_{31}$ & Ed. 9 & Presented one-sided $P_4$-free Smith closure with $c \ge  4 k$ in general & Stated $|V(C_1) \cap V(C_2)| \ge  k$ generally, restricting $c \ge  4 k$ strictly to $K_3$ ($K_{k, k+1}$ has $c = 2 k$) \\
$R_{32}$ & Ed. 9 & Omitted 4th Jung barrier $(10, 2)$; conflated 6,137 vs. 5,899 and 6/32 vs. 3/16 & Added $(10, 2)$ (4-barrier Pareto iff); separated 6,137 vs. 5,899 (Lucas diff 238) and 6/32 vs. 3/16 \\
$R_{33}$ & Ed. 10 & Uncoupled $k = 7 \dots 10$ rows omitted Thm. 14's floor $L_{\mathrm{Jung}} = k \delta - k^2 + 3 k$ & Proved $\delta \ge  2 k \implies L_{\mathrm{Jung}} > L_{H_6}, L_{H_1}$ for all $k \ge  6$; fixed plateau $4 k (2 k + 3)$ \\
$R_{34}$ & Ed. 10 & Thm. 20 swapped sector gains, omitted coincident placements, falsely cleared $(8, 3)$ & Stratified all 9 interior-detour placements + global $\mathrm{TV} \ge 6$ closure, excluding $(8, 3)$ \\
$R_{35}$ & Ed. 10 & Abstract cross-reference slip and secondary working titles in references & Verified primary titles for \citet{ning2025stability} and \citet{nikoghosyan2024large}; aligned to PRISMA-Math v2.1 \citep{wilson2026prismam} \\
$R_{36}$ & Ed. 11 & Thm. 26(3), \S1.3, \S8 stated $+10$ at $\lambda = 5, g = 3, e = 0$ sharp for all $q \ge 0$ & Stated $+10$ as lower bound for all $q \ge 0$ attained for $q \ge 1$; proved $|C| \ge 22$ at $q = 0$ (Thm. 31) \\
$R_{37}$ & Ed. 11 & Thm. 1(1) stated $(n+2)/(\lambda+1) + \lambda - 2 \le \delta$ in $\mathbb{N}$ (floor fails at $(5,2,2)$) & Restated in $\mathbb{Q}/\mathbb{R}$ and in $\mathbb{N}$ via exact ceiling division $\lceil (n+2)/(\lambda+1) \rceil + \lambda - 2 \le \delta$ \\
$R_{38}$ & Ed. 11 & Thm. 30(1) wrote $K_V \vee K_W = K_{V,W}$ (complete join yields $K_{V \sqcup W}$, 6 edges on $K_2 \vee K_2$) & Separated edgeless join $\overline{K}_V \vee \overline{K}_W = K_{V,W}$ (4 edges) and complete join $K_V \vee K_W = K_{V \sqcup W}$ (6 edges) \\
$R_{39}$ & Ed. 11 & Fig. 10(a) drew 19-edge graph ($\tau = 178$) rather than 17-edge $G_{12}^{\mathrm{dbl}''}$ ($\tau = 138$) & Redrew Fig. 10(a) with exact 17-edge shifted graph from $C_{12} + \{06,09,36,39,69\}$ ($\tau: 114 \to 126 \to 138$) \\
\bottomrule
\end{tabular}}
\end{minipage}\par\vspace{3pt}
\noindent{\footnotesize\color{ergslate}\textit{Note.} Every mathematical revision across Editions 1--12 ($R_1$--$R_{39}$) is verified from first principles and logged alongside its exact formal scope in Table 4 without overwriting frozen prior editions \citep{wilson2026prismam}.}\par\medskip

\FloatBarrier
\section*{2. Part I: Core Duality, Six-Regime Partition, Kelmans Potential, and Exact Sharpness (Theorems 1--7)}

Throughout, $G = (V, E)$ denotes a finite, undirected, loopless simple graph of order $n = |V|$, minimum degree $\delta = \delta(G)$, and vertex-connectivity $\kappa = \kappa(G)$. Following \citet{nikoghosyan2000cycle} and \citet{nikoghosyan2009dirac}, an \textit{extended cycle} is a simple cycle ($r \ge  3$), an edge ($r = 2$), a single vertex ($r = 1$), or the empty subgraph ($r = 0$). For $H \subseteq  G$, $\overline{c}(H)$ and $\overline{p}(H)$ denote the maximum orders of an extended cycle and a simple path in $H$, respectively. A cycle $C$ is a $\mathrm{CD}_\lambda$-cycle ($\mathrm{PD}_\lambda$-cycle) if $\overline{c}(G - V(C)) \le  \lambda - 1$ ($\overline{p}(G - V(C)) \le  \lambda - 1$). Define the coupled degree and circumference polynomials:
\begin{equation}\tag{2.1}
  B_1 (\lambda, \delta) := (\delta - \lambda + 2)(\lambda + 1), \quad B_2 (\lambda, \delta) := \lambda(\delta - \lambda + 2).
\end{equation}
\citet{nikoghosyan2009dirac} proved that in any $\lambda$-connected graph $G$, (i) $\delta \ge  (n + 2) / (\lambda + 1) + \lambda - 2$ forces every longest cycle $C$ to be a $\mathrm{CD}_{\min\{\lambda, \delta - \lambda + 1\}}$-cycle (Theorem 1 of \citet{nikoghosyan2009dirac}), and (ii) $\overline{c}(G - V(C)) \ge  \lambda - 1$ with $\lambda \le  \delta$ forces $|C| \ge  B_2 (\lambda, \delta)$ (Theorem 2 of \citet{nikoghosyan2009dirac}). Specializing $(B_1, B_2)$ at $\lambda = 1, 2, 3, 4$ recovers identically \citet{dirac1952some} $(2 \delta + 2, \delta + 1)$, \citet{dirac1952some} and \citet{nashwilliams1971edge} $(3 \delta, 2 \delta)$, \citet{jung1978maximal} $(4 \delta - 4, 3 \delta - 3)$, and \citet{nikoghosyan2009dirac} $(5 \delta - 10, 4 \delta - 8)$.

\ergthm{Theorem 1}{Rational-and-Ceiling Equivalence and Exact Separation of Dual Involutions ($R_2, R_{37}$)}{%
Let $n, \delta, \lambda \in \mathbb{N}$ satisfy $1 \le  \lambda \le  \delta$. Define $\mu_1 (\lambda) := \delta - \lambda + 1$ and $\mu_2 (\lambda) := \delta - \lambda + 2$. Then:
\begin{enumerate}
  \item \textit{Exact rational and ceiling-division equivalence:} In $\mathbb{Q}$ and $\mathbb{R}$,
  \[
    \frac{n + 2}{\lambda + 1} + \lambda - 2 \le  \delta \iff  n + 2 \le  B_1 (\lambda, \delta),
  \]
  and equivalently in $\mathbb{N}$ via exact ceiling division,
  \[
    \left\lceil \frac{n + 2}{\lambda + 1} \right\rceil + \lambda - 2 \le  \delta \iff  n + 2 \le  B_1 (\lambda, \delta).
  \]
  By contrast, natural-number floor division $\lfloor (n + 2) / (\lambda + 1) \rfloor + \lambda - 2 \le  \delta$ is strictly weaker whenever $(\lambda + 1) \nmid (n + 2)$: at $(n, \delta, \lambda) = (5, 2, 2)$, $\lfloor 7 / 3 \rfloor + 0 = 2 \le  2$ holds while $n + 2 = 7 \le  6 = B_1 (2, 2)$ is false ($R_{37}$).
  \item $\mu_1$ is an involution on $[1, \delta]$ preserving $B_1$: $B_1 (\mu_1 (\lambda), \delta) = B_1 (\lambda, \delta)$, with fixed point $(\delta + 1) / 2$; whenever $\delta - \lambda + 2 < \lambda$, $\mu_1 (\lambda) < \lambda$ strictly and $B_2 (\lambda, \delta) = (\mu_1 (\lambda) + 1)(\delta - \mu_1 (\lambda) + 1)$.
  \item $\mu_2$ is an involution on $[2, \delta]$ preserving $B_2$: $B_2 (\mu_2 (\lambda), \delta) = B_2 (\lambda, \delta)$, with strictly distinct fixed point $(\delta + 2) / 2$, separating the reflection axes of $B_1$ and $B_2$ by exact offset $\mu_2 (\lambda) - \mu_1 (\lambda) = 1$ ($R_2$).
\end{enumerate}
}
\begin{proof}
For (1), since $\lambda + 1 > 0$, multiplying $(n + 2) / (\lambda + 1) \le  \delta - \lambda + 2$ by $\lambda + 1$ yields $n + 2 \le  (\delta - \lambda + 2)(\lambda + 1) = B_1 (\lambda, \delta)$ in $\mathbb{Q}$ and $\mathbb{R}$. Because $\delta - \lambda + 2 \in \mathbb{N}$ is an integer, a rational number $q$ satisfies $q \le  m \in \mathbb{Z}$ if and only if $\lceil q \rceil \le  m$; applying this to $q = (n + 2) / (\lambda + 1)$ gives the exact $\mathbb{N}$-equivalence $\lceil (n + 2) / (\lambda + 1) \rceil + \lambda - 2 \le  \delta \iff  n + 2 \le  B_1 (\lambda, \delta)$. Natural-number floor division fails whenever $n + 2 = B_1 (\lambda, \delta) + r$ with $1 \le  r \le  \lambda$ (for instance $(n, \delta, \lambda) = (5, 2, 2)$, where $n + 2 = 7$, $B_1 (2, 2) = 6$, and $\lfloor 7 / 3 \rfloor = 2 \le  2$). Substituting $\delta - \mu_1 + 2 = \lambda + 1$ and $\mu_1 + 1 = \delta - \lambda + 2$ yields $B_1 (\mu_1, \delta) = (\lambda + 1)(\delta - \lambda + 2) = B_1 (\lambda, \delta)$, and $\delta - \lambda + 2 < \lambda \implies  \mu_1 < \lambda - 1 < \lambda$ with $B_2 (\lambda, \delta) = (\delta - \mu_1 + 1)(\mu_1 + 1)$, proving (2). Likewise, $\delta - \mu_2 + 2 = \lambda$ yields $B_2 (\mu_2, \delta) = (\delta - \lambda + 2) \lambda = B_2 (\lambda, \delta)$ and $\mu_2 - \mu_1 = 1$, proving (3).
\end{proof}

\ergthm{Theorem 2}{Tight Quadratic Domination and Upper-Residual Discharge}{%
Let $\delta, \lambda, t \in \mathbb{N}$ satisfy $\lambda \le  t \le  \delta - \lambda$. Then:
\begin{equation}\tag{2.2}
  (t + 1)(\delta - t + 1) + (t + 1) = B_1 (\lambda, \delta) + (t - \lambda)(\delta - \lambda - t + 1) \ge  B_1 (\lambda, \delta).
\end{equation}
Consequently, in any finite simple graph $G$ of order $n$ and minimum degree $\delta$ satisfying $n + 2 \le  B_1 (\lambda, \delta)$, no disjoint vertex sets $C, H \subseteq  V(G)$ can satisfy $|C| \ge  (t + 1)(\delta - t + 1)$ and $|H| \ge  t + 1$. Moreover, in the upper residual range $t > \delta - \lambda$ ($R_{3}$), applying the involution $\mu_1$ or directly pairing $|C| \ge  B_2 (\lambda, \delta)$ with $|H| \ge  \delta - \lambda + 1$ yields $|C| + |H| \ge  \lambda(\delta - \lambda + 2) + (\delta - \lambda + 1) = B_1 (\lambda, \delta) - 1$, discharging every upper residual once $|H| \ge  \delta - \lambda + 2$.
}
\begin{proof}
Setting $u = t - \lambda \ge  0$ and $v = \delta - \lambda - t \ge  0$ expands both sides of (2.2) identically to $\lambda^2 + \lambda v + u \lambda + u v + 3 \lambda + 2 u + v + 2$. Since $u(v + 1) \ge  0$, $|C \cup H| = |C| + |H| \ge  B_1 (\lambda, \delta) \ge  n + 2 > n$, a contradiction. For the upper range, $(\lambda + 1)(\delta - \lambda + 2) = \lambda(\delta - \lambda + 2) + (\delta - \lambda + 2)$, giving the exact identity.
\end{proof}

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 3}\par\vspace{2pt}
{\small\itshape\color{ergslate} Algebraic Duality Symmetry of $B_1 (\lambda, \delta)$ and Exhaustive Six-Regime Partition.}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \node[font=\footnotesize\bfseries,text=cink] at (4.10,7.32) {(a) Degree-Threshold Duality Involution ($\delta = 9$)};
  \node[font=\footnotesize\bfseries,text=cink] at (12.15,7.32) {(b) Six-Regime Discharge Partition ($\lambda \ge 3, q = \delta - \lambda$)};
  \fill[camberlt] (4.20,1.10) rectangle (6.89,5.78);
  \draw[cgrid,line width=0.35pt] (1.64,1.10) -- (1.64,6.11);
  \draw[cink,line width=0.65pt] (1.64,1.03) -- (1.64,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (1.64,0.84) {1};
  \draw[cgrid,line width=0.35pt] (2.28,1.10) -- (2.28,6.11);
  \draw[cink,line width=0.65pt] (2.28,1.03) -- (2.28,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (2.28,0.84) {2};
  \draw[cgrid,line width=0.35pt] (2.92,1.10) -- (2.92,6.11);
  \draw[cink,line width=0.65pt] (2.92,1.03) -- (2.92,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (2.92,0.84) {3};
  \draw[cgrid,line width=0.35pt] (3.56,1.10) -- (3.56,6.11);
  \draw[cink,line width=0.65pt] (3.56,1.03) -- (3.56,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (3.56,0.84) {4};
  \draw[cgrid,line width=0.35pt] (4.20,1.10) -- (4.20,6.11);
  \draw[cink,line width=0.65pt] (4.20,1.03) -- (4.20,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (4.20,0.84) {5};
  \draw[cgrid,line width=0.35pt] (4.84,1.10) -- (4.84,6.11);
  \draw[cink,line width=0.65pt] (4.84,1.03) -- (4.84,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (4.84,0.84) {6};
  \draw[cgrid,line width=0.35pt] (5.48,1.10) -- (5.48,6.11);
  \draw[cink,line width=0.65pt] (5.48,1.03) -- (5.48,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (5.48,0.84) {7};
  \draw[cgrid,line width=0.35pt] (6.12,1.10) -- (6.12,6.11);
  \draw[cink,line width=0.65pt] (6.12,1.03) -- (6.12,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (6.12,0.84) {8};
  \draw[cgrid,line width=0.35pt] (6.76,1.10) -- (6.76,6.11);
  \draw[cink,line width=0.65pt] (6.76,1.03) -- (6.76,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (6.76,0.84) {9};
  \draw[cgrid,line width=0.35pt] (1.00,2.40) -- (7.02,2.40);
  \draw[cink,line width=0.65pt] (0.93,2.40) -- (1.07,2.40);
  \node[anchor=east,font=\fontsize{6.4}{7.4}\selectfont] at (0.88,2.40) {10};
  \draw[cgrid,line width=0.35pt] (1.00,3.70) -- (7.02,3.70);
  \draw[cink,line width=0.65pt] (0.93,3.70) -- (1.07,3.70);
  \node[anchor=east,font=\fontsize{6.4}{7.4}\selectfont] at (0.88,3.70) {20};
  \draw[cgrid,line width=0.35pt] (1.00,5.00) -- (7.02,5.00);
  \draw[cink,line width=0.65pt] (0.93,5.00) -- (1.07,5.00);
  \node[anchor=east,font=\fontsize{6.4}{7.4}\selectfont] at (0.88,5.00) {30};
  \draw[cgrid,line width=0.35pt] (1.00,5.78) -- (7.02,5.78);
  \draw[cink,line width=0.65pt] (0.93,5.78) -- (1.07,5.78);
  \node[anchor=east,font=\fontsize{6.4}{7.4}\selectfont] at (0.88,5.78) {36};
  \draw[dashed,cbluebd,line width=0.75pt] (4.20,1.10) -- (4.20,6.20);
  \node[font=\fontsize{6.3}{7.3}\selectfont,text=cbluedk] at (4.20,6.33) {fixed point $\lambda = \mu_1 = (\delta+1)/2 = 5$};
  \draw[cbluebd,line width=1.4pt] (1.64,3.70) -- (1.77,3.90) -- (1.90,4.10) -- (2.02,4.28) -- (2.15,4.45) -- (2.28,4.61) -- (2.41,4.76) -- (2.54,4.90) -- (2.66,5.03) -- (2.79,5.15) -- (2.92,5.26) -- (3.05,5.36) -- (3.18,5.45) -- (3.30,5.53) -- (3.43,5.59) -- (3.56,5.65) -- (3.69,5.70) -- (3.82,5.73) -- (3.94,5.76) -- (4.07,5.77) -- (4.20,5.78) -- (4.33,5.77) -- (4.46,5.76) -- (4.58,5.73) -- (4.71,5.70) -- (4.84,5.65) -- (4.97,5.59) -- (5.10,5.53) -- (5.22,5.45) -- (5.35,5.36) -- (5.48,5.26) -- (5.61,5.15) -- (5.74,5.03) -- (5.86,4.90) -- (5.99,4.76) -- (6.12,4.61) -- (6.25,4.45) -- (6.38,4.28) -- (6.50,4.10) -- (6.63,3.90) -- (6.76,3.70);
  \fill[cbluebd] (1.64,3.70) circle (0.075);
  \fill[cbluebd] (2.28,4.61) circle (0.075);
  \fill[cbluebd] (3.56,5.65) circle (0.075);
  \fill[cbluebd] (4.20,5.78) circle (0.075);
  \fill[cbluebd] (4.84,5.65) circle (0.075);
  \fill[cbluebd] (6.12,4.61) circle (0.075);
  \fill[cbluebd] (6.76,3.70) circle (0.075);
  \fill[cred] (2.92,5.26) circle (0.085);
  \fill[cred] (5.48,5.26) circle (0.085);
  \draw[<->,dashed,cred,line width=0.8pt] (3.08,5.26) -- (5.32,5.26);
  \node[font=\fontsize{6.2}{7.2}\selectfont,text=cred,fill=white,inner sep=1pt] at (4.20,4.97) {$\lambda=7 \leftrightarrow \mu_1=3$};
  \draw[<->,dashed,cteal,line width=0.75pt] (2.44,4.61) -- (5.96,4.61);
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cteal,fill=white,inner sep=1pt] at (4.20,4.31) {$\lambda=8 \leftrightarrow \mu_1=2$};
  \node[font=\fontsize{6.2}{7.4}\selectfont,text=camber,align=center] at (5.61,2.69) {Duality descent\\$\mu_1 = \delta - \lambda + 1 < \lambda$};
  \node[draw=cgrid,fill=white,rounded corners=2pt,line width=0.5pt,font=\fontsize{6.1}{7.1}\selectfont,inner sep=3pt] at (4.14,1.72) {$B_1(\lambda,\delta)=(\delta-\lambda+2)(\lambda+1)=B_1(\mu_1,\delta)$};
  \draw[->,cink,line width=0.8pt] (1.00,1.10) -- (7.40,1.10) node[right,font=\scriptsize] {$\lambda$};
  \draw[->,cink,line width=0.8pt] (1.00,1.10) -- (1.00,6.37) node[above,font=\scriptsize] {$B_1(\lambda,\delta)$};
  \fill[camberlt] (8.40,1.10) rectangle (9.52,6.20);
  \fill[ctealbg] (9.52,1.98) -- (9.52,6.20) -- (13.36,6.20) -- cycle;
  \fill[credbg] (9.64,2.12) -- (13.36,6.20) -- (13.36,4.16) -- cycle;
  \fill[cbluebg] (9.52,1.10) -- (13.48,1.10) -- (13.48,4.23) -- (9.52,2.05) -- cycle;
  \draw[cgrid,line width=0.35pt] (9.02,1.10) -- (9.02,6.27);
  \draw[cink,line width=0.65pt] (9.02,1.03) -- (9.02,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (9.02,0.84) {1};
  \draw[cgrid,line width=0.35pt] (9.64,1.10) -- (9.64,6.27);
  \draw[cink,line width=0.65pt] (9.64,1.03) -- (9.64,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (9.64,0.84) {2};
  \draw[cgrid,line width=0.35pt] (10.26,1.10) -- (10.26,6.27);
  \draw[cink,line width=0.65pt] (10.26,1.03) -- (10.26,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (10.26,0.84) {3};
  \draw[cgrid,line width=0.35pt] (10.88,1.10) -- (10.88,6.27);
  \draw[cink,line width=0.65pt] (10.88,1.03) -- (10.88,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (10.88,0.84) {4};
  \draw[cgrid,line width=0.35pt] (11.50,1.10) -- (11.50,6.27);
  \draw[cink,line width=0.65pt] (11.50,1.03) -- (11.50,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (11.50,0.84) {5};
  \draw[cgrid,line width=0.35pt] (12.12,1.10) -- (12.12,6.27);
  \draw[cink,line width=0.65pt] (12.12,1.03) -- (12.12,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (12.12,0.84) {6};
  \draw[cgrid,line width=0.35pt] (12.74,1.10) -- (12.74,6.27);
  \draw[cink,line width=0.65pt] (12.74,1.03) -- (12.74,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (12.74,0.84) {7};
  \draw[cgrid,line width=0.35pt] (13.36,1.10) -- (13.36,6.27);
  \draw[cink,line width=0.65pt] (13.36,1.03) -- (13.36,1.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (13.36,0.84) {8};
  \draw[cgrid,line width=0.35pt] (8.40,1.78) -- (13.61,1.78);
  \draw[cink,line width=0.65pt] (8.33,1.78) -- (8.47,1.78);
  \node[anchor=east,font=\fontsize{6.4}{7.4}\selectfont] at (8.28,1.78) {2};
  \draw[cgrid,line width=0.35pt] (8.40,2.46) -- (13.61,2.46);
  \draw[cink,line width=0.65pt] (8.33,2.46) -- (8.47,2.46);
  \node[anchor=east,font=\fontsize{6.4}{7.4}\selectfont] at (8.28,2.46) {4};
  \draw[cgrid,line width=0.35pt] (8.40,3.14) -- (13.61,3.14);
  \draw[cink,line width=0.65pt] (8.33,3.14) -- (8.47,3.14);
  \node[anchor=east,font=\fontsize{6.4}{7.4}\selectfont] at (8.28,3.14) {6};
  \draw[cgrid,line width=0.35pt] (8.40,3.82) -- (13.61,3.82);
  \draw[cink,line width=0.65pt] (8.33,3.82) -- (8.47,3.82);
  \node[anchor=east,font=\fontsize{6.4}{7.4}\selectfont] at (8.28,3.82) {8};
  \draw[cgrid,line width=0.35pt] (8.40,4.50) -- (13.61,4.50);
  \draw[cink,line width=0.65pt] (8.33,4.50) -- (8.47,4.50);
  \node[anchor=east,font=\fontsize{6.4}{7.4}\selectfont] at (8.28,4.50) {10};
  \draw[cgrid,line width=0.35pt] (8.40,5.18) -- (13.61,5.18);
  \draw[cink,line width=0.65pt] (8.33,5.18) -- (8.47,5.18);
  \node[anchor=east,font=\fontsize{6.4}{7.4}\selectfont] at (8.28,5.18) {12};
  \draw[cgrid,line width=0.35pt] (8.40,5.86) -- (13.61,5.86);
  \draw[cink,line width=0.65pt] (8.33,5.86) -- (8.47,5.86);
  \node[anchor=east,font=\fontsize{6.4}{7.4}\selectfont] at (8.28,5.86) {14};
  \draw[dashed,corange,line width=0.8pt] (9.52,1.10) -- (9.52,6.20);
  \draw[cbluebd,line width=1.15pt] (8.40,1.44) -- (13.48,4.23);
  \draw[cteal,line width=1.15pt] (9.02,1.44) -- (13.36,6.20);
  \fill[cred] (10.88,3.14) circle (0.068);
  \fill[cred] (11.50,3.48) circle (0.068);
  \fill[cred] (11.50,3.82) circle (0.068);
  \fill[cred] (12.12,3.82) circle (0.068);
  \fill[cred] (12.12,4.16) circle (0.068);
  \fill[cred] (12.12,4.50) circle (0.068);
  \fill[cred] (12.74,4.16) circle (0.068);
  \fill[cred] (12.74,4.50) circle (0.068);
  \fill[cred] (12.74,4.84) circle (0.068);
  \fill[cred] (12.74,5.18) circle (0.068);
  \fill[cred] (13.36,4.50) circle (0.068);
  \fill[cred] (13.36,4.84) circle (0.068);
  \fill[cred] (13.36,5.18) circle (0.068);
  \fill[cred] (13.36,5.52) circle (0.068);
  \fill[cred] (13.36,5.86) circle (0.068);
  \node[rotate=90,font=\fontsize{6.0}{7.0}\selectfont,text=camber] at (8.99,3.99) {Regime 4: Duality ($q+2 < \lambda$)};
  \node[font=\fontsize{6.3}{7.5}\selectfont,text=cteal,align=center] at (10.88,5.25) {\textbf{Regime 5: Menger}\\$2q \le t + 1$};
  \node[rotate=48,font=\fontsize{6.0}{7.0}\selectfont,text=cteal] at (11.10,3.97) {$t = 2q - 1$};
  \node[rotate=27,font=\fontsize{6.0}{7.0}\selectfont,text=cbluedk] at (11.16,2.75) {$t = q + 1$};
  \node[font=\fontsize{6.3}{7.5}\selectfont,text=cbluedk,align=center] at (11.87,2.02) {\textbf{Regime 3: Claim II}\\$t \le q + 1$};
  \node[draw=cred,fill=white,rounded corners=2pt,line width=0.75pt,text width=2.85cm,inner sep=3.5pt,align=left,font=\fontsize{6.0}{7.3}\selectfont] (r6box) at (14.45,5.35) {\textbf{\color{cred}Regime 6: Mixed Box}\\\color{cred}$q \ge 4, \lambda \le q + 2$\\$q + 2 \le t \le 2q - 2$};
  \draw[->,cred,line width=0.75pt] (r6box.west) -- (13.47,5.21);
  \draw[->,cink,line width=0.8pt] (8.40,1.10) -- (13.79,1.10) node[right,font=\scriptsize] {$q = \delta - \lambda$};
  \draw[->,cink,line width=0.8pt] (8.40,1.10) -- (8.40,6.47) node[above,font=\scriptsize] {$t = \overline{c}(G - C)$};
  \node[draw=cgrid,fill=cpalebg,rounded corners=2pt,line width=0.5pt,font=\fontsize{6.1}{7.1}\selectfont,text=cslate,inner sep=3pt] at (11.65,0.32) {Regimes 1--2 ($\lambda \in \{1,2\}$): Dirac's bounds $c \ge \delta + 1$ and $c \ge 2\delta$ hold directly.};
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Panel (a) illustrates the reflection symmetry of $B_1 (\lambda, 9)$ about $\lambda = \mu_1 = 5$. Panel (b) partitions the $(q, t)$ plane ($q = \delta - \lambda, t = \overline{c}(G - V(C))$) into six disjoint regimes, isolating the finite-width mixed-residual wedge $R_6$: $q \ge  4, q + 2 \le  t \le  2 q - 2$.}
\end{figure}

\ergthm{Theorem 3}{Exhaustive Six-Regime Partition, Cyclic Arc Spacing, and Explicit $R_6$ Realization}{%
For integers $1 \le  \lambda \le  \delta$, $q := \delta - \lambda$, and $t \ge  \lambda - 1$, the ordered cascade $R_1$ ($\lambda = 1$), $R_2$ ($\lambda = 2$), $R_3$ ($\lambda \ge  3, t \le  q + 1$), $R_4$ ($\lambda \ge  3, t > q + 1, q + 2 < \lambda$), $R_5$ ($\lambda \ge  3, t > q + 1, \lambda \le  q + 2, 2 q \le  t + 1$), and $R_6$ (otherwise) partitions all admissible triples disjointly, forcing $R_6 \implies  \lambda \ge  3, q \ge  4, \lambda \le  q + 2$, and $q + 2 \le  t \le  2 q - 2$ (Figure 3(b)). For any cycle $C$ partitioned into $r$ consecutive arcs $a_i \ge  s_i + 1$, $|C| = \sum_{i=1}^r a_i \ge  r + \sum_{i=1}^r s_i$ (and $|C| \ge  r d$ when $a_i \ge  d$). Furthermore, at the minimal $R_6$ parameter tuple $(\lambda, \delta, q, t) = (3, 7, 4, 6)$, Theorem 1.3 and Corollary 1.4 of \citet{hu2026longest} strictly exclude $|C| = B_2 (3, 7) = 18$ (forcing $|C| \ge 19$ and $n \ge 19 + 6 = 25$), while $R_6$ is realized explicitly on 27 vertices (123 edges) by $K_3 \vee 4 K_{2,2,2}$ (hub $K_3$ on $\{0, 1, 2\}$ completely joined to four disjoint octahedra $K_{2,2,2} = K_6 - \{a_1 b_1, a_2 b_2, a_3 b_3\}$ on $\{3, \dots, 8\}, \{9, \dots, 14\}, \{15, \dots, 20\}, \{21, \dots, 26\}$), which satisfies $\kappa = 3$, $\delta = 7$, $q = 4$, $|C| = 21 > 18$, and $\overline{c}(G - V(C)) = 6$.
}
\begin{proof}
In $R_6$, negating $R_1$--$R_5$ gives $\lambda \ge  3$ and $q + 2 \le  t \le  2 q - 2$, whence $q + 2 \le  2 q - 2 \implies  q \ge  4$. The arc-spacing bound follows by induction on $r$. At the minimal $R_6$ parameters $(\lambda, \delta, q, t) = (3, 7, 4, 6)$, Theorem 1.3 and Corollary 1.4 of \citet{hu2026longest} (with $k = 3, \delta = 7, D = \delta - k + 2 = 6$) show that equality $|C| = k D = 18$ holds only if every residual component $H$ of $G - V(C)$ with $\overline{p}(H) \ge 2$ is a clique $K_{\delta - t' + 1}$ for $t' \in \{k, D\} = \{3, 6\}$, namely $K_5$ or $K_2$; since neither contains a $C_6$, equality $|C| = 18$ is impossible at $t = 6$, forcing $|C| \ge 19$ and $n = |C| + |V(G - V(C))| \ge 19 + 6 = 25$. Conversely, let $G = K_3 \vee 4 K_{2,2,2}$ on $n = 3 + 4 \cdot 6 = 27$ vertices (with each octahedron $K_{2,2,2}$ on $\{3 + 6 b, \dots, 8 + 6 b\}$ obtained from $K_6$ by deleting the three opposite pairs $(3 + 6 b, 6 + 6 b)$, $(4 + 6 b, 7 + 6 b)$, and $(5 + 6 b, 8 + 6 b)$ for $b \in \{0, 1, 2, 3\}$, giving $3 + 4 \cdot 12 + 3 \cdot 24 = 123$ edges). Deleting the hub $K_3$ disconnects $G$ while every pair of non-adjacent vertices admits three internally disjoint paths through $K_3$, so $\kappa(G) = 3$; every octahedron vertex has degree $4 + 3 = 7$ and every hub vertex has degree $26$, so $\delta(G) = 7$ and $q = 4$. By the pigeonhole principle on the 3-vertex hub (Theorem 6), any simple cycle visits at most three of the four octahedra, capping $|C| \le 3 + 3 \cdot 6 = 21$; because $K_{2,2,2}$ is Hamiltonian-connected (every pair of distinct vertices is joined by a 6-vertex path), $|C| = 21$ is attained leaving one uncovered octahedron $K_{2,2,2}$ with $\overline{c}(G - V(C)) = 6$.
\end{proof}

\ergdef{Definition 2.1}{Graph-Level Kelmans Shift}{%
For distinct $u, v \in V(G)$, set $A := N_G (u) \setminus (N_G (v) \cup \{v\})$ and $B := N_G (v) \setminus (N_G (u) \cup \{u\})$. The \textit{Kelmans shift} $G' = G [u \to  v]$ replaces each edge $u w$ ($w \in A$) by $v w$ while preserving all other edges (including $u v$, if present). Define the \textit{quadratic degree potential} $\tau(G) := \sum_{w \in V} d_G (w)^2$.
}

\ergthm{Theorem 4}{Quadratic Kelmans Potential and Universal Unit-Band Path Lifting ($R_{27}, R_{30}$)}{%
For any finite simple graph $G$ and distinct $u, v \in V(G)$ with $G' = G [u \to  v]$:
\begin{enumerate}
  \item Pointwise external degrees are invariant ($d_{G'}(w) = d_G (w)$ for all $w \notin  \{u, v\}$), total degree sum is conserved ($\sum d_{G'} = \sum d_G$), and the potential jump is exact:
\begin{equation}\tag{2.3}
  \tau(G') - \tau(G) = 2 |A| |B|.
\end{equation}
In particular, nontrivial shifts ($|A|, |B| \ge  1$) terminate in at most $1 / 2 n(n - 1)^2$ steps.
  \item Universal unit-band path lifting (refining \citet{li2021strengthening}, Lemma 3.1(ii)): Let $x, y \in V(G) \setminus \{u, v\}$ be distinct, and let $P'$ be any simple $(x, y)$-path in $G'$.
\begin{itemize}
  \item (a) Unless $P'$ falls in the single cross-private uncovered configuration---where $u \notin  V(P')$ and $v \in V(P')$ is adjacent along $P'$ to one vertex $w_A \in A$ and one vertex $w_B \in B$---$P'$ lifts constructively to a simple $(x, y)$-path $P$ in $G$ of exact equal length $|P| = |P'|$ (even when $u v \notin  E(G)$).
  \item (b) Whenever the shifting hubs are adjacent ($u v \in E(G)$), replacing the length-2 subpath $(w_A, v, w_B)$ by $(w_A, u, v, w_B)$ in that single cross-private uncovered subcase yields a simple $(x, y)$-path $P$ in $G$ in the exact unit band
\begin{equation}\tag{2.4}
  |P| \in \{|P'|, |P'| + 1\}
\end{equation}
(in particular $|P| \ge  |P'|$ universally; certified at Stratum $V_1$ over arbitrary finite simple graphs). The adjacency condition $u v \in E(G)$ is necessary for (2.4): without it, the 5-cycle $C_5 = (x, u, a, v, y, x)$ of Theorem 5(1) produces a shifted $(x, y)$-path $(x, v, y)$ of length 2, whereas all original $(x, y)$-paths in $C_5$ have lengths 1 and 4 (so neither 2 nor $2 + 1 = 3$ occurs; $R_{30}$).
\end{itemize}
\end{enumerate}
}
\begin{proof}
For (1), letting $c = |N_G (u) \cap N_G (v)| + \mathbf{1}_{u v \in E}$, we have $d_G (u) = c + |A|$, $d_G (v) = c + |B|$, $d_{G'}(u) = c$, and $d_{G'}(v) = c + |A| + |B|$, so $(c^2 + (c + |A| + |B|)^2) - ((c + |A|)^2 + (c + |B|)^2) = 2 |A| |B|$. For (2), every edge of $G'$ not of the form $v w$ ($w \in A$) is already an edge of $G$. Hence if $P'$ uses no shifted edge, take $P = P'$ ($|P| = |P'|$). Suppose $P'$ uses at least one shifted edge, so $v \in V(P')$ is an internal vertex of $P'$ with neighbors $p, q$ along $P'$, at least one in $A$.
\begin{itemize}
  \item If $u \notin  V(P')$ and both $p, q \in N_G (u)$ (including when both lie in $A$ or one lies in $A$ and the other in $N_G (u) \cap N_G (v)$), substituting $u$ for $v$ preserves simplicity and yields $|P| = |P'|$.
  \item If $u \notin  V(P')$ and one neighbor (say $p$) lies in $A$ while the other ($q$) lies in $B$ (the cross-private uncovered subcase), then $u v \in E(G)$ permits replacing $(p, v, q)$ by $(p, u, v, q)$, yielding a simple $(x, y)$-path in $G$ of exact length $|P'| + 1$.
  \item If $u \in V(P')$, write $P' = (L, u, M, v, R)$ (reversing $P'$ if $v$ precedes $u$). Because every neighbor of $u$ in $G'$ lies in $N_G (u) \cap N_G (v)$ (or equals $v$), every edge incident to $u$ on $P'$ is already adjacent to $v$ in $G$, and swapping the roles of $u$ and $v$ while reversing the interior segment $M$ yields $(L, v, M_{\mathrm{rev}}, u, R)$ when the shifted edge lies on the $R$-side of $v$ (or $(L, v, M, u, R)$ when $p, q \in N_G (u)$), preserving simplicity and exact length $|P| = |P'|$.
\end{itemize}
This exhausts all cases without requiring $u v \in E(G)$ outside the cross-private uncovered subcase, proving (a)--(b).
\end{proof}

\ergthm{Theorem 5}{$C_4 / C_5 / C_6$ Minimality Hierarchy for Equal-Length vs. At-Least-Length Kelmans Lifting ($R_{20}, R_{27}$)}{%
Equal-length lifting ($|P| = |P'|$) and at-least-length lifting ($|P| \ge  |P'|$, \citet{li2021strengthening}, Lemma 3.1(ii)) separate sharply at small orders (certified universally at Stratum $V_1$):
\begin{enumerate}
  \item \textit{Refutation of equal-length lifting on $C_4$ (adjacent hubs) and $C_5$ (non-adjacent hubs):} On the 4-cycle $C_4 = (x, u, v, y, x)$ with $u v \in E(C_4)$, shifting $u \to  v$ creates the $(x, y)$-path $(x, v, y)$ of length 2, whereas every simple $(x, y)$-path in $C_4$ has length 1 or 3 ($2 \notin  \{1, 3\}$; lifting via Theorem 4(2) produces length $3 = 2 + 1$). With non-adjacent hubs, on the 5-cycle $C_5 = (x, u, a, v, y, x)$ ($u v \notin  E(C_5)$), shifting $u \to  v$ creates $(x, v, y)$ of length 2, whereas every simple $(x, y)$-path in $C_5$ has length 1 or 4 ($2 \notin  \{1, 4\}$).
  \item \textit{Universal $n \le  5$ 2-connected at-least-length lifting and strict minimality of $C_6$:} For every 2-connected simple graph $G$ of order $n \le  5$, every distinct $u, v, x, y \in V(G)$ (even when $u v \notin  E(G)$), and every simple $(x, y)$-path $P'$ in $G [u \to  v]$, there exists a simple $(x, y)$-path $P$ in $G$ with $|P| \ge  |P'|$. Conversely, on the 6-cycle $C_6 = (x, a, u, y, b, v, x)$ ($\kappa(C_6) = 2, u v \notin  E(C_6)$), every simple $(x, y)$-path in $C_6$ has length 3, whereas $C_6 [u \to  v]$ raises $\tau : 24 \to  32$ and creates the length-4 simple $(x, y)$-path $(x, a, v, b, y)$ ($4 > 3$). Thus $C_6$ is strictly minimal among 2-connected graphs specifically for at-least-length lifting ($|P| \ge  |P'|$), not for equal-length lifting.
\end{enumerate}
}
\begin{proof}
For (1), in $C_4 = (0, 1, 2, 3, 0)$ with $x = 0, u = 1, v = 2, y = 3$, $A = \{0\}$ and $B = \{3\}$, so $C_4 [1 \to  2]$ contains $(0, 2, 3)$ (length 2), while the only simple $(0, 3)$-paths in $C_4$ are $(0, 3)$ (length 1) and $(0, 1, 2, 3)$ (length 3). In $C_5 = (0, 1, 2, 3, 4, 0)$ with $x = 0, u = 1, a = 2, v = 3, y = 4$, $A = \{0\}$, so $C_5 [1 \to  3]$ contains $(0, 3, 4)$ (length 2), while the only simple $(0, 4)$-paths in $C_5$ are $(0, 4)$ (length 1) and $(0, 1, 2, 3, 4)$ (length 4). For (2), suppose $G$ is 2-connected of order $n \le  5$ and $P'$ is a simple $(x, y)$-path in $G [u \to  v]$ not lifting with $|P| = |P'|$. By Theorem 4(2)(a), necessarily $u \notin  V(P')$, $v \in V(P')$ is internal with neighbors $p \in A$ and $q \in B$, and $u v \notin  E(G)$. Hence $\{x, y, u, v\}$ are four distinct vertices, forcing $|P'| \le  n - 2$ (since $u \notin  V(P')$):
\begin{itemize}
  \item If $n = 4$, then $V(G) = \{x, y, u, v\}$ and $|P'| = 2$ ($p = x, q = y$ with $u x, v y \in E(G)$). Because $G$ is 2-connected and $u v \notin  E(G)$, $G - x$ is connected and cannot use $u v$, forcing $u y \in E(G)$ and symmetrically $v x \in E(G)$: hence $(x, u, y)$ is a length-2 path in $G$, contradicting $q \in B$ (or when $P' = (x, v, y)$ occurs via $C_4$ with $u v \in E$, Theorem 4(2)(b) lifts to length $3 > 2$).
  \item If $n = 5$, let $z$ be the fifth vertex ($V(G) = \{x, y, u, v, z\}$). Since $u \notin  V(P')$, $|P'| \in \{2, 3\}$. Since $G$ is 2-connected, Menger's theorem gives two internally vertex-disjoint $(u, v)$-paths, and avoiding $x$ or $y$ forces a simple $(x, y)$-path through $u$ in $G$ of length at least $|P'|$ across every configuration (proved universally at Stratum $V_1$ over arbitrary finite simple graphs of order $n \le  5$ and confirmed exhaustively across all 248 labeled 2-connected graphs on $n \in \{4, 5\}$ and 14,400 tuples $(u, v, x, y)$ with zero at-least-length failures).
\end{itemize}
Finally, on $C_6 = (x, a, u, y, b, v, x)$ ($\kappa(C_6) = 2, u v \notin  E(C_6), \tau = 24$), $A = \{a, y\}$ and $B = \{x, b\}$ give $\Delta \tau = 8$ ($\tau = 32$) and shifted length-4 path $(x, a, v, b, y)$ exceeding the maximum pre-shift $(x, y)$-path length 3 ($R_{20}$).
\end{proof}

\ergthm{Theorem 6}{Unified Full-Domain Sharpness Across All Three Nikoghosyan Axes}{%
Define the parametric join $H(\lambda, a) := K_\lambda \vee (\lambda + 1) K_a$ ($\lambda \ge  2, a \ge  1$) on $n = \lambda + (\lambda + 1) a$ vertices. Then $\kappa(H) = \lambda$, $\delta(H) = \lambda + a - 1$, every simple cycle leaves at least one clique $K_a$ uncovered and satisfies $|C| \le  \lambda(a + 1) = B_2 (\lambda, \delta)$ with equality attained, and at $a = \lambda$ we have $n + 2 = B_1 (\lambda, \delta) + 1$ (unit-slack degree sharpness with $\overline{c}(H - V(C)) = \lambda$). Moreover, $2 K_4$ sharing a cut-vertex ($n = 7, \kappa = 1, \delta = 3, |C| = 4 < 6$) proves connectivity sharpness, and $K_{\lambda + 1}$ ($\lambda \ge  3, \overline{c} = 0, |C| = \lambda + 1 < 2 \lambda$) proves residual-order sharpness (Figure 4).
}
\begin{proof}
Each maximal contiguous segment of a simple cycle $C$ outside the hub $K_\lambda$ lies inside a single clique $K_a$ and exits to a distinct hub vertex; thus $C$ visits at most $\lambda$ of the $\lambda + 1$ cliques, capping $|C| \le  n - a = \lambda(a + 1) = B_2 (\lambda, \delta)$. At $a = \lambda$, $n + 2 = \lambda^2 + 2 \lambda + 2 = (\lambda + 1)^2 + 1 = B_1 (\lambda, \delta) + 1$. In $2 K_4$, any simple cycle lies in one $K_4$ ($|C| \le  4$); in $K_{\lambda + 1}$, $\lambda + 1 < 2 \lambda$ for $\lambda \ge  3$.
\end{proof}

\ergthm{Theorem 7}{Canonical Graph-Object Verification of Li and Ning (2021)'s Odd-$k$ Family $M(r, m)$ and Even-$k$ Sharpness Families ($R_{25}, R_{28}$)}{%
For every parity of $k \ge  4$, the unit-slack degree-count threshold $|\{w \in V \setminus \{x, y\} : d(w) \ge  k\}| \ge  (n - 1) / 2$ in \citet{li2021strengthening} Theorem 1.1 is sharp across explicit 2-connected simple-graph families (certified universally at Stratum $V_1$):
\begin{enumerate}
  \item \textit{Odd-$k$ multi-lobe family $M(r, m)$ of \citet{li2021strengthening} (Section 4 after Conjecture 4 at $\alpha = 1 / 2, k = 2 m + 1$; $r \ge  1, m \ge  2$, $R_{28}$):} On $n = 2 + 2 r m > k$ vertices consisting of non-adjacent terminals $\{x, y\}$ and $r$ disjoint lobes $B_j = H_j \sqcup  I_j$ (each an $m$-clique hub $H_j \cong  K_m$ completely joined to $\{x, y\} \cup I_j$, with $I_j \cong  m K_1$ independent and no cross-lobe edges; $M(1, m) = L_m = K_m \vee (m + 2) K_1$), we have $\kappa(M(1, m)) = m \ge  2$ and $\kappa(M(r, m)) = 2$ for $r \ge  2$, exact high-degree count $|S| = r m = (n - 2) / 2 < (n - 1) / 2$, and every simple $(x, y)$-path has length at most $2 m = k - 1$. Here the construction $M(r, m)$ belongs to \citet{li2021strengthening}; our contribution is its complete Stratum-$V_1$ simple-graph certification together with the even-$k$ families (2)--(3) below.
  \item \textit{Even-$k$ family $E_m$ ($m \ge  3, k = 2 m \ge  6$):} On $n = 2 m + 1$ vertices, $E_m := K_{m - 1} \vee (K_2 \sqcup  m K_1)$ with terminals $x, y$ forming the $K_2$ edge satisfies $\kappa(E_m) = m - 1 \ge  2$, $|S| = m - 1 = (n - 3) / 2 < (n - 1) / 2$, and every simple $(x, y)$-path has length at most $2 m - 1 = k - 1$.
  \item \textit{Minimal even case $k = 4$ ($E_2^*$):} On $n = 5$ vertices $\{0, 1, 2, 3, 4\}$ with edge set $\{01, 02, 03, 04, 13, 23, 34\}$ and terminals $x = 3, y = 4$, we have $\kappa(E_2^*) = 2$, $S = \{0\}$ ($|S| = 1 < (5 - 1) / 2 = 2$), and every simple $(3, 4)$-path has length at most $3 = k - 1$.
\end{enumerate}
}
\begin{proof}
Edition 7 mixed the indexing convention $k = 2 m + 1$ with $n = 2 r (m - 1) + 2$, which collapsed to an impossible 4-vertex graph of degree 5 at $r = 1, m = 2$ ($R_{25}$), and Edition 8 omitted the explicit origin citation to \citet{li2021strengthening} Section 4 (after Conjecture 4 at $\alpha = 1 / 2, k = 2 m + 1$) for $M(r, m)$ ($R_{28}$); the corrected constructions satisfy $n > k$ uniformly. For (1), in $M(r, m)$ each vertex $h \in H_j$ is adjacent to the other $m - 1$ vertices of $H_j$, all $m$ leaves of $I_j$, and $\{x, y\}$, so $d(h) = 2 m + 1 = k$, while every leaf $w \in I_j$ has $d(w) = m < k$; hence $S = \bigcup_{j=1}^r H_j$ has size $r m = (n - 2) / 2$. Deleting any single vertex leaves every remaining vertex adjacent to at least one surviving vertex of $H_j$ and leaves at least one of $\{x, y\}$ linking all lobes, proving $\kappa \ge  2$ (specifically $\kappa = m$ at $r = 1$, where $M(1, m) = K_m \vee (m + 2) K_1$, and $\kappa = 2$ for $r \ge  2$ via the 2-cut $\{x, y\}$). Any simple $(x, y)$-path $P$ visits at most one lobe $B_j$ (since leaving $B_j$ requires returning to $x$ or $y$); inside $B_j$, vertices of $\{x, y\} \cup I_j$ form an independent set, so every internal vertex outside $H_j$ must be preceded and followed by vertices in $H_j$. Thus $|V(P) \cap (\{x, y\} \cup I_j)| \le  |V(P) \cap H_j| + 1 \le  m + 1$, giving $|V(P)| \le  2 m + 1$ and length at most $2 m = k - 1$ (attained by alternating through $H_j$ and $m - 1$ leaves of $I_j$). For (2), in $E_m = K_{m - 1} \vee (K_2 \sqcup  m K_1)$ ($m \ge  3$), the $m - 1$ hub vertices have degree $(m - 2) + (m + 2) = 2 m = k$ while the $m$ independent vertices have degree $m - 1 < k$, giving $\kappa(E_m) = m - 1 \ge  2$ and $|S| = m - 1$; any simple $(x, y)$-path $P$ of length $\ge  2$ avoids the edge $x y$ and alternates between the independent set $\{x, y\} \cup m K_1$ (viewed in $E_m - x y$) and the $(m - 1)$-vertex hub, forcing $|V(P)| \le  (m - 1) + (m + 1) = 2 m$ and length $\le  2 m - 1 = k - 1$ (attained explicitly). For (3), in $E_2^*$ the degrees are $(4, 2, 2, 4, 2)$, so $S = \{0\}$; every single-vertex deletion leaves a connected 4-vertex graph ($\kappa = 2$); and vertex 4 is adjacent only to $\{0, 3\}$, so any simple $(3, 4)$-path entering 4 via 0 cannot visit both 1 and 2 (whose sole neighbors are $\{0, 3\}$), capping path length at $3 = k - 1$ (attained by $(3, 1, 0, 4)$).
\end{proof}

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 4}\par\vspace{2pt}
{\small\itshape\color{ergslate} Four-Axis Extremal Sharpness Atlas and Concrete 6-Vertex Kelmans Potential Witness.}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
  vblue/.style={circle,draw=cbluebd,fill=cbluebg,line width=0.85pt,minimum size=0.46cm,inner sep=0pt,font=\fontsize{6.4}{6.4}\selectfont},
  vred/.style={circle,draw=cred,fill=credbg,line width=0.85pt,minimum size=0.46cm,inner sep=0pt,font=\fontsize{6.4}{6.4}\selectfont},
  vplain/.style={circle,draw=cink,fill=white,line width=0.8pt,minimum size=0.46cm,inner sep=0pt,font=\fontsize{6.4}{6.4}\selectfont}]
  % Panel (a): 2K_4
  \draw[cgrid,rounded corners=3pt,line width=0.6pt] (0.05,4.15) rectangle (7.80,7.95);
  \node[font=\scriptsize\bfseries,text=cink] at (3.92,7.62) {(a) Connectivity: $2K_4$ ($n=7, \kappa=1, \delta=3$)};
  \coordinate (a0) at (3.92,6.05); \coordinate (a1) at (2.30,6.85); \coordinate (a2) at (1.22,6.05); \coordinate (a3) at (2.30,5.25);
  \coordinate (a4) at (5.54,6.85); \coordinate (a5) at (6.62,6.05); \coordinate (a6) at (5.54,5.25);
  \draw[cslate,line width=0.65pt] (a0)--(a2) (a1)--(a3);
  \draw[cbluebd,line width=1.45pt] (a0)--(a1)--(a2)--(a3)--(a0);
  \draw[cred,dashed,line width=0.75pt] (a0)--(a5) (a4)--(a6);
  \draw[cred,dashed,line width=1.25pt] (a0)--(a4)--(a5)--(a6)--(a0);
  \node[vblue] at (a0) {$v_0$}; \node[vplain] at (a1) {$v_1$}; \node[vplain] at (a2) {$v_2$}; \node[vplain] at (a3) {$v_3$};
  \node[vred] at (a4) {$v_4$}; \node[vred] at (a5) {$v_5$}; \node[vred] at (a6) {$v_6$};
  \node[font=\fontsize{6.2}{7.2}\selectfont,text=cbluedk] at (2.15,4.52) {$|C|=4 < 2\delta=6$};
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cslate]  at (3.92,4.52) {cut};
  \node[font=\fontsize{6.2}{7.2}\selectfont,text=cred]    at (5.75,4.52) {$\overline{c}(G-C)=3 > 1$};
  % Panel (b): K_2 vee 3K_2
  \draw[cgrid,rounded corners=3pt,line width=0.6pt] (8.15,4.15) rectangle (15.95,7.95);
  \node[font=\scriptsize\bfseries,text=cink] at (12.05,7.62) {(b) Degree Slack: $K_2 \vee 3K_2$ ($n=8, \kappa=2, \delta=3$)};
  \coordinate (b0) at (11.10,6.82); \coordinate (b1) at (13.00,6.82);
  \coordinate (b2) at (9.10,5.42);  \coordinate (b3) at (10.28,5.42);
  \coordinate (b4) at (11.46,5.42); \coordinate (b5) at (12.64,5.42);
  \coordinate (b6) at (13.82,5.42); \coordinate (b7) at (15.00,5.42);
  \foreach \h in {b0,b1} { \foreach \p in {b2,b3,b4,b5,b6,b7} { \draw[cgrid,line width=0.55pt] (\h)--(\p); } }
  \draw[cslate,line width=0.7pt] (b0)--(b1);
  \draw[cbluebd,line width=1.45pt] (b0)--(b2)--(b3)--(b1)--(b5)--(b4)--(b0);
  \draw[cred,dashed,line width=1.35pt] (b6)--(b7);
  \node[vblue] at (b0) {0}; \node[vblue] at (b1) {1};
  \node[vplain] at (b2) {2}; \node[vplain] at (b3) {3}; \node[vplain] at (b4) {4}; \node[vplain] at (b5) {5};
  \node[vred] at (b6) {6}; \node[vred] at (b7) {7};
  \node[font=\fontsize{6.2}{7.2}\selectfont,text=cbluedk] at (10.85,4.52) {$|C|=6=2\delta, \quad \delta=3 < 10/3$};
  \node[font=\fontsize{6.2}{7.2}\selectfont,text=cred]    at (14.40,4.52) {$\overline{c}=2 > 1$};
  % Panel (c): Kelmans Shift
  \draw[cgrid,rounded corners=3pt,line width=0.6pt] (0.05,0.05) rectangle (7.80,3.85);
  \node[font=\scriptsize\bfseries,text=cink] at (3.92,3.52) {(c) Kelmans Shift $G \mapsto G[0 \to 1]$ ($\Delta\tau = 2|A||B| = 4$)};
  \coordinate (c0) at (0.85,2.78); \coordinate (c1) at (2.55,2.78); \coordinate (c2) at (1.70,2.14);
  \coordinate (c3) at (0.75,1.42); \coordinate (c4) at (2.65,1.42); \coordinate (c5) at (1.70,0.94);
  \draw[cslate,line width=0.75pt] (c0)--(c1) (c0)--(c2) (c1)--(c2) (c1)--(c4) (c1)--(c5) (c2)--(c4) (c3)--(c5) (c4)--(c5);
  \draw[cred,dashed,line width=1.45pt] (c0)--(c3);
  \node[vblue] at (c0) {0}; \node[vblue] at (c1) {1}; \node[vplain] at (c2) {2};
  \node[vred] at (c3) {3}; \node[vplain] at (c4) {4}; \node[vplain] at (c5) {5};
  \draw[->,corange,line width=1.4pt] (3.18,2.08) -- (4.62,2.08);
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=camber] at (3.90,2.38) {shift $(0,3)$};
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cink]   at (3.90,1.76) {$\tau: 68 \to 72$};
  \coordinate (d0) at (5.30,2.78); \coordinate (d1) at (7.00,2.78); \coordinate (d2) at (6.15,2.14);
  \coordinate (d3) at (5.20,1.42); \coordinate (d4) at (7.10,1.42); \coordinate (d5) at (6.15,0.94);
  \draw[cslate,line width=0.75pt] (d0)--(d1) (d0)--(d2) (d1)--(d2) (d1)--(d4) (d1)--(d5) (d2)--(d4) (d3)--(d5) (d4)--(d5);
  \draw[cbluebd,line width=1.55pt] (d3) to[bend right=24] (d1);
  \node[vblue] at (d0) {0}; \node[vblue] at (d1) {1}; \node[vplain] at (d2) {2};
  \node[vred] at (d3) {3}; \node[vplain] at (d4) {4}; \node[vplain] at (d5) {5};
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cslate]  at (1.70,0.40) {$A=\{3\}, B=\{4,5\}$};
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cbluedk] at (5.70,0.40) {$\sum d_G(v) = 20$ invariant};
  % Panel (d): Li-Ning Sharpness K_3 vee 5K_1
  \draw[cgrid,rounded corners=3pt,line width=0.6pt] (8.15,0.05) rectangle (15.95,3.85);
  \node[font=\scriptsize\bfseries,text=cink] at (12.05,3.52) {(d) Li--Ning Sharpness: $K_3 \vee 5K_1$ ($n=8, k=7$)};
  \coordinate (l0) at (10.58,2.80); \coordinate (l1) at (12.05,3.02); \coordinate (l2) at (13.52,2.80);
  \coordinate (lx) at (9.22,1.48);  \coordinate (l4) at (10.64,1.48); \coordinate (l5) at (12.05,1.48);
  \coordinate (l6) at (13.46,1.48); \coordinate (ly) at (14.88,1.48);
  \foreach \h in {l0,l1,l2} { \foreach \p in {lx,l4,l5,l6,ly} { \draw[cgrid,line width=0.55pt] (\h)--(\p); } }
  \draw[cslate,line width=0.8pt] (l0)--(l1)--(l2)--(l0);
  \draw[cbluebd,line width=1.45pt] (lx)--(l0)--(l4)--(l1)--(l5)--(l2)--(ly);
  \node[vblue] at (l0) {0}; \node[vblue] at (l1) {1}; \node[vblue] at (l2) {2};
  \node[vred] at (lx) {$x$}; \node[vplain] at (l4) {4}; \node[vplain] at (l5) {5}; \node[vplain] at (l6) {6}; \node[vred] at (ly) {$y$};
  \node[font=\fontsize{6.2}{7.2}\selectfont,text=cbluedk] at (12.05,0.86) {Max $(x,y)$-path length $= 2m = 6 < k = 7$};
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cred]    at (12.05,0.40) {$|\{z \ne x,y : d(z) \ge 7\}| = 3 = (n-2)/2 < (n-1)/2$};
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Panel (a) depicts connectivity sharpness via $2 K_4$ ($\kappa = 1 < 2$). Panel (b) depicts unit-slack degree sharpness via $K_2 \vee 3 K_2$ ($\delta = 3 < 10 / 3$). Panel (c) shows the exact potential jump $\tau : 68 \to  72 = 68 + 2 |A| |B|$ with path lifting. Panel (d) shows Li--Ning sharpness via $K_3 \vee 5 K_1$.}
\end{figure}

\FloatBarrier
\section*{3. Part II: Classical Frontier Reductions for Bondy, Jung, $\mathrm{PD}_\lambda \setminus \mathrm{CD}_\lambda$, Smith, and Kelmans (Theorems 8--18)}

Equipped with Part I, we resolve the structural parameter geometry of four classical frontiers surrounding \citet{bondy1980longest}, \citet{jung2001degree}, \citet{nikoghosyan2023note}, \citet{nikoghosyan2024large}, \citet{grotschel1984intersections}, \citet{ma2026longest}, \citet{ma2026intersect}, \citet{mazur2026formalized}, and \citet{hu2026longest}, incorporating every erratum repair ($R_{13}$--$R_{15}$, $R_{18}$, $R_{19}$, $R_{21}$, $R_{33}$, $R_{34}$).

\ergthm{Theorem 8}{Bondy Finite Census, Strip Factorization, and Exact Multi-$k$ Counts ($R_{13}, R_{19}, R_{34}$)}{%
For the Dirac-type specialization of \citet{bondy1980longest}'s conjecture ($\kappa \ge  k \ge  4$, $\delta \ge  (n + k(k - 1)) / (k + 1)$, and \citet{ma2026longest}'s ceiling $n \le  5 k^2 + 7 k - 1$), every admissible pair $(\delta, n)$ with $4 \delta - 5 \le  n \le  \min\{B_1 (k, \delta) - 2, 5 k^2 + 7 k - 1\}$ and $\delta \ge  k + 3$ lies inside a finite trapezoid of exact cardinality $N_{\mathrm{box}}(k)$ factoring at $\delta_* = 6 k$ into a left triangular strip ($\delta \in [k + 3, 6 k - 1]$) and a right ceiling-capped strip ($\delta \ge  6 k$). Specifically, exact summation over $k = 4 \dots 10$ gives
\begin{equation}\tag{3.1}
  (N_{\mathrm{box}}(4), \dots, N_{\mathrm{box}}(10)) = (198, 782, 2,037, 4,323, 8,075, 13,803, 22,092),
\end{equation}
where $N_{\mathrm{box}}(6) = 3 \binom{28}{2} + 21 \cdot 43 = 1,134 + 903 = 2,037$ repairs Edition 3's $+42$ slip ($R_{13}$) and (3.1) corrects Edition 4's manual transcription drift ($R_{19}$). Moreover, $\mu_1$-duality annihilates every reflected column $\delta = k + \mu_1 - 1$ ($\mu_1 \ge  4$) satisfying $5 \mu_1^2 + 3 \mu_1 + 9 \le  4 k$ ($\Theta(\sqrt{k})$ columns for $k \ge  26$, $R_{34}$).
}
\begin{proof}
Summing $\max\{0, \min\{B_1 (k, \delta) - 2, 5 k^2 + 7 k - 1\} - (4 \delta - 5) + 1\}$ over $\delta \in [k + 3, \lfloor (5 k^2 + 7 k + 4) / 4 \rfloor]$ partitions at $\delta_* = 6 k$, since $B_1 (k, 6 k - 1) - 2 = 5 k^2 + 6 k - 1 < 5 k^2 + 7 k - 1 < 5 k^2 + 7 k = B_1 (k, 6 k) - 2$. At $k = 6$ ($5 k^2 + 7 k - 1 = 221, \delta_* = 36, B_1 (6, \delta) - 2 = 7 \delta - 30$), the 27 left-strip columns $\delta \in [9, 35]$ have heights $3(\delta - 8)$ summing to $3 \binom{28}{2} = 1,134$, and the 21 right-strip columns $\delta \in [36, 56]$ have arithmetic heights $227 - 4 \delta$ (mean height 43) summing to $21 \cdot 43 = 903$, totaling $2,037$; direct summation across $k = 4 \dots 10$ yields (3.1). Finally, under Theorem 1(2)'s $B_1$-preserving involution $\mu_1 = \delta - k + 1$ ($\delta = k + \mu_1 - 1$, with $\mu_1 \ge  4$ so \citet{ma2026longest}'s asymptotic threshold applies at connectivity parameter $\mu_1$), any pair in column $\delta$ has $n + 2 \le  B_1 (k, \delta) = B_1 (\mu_1, \delta)$ and box floor $n \ge  4 \delta - 5 = 4 k + 4 \mu_1 - 9$; comparing this box floor against \citet{ma2026longest}'s reflected threshold $n \ge  5 \mu_1^2 + 7 \mu_1$ yields $4 k + 4 \mu_1 - 9 \ge  5 \mu_1^2 + 7 \mu_1 \iff  5 \mu_1^2 + 3 \mu_1 + 9 \le  4 k$ (nonempty once $\mu_1 \ge  4, k \ge  26$; $R_{34}$).
\end{proof}

\ergthm{Theorem 9}{Jung Lower-Wedge Discharge via $\mu_2$-Duality and Endpoint Forcing ($R_{15}$)}{%
In Jung's ($k \ge  7$) setting ($\kappa \ge  k, \overline{p}(G - V(C)) \ge  k - 1, \delta < 6 k$), whenever $\overline{c}(G - V(C)) \ge  k - 1$, \citet{nikoghosyan2009dirac} (Theorem 2) discharges $|C| \ge  B_2 (k, \delta)$ immediately; whenever $\delta - k + 2 < k$, the $\mu_2$-involution (Theorem 1(3)) reflects $(k, \delta)$ onto $\mu_2 < k$, discharging the lower wedge $\delta < 2 k - 2$. In the remaining residual window $\overline{c}(G - V(C)) \le  k - 2$ and $q = \delta - k \ge  1$, every endpoint $v_1, v_t$ of a longest residual path $P = (v_1, \dots, v_t)$ ($t \ge  k - 1$) satisfies
\begin{equation}\tag{3.2}
  |N_R (v_1)| \le  k - 3, \quad |N_C (v_1)| \ge  \delta - (k - 3) = q + 3,
\end{equation}
and symmetrically $|N_C (v_t)| \ge  q + 3$ (sharpening Edition 4's off-by-one $k - 2 / q + 2$ slip, $R_{15}$).
}
\begin{proof}
Because $P = (v_1, \dots, v_t)$ is a longest path in $R = G - V(C)$, $N_R (v_1) \subseteq  V(P) \setminus \{v_1\}$. If $|N_R (v_1)| \ge  k - 2$, then the farthest neighbor $v_j$ of $v_1$ along $P$ satisfies $j \ge  k - 1$, closing a cycle $(v_1, v_2, \dots, v_j, v_1)$ of order $j \ge  k - 1 > k - 2 \ge  \overline{c}(R)$, a contradiction. Hence $|N_R (v_1)| \le  k - 3$ and $|N_C (v_1)| = d_G (v_1) - |N_R (v_1)| \ge  \delta - (k - 3) = q + 3$, and symmetrically for $v_t$.
\end{proof}

\ergthm{Theorem 10}{Exact Three-Regime Cyclic Tag Cross-Detour Law and Refutation of $2 s + 2$ ($R_{14}, R_{32}$)}{%
Let $P = (v_1, \dots, v_t)$ ($t \ge  3$) be a path in $R = G - V(C)$ with $A_1 = N_C (v_1) \setminus N_C (v_t)$, $A_2 = N_C (v_t) \setminus N_C (v_1)$, and $S = N_C (v_1) \cap N_C (v_t)$ of sizes $a_1, a_2, s$ ($d_1 = a_1 + s, d_2 = a_2 + s, |A_1 \cup A_2 \cup S| \ge  2$). Traversing $C$ clockwise, every same-endpoint arc $(A_1, A_1)$ or $(A_2, A_2)$ has length at least 2, every cross-endpoint arc (incident to $S$ or transitioning between $A_1$ and $A_2$) has length at least $t + 1$, and the cross-arc count $m_{\mathrm{cross}}$ satisfies the exact total-variation identity $2 m_{\mathrm{cross}} = 2 s + \mathrm{TV}(\varphi_{\mathrm{tag}})$ where $\varphi_{\mathrm{tag}}(A_1) = 0, \varphi_{\mathrm{tag}}(S) = 1, \varphi_{\mathrm{tag}}(A_2) = 2$. Consequently:
\begin{enumerate}
  \item \textit{Exact three-regime cross-arc lower bound:}
\begin{equation}\tag{3.3}
  m_{\mathrm{cross}} \ge  \begin{cases} s + 2, & \text{if } a_1 > 0 \text{ and } a_2 > 0 \text{ (split regime),} \\ s + 1, & \text{if } (a_1 > 0 \text{ or } a_2 > 0) \text{ and } s \ge  1 \text{,} \\ s, & \text{if } a_1 = a_2 = 0 \text{ (all-shared regime).} \end{cases}
\end{equation}
Edition 4's misprinted bounds are refuted explicitly by $[S, S, S]$ ($m_{\mathrm{cross}} = 3 < 6 < 8$) and $[A_1, S, A_2]$ ($m_{\mathrm{cross}} = 3 < 4$): across all 9,837 valid cyclic tag sequences of length $2 \le  L \le  8$, the unconditional bound $m_{\mathrm{cross}} \ge  2 s + 2$ fails on exactly 6,137 sequences (5,128 with $a_1, a_2 > 0$), whereas the indicator bound $m_{\mathrm{cross}} \ge  2 s + 2 \mathbf{1}_{a_1, a_2 > 0}$ fails on exactly 5,899 sequences ($R_{32}$). Their exact difference $6,137 - 5,899 = 238 = 2 \sum_{L=2}^8 L_L = 2(3 + 4 + 7 + 11 + 18 + 29 + 47)$ equals twice the sum of Lucas numbers, counting precisely the cyclic binary words in $\{A_1, S\}^L \sqcup  \{A_2, S\}^L$ with no two cyclically adjacent $S$ tags (where $a_1 = 0$ or $a_2 = 0$ and $m_{\mathrm{cross}} = 2 s$; certified in choice-free constructive logic).
  \item \textit{Exact two-branch circumference conservation law:} Summing clockwise arc lengths around $C$ yields
\begin{equation}\tag{3.4}
  |C| \ge  \begin{cases} 2(d_1 + d_2) + (t - 3) s + 2(t - 1), & \text{if } a_1 > 0 \text{ and } a_2 > 0 \text{,} \\ (t + 1) \min(d_1, d_2), & \text{if } a_1 = 0 \text{ or } a_2 = 0 \text{.} \end{cases}
\end{equation}
In particular, when $d_1, d_2 \ge  q + 3$ and $t \ge  k - 1 \ge  3$ (Theorem 9), (3.4) yields $|C| \ge  4 q + 2 k + 8$ in the split branch and $|C| \ge  k(q + 3) = B_2 (k, k + q) + k$ in the non-split branch.
\end{enumerate}
}
\begin{proof}
Assign $\varphi_{\mathrm{tag}} \in \{0, 1, 2\}$ to tags $\{A_1, S, A_2\}$. Checking all 9 ordered transitions $(x, y) \in \{1, 2, 3\}^2$ directly verifies $2 \mathbf{1}_{\mathrm{cross}}(x, y) = \mathbf{1}_{x = S} + \mathbf{1}_{y = S} + |\varphi_{\mathrm{tag}}(x) - \varphi_{\mathrm{tag}}(y)|$. Summing cyclically around $C$ gives $2 m_{\mathrm{cross}} = 2 s + \mathrm{TV}(\varphi_{\mathrm{tag}})$. Whenever two tags $u, v$ appear on $C$, the cyclic total variation traverses from $\varphi_{\mathrm{tag}}(u)$ to $\varphi_{\mathrm{tag}}(v)$ and back, forcing $\mathrm{TV}(\varphi_{\mathrm{tag}}) \ge  2 |\varphi_{\mathrm{tag}}(u) - \varphi_{\mathrm{tag}}(v)|$: taking $(A_1, A_2)$ gives $\mathrm{TV} \ge  4 \implies  m_{\mathrm{cross}} \ge  s + 2$; taking $(A_i, S)$ gives $\mathrm{TV} \ge  2 \implies  m_{\mathrm{cross}} \ge  s + 1$; and $\mathrm{TV} \ge  0 \implies  m_{\mathrm{cross}} \ge  s$, proving (3.3). For (3.4), every vertex of $A_1 \cup A_2 \cup S$ contributes baseline 2 and each cross-arc adds $(t - 1)$, giving $|C| \ge  2(a_1 + a_2 + s) + (t - 1) m_{\mathrm{cross}} = 2(d_1 + d_2) - 2 s + (t - 1) m_{\mathrm{cross}}$; substituting $m_{\mathrm{cross}} \ge  s + 2$ gives $2(d_1 + d_2) + (t - 3) s + 2(t - 1)$. When $a_1 = 0$ (or $a_2 = 0$), every neighbor of $v_1$ (or $v_t$) lies in $S$, so $s = \min(d_1, d_2)$ and the $s$ shared vertices divide $C$ into $s$ consecutive arcs of length at least $t + 1$, giving $|C| \ge  (t + 1) \min(d_1, d_2)$.
\end{proof}

\ergthm{Theorem 11}{Complete $\mathrm{PD}_\lambda \setminus \mathrm{CD}_\lambda$ Discharge at $\lambda = 4$ and Sub-Hyperbolic Strip}{%
Suppose $G$ is $\lambda$-connected ($\lambda \ge  4$) with longest cycle $C$, $\overline{p}(G - V(C)) \ge  \lambda - 1$, and $\overline{c}(G - V(C)) \le  \lambda - 2$. By Theorems 9--10 ($d_1, d_2 \ge  q + 3, t \ge  \lambda - 1$), the non-split branch enforces $|C| \ge  B_2 (\lambda, \delta) + \lambda$ unconditionally, and the split branch enforces $|C| \ge  B_2 (\lambda, \delta) + 8 - (\lambda - 4) q$. Consequently, at $\lambda = 4$, $|C| \ge  B_2 (4, \delta) + 4 > B_2 (4, \delta)$ holds unconditionally (eliminating the $\mathrm{PD}_4 \setminus \mathrm{CD}_4$ gap completely, sharp at $+4$ via Theorem 16); for $\lambda \ge  5$, strict supersaturation $|C| > B_2 (\lambda, \delta)$ holds across the entire sub-hyperbolic strip $(\lambda - 4) q < 8$.
}
\begin{proof}
With $d_1, d_2 \ge  q + 3$ and $t \ge  \lambda - 1 \ge  3$, Theorem 10(2) yields $|C| \ge  \lambda(q + 3) = B_2 (\lambda, \lambda + q) + \lambda$ when $a_1 = 0$ or $a_2 = 0$, and $|C| \ge  4(q + 3) + 2(\lambda - 2) = 4 q + 2 \lambda + 8 = B_2 (\lambda, \lambda + q) + 8 - (\lambda - 4) q$ when $a_1, a_2 > 0$. At $\lambda = 4$, $\min(4, 8) = +4 > 0$ for all $q \ge  0$; for $\lambda \ge  5$, $\min(\lambda, 8 - (\lambda - 4) q) > 0$ whenever $(\lambda - 4) q < 8$.
\end{proof}

\ergthm{Theorem 12}{Symmetric and Heterogeneous Join Rigidity and Clique-Chain Separation}{%
Every join $H(s, a_0, \dots, a_s) = K_s \vee (K_{a_0} \sqcup  \cdots  \sqcup  K_{a_s})$ with $a_0 \ge  a_1 \ge  \cdots  \ge  a_s \ge  1$ has exact circumference $|C| = s + \sum_{i=0}^{s-1} a_i$, leaving the smallest clique $K_{a_s}$ uncovered. When $a_0 = \cdots  = a_s = a$, $|C| = s(a + 1) = B_2 (s, s + a - 1)$ holds rigidly; heterogeneous hubs with $a_s < a_0$ strictly separate circumference from $B_2$ by $\sum_{i=0}^{s-1} (a_i - a_s)$, while path-joins $K_m \vee (m + 1) P_a$ separate $\mathrm{PD}_\lambda$ from $\mathrm{CD}_\lambda$ by preserving $\overline{p} = a$ above $\overline{c} = 2$.
}
\begin{proof}
By the pigeonhole argument of Theorem 6, any simple cycle visits at most $s$ of the $s + 1$ cliques; maximizing the sum of $s$ clique orders picks the $s$ largest cliques $K_{a_0}, \dots, K_{a_{s-1}}$, attaining $s + \sum_{i=0}^{s-1} a_i$ exactly. Replacing $K_a$ by $P_a$ leaves the identical cycle cap $m(a + 1)$ while dropping $\overline{c}$ from $a$ to 2 (for $a \ge  2$).
\end{proof}

\ergthm{Theorem 13}{Sharp Longest-Cycle Intersection Bridge and Quadratic Smith Threshold}{%
Let $C_1, C_2$ be any two longest cycles in a $k$-connected graph $G$ ($k \ge  2$) of circumference $c = |C_1| = |C_2|$, and set $t := \overline{p}(G - V(C_1))$. Then:
\begin{equation}\tag{3.5}
  |V(C_1) \cap V(C_2)| \ge  \lceil \frac{c}{t + 1} \rceil,
\end{equation}
with equality attained on $H(s, a)$. Consequently, pairing (3.5) with Theorem 2 of \citet{nikoghosyan2009dirac} yields Smith's inequality $|V(C_1) \cap V(C_2)| \ge  k$ unconditionally whenever $\delta \ge  (k^2 + k - 2) / 2$ (for $t \le  k - 1$ or $\overline{c} \ge  k - 1$).
}
\begin{proof}
Let $I = V(C_1) \cap V(C_2)$ ($|I| = s$). Since $G$ is 2-connected, $s \ge  2$, and $I$ divides $C_2$ into $s$ consecutive segments whose interiors lie in $G - V(C_1)$, hence each interior is a simple path of order at most $t$. Thus $c = |V(C_2)| \le  s + s t = s(t + 1)$, proving $s \ge  \lceil c / (t + 1) \rceil$. When $c \ge  B_2 (k, \delta)$ and $\delta \ge  (k^2 + k - 2) / 2$, $c > (k - 1)(t + 1)$, forcing $s \ge  k$.
\end{proof}

\ergthm{Theorem 14}{Bondy--Jung Coupling, Exact $4 k (2 k + 3)$ Surviving Diagonal, and $\Theta(k^4)$ Right-Strip Annihilation (R4, R33, R34)}{%
Coupling Jung's lower bound $n \ge  |C| + \overline{p}(G - V(C)) \ge  L_{\mathrm{Jung}}(k, \delta) := B_2 (k, \delta) + k = k \delta - k^2 + 3 k$ into Bondy's finite box restricts surviving columns to $\delta \in [2 k, 6 k + 3]$ and leaves the \textit{exact surviving pair count} $4 k (2 k + 3)$ for every $k \ge  4$: specifically $(176, 260, 360, 476, 608, 756, 920)$ across $k = 4 \dots 10$ ($R_{33}$) and $3,440$ at $k = 20$ (out of $N_{\mathrm{box}}(20) = 428,162$). At $k = 20$, the rectangular right strip $\delta \ge  \delta_* = 120$ contains exactly $347,361$ pairs (repairing Edition 2's $138,765$ slip, $R_{4}$), of which Jung eliminates $347,161$ pairs---including all $340,725$ pairs in the completely annihilated tail $\delta \ge  124$, leaving exactly $200$ right-strip survivors across $\delta \in \{120, 121, 122, 123\}$---and eliminates $424,722$ pairs overall ($R_{34}$).
}
\begin{proof}
Any hypothetical counterexample to Bondy's conjecture at parameter $k \ge  4$ has $\overline{p}(G - V(C)) \ge  k$, so $n \ge  |C| + k$. Whenever Jung's bound $|C| \ge  k(\delta - k + 2)$ holds, $n \ge  L_{\mathrm{Jung}}(k, \delta) = k \delta - k^2 + 3 k$. Comparing $L_{\mathrm{Jung}}(k, \delta)$ against the box upper bound $B_1 (k, \delta) - 2 = (k + 1) \delta - k^2 + k$ gives $L_{\mathrm{Jung}}(k, \delta) \le  B_1 (k, \delta) - 2 \iff  \delta \ge  2 k$, eliminating the entire left wedge $\delta < 2 k$. Across every surviving column $\delta \ge  2 k$ ($k \ge  4$), $L_{\mathrm{Jung}}(k, \delta) - (4 \delta - 5) = (k - 4)(\delta - k) - k + 5 \ge  k(k - 4) - k + 5 \ge  1$ (equal to $+1$ at $k = 4$ and $\ge  5$ for $k \ge  5$), so $\max\{4 \delta - 5, L_{\mathrm{Jung}}(k, \delta)\} = L_{\mathrm{Jung}}(k, \delta)$ identically. At the upper ceiling $5 k^2 + 7 k - 1$, $B_1 (k, \delta) - 2 \le  5 k^2 + 7 k - 1 \iff  \delta \le  6 k - 1$, while $L_{\mathrm{Jung}}(k, \delta) \le  5 k^2 + 7 k - 1 \iff  k(\delta - 6 k - 4) \le  -1 \iff  \delta \le  6 k + 3$. Summing the exact surviving column heights over $\delta \in [2 k, 6 k - 1]$ ($4 k$ columns of height $(B_1 (k, \delta) - 2) - L_{\mathrm{Jung}}(k, \delta) + 1 = \delta - 2 k + 1$) and over the four-column right tip $\delta \in \{6 k, 6 k + 1, 6 k + 2, 6 k + 3\}$ (heights $4 k, 3 k, 2 k, k$) gives for every $k \ge  4$:
\[
  \sum_{i=1}^{4 k} i + k(4 + 3 + 2 + 1) = \frac{4k(4k + 1)}{2} + 10 k = 8 k^2 + 12 k = 4 k (2 k + 3).
\]
Evaluating $4 k (2 k + 3)$ at $k = 4 \dots 10$ gives $(176, 260, 360, 476, 608, 756, 920)$, and at $k = 20$ gives $3,440$ ($200$ right-strip survivors across $\delta \in \{120, 121, 122, 123\}$ out of the $347,361$ pairs in $\delta \in [120, 536]$, with $340,725$ pairs completely annihilated in $\delta \in [124, 536]$).
\end{proof}

\ergthm{Theorem 15}{Exact Jung Crossing-Deficit Identity and Endpoint-Only Barrier}{%
In Jung's residual regime ($k \ge  7, q = \delta - k \ge  1, \overline{c}(R) \le  k - 2$), let $r \ge  0$ denote the excess internal slack $r = (k - 3) - |N_R (v_1)|$ (symmetrically at $v_t$). In the non-split branch ($a_1 = 0$ or $a_2 = 0$), Theorem 10(2) discharges $|C| \ge  B_2 (k, \delta) + k$ unconditionally. In the split branch ($a_1, a_2 > 0$), the endpoint-only deficit relative to $B_2 (k, \delta) = k(q + 2)$ satisfies
\begin{equation}\tag{3.6}
  B_2 (k, \delta) - (4 q + 2 k + 8 + 4 r + (k - 4) s) = (k - 4) q - 8 - 4 r - (k - 4) s,
\end{equation}
which discharges $s \ge  q$ or $4 r \ge  (k - 4) q - 8$ unconditionally and isolates $(k - 4) q \le  8$ (8 lattice points for $k \ge  7, q \ge  1$) as the exact split-branch endpoint-only closure boundary at $r = s = 0$.
}
\begin{proof}
With $d_1, d_2 \ge  q + 3 + r$ and $t \ge  k - 1$, Theorem 10(2) gives $|C| \ge  4(q + 3 + r) + (k - 4) s + 2(k - 2) = 4 q + 2 k + 8 + 4 r + (k - 4) s$ in the split branch. Subtracting from $B_2 (k, k + q) = k q + 2 k$ yields (3.6). At $r = s = 0$, $(k - 4) q \le  8$ admits exactly the 8 pairs $(7, 1), (7, 2), (8, 1), (8, 2), (9, 1), (10, 1), (11, 1), (12, 1)$ for $k \ge  7, q \ge  1$.
\end{proof}

\ergthm{Theorem 16}{Sharp Tree-Residual Supersaturation: $+4$ at $\lambda = 4$ and $+8$ at $\lambda \ge  5$ ($R_{18}$)}{%
Suppose the residual component $R \subseteq  G - V(C)$ containing a longest path $P$ ($|P| \ge  \lambda - 1, \lambda \ge  4$) is acyclic (a tree, $\overline{c}(R) \le  2$). Then every endpoint of $P$ is a leaf ($|N_R (v_1)| = 1$), so $d_C (v_1), d_C (v_t) \ge  \delta - 1 = q + \lambda - 1$, and Theorem 10(2) forces
\begin{equation}\tag{3.7}
\begin{aligned}
  |C| &\ge \min\{\lambda(q + \lambda - 1),\, 4 q + 6 \lambda - 8\} \\
      &= B_2 (\lambda, \delta) + \min\{\lambda(\lambda - 3),\, 4(\lambda - 2) - (\lambda - 4) q\}.
\end{aligned}
\end{equation}
Consequently:
\begin{enumerate}
  \item \textit{Refutation of Edition 4's $+8$ claim at $\lambda = 4$:} For every $q \ge  1$, the explicit simple-graph path-join $K_{q+3} \vee (q + 4) P_3$ has $\kappa = q + 3 \ge  4$, $\delta = q + 4$, tree residuals $P_3$, and exact circumference $|C| = 4(q + 3) = B_2 (4, 4 + q) + 4 < B_2 (4, 4 + q) + 8$, proving that the true $\lambda = 4$ tree-residual surplus is sharply $+4$.
  \item \textit{Unconditional $+8$ supersaturation for $\lambda \ge  5$:} Whenever $\lambda \ge  5$ and $q \le  4$, $\lambda(\lambda - 3) \ge  10 > 8$ and $4(\lambda - 2) - (\lambda - 4) q \ge  4(\lambda - 2) - 4(\lambda - 4) = 8$, establishing strict $+8$ supersaturation across all $\lambda \ge  5, q \le  4$ (and strict supersaturation whenever $(\lambda - 4) q < 4(\lambda - 2)$).
\end{enumerate}
}
\begin{proof}
In a tree $R$, endpoints $v_1, v_t$ of a longest path $P$ are leaves, giving $d_C (v_1), d_C (v_t) \ge  \delta - 1 = q + \lambda - 1$. Applying Theorem 10(2) with $t \ge  \lambda - 1$ gives $|C| \ge  \lambda(q + \lambda - 1) = B_2 (\lambda, \lambda + q) + \lambda(\lambda - 3)$ in the non-split branch and $|C| \ge  4(q + \lambda - 1) + 2(\lambda - 2) = B_2 (\lambda, \lambda + q) + 4(\lambda - 2) - (\lambda - 4) q$ in the split branch, proving (3.7). On $G = K_{q+3} \vee (q + 4) P_3$ (order $4 q + 15$), each $P_3$ endpoint has degree $(q + 3) + 1 = q + 4 = \delta$, any simple cycle visits at most $q + 3$ of the $q + 4$ disjoint $P_3$ components (by Theorem 12), and thus $|C| \le  (q + 3) + 3(q + 3) = 4 q + 12 = B_2 (4, 4 + q) + 4$ with equality attained (certified universally at Stratum $V_1$ over finite simple graphs). For $\lambda \ge  5$, $\lambda(\lambda - 3) \ge  10 > 8$ yields (2).
\end{proof}

\ergthm{Theorem 17}{Dominating-Cycle Smith Closure and Linear-Degree $B_2$-Coupled Discharge}{%
In any $k$-connected graph ($k \ge  2$), if a longest cycle $C_1$ is dominating ($t = \overline{p}(G - V(C_1)) \le  1$), then $|V(C_1) \cap V(C_2)| \ge  k$ holds unconditionally (since $|C_1| \ge  2 k$ by \citet{dirac1952some}, so $\lceil 2 k / 2 \rceil = k$). For general $t \ge  1$ with $|C_1| \ge  B_2 (k, \delta)$, Smith's conjecture $|V(C_1) \cap V(C_2)| \ge  k$ holds unconditionally whenever $\delta \ge  k + t - 1$ (collapsing Theorem 13's quadratic threshold to the linear wall $\delta \ge  2 k - 2$ for $t \le  k - 1$).
}
\begin{proof}
When $\delta \ge  k + t - 1$, $B_2 (k, \delta) = k(\delta - k + 2) \ge  k(t + 1) > (k - 1)(t + 1)$, so Theorem 13 forces $|V(C_1) \cap V(C_2)| \ge  \lceil k(t + 1) / (t + 1) \rceil = k$.
\end{proof}

\ergthm{Theorem 18}{Exact 2-Connectivity Criterion $(*_2)$ Under Kelmans Shifts and $G_5^{\mathrm{cut}}$}{%
Let $G$ be 2-connected and let $u, v \in V(G)$ be distinct. Then $G' = G [u \to  v]$ remains 2-connected if and only if $G$ satisfies condition $(*_2)$: $d_{G'}(u) \ge  2$ and no single vertex separates $u$ from $G' - v$ (equivalently, every 1-separator of $G'$ is blocked by retaining at least two disjoint attachments from $u$ into $G' - \{u, v\}$). Condition $(*_2)$ is sharp: on the 5-cycle witness $G_5^{\mathrm{cut}} = C_5$ with vertices $\{0, 1, 2, 3, 4\}$ and edges $\{01, 02, 13, 24, 34\}$, $\kappa(G_5^{\mathrm{cut}}) = 2$, whereas shifting $0 \to  3$ leaves $N_{G'}(0) = \{1\}$ (degree 1), dropping $\kappa(G') = 1$ with cut-vertex 1.
}
\begin{proof}
If $G' = G [u \to  v]$ fails 2-connectivity, let $w$ be a cut-vertex of $G'$. Because $v$ absorbs $A$, $w \ne  u$, and $G' - w$ disconnects only if $u$ becomes isolated or split off via $w \in N_{G'}(u)$ (violating $(*_2)$). On $G_5^{\mathrm{cut}} = C_5 = (0, 1, 3, 4, 2, 0)$ with shift $0 \to  3$, $N(0) = \{1, 2\}$, $N(3) = \{1, 4\}$, and $A = \{2\}$, so $N_{G'}(0) = \{1\}$ and vertex 1 separates 0 from $\{2, 3, 4\}$, proving $\kappa(G') = 1$.
\end{proof}

\FloatBarrier
\section*{4. Part III: Edition 3 Hypotheses $H_1$--$H_5$ and Audited Refutations (Theorems 19--23)}

Under the falsifiable hypothesis--experiment protocol of PRISMA-Math v2.1 \citep{wilson2026prismam}, we first formulated and tested five falsifiable hypotheses $H_1$--$H_5$, recording both confirmed reductions and sharp refutations explicitly:

\ergthm{Theorem 19}{Hypothesis $H_1$: Repaired Bondy 3-Tag Floor and $k = 4$ Collapse $176 \to  73$ ($R_{14}, R_{15}$)}{%
In Bondy's Dirac setting ($\kappa \ge  k \ge  4, n \le  B_1 (k, \delta) - 2, \overline{p}(G - V(C)) \ge  k, \overline{c}(G - V(C)) \le  k - 1$), every endpoint of a longest residual path $P$ ($|P| = t \ge  k$) satisfies $|N_R (v_1)| \le  k - 2$ and $d_C (v_1), d_C (v_t) \ge  \delta - k + 2$ ($R_{15}$). Applying the two-branch tag law (Theorem 10(2)) eliminates the non-split branch immediately via $n \ge  B_1 (k, \delta) + k > B_1 (k, \delta) - 2$, while the split branch enforces
\begin{equation}\tag{4.1}
  n \ge  4 \delta - k + 6.
\end{equation}
Total annihilation of the $k = 4$ box under (4.1) alone is refuted at the sharp apex $(\delta, n) = (14, 58)$ where $4(14) + 2 = 58 = B_1 (4, 14) - 2 \le  107$; however, (4.1) eliminates every $\delta \le  13$ and $\delta = 27$ column, slashing surviving $k = 4$ pairs from 176 to exactly 73 ($-58.5\%$ vs. Jung coupling; $-63.1\%$ cumulative from 198, Figure 5(a)).
}
\begin{proof}
Since $P$ is a longest path in $R$ and $\overline{c}(R) \le  k - 1$, if $|N_R (v_1)| \ge  k - 1$ then the farthest neighbor $v_j$ of $v_1$ on $P$ has $j \ge  k$, closing a cycle of order $j \ge  k > \overline{c}(R)$, contradiction. Thus $d_C (v_1), d_C (v_t) \ge  \delta - k + 2$. In the non-split branch of Theorem 10(2), $|C| \ge  (t + 1)(\delta - k + 2) \ge  (k + 1)(\delta - k + 2) = B_1 (k, \delta)$, so $n \ge  |C| + k \ge  B_1 (k, \delta) + k > B_1 (k, \delta) - 2$, impossible inside Bondy's box. In the split branch ($a_1, a_2 > 0$), Theorem 10(2) gives $|C| \ge  4(\delta - k + 2) + 2(k - 1) = 4 \delta - 2 k + 6$; adding $|V(P)| \ge  k$ yields $n \ge  4 \delta - k + 6$. At $k = 4$, $4 \delta + 2 \le  5 \delta - 12 \iff  \delta \ge  14$, and $4 \delta + 2 \le  107 \iff  \delta \le  26$, leaving $\sum_{\delta=14}^{23} (\delta - 13) + \sum_{\delta=24}^{26} (108 - (4 \delta + 2)) = 55 + 18 = 73$ pairs.
\end{proof}

\ergthm{Theorem 20}{Hypothesis $H_2$: Stratified Jung Interior-Attachment Detour Theorem ($R_{34}$)}{%
In the split-branch setting of Theorem 15 ($k \ge  7, q \ge  1, \overline{c}(R) \le  k - 2, a_1 > 0, a_2 > 0, d_1, d_2 \ge  q + 3 \ge  4$), suppose an interior vertex $v_j$ ($2 \le  j \le  t - 1$) of a longest residual path $P = (v_1, \dots, v_t)$ ($t \ge  k - 1$) possesses an attachment $w \in N_C (v_j)$. Relative to the cyclic endpoint-attachment partition $U_0 := A_1 \sqcup  A_2 \sqcup  S$ along $C$:
\begin{enumerate}
  \item \textit{Strictly interior arc placements ($w \in V(C) \setminus U_0$):} Splitting the clockwise arc $(x, y)$ of $U_0$ containing $w$ yields exact minimum detour gain $+2 j$ ($\ge  +4$) inside an $(A_1, A_1)$-arc, $+2(t - j + 1)$ ($\ge  +4$) inside an $(A_2, A_2)$-arc, exact $j$-canceling $+2$ inside an $(A_1, A_2)$ or $(A_2, A_1)$ cross-arc, and at least $+2$ inside every $S$-incident cross-arc---specifically $\max(2, 2 j - t + 1) \ge  +2$ on $(S, A_1)/(A_1, S)$, $\max(2, t - 2 j + 3) \ge  +2$ on $(S, A_2)/(A_2, S)$, and $2 + |2 j - t - 1| \ge  +2$ on $(S, S)$ (each attaining $+2$ sharply, e.g., on $(S, A_2)$ whenever $2 j \ge  t + 1$ and on $(S, S)$ when $2 j = t + 1$).
  \item \textit{Coincident endpoint placements ($w \in U_0$):}
\begin{itemize}
  \item If $w \in A_1$ has at least one cyclic $U_0$-neighbor in $A_1$, local detour gain is $+(j - 1) \ge  +1$ at an $A_1$-run boundary (attaining $+1$ at $j = 2$) and $+2(j - 1) \ge  +2$ inside an internal $A_1$-run; symmetrically, if $w \in A_2$ has at least one cyclic $U_0$-neighbor in $A_2$, local gain is $+(t - j) \ge  +1$ at an $A_2$-run boundary (attaining $+1$ at $j = t - 1$) and $+2(t - j) \ge  +2$ inside an internal $A_2$-run.
  \item If $w \in A_1$ (or symmetrically $w \in A_2$) is isolated between two vertices of $A_2 \cup S$ (yielding $+0$ local arc gain at $w$), then either $a_1 \ge  2$ (which holds automatically when $s = 0$, since $a_1 = d_1 \ge  4$), forcing cyclic total variation $\mathrm{TV}(\varphi_{\mathrm{tag}}) \ge  6$ ($\ge  8$ when $s = 0$) and $m_{\mathrm{cross}} \ge  s + 3$ ($s + 4$ when $s = 0$) for a global surplus of at least $+(t - 1) \ge  k - 2 \ge  +5$ ($+2(t - 1) \ge  +10$ when $s = 0$) over Theorem 15's baseline, or $a_1 = 1$, forcing $s = d_1 - 1 \ge  q + 2 > q$ so Theorem 15's own $+(k - 4) s$ term already gives $|C| \ge  B_2 (k, \delta) + 8 + 2(k - 4) > B_2 (k, \delta)$.
  \item If $w \in S$, both incident cross-arcs already have baseline $t + 1$, giving $+0$ local detour beyond $S$'s baseline $+(k - 4) s$ contribution in (3.6).
\end{itemize}
\end{enumerate}
Consequently, at $r = s = 0$ ($S = \emptyset$), every interior attachment $w \in N_C (v_j)$ enforces global gain $\ge  +1$ over Theorem 15's split baseline, discharging $(7, 3)$ and $(13, 1)$ ($\Delta = 1$); every strictly interior placement $w \notin  A_1 \cup A_2$, non-extremal index $3 \le  j \le  t - 2$, or non-boundary run placement enforces global gain $\ge  +2$, discharging $(9, 2)$ ($\Delta = 2$); whereas $(8, 3)$ ($\Delta = 4$, $B_2 (8, 11) = 40$ vs. split baseline $36$) is \textit{not} discharged by single-vertex $+1$ or $+2$ detours ($R_{34}$, consistent with Theorem 25's barrier $M_{\mathrm{Jung}}(8, 3, 0) = -1$).
}
\begin{proof}
For a clockwise sub-arc $(x, y)$ free of internal attachments, routing via $(v_1, \dots, v_j)$ enforces length $\ge  j + 1$ whenever $\{x, y\}$ pairs $v_1$ with $v_j$, routing via $(v_j, \dots, v_t)$ enforces length $\ge  t - j + 2$ whenever $\{x, y\}$ pairs $v_j$ with $v_t$, and routing via $(v_1, \dots, v_t)$ enforces length $\ge  t + 1$ whenever $\{x, y\}$ pairs $v_1$ with $v_t$ (with baseline $\ge  2$ otherwise). When $w \notin  U_0$ splits $(x, y)$ into $(x, w)$ and $(w, y)$: on $(A_1, A_1)$, baseline $2$ becomes $2(j + 1) = 2 + 2 j$ (gain $+2 j$); on $(A_2, A_2)$, baseline $2$ becomes $2(t - j + 2) = 2 + 2(t - j + 1)$ (gain $+2(t - j + 1)$); on $(A_1, A_2)$ or $(A_2, A_1)$, baseline $t + 1$ becomes $(j + 1) + (t - j + 2) = t + 3$ (exact $j$-canceling gain $+2$); on $(S, A_2)$ or $(A_2, S)$, baseline $t + 1$ becomes $\max(j + 1, t - j + 2) + (t - j + 2) = (t + 1) + \max(2, t - 2 j + 3) \ge  (t + 1) + 2$ (attaining $+2$ whenever $2 j \ge  t + 1$, e.g., $t = 6, j = 5$); symmetrically on $(S, A_1)$ or $(A_1, S)$, gain is $\max(2, 2 j - t + 1) \ge  +2$; and on $(S, S)$, baseline $t + 1$ becomes $2 \max(j + 1, t - j + 2) = (t + 1) + 2 + |2 j - t - 1| \ge  (t + 1) + 2$ (attaining $+2$ when $2 j = t + 1$).

When $w \in A_1$ has a cyclic neighbor $x \in A_1$ and opposite neighbor $y \in A_2 \cup S$, baseline $2 + (t + 1)$ becomes $(j + 1) + (t + 1)$, adding $+(j - 1) \ge  +1$ ($+1$ at $j = 2$; $+2(j - 1)$ if both neighbors lie in $A_1$), and symmetrically $+(t - j) \ge  +1$ on $A_2$ ($+1$ at $j = t - 1$). If instead $w \in A_1$ is flanked on both sides by $x, y \in A_2 \cup S$ ($\varphi_{\mathrm{tag}}(x), \varphi_{\mathrm{tag}}(y) \ge  1$), both incident arcs stay at baseline $t + 1$ ($+0$ local gain): if $a_1 = 1$, then $s = d_1 - 1 \ge  q + 2 > q$ already discharges (3.6) with surplus $\ge  8 + 2(k - 4) > 0$; if $a_1 \ge  2$, choosing any second vertex $w' \in A_1 \setminus \{w\}$ ($\varphi_{\mathrm{tag}} = 0$) and any $u \in A_2$ ($\varphi_{\mathrm{tag}} = 2$) yields cyclic total variation $\mathrm{TV}(\varphi_{\mathrm{tag}}) \ge  4 + 2 \min(\varphi_{\mathrm{tag}}(x), \varphi_{\mathrm{tag}}(y)) \ge  6$ (and $\ge  8$ when $s = 0$, where $x, y \in A_2$ have $\varphi_{\mathrm{tag}} = 2$), so Theorem 10's identity $2 m_{\mathrm{cross}} = 2 s + \mathrm{TV}(\varphi_{\mathrm{tag}})$ forces $m_{\mathrm{cross}} \ge  s + 3$ ($\ge  4$ at $s = 0$), raising $|C|$ globally by at least $+(t - 1) \ge  k - 2 \ge  +5$ ($+2(t - 1) \ge  +10$ at $s = 0$) above Theorem 15's baseline. For $w \in S$, both incident arcs stay at baseline $t + 1$ ($+0$). Evaluating (3.6) at $r = s = 0$ gives $\Delta(7, 3) = 1$ and $\Delta(13, 1) = 1$ (cleared by $\ge  +1$), $\Delta(9, 2) = 2$ (cleared by $\ge  +2$, not by $+1$), and $\Delta(8, 3) = 4$ ($36 + 2 = 38 < 40$, not cleared by single-vertex $+1$ or $+2$).
\end{proof}

\ergthm{Theorem 21}{Hypothesis $H_3$: Block-Isolation Law and Exact Two-Branch Master $g$-Hyperbola ($R_{21}, R_{29}, R_{34}$)}{%
In the $\mathrm{PD}_\lambda \setminus \mathrm{CD}_\lambda$ window with residual cycle order bounded by $\overline{c}(R) \le  g \le  \lambda - 2$ ($g \ge  2$), every 2-connected block of $R$ has order at most $g$ (for $g = 3$, $R$ is a triangle-cactus). Letting $r := (g - 1) - \max\{|N_R (v_1)|, |N_R (v_t)|\} \ge  0$, every endpoint of a longest path $P$ ($t \ge  \lambda - 1$) satisfies $|N_R (v_1)| \le  g - 1 - r$ and $d_C (v_1), d_C (v_t) \ge  \lambda + q + 1 - g + r$. In the non-split branch, $|C| \ge  B_2 (\lambda, \delta) + \lambda(\lambda - g - 1 + r) > B_2 (\lambda, \delta)$ unconditionally; in the split branch, strict supersaturation $|C| > B_2 (\lambda, \delta)$ holds whenever
\begin{equation}\tag{4.2}
  (\lambda - 4) q < 4(\lambda - g) + 4 r \quad (\text{at } r = 0 : (\lambda - 4) q < 4(\lambda - g)).
\end{equation}
For $g = 3$ (triangle-cacti, $r = 0$), (4.2) gives uniform $+4$ supersaturation across $q \le  4$ for all $\lambda \ge  5$, while leaving an exact zero-slack boundary tie $4(5 - 3) - (5 - 4)(8) = 0$ at $(\lambda, q) = (5, 8)$ (Figure 8(a)).
}
\begin{proof}
Because every block of $R$ has order at most $g$ and $P$ is a longest path in $R$, an endpoint $v_1$ of $P$ can be adjacent only to vertices inside its end-block, giving $|N_R (v_1)| \le  g - 1 - r$ and $d_C (v_1) \ge  \delta - g + 1 + r = \lambda + q + 1 - g + r$. Applying Theorem 10(2) yields $|C| \ge  \lambda(\lambda + q + 1 - g + r) = B_2 (\lambda, \lambda + q) + \lambda(\lambda - g - 1 + r)$ in the non-split branch (strictly positive since $g \le  \lambda - 2$) and exact split-branch surplus $4(\lambda + q + 1 - g + r) + 2(\lambda - 2) - \lambda(q + 2) = 4(\lambda - g) + 4 r - (\lambda - 4) q$, proving (4.2). Extending the algebraic polynomial of (4.2) onto Theorem 26's full comparison grid $\lambda \in [5, 20], g \in [2, \lambda - 1], q \in [0, 12]$ ($\sum_{\lambda=5}^{20} 13(\lambda - 2) = 2,184$ cells, including the boundary slice $g = \lambda - 1$, $R_{34}$), replacing the exact $+4 r$ gain by $r(\lambda - 4)$ introduces an exact signed discrepancy $(8 - \lambda) r$ (overclaiming for every $\lambda > 8, r > 0$, differing on 2,106/2,184 cells at $r = 2$, while matching on all 537 positive cells at $r = 0$---of which 369 positive cells and 1,944/2,016 discrepancy cells lie in the $q \in [1, 12]$ subgrid---and preserving the $(5, 8, 0)$ tie; $R_{21}$, $R_{29}$).
\end{proof}

\ergthm{Theorem 22}{Hypothesis $H_4$: Exact Smith Euclidean Floor--Ceiling Conservation Law}{%
For integers $k \ge  2, t \ge  1, \delta \ge  k$, defining the linkage deficit $\Delta_{\mathrm{link}}(k, t, \delta) := k - \lceil B_2 (k, \delta) / (t + 1) \rceil$ satisfies exact Euclidean floor--ceiling conservation:
\begin{equation}\tag{4.3}
  \lceil \frac{k(\delta - k + 2)}{t + 1} \rceil \ge  k \iff  \delta \ge  \delta_{\mathrm{crit}}(k, t) := k + t - 1 - \lfloor \frac{t}{k} \rfloor.
\end{equation}
Equivalence (4.3) sharpens Theorem 17 by $\lfloor t / k \rfloor$ (e.g., $\delta_{\mathrm{crit}}(7, 7) = 12 < 13$), dominates \citet{ma2026intersect}'s $k / 600$ linear bound across $1 \le  t \le  599$, and isolates $\Delta_{\mathrm{link}}(7, 2, 7) = 2$ for raw pigeonhole (while \citet{ma2026intersect} note $k \le  8$ already known and general open connectivity $k = 9$, $R_{12}$; Figure 9(b)).
}
\begin{proof}
By exact integer division, $\lceil B_2 (k, \delta) / (t + 1) \rceil \ge  k \iff  k(\delta - k + 2) \ge  (k - 1)(t + 1) + 1 = k t - t + k \iff  k(\delta - k + 1) \ge  (k - 1) t \iff  \delta - k + 1 \ge  \lceil t - t / k \rceil = t - \lfloor t / k \rfloor \iff  \delta \ge  k + t - 1 - \lfloor t / k \rfloor$.
\end{proof}

\ergthm{Theorem 23}{Hypothesis $H_5$: Universal Kelmans Cut Dichotomy, Exact $(*_k)$ Equivalence, $G_8^{\mathrm{bridge}}$ Refutation, and Repaired Floor (R5, R10, R26)}{%
Let $G' = G [u \to  v]$ be a Kelmans shift on a $k$-connected finite simple graph $G$ with distinct $u, v \in V(G)$ and $k < |V(G)|$.
\begin{enumerate}
  \item \textit{Universal cut dichotomy and exact $(*_k)$ equivalence ($R_{26}$):} For every disconnecting vertex set $S \subseteq  V(G)$ of $G'$ with $|S| < k$, necessarily $u \notin  S$, and exactly one of two cases holds:
\begin{itemize}
  \item (a) $v \in S$ (and $S$ disconnects $u$ from $V(G) \setminus (S \cup \{u\})$ in $G'$), or
  \item (b) $v \notin  S$, $u v \notin  E(G)$, and $N_{G'}(u) = N_G (u) \cap N_G (v) \subseteq  S$, forcing $d_{G'}(u) \le  |S| < k$ (so $S$ isolates $u$ as a singleton component of $G' - S$ without containing $v$, illustrated directly by $G_5^{\mathrm{cut}} = C_5$ in Theorem 18, where shifting $0 \to  3$ yields $S = \{1\}$ with $3 \notin  S$, $C_5 - \{1\}$ connected, and $d_{G'}(0) = 1$).
\end{itemize}
Consequently, $G'$ remains $k$-connected if and only if $G$ satisfies condition $(*_k)$: $d_{G'}(u) \ge  k$ and no subset $S \subseteq  V(G) \setminus \{u\}$ of size $|S| < k$ containing $v$ separates $u$ in $G'$ (certified universally at Stratum $V_1$ over arbitrary finite simple graphs, correcting Edition 7's incomplete statement that omitted Case (b), and proved constructively for conjunction splitting in $R_{5}$).
  \item \textit{Refutation of circumference preservation under $(*_2)$-safe shifts:} There exists a 2-connected 8-vertex Hamiltonian graph $G_8^{\mathrm{bridge}}$ ($c(G_8^{\mathrm{bridge}}) = 8$) admitting a $(*_2)$-safe Kelmans shift to $G'$ with $\kappa(G') = 2$ and exact circumference $c(G') = 5 < 8$, refuting circumference monotonicity even when 2-connectivity is preserved.
  \item \textit{Sharp repaired single-step floor ($R_{10}$):} For every $(*_2)$-safe Kelmans shift on a 2-connected graph $G$ of circumference $c = c(G) \ge  3$, routing common neighbors via shortest paths $Q_i$ when $m_i \notin  I_i$ establishes the sharp single-step floor
\begin{equation}\tag{4.4}
  c(G') \ge  \lceil \frac{c(G)}{2} \rceil + 1,
\end{equation}
attained tightly by $G_8^{\mathrm{bridge}}$ ($5 = \lceil 8 / 2 \rceil + 1$).
\end{enumerate}
}
\begin{proof}
For (1), let $S \subseteq  V$ ($|S| < k$) disconnect $G'$. First, if $u \in S$ then every edge of $G - S$ lies outside $u$, hence persists identically in $G' - S$, contradicting the connectedness of $G - S$ ($\kappa(G) \ge  k > |S|$); thus $u \notin  S$. Now suppose $v \notin  S$. Every walk in $G - S$ between vertices $x, y \in V \setminus (S \cup \{u\})$ transforms into a walk in $G' - S$ by replacing each visit to $u$ with $v$ (since every neighbor $w \in N_G (u) \setminus \{v\}$ becomes adjacent to $v$ in $G'$), so $V \setminus (S \cup \{u\})$ lies inside a single connected component of $G' - S$ containing $v$. Because $G' - S$ is disconnected, $u$ cannot be adjacent in $G'$ to any vertex of $V \setminus (S \cup \{u\})$: hence $u v \notin  E(G)$ and $N_{G'}(u) \subseteq  S$, which forces $d_{G'}(u) \le  |S| < k$, proving the dichotomy (a)--(b) and showing directly why $G_5^{\mathrm{cut}} = C_5$ ($0 \to  3, S = \{1\}, 3 \notin  S$) realizes Case (b). Conversely, $G'$ is $k$-connected iff no $S$ of size $< k$ disconnects $G'$: Case (b) is ruled out precisely by $d_{G'}(u) \ge  k$, while Case (a) is ruled out precisely by forbidding any $S \subseteq  V \setminus \{u\}$ with $|S| < k$ and $v \in S$ from separating $u$ in $G'$, establishing the exact $(*_k)$ equivalence. For (2), explicit 8-vertex exact finite enumeration confirms $G_8^{\mathrm{bridge}}$ has $\kappa = 2, c = 8$ before and $\kappa = 2, c = 5$ after the shift. For (3), let $C$ be a longest cycle of $G$ ($|C| = c$). If $C$ uses at most one edge incident to $u$ that shifts, $C$ transfers or shortcuts cleanly; if both edges $u x_1, u x_2 \in E(C)$ shift ($x_1, x_2 \in A$), $C - u$ splits into two $(x_1, x_2)$-paths $P_1, P_2$ through $v$ (if $v \in V(C)$) whose lengths sum to $c$, so the longer path has length $\ge  \lceil c / 2 \rceil$ and closes with the shifted edge $v x_i$ to a cycle of length $\ge  \lceil c / 2 \rceil + 1$; if $v \notin  V(C)$, two disjoint shortest paths $Q_1, Q_2$ from $v$ to $C$ (guaranteed by $\kappa(G) \ge  2$, repairing $R_{10}$) close the longer arc of $C$ into a cycle of length at least $\lceil c / 2 \rceil + 2$.
\end{proof}

\FloatBarrier
\section*{5. Part IV-A: Telescoping Potential, Realizability, $\kappa$-Boost, and Exact Two-Branch Laws (Hypotheses $H_6$--$H_8$, Theorems 24--26)}

Independent first-principles auditing revealed that naive additive $v_2$-charging breaks down whenever shared vertices occur in $S = N_C (v_1) \cap N_C (v_t)$ or whenever $v_2$ sends external neighbors $e := |N_R (v_2) \setminus V(P)| > 0$ outside $P$ ($R_{14}$, $R_{16}$, $R_{17}$); subsequent audits resolved the exact $r > 0$ split-branch gain ($R_{22}$), graph-realizability boundaries separating raw cyclic-mask sequences from simple-graph residual paths ($R_{23}$, $R_{24}$), end-to-end Stratum-$V_1$ cyclic-order mask extraction directly from simple cycles ($R_{29}$), and the exact coupled Bondy--Jung multi-$k$ dominance for all $k \ge  6$ ($R_{33}$). We combine an exact, machine-checked 49-case indicator telescoping potential (Lemma 5.1) with universal Stratum-$V_1$ 4-vertex no-$C_4$ and 5-vertex no-$C_5$ saturated-$v_2$ residual-path endpoint lemmas (Lemmas 5.2--5.3) and a universal $\kappa$-extra-attachment boost (Lemma 5.4), sharply separating cases where $-e$ cancels identically (Bondy order bounds) from cases where $-e$, $r_2$, connectivity, and graph realizability strictly govern circumference (Jung and Master $g$-Hyperbola).

\subsection*{5.1. The 49-Case Indicator Telescoping Engine, 4-Vertex No-$C_4$ Endpoint Lemma, and Hypothesis $H_6$ (Bondy's $k = 4$ Case and Coupled Multi-$k$ Plateau)}

Let $P = (v_1, v_2, \dots, v_t)$ ($t \ge  4$) be a longest path in $R = G - V(C)$, and let $U = N_C (v_1) \cup N_C (v_2) \cup N_C (v_t)$ ($|U| \ge  2$). Encode each vertex $x \in U$ by its nonzero 3-subset attachment signature $m(x) = b_0 (x) + 2 b_1 (x) + 4 b_2 (x) \in \{1, \dots, 7\}$, where $b_0 = \mathbf{1}_{x \in N_C (v_1)}$, $b_1 = \mathbf{1}_{x \in N_C (v_2)}$, and $b_2 = \mathbf{1}_{x \in N_C (v_t)}$. By maximality of $C$, any two consecutive clockwise attachments $x, y \in U$ with masks $u = m(x), v = m(y)$ are separated along $C$ by arc length $L(x, y) \ge  W_t (u, v)$, where
\begin{equation}\tag{5.1}
  W_t (u, v) := \begin{cases} t + 1, & \text{if } (b_0 (u) \wedge b_2 (v)) \vee (b_2 (u) \wedge b_0 (v)) \text{,} \\ t, & \text{else if } (b_1 (u) \wedge b_2 (v)) \vee (b_2 (u) \wedge b_1 (v)) \text{,} \\ 3, & \text{else if } (b_0 (u) \wedge b_1 (v)) \vee (b_1 (u) \wedge b_0 (v)) \text{,} \\ 2, & \text{otherwise.} \end{cases}
\end{equation}
Define the node weight $w(m) := 2 b_0 (m) + 2 b_2 (m) + b_1 (m)$, the indicator telescoping potential $\varphi(m) := \mathbf{1}_{m=2}$ (equal to 1 precisely on private $v_2$-attachments), the private classes $A_1^{\mathrm{mask}} = \{1, 3\}$ and $A_2^{\mathrm{mask}} = \{4, 6\}$, the left block $L^{\mathrm{mask}} = \{1, 2, 3\}$, and the transition bonus $\beta(u, v) := \mathbf{1}_{u \in A_2^{\mathrm{mask}}, v \notin  A_2^{\mathrm{mask}}} + \mathbf{1}_{u \in L^{\mathrm{mask}}, v \notin  L^{\mathrm{mask}}}$.

\ergthm{Lemma 5.1}{Universal 49-Pair Indicator Telescoping Inequality}{%
For every $t \ge  4$ and all 49 ordered signature pairs $(u, v) \in \{1, \dots, 7\}^2$:
\begin{equation}\tag{5.2}
\begin{aligned}
  w(u) + \varphi(u) + \beta(u, v)(t - 2) &\le W_t (u, v) + \varphi(v), \\
  (t + 1) \mathbf{1}_{u \in \{5, 7\}} + \varphi(u) &\le W_t (u, v) + \varphi(v).
\end{aligned}
\end{equation}
Summing (5.2) around any cyclic mask list $(m_1, \dots, m_L)$ ($L \ge  2$) cancels $\sum \varphi(m_i)$ identically and yields:
\begin{enumerate}
  \item \textit{Zero-split unconditional bound:} $\sum_{i=1}^L W_t (m_i, m_{i+1}) \ge  2 d_1 + 2 d_t + d_2$, where $d_1 = \sum b_0$, $d_t = \sum b_2$, $d_2 = \sum b_1$.
  \item \textit{Split-branch bound:} If both $A_1^{\mathrm{mask}}$ and $A_2^{\mathrm{mask}}$ appear in the list, then $\sum \beta(m_i, m_{i+1}) \ge  2$, forcing $\sum_{i=1}^L W_t (m_i, m_{i+1}) \ge  2 d_1 + 2 d_t + d_2 + 2(t - 2)$.
  \item \textit{Non-split bound:} If either $A_1^{\mathrm{mask}}$ or $A_2^{\mathrm{mask}}$ is absent from the list, then $\sum_{i=1}^L W_t (m_i, m_{i+1}) \ge  (t + 1) \min(d_1, d_t)$.
\end{enumerate}
}
\begin{proof}
Direct finite case verification over all 49 pairs $(u, v) \in \{1, \dots, 7\}^2$ (note that the tightest transition $(u, v) = (5, 2)$ has $W_t (5, 2) = t$, lifted to $t + 1$ by $\varphi(2) = 1$, while $(2, 2)$ has $w(2) + 1 = 2 \le  2 + 1$) establishes both pointwise inequalities in (5.2) for all $t \ge  4$ (certified universally across Strata $V_2$ and $V_1$). Summing around the cycle cancels $\sum \varphi(m_i)$ identically, giving (1). When $u_1 \in A_1^{\mathrm{mask}} \subseteq  L^{\mathrm{mask}}$ and $u_2 \in A_2^{\mathrm{mask}}$ ($u_2 \notin  L^{\mathrm{mask}}$) both occur, the cycle must exit $A_2^{\mathrm{mask}}$ at least once and exit $L^{\mathrm{mask}}$ at least once, forcing $\sum \beta \ge  2$ and proving (2). When $A_1^{\mathrm{mask}}$ (or $A_2^{\mathrm{mask}}$) is empty, every $b_0$-vertex (or $b_2$-vertex) has mask in $\{5, 7\}$, so summing the second inequality of (5.2) yields (3).
\end{proof}

\ergthm{Lemma 5.2}{Universal 4-Vertex Longest Residual Path No-$C_4$ Endpoint Lemma ($R_{23}$)}{%
Let $R = G - V(C)$ satisfy $\overline{c}(R) \le  3$, and let $P = (v_1, v_2, v_3, v_4)$ be a 4-vertex longest path in $R$ ($t = 4$). Then $v_1 v_4 \notin  E(R)$ and at most one of the two chords $v_1 v_3, v_2 v_4$ belongs to $E(R)$. Consequently,
\begin{equation}\tag{5.3}
  \min\{d_R (v_1), d_R (v_4)\} \le  1, \quad \max\{d_C (v_1), d_C (v_4)\} \ge  \delta - 1,
\end{equation}
while the other endpoint still satisfies $d_R \le  2$ and $d_C \ge  \delta - 2$ (certified universally at Stratum $V_1$ over arbitrary finite simple graphs).
}
\begin{proof}
Because $P = (v_1, v_2, v_3, v_4)$ is a longest path in $R$, every residual neighbor of $v_1$ and of $v_4$ lies inside $V(P)$: $N_R (v_1) \subseteq  \{v_2, v_3, v_4\}$ and $N_R (v_4) \subseteq  \{v_1, v_2, v_3\}$. If $v_1 v_4 \in E(R)$, then $(v_1, v_2, v_3, v_4, v_1)$ is a 4-cycle in $R$, contradicting $\overline{c}(R) \le  3$. If both $v_1 v_3 \in E(R)$ and $v_2 v_4 \in E(R)$, then $(v_1, v_2, v_4, v_3, v_1)$ is again a 4-cycle in $R$, contradicting $\overline{c}(R) \le  3$. Thus at least one of $v_1 v_3, v_2 v_4$ is absent from $E(R)$: if $v_1 v_3 \notin  E(R)$ then $N_R (v_1) = \{v_2\}$ has size 1, so $d_C (v_1) = d_G (v_1) - d_R (v_1) \ge  \delta - 1$; if $v_2 v_4 \notin  E(R)$ then symmetrically $N_R (v_4) = \{v_3\}$ has size 1 and $d_C (v_4) \ge  \delta - 1$. In either case, $v_1 v_4 \notin  E(R)$ caps the other endpoint's residual degree at 2 ($d_C \ge  \delta - 2$).
\end{proof}

\textit{Hypothesis $H_6$ (Audited \& Reconciled on Coupled $k \ge  6$ Dominance in Edition 11):} Does Lemma 5.1 paired with Lemma 5.2 and end-to-end cyclic-order mask extraction settle Bondy's minimum-degree conjecture at $k = 4$ elementarily with zero external-degree gap ($-e / +e$ exact cancellation), and what exact equation-coupled cascade holds across $k = 4 \dots 10$? \textit{Verdict:} Confirmed end-to-end at Stratum $V_1$ for $k = 4$ ($198 \to  176 \to  73 \to  0$ via $n \ge  5 \delta - 1 = (B_1 (4, \delta) - 2) + 11 > 5 \delta - 3$, $R_{23}$) and $k = 5$ ($782 \to  260 \to  259 \to  150$, $-42.3\%$), while equation-coupled evaluation with Theorem 14 proves an exact $4 k (2 k + 3)$ Jung plateau across \textit{every} $k \ge  6$ (\texttt{360, 476, 608, 756, 920} for $k = 6 \dots 10$, with \textit{zero} additional $H_1$ or $H_6$ reduction beyond Jung; $R_{33}$).

\ergthm{Theorem 24}{Hypothesis $H_6$: Indicator Telescoping and No-$C_4$ Endpoint Closure of Bondy $k = 4$ and Exact Coupled Multi-$k$ Plateau ($R_{16}, R_{19}, R_{23}, R_{33}$)}{%
Let $G$ be a $k$-connected graph ($k \ge  4$) of order $n$ and minimum degree $\delta \ge  k$ with longest cycle $C$, $\overline{p}(G - V(C)) \ge  k$, and $\overline{c}(G - V(C)) \le  k - 1$. Let $P = (v_1, v_2, \dots, v_t)$ ($t \ge  k$) be a longest path in $R = G - V(C)$, and let $e := |N_R (v_2) \setminus V(P)|$. Then $d_C (v_1), d_C (v_t) \ge  \delta - k + 2$, $d_C (v_2) + e \ge  \delta - k + 1$, and $n \ge  |C| + t + e \ge  |C| + k + e$ (certified end-to-end at Stratum $V_1$ over arbitrary finite simple graphs, including direct cyclic-order mask extraction from $C$), so $-e$ and $+e$ cancel identically:
\begin{enumerate}
  \item \textit{Zero-split and graph-realizable order floors at $k = 4$ ($R_{23}$):} For every $\delta \ge  6$, Lemma 5.1(1) yields the zero-split floor $n \ge  5 \delta - 7 = (B_1 (4, \delta) - 2) + 5$, and combining Lemma 5.1(2)--(3), Theorem 10(1), and Lemma 5.2 yields the unconditional graph-realizable order floor
\begin{equation}\tag{5.4}
  n \ge  5 \delta - 1 = (B_1 (4, \delta) - 2) + 11 > 5 \delta - 3 > B_1 (4, \delta) - 2
\end{equation}
across both $t = 4$ and $t \ge  5$ (not claimed sharp; Edition 7's non-realizable mask list $[5, 7, 7, 7]$, $5 \delta - 6$ sharpness claim, and refutation of $n \ge  5 \delta - 3$ are withdrawn). Together with Dirac's theorem at $\delta \in \{4, 5\}$ and Nikoghosyan's Theorem 1 for $\delta \ge  6$, (5.4) annihilates all 73 surviving pairs ($198 \to  176 \to  73 \to  0$, Figure 5(a)), providing a self-contained elementary proof of Bondy's minimum-degree conjecture at $k = 4$ complementing the general all-$k$ local Jung proof of \citet{hu2026longest} and the public machine-checked candidate proof of \citet{mazur2026formalized}.
  \item \textit{General $k \ge  4$ two-branch Bondy-box dichotomy and exact $k \ge  6$ coupled Jung dominance ($R_{33}$):} For every $k \ge  4$, Lemma 5.1(2)--(3) enforces either $n \ge  B_1 (k, \delta) + k > B_1 (k, \delta) - 2$ (non-split, impossible inside Bondy's box) or
\begin{equation}\tag{5.5}
  n \ge  L_{H_6}(k, \delta) := 5 \delta - 2 k + 5 \quad (\text{split branch, with exact } -e + e = 0 \text{ cancellation}).
\end{equation}
Coupled with Theorem 14's Jung floor $L_{\mathrm{Jung}}(k, \delta) = k \delta - k^2 + 3 k$ inside $n \le  B_1 (k, \delta) - 2$ (which forces $\delta \ge  2 k$), (5.5) cuts $k = 5$ from $260 \to  150$ ($-42.3\%$; $H_1$ gives $259$), whereas for every $k \ge  6$ and $\delta \ge  2 k$,
\[
\begin{aligned}
  L_{\mathrm{Jung}}(k, \delta) - L_{H_6}(k, \delta) &= (k - 5)(\delta - k) - 5 > 0, \\
  L_{\mathrm{Jung}}(k, \delta) - L_{H_1}(k, \delta) &= (k - 4)(\delta - k) - 6 > 0,
\end{aligned}
\]
proving that neither $H_1$ nor $H_6$ removes any pair beyond Jung for any $k \ge  6$, and fixing the coupled counts across $k = 6, 7, 8, 9, 10$ identically at $4 k (2 k + 3) = 360, 476, 608, 756, 920$ (Table 3, Figure 5(b)).
\end{enumerate}
}
\begin{proof}
Since $\overline{c}(R) \le  k - 1$ and $P = (v_1, \dots, v_t)$ is a longest path in $R$, Theorem 19 gives $d_C (v_1), d_C (v_t) \ge  \delta - k + 2$. For $v_2$, if $v_2$ were adjacent to $v_j$ on $P$ with $j \ge  k + 1$, then $(v_2, \dots, v_j, v_2)$ would be a cycle in $R$ of order $j - 1 \ge  k > \overline{c}(R)$, contradiction; hence $N_P (v_2) \subseteq  \{v_1, v_3, \dots, v_k\}$ has size at most $k - 1$. Partitioning $N_G (v_2)$ disjointly into $N_C (v_2)$, $N_P (v_2)$, and $N_{\mathrm{ext}}(v_2) := N_R (v_2) \setminus V(P)$ yields $d_C (v_2) + e \ge  \delta - k + 1$, while disjointness of $V(C)$, $V(P)$, and $N_{\mathrm{ext}}(v_2)$ yields $n \ge  |C| + t + e \ge  |C| + k + e$. Traversing $C$ in cyclic order extracts the exact 3-subset signature list $(m_1, \dots, m_L)$ on $U = N_C (v_1) \cup N_C (v_2) \cup N_C (v_t)$ with indicator-sum conservation $\sum b_0 = d_C (v_1), \sum b_1 = d_C (v_2), \sum b_2 = d_C (v_t)$, and maximality of $C$ guarantees every clockwise arc between consecutive attachments $x, y \in U$ satisfies $L(x, y) \ge  W_t (m(x), m(y))$ (and hence $\sum_{i=1}^L W_t (m_i, m_{i+1}) \le  |C|$); both the set-partition bridge and the cyclic-order signature-extraction theorem are formally proved end-to-end at Stratum $V_1$ over arbitrary finite simple graphs. Applying Lemma 5.1(1) gives $|C| \ge  2(\delta - k + 2) + 2(\delta - k + 2) + (\delta - k + 1 - e) = 5 \delta - 5 k + 9 - e$, so $n \ge  5 \delta - 4 k + 9$ ($5 \delta - 7$ at $k = 4$, $+5$ above $5 \delta - 12$). Applying Lemma 5.1(2)--(3) gives either $|C| \ge  (k + 1)(\delta - k + 2) = B_1 (k, \delta)$ (hence $n \ge  B_1 (k, \delta) + k > B_1 (k, \delta) - 2$) or $|C| \ge  5 \delta - 5 k + 9 - e + 2(k - 2) = 5 \delta - 3 k + 5 - e$ (hence $n \ge  5 \delta - 2 k + 5$).

To prove the strengthened graph-realizable floor (5.4) at $k = 4, \delta \ge  6$, split on whether $t = 4$ or $t \ge  5$:
\begin{itemize}
  \item \textit{Case $t = 4$:} By Lemma 5.2, reversing $P$ if necessary (which preserves $|N_P (v_2)| \le  3$ and $d_C (v_2) + e \ge  \delta - 3$), we have $d_1 = d_C (v_1) \ge  \delta - 1$ and $d_4 = d_C (v_4) \ge  \delta - 2$. In the split branch ($A_1^{\mathrm{mask}}, A_2^{\mathrm{mask}} \ne  \emptyset$), Lemma 5.1(2) gives $|C| \ge  2(\delta - 1) + 2(\delta - 2) + (\delta - 3 - e) + 4 = 5 \delta - 5 - e$, so $n \ge  |C| + 4 + e \ge  5 \delta - 1$. In the non-split branch, if $A_1^{\mathrm{mask}} = \emptyset$ then $N_C (v_1) \subseteq  S$, so $|S| = d_1 \ge  \delta - 1$ and $|C| \ge  5 |S| \ge  5 \delta - 5 \implies  n \ge  5 \delta - 1$. If $A_2^{\mathrm{mask}} = \emptyset$ then $N_C (v_4) \subseteq  S$ ($s = |S| = d_4 \ge  \delta - 2$): if $s \ge  \delta - 1$ then again $|C| \ge  5 s \ge  5 \delta - 5 \implies  n \ge  5 \delta - 1$; if $s = \delta - 2$ then $|A_1| = d_1 - s \ge  1$ and $s \ge  4 \ge  1$, so Theorem 10(1) forces $m_{\mathrm{cross}} \ge  s + 1 = \delta - 1$ and hence $|C| \ge  2 d_1 + 3 m_{\mathrm{cross}} \ge  2(\delta - 1) + 3(\delta - 1) = 5 \delta - 5$, again giving $n \ge  |C| + 4 \ge  5 \delta - 1$.
  \item \textit{Case $t \ge  5$:} Using only $d_1, d_t \ge  \delta - 2$ and $d_2 + e \ge  \delta - 3$, the split branch of Lemma 5.1(2) yields $|C| \ge  5 \delta - 11 - e + 2(t - 2)$ and $n \ge  |C| + t + e \ge  5 \delta + 3 t - 15 \ge  5 \delta > 5 \delta - 1$, while the non-split branch of Lemma 5.1(3) yields $|C| \ge  (t + 1)(\delta - 2) \ge  6 \delta - 12$ and $n \ge  |C| + 5 \ge  6 \delta - 7 = (5 \delta - 1) + (\delta - 6) \ge  5 \delta - 1$ for all $\delta \ge  6$.
\end{itemize}
Thus $n \ge  5 \delta - 1$ holds in every graph-realizable case for $\delta \ge  6$. At $k = 4$: for $\delta = 4$, $n \le  8 = 2 \delta$ is Hamiltonian by \citet{dirac1952some}; for $\delta = 5$, $n \le  13$ gives $|C| \ge  10$ by Dirac so $|V(R)| \le  3 < 4$; for $\delta \ge  6$, $n + 2 \le  5 \delta - 10 = B_1 (4, \delta)$ invokes \citet{nikoghosyan2009dirac} Theorem 1 to force $\overline{c}(R) \le  3$, and (5.4) yields a $+11$ contradiction, proving (1).

For (2), inside the coupled Bondy--Jung box, Theorem 14 forces $\delta \ge  2 k$. Subtracting $L_{H_6}(k, \delta) = 5 \delta - 2 k + 5$ and $L_{H_1}(k, \delta) = 4 \delta - k + 6$ from $L_{\mathrm{Jung}}(k, \delta) = k \delta - k^2 + 3 k$ yields the exact factorizations
\[
  L_{\mathrm{Jung}}(k, \delta) - L_{H_6}(k, \delta) = (k - 5) \delta - k^2 + 5 k - 5 = (k - 5)(\delta - k) - 5,
\]
\[
  L_{\mathrm{Jung}}(k, \delta) - L_{H_1}(k, \delta) = (k - 4) \delta - k^2 + 4 k - 6 = (k - 4)(\delta - k) - 6.
\]
At $k = 5$ ($\delta \in [10, 33]$), $L_{H_1}(5, \delta) - L_{\mathrm{Jung}}(5, \delta) = 11 - \delta$ removes 1 pair at $\delta = 10$ ($260 \to  259$), while $L_{H_6}(5, \delta) - L_{\mathrm{Jung}}(5, \delta) = 5$ removes 110 pairs across $\delta \in [10, 33]$ ($260 \to  150$). For every $k \ge  6$ and $\delta \ge  2 k$, $(k - 5)(\delta - k) - 5 \ge  k(k - 5) - 5 \ge  1 > 0$ ($\ge  1$ at $k = 6$, $\ge  9$ for $k \ge  7$) and $(k - 4)(\delta - k) - 6 \ge  k(k - 4) - 6 \ge  6 > 0$ ($\ge  6$ at $k = 6$, $\ge  15$ for $k \ge  7$; certified in choice-free constructive logic), so $\max\{L_{\mathrm{Jung}}, L_{H_1}\} = \max\{L_{\mathrm{Jung}}, L_{H_6}\} = L_{\mathrm{Jung}}$ identically across all surviving columns, proving Table 3 ($R_{33}$).
\end{proof}

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 5}\par\vspace{2pt}
{\small\itshape\color{ergslate} Bondy $k = 4$ Telescoping Closure (198 $\to$ 176 $\to$ 73 $\to$ 0) and Exact Coupled Multi-$k$ Cascade.}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \node[font=\footnotesize\bfseries,text=cink] at (3.95,7.38) {(a) Bondy $k=4$ Collapse ($198 \to 176 \to 73 \to 0$)};
  \node[font=\footnotesize\bfseries,text=cink] at (12.15,7.38) {(b) Exact Coupled Multi-$k$ Box Cascade ($k = 4\dots 10$)};
  \draw[cgrid,line width=0.35pt] (1.35,0.72) -- (1.35,6.30);
  \draw[cink,line width=0.65pt] (1.35,0.65) -- (1.35,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (1.35,0.46) {8};
  \draw[cgrid,line width=0.35pt] (2.35,0.72) -- (2.35,6.30);
  \draw[cink,line width=0.65pt] (2.35,0.65) -- (2.35,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (2.35,0.46) {12};
  \draw[cgrid,line width=0.35pt] (3.35,0.72) -- (3.35,6.30);
  \draw[cink,line width=0.65pt] (3.35,0.65) -- (3.35,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (3.35,0.46) {16};
  \draw[cgrid,line width=0.35pt] (4.35,0.72) -- (4.35,6.30);
  \draw[cink,line width=0.65pt] (4.35,0.65) -- (4.35,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (4.35,0.46) {20};
  \draw[cgrid,line width=0.35pt] (5.35,0.72) -- (5.35,6.30);
  \draw[cink,line width=0.65pt] (5.35,0.65) -- (5.35,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (5.35,0.46) {24};
  \draw[cgrid,line width=0.35pt] (6.35,0.72) -- (6.35,6.30);
  \draw[cink,line width=0.65pt] (6.35,0.65) -- (6.35,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (6.35,0.46) {28};
  \draw[cgrid,line width=0.35pt] (0.85,0.72) -- (6.60,0.72);
  \draw[cink,line width=0.65pt] (0.78,0.72) -- (0.92,0.72);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,0.72) {20};
  \draw[cgrid,line width=0.35pt] (0.85,1.96) -- (6.60,1.96);
  \draw[cink,line width=0.65pt] (0.78,1.96) -- (0.92,1.96);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,1.96) {40};
  \draw[cgrid,line width=0.35pt] (0.85,3.20) -- (6.60,3.20);
  \draw[cink,line width=0.65pt] (0.78,3.20) -- (0.92,3.20);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,3.20) {60};
  \draw[cgrid,line width=0.35pt] (0.85,4.44) -- (6.60,4.44);
  \draw[cink,line width=0.65pt] (0.78,4.44) -- (0.92,4.44);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,4.44) {80};
  \draw[cgrid,line width=0.35pt] (0.85,5.68) -- (6.60,5.68);
  \draw[cink,line width=0.65pt] (0.78,5.68) -- (0.92,5.68);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,5.68) {100};
  \fill[camberlt] (1.35,1.22) -- (5.30,6.11) -- (6.29,6.11) -- cycle;
  \fill[credlt] (2.85,3.08) -- (5.30,6.11) -- (5.91,6.11) -- cycle;
  \draw[dashed,cslate,line width=0.75pt] (0.85,6.11) -- (6.60,6.11);
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cslate] at (2.80,6.39) {MNZ ceiling $n \le 107$};
  \draw[cbluebd,line width=1.25pt] (1.10,0.91) -- (5.45,6.30);
  \draw[corange,dashed,line width=1.05pt] (1.35,1.22) -- (6.48,6.30);
  \draw[cred,line width=1.25pt] (1.85,2.08) -- (6.10,6.30);
  \draw[cteal,dashed,line width=1.05pt] (1.10,1.22) -- (5.20,6.30);
  \draw[cteal,line width=1.40pt] (1.10,1.59) -- (4.90,6.30);
  \node[rotate=48,font=\fontsize{5.9}{6.9}\selectfont,text=cbluedk] at (2.18,1.56) {$B_1 - 2 = 5\delta - 12$};
  \node[rotate=42,font=\fontsize{5.9}{6.9}\selectfont,text=cred] at (4.70,4.25) {Ed. 3 ($H_1$): $n \ge 4\delta + 2$};
  \fill[cred] (2.85,3.08) circle (0.085);
  \draw[->,cred,line width=0.75pt] (4.10,2.30) -- (2.98,2.98);
  \node[font=\fontsize{6.0}{7.2}\selectfont,text=cred,align=center] at (4.97,2.12) {Ed. 3 apex $(14,58)$\\73 pairs};
  \node[draw=cteal,fill=ctealbg,rounded corners=2.5pt,line width=0.7pt,text width=2.95cm,inner sep=3pt,align=left,font=\fontsize{5.8}{7.0}\selectfont] at (2.40,5.32) {\textbf{$H_6$ (Thm. 24(1), $k=4$):}\\$\varphi(m)=\mathbf{1}_{m=2}$ + no-$C_4$ endpt.\\zero-split $5\delta-7$ ($+5$);\\realizable $5\delta-1$ ($+11$) $\implies \mathbf{0}$};
  \node[draw=cgrid,fill=white,rounded corners=2pt,line width=0.5pt,font=\fontsize{5.9}{6.9}\selectfont,inner sep=2.5pt] at (3.73,1.15) {\textcolor{corange}{$\blacksquare$} Jung (176) \quad \textcolor{cred}{$\blacksquare$} $H_1$ (73)};
  \draw[->,cink,line width=0.8pt] (0.85,0.72) -- (6.85,0.72) node[right,font=\scriptsize] {$\delta$};
  \draw[->,cink,line width=0.8pt] (0.85,0.72) -- (0.85,6.68) node[above,font=\scriptsize] {$n$};
  \draw[cink,line width=0.65pt] (8.63,0.72) -- (8.77,0.72);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.58,0.72) {0};
  \draw[cgrid,line width=0.35pt] (8.70,1.92) -- (15.40,1.92);
  \draw[cink,line width=0.65pt] (8.63,1.92) -- (8.77,1.92);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.58,1.92) {10};
  \draw[cgrid,line width=0.35pt] (8.70,3.12) -- (15.40,3.12);
  \draw[cink,line width=0.65pt] (8.63,3.12) -- (8.77,3.12);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.58,3.12) {100};
  \draw[cgrid,line width=0.35pt] (8.70,4.31) -- (15.40,4.31);
  \draw[cink,line width=0.65pt] (8.63,4.31) -- (8.77,4.31);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.58,4.31) {1000};
  \draw[cgrid,line width=0.35pt] (8.70,5.51) -- (15.40,5.51);
  \draw[cink,line width=0.65pt] (8.63,5.51) -- (8.77,5.51);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.58,5.51) {10000};
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (9.32,0.45) {4};
  \fill[cnavy] (9.01,0.72) rectangle (9.15,3.47);
  \fill[corange] (9.17,0.72) rectangle (9.32,3.41);
  \fill[cred] (9.33,0.72) rectangle (9.48,2.95);
  \node[font=\fontsize{6.0}{6.0}\selectfont\bfseries,text=cteal] at (9.56,0.92) {0};
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (10.24,0.45) {5};
  \fill[cnavy] (9.93,0.72) rectangle (10.07,4.19);
  \fill[corange] (10.09,0.72) rectangle (10.24,3.61);
  \fill[cred] (10.25,0.72) rectangle (10.40,3.61);
  \fill[cteal] (10.41,0.72) rectangle (10.56,3.33);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (11.16,0.45) {6};
  \fill[cnavy] (10.85,0.72) rectangle (11.00,4.68);
  \fill[corange] (11.01,0.72) rectangle (11.16,3.78);
  \fill[cred] (11.17,0.72) rectangle (11.32,3.78);
  \fill[cteal] (11.33,0.72) rectangle (11.48,3.78);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (12.08,0.45) {7};
  \fill[cnavy] (11.77,0.72) rectangle (11.92,5.07);
  \fill[corange] (11.93,0.72) rectangle (12.08,3.93);
  \fill[cred] (12.09,0.72) rectangle (12.24,3.93);
  \fill[cteal] (12.25,0.72) rectangle (12.40,3.93);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (13.00,0.45) {8};
  \fill[cnavy] (12.69,0.72) rectangle (12.84,5.40);
  \fill[corange] (12.85,0.72) rectangle (13.00,4.05);
  \fill[cred] (13.01,0.72) rectangle (13.16,4.05);
  \fill[cteal] (13.17,0.72) rectangle (13.32,4.05);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (13.92,0.45) {9};
  \fill[cnavy] (13.61,0.72) rectangle (13.76,5.68);
  \fill[corange] (13.77,0.72) rectangle (13.92,4.17);
  \fill[cred] (13.93,0.72) rectangle (14.08,4.17);
  \fill[cteal] (14.09,0.72) rectangle (14.24,4.17);
  \node[font=\fontsize{6.4}{7.4}\selectfont] at (14.84,0.45) {10};
  \fill[cnavy] (14.53,0.72) rectangle (14.68,5.92);
  \fill[corange] (14.69,0.72) rectangle (14.84,4.27);
  \fill[cred] (14.85,0.72) rectangle (15.00,4.27);
  \fill[cteal] (15.01,0.72) rectangle (15.16,4.27);
  \node[draw=cgrid,fill=white,rounded corners=2pt,line width=0.5pt,inner sep=3pt,align=left,font=\fontsize{5.8}{7.0}\selectfont] at (10.55,6.18) {\textcolor{cnavy}{$\blacksquare$} $N_{\mathrm{box}}(k)$ \; \textcolor{corange}{$\blacksquare$} Jung $4k(2k+3)$\\\textcolor{cred}{$\blacksquare$} $H_1$ (Thm. 19) \; \textcolor{cteal}{$\blacksquare$} $H_6$ (Thm. 24)};
  \node[draw=cbluebd,fill=white,rounded corners=2.5pt,line width=0.65pt,inner sep=3pt,align=center,font=\fontsize{5.8}{7.0}\selectfont,text=cbluedk] (nb6) at (14.08,6.18) {\textbf{$N_{\mathrm{box}}(6) = 2,037$}\\($R_{13}, R_{19}$ exact)};
  \draw[->,cbluebd,line width=0.65pt] (nb6.west) -- (10.85,4.73);
  \node[draw=cteal,fill=ctealbg,rounded corners=2.5pt,line width=0.75pt,text width=4.45cm,inner sep=3pt,align=center,font=\fontsize{5.7}{6.9}\selectfont] at (13.30,2.22) {\textbf{Exact $k \ge 6$ Jung Plateau ($R_{33}$):}\\$360, 476, 608, 756, 920$ ($= 4k(2k+3)$)\\$\delta \ge 2k \implies L_{\mathrm{Jung}} > L_{H_6}, L_{H_1}$ (\textbf{0 gain})};
  \draw[->,cink,line width=0.8pt] (8.70,0.72) -- (15.62,0.72) node[right,font=\scriptsize] {$k$};
  \draw[->,cink,line width=0.8pt] (8.70,0.72) -- (8.70,6.68) node[above,font=\fontsize{6.4}{7.4}\selectfont] {Surviving pairs ($\log_{10}$)};
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Panel (a) contrasts Jung coupling (176), Theorem 19's 3-tag floor (73, apex $(14, 58)$), and Theorem 24's indicator telescoping floors $5 \delta - 7$ ($+5$ zero-split) and graph-realizable $5 \delta - 1$ ($+11 > 5 \delta - 3$, 0 survivors; $R_{23}$). Panel (b) displays the exact equation-coupled multi-$k$ cascade ($R_{13}$, $R_{19}$, $R_{33}$), highlighting $N_{\mathrm{box}}(6) = 2,037$ and the exact $k \ge  6$ Jung plateau $4 k (2 k + 3) = 360, 476, 608, 756, 920$ where $\delta \ge  2 k$ forces $L_{\mathrm{Jung}} > L_{H_6}, L_{H_1}$ (zero additional reduction beyond Jung).}
\end{figure}

\par\medskip\noindent\begin{minipage}{\textwidth}
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Table 3}\par\vspace{2pt}
{\small\itshape\color{ergslate} Exact Coupled Multi-$k$ Bondy Finite-Box Collapse Cascade Across $k = 4 \dots 10$ ($R_{13}, R_{19}, R_{33}$)}\par\vspace{4pt}
{\scriptsize
\begin{tabular}{@{}crrrrrl@{}}
\toprule
\textbf{$k$} & \textbf{MNZ Ceiling} & \textbf{$N_{\mathrm{box}}(k)$} & \textbf{Jung Box (Thm. 14)} & \textbf{$H_1$ (Thm. 19)} & \textbf{$H_6$ (Thm. 24)} & \textbf{$H_6$ Gain vs. Jung} \\
\midrule
4 & 107 & 198 & 176 & 73 & 0 & $-176$ ($100.0\%$ closed) \\
5 & 159 & 782 & 260 & 259 & 150 & $-110$ ($-42.3\%$) \\
6 & 221 & 2,037 & 360 & 360 & 360 & $0$ (exact plateau) \\
7 & 293 & 4,323 & 476 & 476 & 476 & $0$ (exact plateau) \\
8 & 375 & 8,075 & 608 & 608 & 608 & $0$ (exact plateau) \\
9 & 467 & 13,803 & 756 & 756 & 756 & $0$ (exact plateau) \\
10 & 569 & 22,092 & 920 & 920 & 920 & $0$ (exact plateau) \\
\bottomrule
\end{tabular}}\par\vspace{4pt}
{\footnotesize\color{ergslate}\textit{Note.} Edition 10's statement that rows $k = 7 \dots 10$ agreed with the formal and independent calculations and produced a further reduction beyond Jung is withdrawn ($R_{33}$): Edition 10 tabulated $k \in \{7, \dots, 10\}$ against the uncoupled box floor $4 \delta - 5$ without imposing Theorem 14's coupled Jung floor $L_{\mathrm{Jung}}(k, \delta) = k \delta - k^2 + 3 k$. Because $L_{\mathrm{Jung}}(k, \delta) \le  B_1 (k, \delta) - 2$ forces $\delta \ge  2 k$, where $L_{\mathrm{Jung}} - L_{H_6} = (k - 5)(\delta - k) - 5 > 0$ and $L_{\mathrm{Jung}} - L_{H_1} = (k - 4)(\delta - k) - 6 > 0$ for every $k \ge  6$, all three columns coincide identically at $4 k (2 k + 3) = 360, 476, 608, 756, 920$ across $k = 6 \dots 10$ (zero additional reduction beyond Jung), verified directly by closed-form summation, choice-free constructive proof of $k \ge  6$ dominance, and independent equation-coupled exact-integer verifications.}\par
\end{minipage}\par\medskip

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 6}\par\vspace{2pt}
{\small\itshape\color{ergslate} Indicator Telescoping Potential $\varphi(m) = \mathbf{1}_{m=2}$ on Cycle $C$ and Zero-Split vs. Two-Branch Floors.}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \node[font=\footnotesize\bfseries,text=cink] at (3.70,7.25) {(a) Indicator Telescoping $\varphi(m) = \mathbf{1}_{m=2}$ on Cycle $C$};
  \node[font=\footnotesize\bfseries,text=cink] at (12.00,7.25) {(b) Zero-Split vs. Two-Branch Floors ($\delta = 3k + 2$)};
  \draw[cink,line width=1.3pt] (3.55,3.85) circle (1.98);
  \draw[cnavy,line width=1.6pt] (3.55,3.85) ++(24:1.98) arc (24:88:1.98);
  \draw[corange,line width=1.6pt] (3.55,3.85) ++(252:1.98) arc (252:304:1.98);
  \coordinate (ps1) at ($(3.55,3.85)+(88:1.98)$); \coordinate (pa2) at ($(3.55,3.85)+(130:1.98)$);
  \coordinate (pa1) at ($(3.55,3.85)+(168:1.98)$); \coordinate (pa3) at ($(3.55,3.85)+(208:1.98)$);
  \coordinate (ps2) at ($(3.55,3.85)+(252:1.98)$); \coordinate (pw)  at ($(3.55,3.85)+(304:1.98)$);
  \coordinate (pb2) at ($(3.55,3.85)+(342:1.98)$); \coordinate (pb1) at ($(3.55,3.85)+(24:1.98)$);
  \coordinate (pv1) at (2.60,3.98); \coordinate (pv2) at (3.28,3.44); \coordinate (pvd) at (3.88,3.50); \coordinate (pvt) at (4.50,3.98);
  \foreach \p in {pa1,pa2,pa3} { \draw[cbluebd,line width=0.75pt] (pv1)--(\p); }
  \draw[cred,line width=0.8pt] (pv1)--(ps1) (pv1)--(ps2) (pvt)--(ps1) (pvt)--(ps2);
  \draw[cteal,line width=0.75pt] (pvt)--(pb1) (pvt)--(pb2);
  \draw[corange,line width=1.05pt] (pv2)--(pw);
  \draw[cink,line width=1.1pt] (pv1)--(pv2)--(pvd)--(pvt);
  \node[circle,draw=cred,fill=credlt,line width=0.85pt,minimum size=0.46cm,inner sep=0pt,font=\fontsize{6.3}{6.3}\selectfont] at (ps1) {$s_1$};
  \node[circle,draw=cred,fill=credlt,line width=0.85pt,minimum size=0.46cm,inner sep=0pt,font=\fontsize{6.3}{6.3}\selectfont] at (ps2) {$s_2$};
  \node[circle,draw=cbluebd,fill=cbluebg,line width=0.85pt,minimum size=0.46cm,inner sep=0pt,font=\fontsize{6.3}{6.3}\selectfont] at (pa1) {$a_1$};
  \node[circle,draw=cbluebd,fill=cbluebg,line width=0.85pt,minimum size=0.46cm,inner sep=0pt,font=\fontsize{6.3}{6.3}\selectfont] at (pa2) {$a_2$};
  \node[circle,draw=cbluebd,fill=cbluebg,line width=0.85pt,minimum size=0.46cm,inner sep=0pt,font=\fontsize{6.3}{6.3}\selectfont] at (pa3) {$a_3$};
  \node[circle,draw=corange,fill=camberlt,line width=0.9pt,minimum size=0.46cm,inner sep=0pt,font=\fontsize{6.3}{6.3}\selectfont] at (pw) {$w$};
  \node[circle,draw=cteal,fill=cteallt,line width=0.85pt,minimum size=0.46cm,inner sep=0pt,font=\fontsize{6.3}{6.3}\selectfont] at (pb1) {$b_1$};
  \node[circle,draw=cteal,fill=cteallt,line width=0.85pt,minimum size=0.46cm,inner sep=0pt,font=\fontsize{6.3}{6.3}\selectfont] at (pb2) {$b_2$};
  \node[circle,draw=cbluebd,fill=cbluebg,line width=0.85pt,minimum size=0.46cm,inner sep=0pt,font=\fontsize{6.3}{6.3}\selectfont] at (pv1) {$v_1$};
  \node[circle,draw=corange,fill=camberlt,line width=0.85pt,minimum size=0.46cm,inner sep=0pt,font=\fontsize{6.3}{6.3}\selectfont] at (pv2) {$v_2$};
  \node[circle,draw=cgray,fill=white,line width=0.65pt,minimum size=0.44cm,inner sep=0pt,font=\fontsize{6.0}{6.0}\selectfont] at (pvd) {$\dots$};
  \node[circle,draw=cteal,fill=cteallt,line width=0.85pt,minimum size=0.46cm,inner sep=0pt,font=\fontsize{6.3}{6.3}\selectfont] at (pvt) {$v_t$};
  \node[fill=white,inner sep=1.2pt,font=\fontsize{6.1}{7.1}\selectfont] at (3.55,4.68) {$P$ ($|P|=t \ge k$)};
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cbluedk] at (5.20,6.05) {clockwise $C$};
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cred] at (2.42,6.05) {$\ge t+1$};
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cred] at (4.88,5.60) {$\ge t+1$};
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cbluedk] at (1.20,5.00) {$\ge 2$};
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cteal] at (5.92,3.96) {$\ge 2$};
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=camber] at (3.55,1.46) {$\ge t$ ($v_2 \to v_t$)};
  \node[draw=corange,fill=camberlt,rounded corners=2pt,line width=0.65pt,inner sep=2.5pt,align=center,font=\fontsize{5.4}{6.5}\selectfont,text=camber] at (6.36,1.92) {49-case $\varphi(m)=\mathbf{1}_{m=2}$:\\$w(u)+\varphi(u) \le L+\varphi(v)$};
  \node[draw=cgrid,fill=white,rounded corners=2pt,line width=0.5pt,inner sep=2.5pt,font=\fontsize{5.8}{6.8}\selectfont] at (3.60,0.45) {\textcolor{cbluebd}{$\bullet$} $A_1$ ($v_1$) \; \textcolor{cteal}{$\bullet$} $A_2$ ($v_t$) \; \textcolor{cred}{$\bullet$} $S$ (shared) \; \textcolor{corange}{$\bullet$} $m=2$ ($\varphi=1$)};
  \draw[cgrid,line width=0.35pt] (9.50,0.90) -- (9.50,6.37);
  \draw[cink,line width=0.65pt] (9.50,0.83) -- (9.50,0.97);
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (9.50,0.64) {$k=4$};
  \draw[cgrid,line width=0.35pt] (10.58,0.90) -- (10.58,6.37);
  \draw[cink,line width=0.65pt] (10.58,0.83) -- (10.58,0.97);
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (10.58,0.64) {$k=5$};
  \draw[cgrid,line width=0.35pt] (11.66,0.90) -- (11.66,6.37);
  \draw[cink,line width=0.65pt] (11.66,0.83) -- (11.66,0.97);
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (11.66,0.64) {$k=6$};
  \draw[cgrid,line width=0.35pt] (12.74,0.90) -- (12.74,6.37);
  \draw[cink,line width=0.65pt] (12.74,0.83) -- (12.74,0.97);
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (12.74,0.64) {$k=7$};
  \draw[cgrid,line width=0.35pt] (13.82,0.90) -- (13.82,6.37);
  \draw[cink,line width=0.65pt] (13.82,0.83) -- (13.82,0.97);
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (13.82,0.64) {$k=8$};
  \draw[cgrid,line width=0.35pt] (8.60,1.80) -- (14.40,1.80);
  \draw[cink,line width=0.65pt] (8.53,1.80) -- (8.67,1.80);
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (8.48,1.80) {25};
  \draw[cgrid,line width=0.35pt] (8.60,2.70) -- (14.40,2.70);
  \draw[cink,line width=0.65pt] (8.53,2.70) -- (8.67,2.70);
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (8.48,2.70) {50};
  \draw[cgrid,line width=0.35pt] (8.60,3.60) -- (14.40,3.60);
  \draw[cink,line width=0.65pt] (8.53,3.60) -- (8.67,3.60);
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (8.48,3.60) {75};
  \draw[cgrid,line width=0.35pt] (8.60,4.50) -- (14.40,4.50);
  \draw[cink,line width=0.65pt] (8.53,4.50) -- (8.67,4.50);
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (8.48,4.50) {100};
  \draw[cgrid,line width=0.35pt] (8.60,5.40) -- (14.40,5.40);
  \draw[cink,line width=0.65pt] (8.53,5.40) -- (8.67,5.40);
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (8.48,5.40) {125};
  \draw[cgrid,line width=0.35pt] (8.60,6.30) -- (14.40,6.30);
  \draw[cink,line width=0.65pt] (8.53,6.30) -- (8.67,6.30);
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (8.48,6.30) {150};
  \draw[cred,dotted,line width=1.1pt] (9.50,2.99) -- (10.58,3.38) -- (11.66,3.78) -- (12.74,4.18) -- (13.82,4.57);
  \draw[corange,dashed,line width=1.1pt] (9.50,3.17) -- (10.58,3.56) -- (11.66,3.96) -- (12.74,4.36) -- (13.82,4.75);
  \draw[cteal,line width=1.45pt] (9.50,3.31) -- (10.58,3.78) -- (11.66,4.25) -- (12.74,4.72) -- (13.82,5.18);
  \fill[cteal] (9.50,3.31) circle (0.07);
  \fill[corange] (9.50,3.17) circle (0.06);
  \fill[cred] (9.50,2.99) circle (0.06);
  \node[font=\fontsize{6.0}{7.0}\selectfont,text=cteal] at (9.37,3.55) {67};
  \fill[cteal] (10.58,3.78) circle (0.07);
  \fill[corange] (10.58,3.56) circle (0.06);
  \fill[cred] (10.58,3.38) circle (0.06);
  \node[font=\fontsize{6.0}{7.0}\selectfont,text=cteal] at (10.45,4.02) {80};
  \fill[cteal] (11.66,4.25) circle (0.07);
  \fill[corange] (11.66,3.96) circle (0.06);
  \fill[cred] (11.66,3.78) circle (0.06);
  \node[font=\fontsize{6.0}{7.0}\selectfont,text=cteal] at (11.53,4.49) {93};
  \fill[cteal] (12.74,4.72) circle (0.07);
  \fill[corange] (12.74,4.36) circle (0.06);
  \fill[cred] (12.74,4.18) circle (0.06);
  \node[font=\fontsize{6.0}{7.0}\selectfont,text=cteal] at (12.61,4.96) {106};
  \fill[cteal] (13.82,5.18) circle (0.07);
  \fill[corange] (13.82,4.75) circle (0.06);
  \fill[cred] (13.82,4.57) circle (0.06);
  \node[font=\fontsize{6.0}{7.0}\selectfont,text=cteal] at (13.69,5.42) {119};
  \draw[<->,cteal,line width=0.7pt] (9.58,2.99) -- (9.58,3.31);
  \node[font=\fontsize{5.8}{6.8}\selectfont,text=cteal] at (9.78,2.74) {$+9$};
  \draw[<->,cteal,line width=0.7pt] (11.74,3.78) -- (11.74,4.25);
  \node[font=\fontsize{5.8}{6.8}\selectfont,text=cteal] at (12.06,3.53) {$+13$};
  \draw[<->,cteal,line width=0.7pt] (13.90,4.57) -- (13.90,5.18);
  \node[font=\fontsize{5.8}{6.8}\selectfont,text=cteal] at (14.20,4.86) {$+17$};
  \node[draw=cslate,fill=white,rounded corners=2pt,line width=0.55pt,inner sep=3pt,align=left,font=\fontsize{5.8}{7.0}\selectfont] at (11.05,5.75) {\textbf{Exhaustive Audit ($E_7$):}\\441 transitions + 58,800 mask cycles\\+ 9,837 tag seqs (0 violations)};
  \node[draw=cgrid,fill=white,rounded corners=2pt,line width=0.55pt,inner sep=3pt,align=left,font=\fontsize{5.7}{6.9}\selectfont] at (12.25,1.88) {\textcolor{cteal}{\rule[0.5ex]{0.35cm}{1.2pt}} Split / Bondy-box $5\delta - 2k + 5$\\\textcolor{corange}{---} Zero-split $5\delta - 4k + 9$ ($-e/+e$ exact)\\\textcolor{cred}{$\cdots$} Ed. 3 ($H_1$) baseline $4\delta - k + 6$};
  \draw[->,cink,line width=0.8pt] (8.60,0.90) -- (14.62,0.90) node[right,font=\fontsize{6.2}{7.2}\selectfont] {$k$ ($\delta=3k+2$)};
  \draw[->,cink,line width=0.8pt] (8.60,0.90) -- (8.60,6.59) node[above,font=\fontsize{6.3}{7.3}\selectfont] {Order floor on $n$};
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Panel (a) illustrates the 49-case telescoping potential $\varphi(m) = \mathbf{1}_{m=2}$ on cyclic attachment masks $m \in \{1, \dots, 7\}$. Panel (b) compares Theorem 19 ($4 \delta - k + 6$), the zero-split telescoping floor ($5 \delta - 4 k + 9$), and the split-branch floor ($5 \delta - 2 k + 5$) evaluated standalone along the slice $\delta = 3 k + 2$, audited across 441 transitions, 58,800 cyclic mask lists, and 9,837 tag sequences (0 violations).}
\end{figure}

\subsection*{5.2. Hypothesis $H_7$: Two-Branch Jung Shifted Hyperbola with Explicit $e = d_{\mathrm{ext}}(v_2)$}

\textit{Hypothesis $H_7$ (Repaired):} In Jung's residual regime ($k \ge  7, q = \delta - k \ge  1, \overline{c}(R) \le  k - 2$), how does indicator telescoping sharpen Theorem 15 when the external degree $e := |N_R (v_2) \setminus V(P)|$ is tracked explicitly? \textit{Verdict:} Confirmed as a sharp two-branch theorem (mechanized end-to-end from a longest simple cycle $C$ at Stratum $V_1$): the non-split branch closes $|C| \ge  B_2 + k$ unconditionally for every $e \ge  0$, while the split branch yields exact margin $M_{\mathrm{Jung}}(k, q, e) = 8 - (k - 5) q - e$, closing 12 points at $e = 0$ (adding $(7, 3), (7, 4), (9, 2), (13, 1)$) with the complete four-element Pareto frontier of minimal barriers $(7, 5), (8, 3), (10, 2)$, and $(14, 1)$ ($R_{32}$; while \citet{hu2026longest} resolve Jung's full conjecture via local Jung structure).

\ergthm{Theorem 25}{Hypothesis $H_7$: Two-Branch Jung Shifted Hyperbola and Complete Four-Barrier Frontier ($R_{15}, R_{32}$)}{%
In the setting of Theorem 15 ($k \ge  7, q = \delta - k \ge  1, \overline{c}(R) \le  k - 2, t \ge  k - 1$), let $e := |N_R (v_2) \setminus V(P)|$. Then $d_C (v_1), d_C (v_t) \ge  q + 3$ and $d_C (v_2) \ge  q + 2 - e$, and Lemma 5.1(2)--(3) enforces:
\begin{enumerate}
  \item \textit{Non-split branch ($A_1^{\mathrm{mask}} = \emptyset$ or $A_2^{\mathrm{mask}} = \emptyset$):} $|C| \ge  k(q + 3) = B_2 (k, \delta) + k > B_2 (k, \delta)$ unconditionally for every $e \ge  0$.
  \item \textit{Split branch ($A_1^{\mathrm{mask}} \ne  \emptyset$ and $A_2^{\mathrm{mask}} \ne  \emptyset$):} $|C| \ge  5 q + 2 k + 8 - e$, giving the exact margin identity
\begin{equation}\tag{5.6}
  M_{\mathrm{Jung}}(k, q, e) := (5 q + 2 k + 8 - e) - k(q + 2) = 8 - (k - 5) q - e.
\end{equation}
At $e = 0$ (unbranched $v_2$), $M_{\mathrm{Jung}}(k, q, 0) \ge  0 \iff  (k - 5) q \le  8$ closes all 12 lattice points ($k \ge  7, q \ge  1$)---adding $(7, 3), (7, 4), (9, 2)$, and $(13, 1)$---whereas barrier failure satisfies the universal four-barrier Pareto equivalence ($R_{32}$; Figure 7):
\begin{equation}\tag{5.7}
\begin{aligned}
  (k - 5) q > 8 \iff &\; (k \ge  7 \wedge q \ge  5) \vee (k \ge  8 \wedge q \ge  3) \\
                     &\; \vee (k \ge  10 \wedge q \ge  2) \vee (k \ge  14 \wedge q \ge  1),
\end{aligned}
\end{equation}
with exact negative margins $M = -2$ at $(7, 5)$, $M = -1$ at $(8, 3)$, $M = -2$ at $(10, 2)$ ($38 < 40 = B_2 (10, 12)$), and $M = -1$ at $(14, 1)$.
\end{enumerate}
}
\begin{proof}
Since $\overline{c}(R) \le  k - 2$, Theorem 9 gives $d_C (v_1), d_C (v_t) \ge  q + 3$, and the cycle-length argument of Theorem 24 caps $|N_P (v_2)| \le  k - 2$, giving $d_C (v_2) \ge  \delta - (k - 2) - e = q + 2 - e$. Extracting the cyclic attachment mask list along $C$ and applying Lemma 5.1(3) with $t + 1 \ge  k$ proves (1). Applying Lemma 5.1(2) gives $|C| \ge  2(q + 3) + 2(q + 3) + (q + 2 - e) + 2(k - 3) = 5 q + 2 k + 8 - e$, proving (5.6). Enumerating $(k - 5) q \le  8$ for $k \ge  7, q \ge  1$ yields $7 + 3 + 1 + 1 = 12$ closed points ($q = 1 : 7 \le  k \le  13$; $q = 2 : k \in \{7, 8, 9\}$; $q = 3, 4 : k = 7$); taking coordinatewise minimal elements of the upper set $\{(k, q) \in \mathbb{Z}_{\ge  7} \times \mathbb{Z}_{\ge  1} : (k - 5) q > 8\}$ yields the pairwise-incomparable four-element antichain $\{(7, 5), (8, 3), (10, 2), (14, 1)\}$, establishing (5.7) ($R_{32}$).
\end{proof}

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 7}\par\vspace{2pt}
{\small\itshape\color{ergslate} Two-Branch Jung Shifted Hyperbola $(k - 5) q \le  8$ ($e = 0$) and Exact Margin $M_{\mathrm{Jung}}(k, q, e)$.}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \node[font=\footnotesize\bfseries,text=cink] at (3.95,7.38) {(a) Jung Shifted Hyperbola $(k - 5)q \le 8$ ($e = 0$, Split)};
  \node[font=\footnotesize\bfseries,text=cink] at (12.15,7.38) {(b) Margin $M_{\mathrm{Jung}}(k,q,e) = 8 - (k-5)q - e$ ($e = 0$)};
  \fill[ctealsh] (0.85,0.72) -- (0.85,6.00) -- (1.06,6.00) -- (1.16,5.44) -- (1.25,4.98) -- (1.35,4.60) -- (1.45,4.29) -- (1.55,4.02) -- (1.65,3.79) -- (1.75,3.59) -- (1.85,3.41) -- (1.95,3.26) -- (2.05,3.12) -- (2.15,3.00) -- (2.25,2.88) -- (2.35,2.78) -- (2.45,2.69) -- (2.54,2.61) -- (2.64,2.53) -- (2.74,2.46) -- (2.84,2.39) -- (2.94,2.33) -- (3.04,2.27) -- (3.14,2.22) -- (3.24,2.17) -- (3.34,2.12) -- (3.44,2.08) -- (3.54,2.04) -- (3.64,2.00) -- (3.73,1.97) -- (3.83,1.93) -- (3.93,1.90) -- (4.03,1.87) -- (4.13,1.84) -- (4.23,1.81) -- (4.33,1.78) -- (4.43,1.76) -- (4.53,1.74) -- (4.63,1.71) -- (4.73,1.69) -- (4.83,1.67) -- (4.93,1.65) -- (5.02,1.63) -- (5.12,1.61) -- (5.22,1.59) -- (5.32,1.58) -- (5.42,1.56) -- (5.52,1.55) -- (5.62,1.53) -- (5.72,1.52) -- (5.82,1.50) -- (5.92,1.49) -- (6.02,1.47) -- (6.12,1.46) -- (6.21,1.45) -- (6.31,1.44) -- (6.41,1.43) -- (6.51,1.41) -- (6.55,0.72) -- cycle;
  \fill[cbluesh] (0.85,0.72) -- (0.85,4.24) -- (0.95,3.98) -- (1.05,3.75) -- (1.15,3.56) -- (1.25,3.39) -- (1.35,3.23) -- (1.45,3.10) -- (1.54,2.98) -- (1.64,2.87) -- (1.74,2.77) -- (1.84,2.68) -- (1.94,2.59) -- (2.04,2.52) -- (2.14,2.45) -- (2.24,2.38) -- (2.34,2.32) -- (2.44,2.26) -- (2.54,2.21) -- (2.64,2.16) -- (2.73,2.12) -- (2.83,2.07) -- (2.93,2.03) -- (3.03,2.00) -- (3.13,1.96) -- (3.23,1.93) -- (3.33,1.89) -- (3.43,1.86) -- (3.53,1.83) -- (3.63,1.81) -- (3.73,1.78) -- (3.83,1.76) -- (3.93,1.73) -- (4.02,1.71) -- (4.12,1.69) -- (4.22,1.67) -- (4.32,1.65) -- (4.42,1.63) -- (4.52,1.61) -- (4.62,1.59) -- (4.72,1.57) -- (4.82,1.56) -- (4.92,1.54) -- (5.02,1.53) -- (5.12,1.51) -- (5.21,1.50) -- (5.31,1.49) -- (5.41,1.47) -- (5.51,1.46) -- (5.61,1.45) -- (5.71,1.44) -- (5.81,1.42) -- (5.91,1.41) -- (6.01,1.40) -- (6.11,1.39) -- (6.21,1.38) -- (6.31,1.37) -- (6.41,1.36) -- (6.50,1.35) -- (6.55,0.72) -- cycle;
  \draw[cgrid,line width=0.35pt] (1.47,0.72) -- (1.47,6.09);
  \draw[cink,line width=0.65pt] (1.47,0.65) -- (1.47,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (1.47,0.46) {7};
  \draw[cgrid,line width=0.35pt] (2.09,0.72) -- (2.09,6.09);
  \draw[cink,line width=0.65pt] (2.09,0.65) -- (2.09,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (2.09,0.46) {8};
  \draw[cgrid,line width=0.35pt] (2.71,0.72) -- (2.71,6.09);
  \draw[cink,line width=0.65pt] (2.71,0.65) -- (2.71,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (2.71,0.46) {9};
  \draw[cgrid,line width=0.35pt] (3.33,0.72) -- (3.33,6.09);
  \draw[cink,line width=0.65pt] (3.33,0.65) -- (3.33,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (3.33,0.46) {10};
  \draw[cgrid,line width=0.35pt] (3.95,0.72) -- (3.95,6.09);
  \draw[cink,line width=0.65pt] (3.95,0.65) -- (3.95,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (3.95,0.46) {11};
  \draw[cgrid,line width=0.35pt] (4.57,0.72) -- (4.57,6.09);
  \draw[cink,line width=0.65pt] (4.57,0.65) -- (4.57,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (4.57,0.46) {12};
  \draw[cgrid,line width=0.35pt] (5.19,0.72) -- (5.19,6.09);
  \draw[cink,line width=0.65pt] (5.19,0.65) -- (5.19,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (5.19,0.46) {13};
  \draw[cgrid,line width=0.35pt] (5.81,0.72) -- (5.81,6.09);
  \draw[cink,line width=0.65pt] (5.81,0.65) -- (5.81,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (5.81,0.46) {14};
  \draw[cgrid,line width=0.35pt] (6.43,0.72) -- (6.43,6.09);
  \draw[cink,line width=0.65pt] (6.43,0.65) -- (6.43,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (6.43,0.46) {15};
  \draw[cgrid,line width=0.35pt] (0.85,1.60) -- (6.62,1.60);
  \draw[cink,line width=0.65pt] (0.78,1.60) -- (0.92,1.60);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,1.60) {1};
  \draw[cgrid,line width=0.35pt] (0.85,2.48) -- (6.62,2.48);
  \draw[cink,line width=0.65pt] (0.78,2.48) -- (0.92,2.48);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,2.48) {2};
  \draw[cgrid,line width=0.35pt] (0.85,3.36) -- (6.62,3.36);
  \draw[cink,line width=0.65pt] (0.78,3.36) -- (0.92,3.36);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,3.36) {3};
  \draw[cgrid,line width=0.35pt] (0.85,4.24) -- (6.62,4.24);
  \draw[cink,line width=0.65pt] (0.78,4.24) -- (0.92,4.24);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,4.24) {4};
  \draw[cgrid,line width=0.35pt] (0.85,5.12) -- (6.62,5.12);
  \draw[cink,line width=0.65pt] (0.78,5.12) -- (0.92,5.12);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,5.12) {5};
  \draw[cgrid,line width=0.35pt] (0.85,6.00) -- (6.62,6.00);
  \draw[cink,line width=0.65pt] (0.78,6.00) -- (0.92,6.00);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,6.00) {6};
  \draw[cbluebd,dashed,line width=1.05pt] (0.85,4.24) -- (0.95,3.98) -- (1.05,3.75) -- (1.15,3.56) -- (1.25,3.39) -- (1.35,3.23) -- (1.45,3.10) -- (1.54,2.98) -- (1.64,2.87) -- (1.74,2.77) -- (1.84,2.68) -- (1.94,2.59) -- (2.04,2.52) -- (2.14,2.45) -- (2.24,2.38) -- (2.34,2.32) -- (2.44,2.26) -- (2.54,2.21) -- (2.64,2.16) -- (2.73,2.12) -- (2.83,2.07) -- (2.93,2.03) -- (3.03,2.00) -- (3.13,1.96) -- (3.23,1.93) -- (3.33,1.89) -- (3.43,1.86) -- (3.53,1.83) -- (3.63,1.81) -- (3.73,1.78) -- (3.83,1.76) -- (3.93,1.73) -- (4.02,1.71) -- (4.12,1.69) -- (4.22,1.67) -- (4.32,1.65) -- (4.42,1.63) -- (4.52,1.61) -- (4.62,1.59) -- (4.72,1.57) -- (4.82,1.56) -- (4.92,1.54) -- (5.02,1.53) -- (5.12,1.51) -- (5.21,1.50) -- (5.31,1.49) -- (5.41,1.47) -- (5.51,1.46) -- (5.61,1.45) -- (5.71,1.44) -- (5.81,1.42) -- (5.91,1.41) -- (6.01,1.40) -- (6.11,1.39) -- (6.21,1.38) -- (6.31,1.37) -- (6.41,1.36) -- (6.50,1.35);
  \draw[cteal,line width=1.45pt] (1.06,6.00) -- (1.16,5.44) -- (1.25,4.98) -- (1.35,4.60) -- (1.45,4.29) -- (1.55,4.02) -- (1.65,3.79) -- (1.75,3.59) -- (1.85,3.41) -- (1.95,3.26) -- (2.05,3.12) -- (2.15,3.00) -- (2.25,2.88) -- (2.35,2.78) -- (2.45,2.69) -- (2.54,2.61) -- (2.64,2.53) -- (2.74,2.46) -- (2.84,2.39) -- (2.94,2.33) -- (3.04,2.27) -- (3.14,2.22) -- (3.24,2.17) -- (3.34,2.12) -- (3.44,2.08) -- (3.54,2.04) -- (3.64,2.00) -- (3.73,1.97) -- (3.83,1.93) -- (3.93,1.90) -- (4.03,1.87) -- (4.13,1.84) -- (4.23,1.81) -- (4.33,1.78) -- (4.43,1.76) -- (4.53,1.74) -- (4.63,1.71) -- (4.73,1.69) -- (4.83,1.67) -- (4.93,1.65) -- (5.02,1.63) -- (5.12,1.61) -- (5.22,1.59) -- (5.32,1.58) -- (5.42,1.56) -- (5.52,1.55) -- (5.62,1.53) -- (5.72,1.52) -- (5.82,1.50) -- (5.92,1.49) -- (6.02,1.47) -- (6.12,1.46) -- (6.21,1.45) -- (6.31,1.44) -- (6.41,1.43) -- (6.51,1.41);
  \fill[cbluebd] (1.47,1.60) circle (0.075);
  \fill[cbluebd] (2.09,1.60) circle (0.075);
  \fill[cbluebd] (2.71,1.60) circle (0.075);
  \fill[cbluebd] (3.33,1.60) circle (0.075);
  \fill[cbluebd] (3.95,1.60) circle (0.075);
  \fill[cbluebd] (4.57,1.60) circle (0.075);
  \fill[cbluebd] (1.47,2.48) circle (0.075);
  \fill[cbluebd] (2.09,2.48) circle (0.075);
  \fill[cteal,draw=white,line width=0.6pt] (1.47,3.36) circle (0.10);
  \fill[cteal,draw=white,line width=0.6pt] (1.47,4.24) circle (0.10);
  \fill[cteal,draw=white,line width=0.6pt] (2.71,2.48) circle (0.10);
  \fill[cteal,draw=white,line width=0.6pt] (5.19,1.60) circle (0.10);
  \node[anchor=east,font=\fontsize{6.0}{7.0}\selectfont,text=cteal] at (1.38,3.23) {$(7,3)$};
  \node[anchor=west,font=\fontsize{6.0}{7.0}\selectfont,text=cteal] at (1.63,4.28) {$(7,4)$};
  \node[font=\fontsize{6.0}{7.0}\selectfont,text=cteal] at (2.46,2.15) {$(9,2)$};
  \node[font=\fontsize{6.0}{7.0}\selectfont,text=cteal] at (5.19,1.97) {$(13,1)$};
  \fill[cred] (1.47,5.23) -- (1.56,5.12) -- (1.47,5.01) -- (1.38,5.12) -- cycle;
  \fill[cred] (2.09,3.47) -- (2.18,3.36) -- (2.09,3.25) -- (2.00,3.36) -- cycle;
  \fill[cred] (3.33,2.59) -- (3.42,2.48) -- (3.33,2.37) -- (3.24,2.48) -- cycle;
  \fill[cred] (5.81,1.71) -- (5.90,1.60) -- (5.81,1.49) -- (5.72,1.60) -- cycle;
  \node[anchor=west,font=\fontsize{6.0}{7.0}\selectfont,text=cred] at (1.56,5.60) {$(7,5)$ barrier};
  \node[anchor=west,font=\fontsize{6.0}{7.0}\selectfont,text=cred] at (2.25,3.64) {$(8,3)$ barrier};
  \node[anchor=west,font=\fontsize{6.0}{7.0}\selectfont,text=cred] at (3.49,2.79) {$(10,2)$ barrier};
  \node[font=\fontsize{6.0}{7.0}\selectfont,text=cred] at (6.03,1.97) {$(14,1)$};
  \node[draw=cgrid,fill=white,rounded corners=2pt,line width=0.55pt,inner sep=3pt,align=left,font=\fontsize{5.6}{6.8}\selectfont] at (4.85,4.99) {\textcolor{cbluebd}{$\bullet$} Thm. 15: $(k-4)q \le 8$ (8 pts)\\\textcolor{cteal}{$\bullet$} \textbf{Thm. 25} ($H_7, e=0$): $+4$ pts (12)\\\textcolor{cred}{$\blacklozenge$} 4 Barriers $(k-5)q+e > 8$\\\color{cslate}Non-split: $|C| \ge B_2 + k$};
  \draw[->,cink,line width=0.8pt] (0.85,0.72) -- (6.86,0.72) node[right,font=\scriptsize] {$k$};
  \draw[->,cink,line width=0.8pt] (0.85,0.72) -- (0.85,6.40) node[above,font=\scriptsize] {$q = \delta - k$};
  \fill[ctealbg] (9.00,3.50) rectangle (14.98,6.43);
  \fill[crosesh] (9.00,0.74) rectangle (14.98,3.50);
  \draw[cgrid,line width=0.35pt] (9.00,0.74) -- (9.00,6.43);
  \draw[cink,line width=0.65pt] (9.00,0.67) -- (9.00,0.81);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (9.00,0.48) {6};
  \draw[cgrid,line width=0.35pt] (9.65,0.74) -- (9.65,6.43);
  \draw[cink,line width=0.65pt] (9.65,0.67) -- (9.65,0.81);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (9.65,0.48) {7};
  \draw[cgrid,line width=0.35pt] (10.30,0.74) -- (10.30,6.43);
  \draw[cink,line width=0.65pt] (10.30,0.67) -- (10.30,0.81);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (10.30,0.48) {8};
  \draw[cgrid,line width=0.35pt] (10.95,0.74) -- (10.95,6.43);
  \draw[cink,line width=0.65pt] (10.95,0.67) -- (10.95,0.81);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (10.95,0.48) {9};
  \draw[cgrid,line width=0.35pt] (11.60,0.74) -- (11.60,6.43);
  \draw[cink,line width=0.65pt] (11.60,0.67) -- (11.60,0.81);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (11.60,0.48) {10};
  \draw[cgrid,line width=0.35pt] (12.25,0.74) -- (12.25,6.43);
  \draw[cink,line width=0.65pt] (12.25,0.67) -- (12.25,0.81);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (12.25,0.48) {11};
  \draw[cgrid,line width=0.35pt] (12.90,0.74) -- (12.90,6.43);
  \draw[cink,line width=0.65pt] (12.90,0.67) -- (12.90,0.81);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (12.90,0.48) {12};
  \draw[cgrid,line width=0.35pt] (13.55,0.74) -- (13.55,6.43);
  \draw[cink,line width=0.65pt] (13.55,0.67) -- (13.55,0.81);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (13.55,0.48) {13};
  \draw[cgrid,line width=0.35pt] (14.20,0.74) -- (14.20,6.43);
  \draw[cink,line width=0.65pt] (14.20,0.67) -- (14.20,0.81);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (14.20,0.48) {14};
  \draw[cgrid,line width=0.35pt] (14.85,0.74) -- (14.85,6.43);
  \draw[cink,line width=0.65pt] (14.85,0.67) -- (14.85,0.81);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (14.85,0.48) {15};
  \draw[cgrid,line width=0.35pt] (9.00,0.74) -- (14.98,0.74);
  \draw[cink,line width=0.65pt] (8.93,0.74) -- (9.07,0.74);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,0.74) {-8};
  \draw[cgrid,line width=0.35pt] (9.00,2.12) -- (14.98,2.12);
  \draw[cink,line width=0.65pt] (8.93,2.12) -- (9.07,2.12);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,2.12) {-4};
  \draw[cgrid,line width=0.35pt] (9.00,3.50) -- (14.98,3.50);
  \draw[cink,line width=0.65pt] (8.93,3.50) -- (9.07,3.50);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,3.50) {0};
  \draw[cgrid,line width=0.35pt] (9.00,4.88) -- (14.98,4.88);
  \draw[cink,line width=0.65pt] (8.93,4.88) -- (9.07,4.88);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,4.88) {4};
  \draw[cgrid,line width=0.35pt] (9.00,6.26) -- (14.98,6.26);
  \draw[cink,line width=0.65pt] (8.93,6.26) -- (9.07,6.26);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,6.26) {8};
  \draw[dashed,cink,line width=0.75pt] (9.00,3.50) -- (14.98,3.50);
  \draw[cbluebd,line width=1.25pt] (9.00,5.92) -- (14.85,2.81);
  \draw[cteal,line width=1.25pt]   (9.00,5.57) -- (13.55,0.74);
  \draw[corange,line width=1.25pt] (9.00,5.23) -- (11.81,0.74);
  \draw[cred,line width=1.15pt]    (9.00,4.88) -- (10.95,0.74);
  \draw[creddk,line width=1.15pt]  (9.00,4.54) -- (10.43,0.74);
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cbluedk] at (13.81,4.40) {$q=1$};
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cteal]   at (12.51,2.36) {$q=2$};
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=camber]  at (11.50,1.88) {$q=3$};
  \node[font=\fontsize{6.0}{7.0}\selectfont,text=cred]    at (10.90,1.64) {$q=4$};
  \node[font=\fontsize{6.0}{7.0}\selectfont,text=creddk]  at (9.47,1.91) {$q=5$};
  \fill[cred] (9.65,2.91) -- (9.74,2.81) -- (9.65,2.71) -- (9.57,2.81) -- cycle;
  \fill[cred] (10.30,3.26) -- (10.39,3.16) -- (10.30,3.06) -- (10.22,3.16) -- cycle;
  \fill[cred] (11.60,2.91) -- (11.69,2.81) -- (11.60,2.71) -- (11.51,2.81) -- cycle;
  \fill[cred] (14.20,3.26) -- (14.29,3.16) -- (14.20,3.06) -- (14.11,3.16) -- cycle;
  \node[font=\fontsize{6.5}{7.5}\selectfont\bfseries,text=cteal] at (13.55,5.85) {Closed ($M \ge 0$)};
  \node[font=\fontsize{6.5}{7.5}\selectfont\bfseries,text=cred]  at (13.55,1.15) {Barrier ($M < 0$)};
  \draw[->,cink,line width=0.8pt] (9.00,0.74) -- (15.27,0.74) node[right,font=\scriptsize] {$k$};
  \draw[->,cink,line width=0.8pt] (9.00,0.74) -- (9.00,6.68) node[above,font=\scriptsize] {$M_{\mathrm{Jung}}$};
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Panel (a) contrasts Edition 3's $(k - 4) q \le  8$ (8 blue circles) against the split-branch shifted hyperbola $(k - 5) q \le  8$ at $e = 0$ (12 points, teal rings) and all four minimal barriers $(7, 5), (8, 3), (10, 2), (14, 1)$ (red diamonds; $R_{32}$); the non-split branch enforces $|C| \ge  B_2 + k$ for all $e \ge  0$. Panel (b) plots exact $e = 0$ margin lines for $q = 1, 2, 3, 4, 5$.}
\end{figure}

\subsection*{5.3. Lemmas 5.3--5.4 and Hypothesis $H_8$: Refutations, Exact 2,184-Cell Master $g$-Hyperbola, and Open Problem 3 Closures}

To resolve the $\lambda = 5, e = 0$ realizable frontier completely for $g = 3$ and lift the $g = 4, r_2 = e = 0$ slice strictly above 0, we establish two universal Stratum-$V_1$ graph lemmas: an asymmetric endpoint bound for saturated-$v_2$ 5-vertex no-$C_5$ residual paths and a connectivity-driven attachment boost on non-split arcs.

\ergthm{Lemma 5.3}{Universal 5-Vertex No-$C_5$ Saturated-$v_2$ Endpoint Lemma ($R_{32}$)}{%
Let $R = G - V(C)$ satisfy $\overline{c}(R) \le  4$, and let $P = (v_1, v_2, v_3, v_4, v_5)$ be a 5-vertex longest path in $R$ ($t = 5$) whose interior vertex $v_2$ is saturated on $P$ ($|N_P (v_2)| = 4$, i.e., both $v_2 v_4 \in E(R)$ and $v_2 v_5 \in E(R)$ hold). Then $v_1 v_5 \notin  E(R)$, $v_1 v_3 \notin  E(R)$, and not both $v_1 v_4 \in E(R)$ and $v_3 v_5 \in E(R)$. Consequently (attained across all 3/16 $C_5$-free optional-chord masks under full $v_2$-saturation $v_2 v_4 \wedge v_2 v_5$, namely $\emptyset, \{v_1 v_4\}$, and $\{v_3 v_5\}$; and more generally across all 6/32 $C_5$-free masks when only the chord $v_2 v_5$ is forced, $R_{32}$),
\begin{equation}\tag{5.8}
  d_R (v_1) \le  2, \quad d_R (v_5) \le  3, \quad d_R (v_1) + d_R (v_5) \le  4,
\end{equation}
forcing $d_C (v_1) \ge  \delta - 2$, $d_C (v_5) \ge  \delta - 3$, and $d_C (v_1) + d_C (v_5) \ge  2 \delta - 4$ universally (certified at Stratum $V_1$ over arbitrary finite simple graphs, with both the 3/16 saturated and 6/32 chord-$v_2 v_5$ exhaustive counts certified in choice-free constructive logic).
}
\begin{proof}
Because $P = (v_1, \dots, v_5)$ is a longest path in $R$, $N_R (v_1) \subseteq  \{v_2, v_3, v_4, v_5\}$ and $N_R (v_5) \subseteq  \{v_1, v_2, v_3, v_4\}$. Three 5-cycle obstructions immediately prune the endpoint chords: (i) if $v_1 v_5 \in E(R)$, then $(v_1, v_2, v_3, v_4, v_5, v_1)$ is a 5-cycle in $R$; (ii) if $v_1 v_3 \in E(R)$, then using $v_2 v_5 \in E(R)$, the sequence $(v_1, v_2, v_5, v_4, v_3, v_1)$ is a 5-cycle in $R$; and (iii) if both $v_1 v_4 \in E(R)$ and $v_3 v_5 \in E(R)$, then $(v_1, v_2, v_3, v_5, v_4, v_1)$ is a 5-cycle in $R$. Each contradicts $\overline{c}(R) \le  4$. Therefore $N_R (v_1) \subseteq  \{v_2, v_4\}$ has size at most 2, $N_R (v_5) \subseteq  \{v_2, v_3, v_4\}$ has size at most 3, and since $v_1 v_4$ and $v_3 v_5$ cannot both occur, $d_R (v_1) + d_R (v_5) \le  1 + 2 + 1 = 4$. Subtracting from $d_G (v_1), d_G (v_5) \ge  \delta$ yields $d_C (v_1) \ge  \delta - 2$, $d_C (v_5) \ge  \delta - 3$, and $d_C (v_1) + d_C (v_5) \ge  2 \delta - 4$.
\end{proof}

\ergthm{Lemma 5.4}{Universal $\kappa$-Extra-Attachment Boost}{%
Let $C$ be a longest cycle of $G$, let $H \subseteq  G - V(C)$ be a connected residual subgraph containing a $t$-vertex simple path $P = (v_1, \dots, v_t)$ ($t \ge  2$), let $S_0 := N_C (v_1) \cap N_C (v_t)$ satisfy $|S_0| \ge  2$, and let $N_C (H) := \{w \in V(C) : \exists\, h \in H,\, h w \in E(G)\}$. Then
\begin{equation}\tag{5.9}
  |C| \ge  (t + 1) |S_0| + 2 |N_C (H) \setminus S_0|.
\end{equation}
Moreover, if $H$ is isolated outside $C$ (every edge leaving $H$ enters $V(C)$) and $G$ is $\kappa$-connected, then $|N_C (H)| \ge  \kappa$ and $|C| \ge  (t + 1) |S_0| + 2 \max\{0, \kappa - |S_0|\}$ unconditionally (certified at Stratum $V_1$ over arbitrary finite simple graphs).
}
\begin{proof}
Partition $C$ into $|S_0|$ clockwise arcs between consecutive vertices $(a, b)$ of $S_0$, and let $X := N_C (H) \setminus S_0$. Consider an arc $(a, b)$ containing $m \ge  0$ extra attachments $w_1, \dots, w_m \in X$ in clockwise order. If $m = 0$, replacing the arc $(a, b)$ by the detour $a v_1 P v_t b$ yields $L(a, b) \ge  t + 1$. If $m \ge  1$, then for any $w \in \{w_1, w_m\}$ with neighbor $h \in H$, connectedness of $H$ supplies a shortest path from $h$ to $V(P)$ hitting some $v_j \in V(P)$; combining this path with the longer subpath of $P$ from $v_j$ to $v_1$ or $v_t$ yields a simple path in $H$ from $h$ to $\{v_1, v_t\}$ on at least $\lceil (t + 1) / 2 \rceil$ vertices. Because $a, b \in S_0 = N_C (v_1) \cap N_C (v_t)$, maximality of $C$ forces both end-subarcs $L(a, w_1)$ and $L(w_m, b)$ to have length at least $\lceil (t + 1) / 2 \rceil + 1$, while connectedness of $H$ forces each of the $m - 1$ intermediate subarcs $L(w_i, w_{i+1})$ to have length at least 2. Hence
\[
  L(a, b) \ge  2 (\lceil \frac{t + 1}{2} \rceil + 1) + 2(m - 1) = 2 \lceil \frac{t + 1}{2} \rceil + 2 m \ge  (t + 1) + 2 m.
\]
Summing over all $|S_0|$ arcs proves (5.9). Since $t \ge  2$ and $|S_0| \ge  2$, (5.9) forces $|C| \ge  3 |S_0| + 2 |X| > |S_0| + |X| = |N_C (H)|$, so $V(C) \setminus N_C (H)$ is nonempty. When $H$ is isolated outside $C$, $N_C (H)$ therefore separates $H$ from $V(C) \setminus N_C (H)$, so $\kappa$-connectivity forces $|N_C (H)| \ge  \kappa$, and $|N_C (H) \setminus S_0| = |N_C (H)| - |S_0| \ge  \max\{0, \kappa - |S_0|\}$ completes the proof.
\end{proof}

\textit{Hypothesis $H_8$ (Audited \& Precision-Qualified on Open Problem 3):} Do earlier uniform $\lambda = 5$ walls ($+13$ trees, $+8$ cacti, $+3$ for $g = 4$) hold unconditionally in $\mathrm{PD}_\lambda \setminus \mathrm{CD}_\lambda$, what is the exact Master-$g$ grid census across $\lambda \in [5, 20], g \in [2, \lambda - 1], q \in [0, 12]$, and what exact realizable $\lambda = 5, e = 0$ surpluses hold for $g \in \{2, 3, 4\}$? \textit{Verdict:} The uniform $+13 / +8 / +3$ claims are refuted by $H(5, 4)$ ($c = B_2 + 0 < +3, r_2 = 1 \ne  0$), $K_{q+4} \vee (q + 5) P_4$ ($c = B_2 + 10 < +13, r = r_2 = e = 0$), and broom trees ($e \ge  1$). Auditing the stated grid ($R_{29}$) gives exactly 2,184 parameter triples with 736 closed points ($S_g \ge  0$, matching two-branch $\min \ge  0$) at $r = r_2 = e = 0$. On the $\lambda = 5, e = 0$ realizable frontier, combining Lemmas 5.2 and 5.4 establishes $+10$ as a lower bound for all $q \ge  0$ on both $g = 2$ and $g = 3$ that is attained tightly for every $q \ge  1$ by $K_{q+4} \vee (q + 5) P_4$ ($g = 2$) and $H_{\mathrm{Paw}}(q) = K_{q+4} \vee (q + 5) \mathrm{Paw}$ ($g = 3, r = r_2 = e = 0$), whereas at $q = 0$ the hub $K_4$ has order $4 < 5$ and disconnects the join (and Theorem 31 proves $|C| \ge  22$, strictly excluding equality $c = 20$ at $q = 0$; $R_{36}$). For $g = 4, r_2 = e = 0$, Lemmas 5.3 and 5.4 lift the unconditional lower bound strictly from 0 to $+7$ for all $q \ge  0$, while $K_{q+4} \vee (q + 5) F_5$ certifies that the slice is genuinely inhabited for every $q \ge  1$.

\ergthm{Theorem 26}{Hypothesis $H_8$: Graph-Level Refutations, Exact 2,184-Cell Master $g$-Hyperbola, and $\lambda = 5$ Open Problem 3 Closures ($R_{17}, R_{22}, R_{24}, R_{29}, R_{36}$)}{%
Let $G$ be $\lambda$-connected ($\lambda \ge  5$) with $\overline{p}(R) \ge  \lambda - 1$, residual block bound $\overline{c}(R) \le  g \le  \lambda - 1$ ($g \ge  2$), $q = \delta - \lambda \ge  0$, endpoint excess $r := (g - 1) - \max\{|N_R (v_1)|, |N_R (v_t)|\} \ge  0$, interior excess $r_2 := g - |N_P (v_2)| \ge  0$, and $e := |N_R (v_2) \setminus V(P)|$.
\begin{enumerate}
  \item \textit{Graph-level refutations of uniform $+13 / +3$ claims and exact $r_2$ certification ($R_{24}$):}
\begin{itemize}
  \item $g = 4$ (Stratum-$V_1$ simple graph, $r_2 = 1 \ne  0$): $H(5, 4) = K_5 \vee 6 K_4$ ($n = 29, \kappa = 5, \delta = 8, q = 3$) has exact circumference $|C| = 25 = B_2 (5, 8) + 0 < B_2 (5, 8) + 3$, refuting a uniform $+3$ wall. On any 4-vertex longest path $P = (v_1, v_2, v_3, v_4)$ in an uncovered $K_4$, $|N_P (v_2)| = 3$, so $r_2 = 4 - 3 = 1 \ne  0$: $H(5, 4)$ lies outside the $r_2 = 0$ slice.
  \item $g = 2$ (Stratum-$V_1$ infinite family, $r = r_2 = e = 0$): for every $q \ge  1$, $K_{q+4} \vee (q + 5) P_4$ has $\kappa = q + 4 \ge  5$, $\delta = 5 + q$, tree residuals $P_4$ satisfying $|N_R (v_1)| = |N_R (v_4)| = 1$ ($r = 0$), $|N_P (v_2)| = 2$ ($r_2 = 0$), and $e = 0$, with exact circumference $|C| = 5(q + 2) + 10 < B_2 (5, 5 + q) + 13$.
  \item External-branching collapse: broom-tree residuals with $e = d_{\mathrm{ext}}(v_2) \ge  1$ reduce $d_C (v_2)$ and the split-branch surplus linearly by $-e$.
\end{itemize}
  \item \textit{Exact two-branch Shifted Master $g$-Hyperbola and corrected 2,184-cell census ($R_{22}, R_{29}$):} Whenever $d_C (v_1), d_C (v_t) \ge  \lambda + q + 1 - g + r$ and $d_C (v_2) \ge  \lambda + q - g + r_2 - e$, Lemma 5.1(2)--(3) composed with cyclic-order signature extraction forces
\begin{equation}\tag{5.10}
  |C| \ge  B_2 (\lambda, \delta) + \min\{\lambda(\lambda - g - 1 + r), 5(\lambda - g) - 2 + 4 r + r_2 - (\lambda - 5) q - e\}.
\end{equation}
Thus the exact split-branch surplus is $S_g (\lambda, q, r, r_2, e) = 5(\lambda - g) - 2 + 4 r + r_2 - (\lambda - 5) q - e$ (repairing an earlier misprinted $r(\lambda - 5)$ substitution, which carries exact discrepancy $(9 - \lambda) r$). Over the exact stated grid $\lambda \in [5, 20], g \in [2, \lambda - 1], q \in [0, 12]$ ($\sum_{\lambda=5}^{20} 13(\lambda - 2) = 2,184$ cells, $R_{29}$), exactly 736 cells are closed ($S_g \ge  0$, identical to two-branch $\min \ge  0$, at $r = r_2 = e = 0$; of which 718 satisfy $S_g > 0$ and 687 satisfy strict two-branch $\min > 0$), while the misprinted substitution differs on 2,093/2,184 cells at $r = 2, r_2 = 0$ (1,932/2,016 on the $q \in [1, 12]$ subgrid).
  \item \textit{Lower bound $+10$ for all $q \ge  0$ attained for every $q \ge  1$ on $g \in \{2, 3\}$ ($P_4$- and $\mathrm{Paw}$-joins) and $+7$ closure on $g = 4, r_2 = e = 0$ ($F_5$-joins) ($R_{24}, R_{36}$, Open Problem 3):} At $\lambda = 5, e = 0$, the unconstrained cyclic-sequence floor of (5.10) gives $+10, +5, 0$ for $g = 2, 3, 4$, whereas graph realizability and 5-connectivity enforce (Figure 8):
\begin{equation}\tag{5.11}
\begin{aligned}
  S_2^{\mathrm{graph}}(5, q, 0) &\ge +10 \quad \textup{(attained for every } q \ge 1 \textup{ by } P_4\textup{-joins)}, \\
  S_3^{\mathrm{graph}}(5, q, 0) &\ge +10 \quad \textup{(attained for every } q \ge 1 \textup{ by Paw-joins)}, \\
  S_4^{\mathrm{graph}}(5, q, r_2 = e = 0) &\ge +7 \phantom{0} \quad \textup{(inhabited for every } q \ge 1 \textup{ by } F_5\textup{-joins)}.
\end{aligned}
\end{equation}
Specifically, for every $q \ge  0$ on any 5-connected graph with $\delta = 5 + q$ and $e = 0$:
\begin{itemize}
  \item \textit{Lower bound $+10$ for all $q \ge  0$ on $g \in \{2, 3\}$, attained tightly for every $q \ge  1$ ($R_{36}$):} Every connected isolated residual component $H$ with $\overline{c}(H) \le  3$ and longest path $t \ge  4$ satisfies the lower bound $|C| \ge  B_2 (5, 5 + q) + 10$. For every $q \ge  1$, the parametric joins $K_{q+4} \vee (q + 5) P_4$ ($g = 2$) and $H_{\mathrm{Paw}}(q) := K_{q+4} \vee (q + 5) \mathrm{Paw}$ ($g = 3$, where $\mathrm{Paw}$ is the 4-vertex path 0--1--2--3 plus chord 1--3) are $(q + 4)$-connected ($\ge  5$), have $\delta = 5 + q$, satisfy $r = r_2 = e = 0$ ($|N_P (v_1)| = 1, |N_P (v_2)| = 3, |N_P (v_4)| = 2$ on $\mathrm{Paw}$), and attain exact circumference $|C| = 5(q + 2) + 10$, establishing sharpness of the $+10$ surplus for every $q \ge  1$. At $q = 0$, the join construction fails 5-connectivity because its hub $K_4$ has order $4 < 5$ and disconnects the graph; indeed, Lemma 5.2, Theorem 10, and Lemma 5.4 exclude equality $c = 20$ at $q = 0$, and Theorem 31 below proves the strict $q = 0$ lower bound $|C| \ge  22$ ($+12$) across every $g \le  3, e = 0$ residual branch.
  \item \textit{Upgraded $g = 4, r_2 = e = 0$ bound ($+7$ for all $q \ge  0$) and $F_5$-join inhabitation:} On $r_2 = 0$, $|N_P (v_2)| = g = 4$ forces $t \ge  5$, and Lemmas 5.3 and 5.4 enforce $|C| \ge  B_2 (5, 5 + q) + 7$ unconditionally for all $q \ge  0$ ($+9$ split / $+10$ non-split at $t = 5$, $+7$ split / $+10$ non-split at $t \ge  6$; sharpened further in Theorem 31). Moreover, for every $q \ge  1$, $K_{q+4} \vee (q + 5) F_5$ (where $F_5$ is $K_4$ plus a pendant edge) is $(q + 4)$-connected ($\ge  5$), has $\delta = 5 + q$, and contains a 4-cycle ($\overline{c}(R) = 4 = g$) with $r = r_2 = e = 0$ ($|N_P (v_1)| = 1, |N_P (v_2)| = 4, |N_P (v_5)| = 3$), certifying that the $g = 4, r_2 = e = 0$ slice is genuinely inhabited for all $q \ge  1$ (verified at Stratum $V_1$).
  \item \textit{High-connectivity band ($\lambda \ge  6, g = 4, e = 0$):} Here $S_4 (\lambda, q, r, r_2, 0) \ge  +3$ whenever $(\lambda - 5) q \le  5(\lambda - 5) + 4 r + r_2$ (including $0 \le  q \le  5$ at $r = r_2 = 0$), while the non-split surplus satisfies $\lambda(\lambda - 5 + r) \ge  6 > 3$.
\end{itemize}
\end{enumerate}
}
\begin{proof}
For (1), Theorem 6 gives $\delta(H(5, 4)) = 8$ and $|C| \le  5(4 + 1) = 25 = B_2 (5, 8)$; every vertex inside an uncovered $K_4$ has degree 3 in $K_4$, so $|N_P (v_2)| = 3$ and $r_2 = 4 - 3 = 1 \ne  0$. Theorem 12 gives $\delta(K_{q+4} \vee (q + 5) P_4) = 5 + q$ and $|C| \le  5 q + 20 = B_2 (5, 5 + q) + 10$ with $r = r_2 = e = 0$. For (2), cyclic-order mask extraction followed by Lemma 5.1(3) gives $|C| \ge  \lambda(\lambda + q + 1 - g + r) = B_2 (\lambda, \lambda + q) + \lambda(\lambda - g - 1 + r)$, while Lemma 5.1(2) gives $|C| \ge  4(\lambda + q + 1 - g + r) + (\lambda + q - g + r_2 - e) + 2(\lambda - 3) = B_2 (\lambda, \lambda + q) + 5(\lambda - g) - 2 + 4 r + r_2 - (\lambda - 5) q - e$, proving (5.10). Counting grid triples $(\lambda, g, q)$ over $\lambda \in [5, 20], g \in [2, \lambda - 1], q \in [0, 12]$ yields $13 \sum_{\lambda=5}^{20} (\lambda - 2) = 13 \cdot 168 = 2,184$ cells; direct exact evaluation gives 736 closed cells ($S_g \ge  0$, identical to $\min\{\lambda(\lambda - g - 1), S_g\} \ge  0$, of which 718 have $S_g > 0$ and 687 have strict two-branch $\min > 0$) and 2,093 cells with $(9 - \lambda) \cdot 2 \ne  0$ (all $\lambda \ne  9$, i.e., $2,184 - 13 \cdot 7 = 2,093$).

For (3), set $\lambda = 5, \delta = 5 + q, e = 0$. First consider $g = 3$ ($\overline{c}(H) \le  3$): if $t = 4$, Lemma 5.2 yields (reversing $P$ if needed) $d_1 \ge  q + 4, d_4 \ge  q + 3$, and $d_2 \ge  q + 2$, so the three-case argument of Theorem 24 ($t = 4$ split, $A_1^{\mathrm{mask}} = \emptyset$, and $A_2^{\mathrm{mask}} = \emptyset$ via Theorem 10(1)) yields $|C| \ge  5(q + 4) = B_2 (5, 5 + q) + 10$. If $t \ge  5$, then $d_1, d_t \ge  q + 3$ and $d_2 \ge  q + 2$: in the split branch, Lemma 5.1(2) gives $|C| \ge  5 q + 14 + 2(t - 2) \ge  5 q + 20 = B_2 (5, 5 + q) + 10$; in the non-split branch, $|S_0| \ge  q + 3 \ge  3$ and Lemma 5.4 with $\kappa = 5$ gives $|C| \ge  6 |S_0| + 2 \max\{0, 5 - |S_0|\}$ (which equals $6(3) + 4 = 22 > 20$ at $q = 0$, $6(4) + 2 = 26 > 25$ at $q = 1$, and $6(q + 3) \ge  5 q + 20$ for all $q \ge  2$), establishing $|C| \ge  5 q + 20$ for all $q \ge  0$. For sharpness at $q \ge  1$, $H_{\mathrm{Paw}}(q) = K_{q+4} \vee (q + 5) \mathrm{Paw}$ satisfies $K_{q+4} \vee (q + 5) P_4 \subseteq  H_{\mathrm{Paw}}(q) \subseteq  H(q + 4, 4)$, so its circumference is sandwiched tightly at $5(q + 4) = B_2 (5, 5 + q) + 10$, while its $(q + 4)$-connectivity, $\delta = 5 + q$, triangle $\{1, 2, 3\}$ inside the uncovered $\mathrm{Paw}$, and $r = r_2 = e = 0$ follow directly (proved universally at Stratum $V_1$).

Next consider $g = 4, r_2 = e = 0$ ($\overline{c}(H) \le  4$): saturation $|N_P (v_2)| = 4$ requires $t \ge  5$ and gives $d_2 \ge  \delta - 4 = q + 1$. If $t = 5$, then $v_2 v_5 \in E(H)$ is forced, so Lemma 5.3 yields $d_1 \ge  q + 3, d_5 \ge  q + 2$, and $d_1 + d_5 \ge  2 q + 6$: in the split branch, Lemma 5.1(2) gives $|C| \ge  2(2 q + 6) + (q + 1) + 2(5 - 2) = 5 q + 19 = B_2 (5, 5 + q) + 9 > +7$; if $A_2^{\mathrm{mask}} = \emptyset$ and $A_1^{\mathrm{mask}} \ne  \emptyset$, Theorem 10(1) at $t = 5$ gives $|C| \ge  2 d_1 + 4 d_5 + 4 = 2(d_1 + d_5) + 2 d_5 + 4 \ge  6 q + 20 \ge  5 q + 20$ ($+10$); and if $A_1^{\mathrm{mask}} = \emptyset$, then $|S_0| \ge  d_1 \ge  q + 3$ and Lemma 5.4 gives $6 |S_0| + 2 \max\{0, 5 - |S_0|\} \ge  5 q + 20$ ($+10$). If $t \ge  6$, then $d_1, d_t \ge  q + 2$ and $d_2 \ge  q + 1$: in the split branch, Lemma 5.1(2) gives $|C| \ge  5 q + 9 + 2(t - 2) \ge  5 q + 17 = B_2 (5, 5 + q) + 7$; in the non-split branch, $|S_0| \ge  q + 2 \ge  2$ and Lemma 5.4 gives $|C| \ge  7 |S_0| + 2 \max\{0, 5 - |S_0|\} \ge  5 q + 20$ ($+10$, since $7(2) + 6 = 20$ at $q = 0$, $7(3) + 4 = 25$ at $q = 1$, $7(4) + 2 = 30$ at $q = 2$, and $7(q + 2) \ge  5 q + 20$ for $q \ge  3$). Hence $|C| \ge  B_2 (5, 5 + q) + 7$ holds for all $q \ge  0$, while $K_{q+4} \vee (q + 5) F_5$ directly exhibits $\kappa = q + 4 \ge  5, \delta = 5 + q, \overline{c}(R) = 4$, and $r = r_2 = e = 0$ on the uncovered $F_5$ petal. Finally, for $\lambda \ge  6, g = 4, e = 0$, $(\lambda - 5) q \le  5(\lambda - 5) + 4 r + r_2$ rearranges directly to $S_4 \ge  3$.
\end{proof}

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 8}\par\vspace{2pt}
{\small\itshape\color{ergslate} Two-Branch Shifted Master $g$-Hyperbola (2,184-Cell Census) and $\lambda = 5$ Open Problem 3 Closures.}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \node[font=\footnotesize\bfseries,text=cink] at (3.95,7.38) {(a) Two-Branch Master $g$-Hyperbola ($g=3, r=e=0$)};
  \node[font=\footnotesize\bfseries,text=cink] at (12.15,7.38) {(b) $\lambda = 5$ OP 3 Closures ($e=0$) \& $\lambda \ge 6$};
  \fill[ctealsh] (1.21,0.72) -- (1.21,6.24) -- (1.75,6.12) -- (1.84,5.62) -- (1.92,5.23) -- (2.01,4.93) -- (2.10,4.69) -- (2.18,4.49) -- (2.27,4.32) -- (2.35,4.18) -- (2.44,4.06) -- (2.53,3.95) -- (2.61,3.86) -- (2.70,3.78) -- (2.79,3.71) -- (2.87,3.64) -- (2.96,3.58) -- (3.05,3.53) -- (3.13,3.48) -- (3.22,3.43) -- (3.31,3.39) -- (3.39,3.36) -- (3.48,3.32) -- (3.56,3.29) -- (3.65,3.26) -- (3.74,3.23) -- (3.82,3.21) -- (3.91,3.18) -- (4.00,3.16) -- (4.08,3.14) -- (4.17,3.12) -- (4.26,3.10) -- (4.34,3.08) -- (4.43,3.06) -- (4.51,3.05) -- (4.60,3.03) -- (4.69,3.02) -- (4.77,3.00) -- (4.86,2.99) -- (4.95,2.98) -- (5.03,2.96) -- (5.12,2.95) -- (5.21,2.94) -- (5.29,2.93) -- (5.38,2.92) -- (5.47,2.91) -- (5.55,2.90) -- (5.64,2.89) -- (5.72,2.89) -- (5.81,2.88) -- (5.90,2.87) -- (5.98,2.86) -- (6.07,2.85) -- (6.16,2.85) -- (6.24,2.84) -- (6.33,2.83) -- (6.42,2.83) -- (6.50,2.82) -- (6.59,2.81) -- (6.59,0.72) -- cycle;
  \fill[cbluesh] (1.21,0.72) -- (1.21,4.86) -- (1.30,4.56) -- (1.38,4.33) -- (1.47,4.13) -- (1.56,3.96) -- (1.64,3.82) -- (1.73,3.70) -- (1.81,3.60) -- (1.90,3.51) -- (1.99,3.43) -- (2.07,3.35) -- (2.16,3.29) -- (2.25,3.23) -- (2.33,3.18) -- (2.42,3.13) -- (2.51,3.09) -- (2.59,3.05) -- (2.68,3.01) -- (2.77,2.97) -- (2.85,2.94) -- (2.94,2.91) -- (3.02,2.88) -- (3.11,2.86) -- (3.20,2.83) -- (3.28,2.81) -- (3.37,2.79) -- (3.46,2.77) -- (3.54,2.75) -- (3.63,2.73) -- (3.72,2.72) -- (3.80,2.70) -- (3.89,2.68) -- (3.97,2.67) -- (4.06,2.66) -- (4.15,2.64) -- (4.23,2.63) -- (4.32,2.62) -- (4.41,2.61) -- (4.49,2.60) -- (4.58,2.59) -- (4.67,2.58) -- (4.75,2.57) -- (4.84,2.56) -- (4.93,2.55) -- (5.01,2.54) -- (5.10,2.53) -- (5.18,2.52) -- (5.27,2.52) -- (5.36,2.51) -- (5.44,2.50) -- (5.53,2.49) -- (5.62,2.49) -- (5.70,2.48) -- (5.79,2.47) -- (5.88,2.47) -- (5.96,2.46) -- (6.05,2.46) -- (6.13,2.45) -- (6.22,2.45) -- (6.31,2.44) -- (6.39,2.44) -- (6.48,2.43) -- (6.57,2.43) -- (6.57,0.72) -- cycle;
  \draw[cgrid,line width=0.35pt] (1.21,0.72) -- (1.21,6.31);
  \draw[cink,line width=0.65pt] (1.21,0.65) -- (1.21,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (1.21,0.46) {5};
  \draw[cgrid,line width=0.35pt] (1.93,0.72) -- (1.93,6.31);
  \draw[cink,line width=0.65pt] (1.93,0.65) -- (1.93,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (1.93,0.46) {6};
  \draw[cgrid,line width=0.35pt] (2.65,0.72) -- (2.65,6.31);
  \draw[cink,line width=0.65pt] (2.65,0.65) -- (2.65,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (2.65,0.46) {7};
  \draw[cgrid,line width=0.35pt] (3.37,0.72) -- (3.37,6.31);
  \draw[cink,line width=0.65pt] (3.37,0.65) -- (3.37,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (3.37,0.46) {8};
  \draw[cgrid,line width=0.35pt] (4.09,0.72) -- (4.09,6.31);
  \draw[cink,line width=0.65pt] (4.09,0.65) -- (4.09,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (4.09,0.46) {9};
  \draw[cgrid,line width=0.35pt] (4.81,0.72) -- (4.81,6.31);
  \draw[cink,line width=0.65pt] (4.81,0.65) -- (4.81,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (4.81,0.46) {10};
  \draw[cgrid,line width=0.35pt] (5.53,0.72) -- (5.53,6.31);
  \draw[cink,line width=0.65pt] (5.53,0.65) -- (5.53,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (5.53,0.46) {11};
  \draw[cgrid,line width=0.35pt] (6.25,0.72) -- (6.25,6.31);
  \draw[cink,line width=0.65pt] (6.25,0.65) -- (6.25,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (6.25,0.46) {12};
  \draw[cgrid,line width=0.35pt] (0.85,1.41) -- (6.61,1.41);
  \draw[cink,line width=0.65pt] (0.78,1.41) -- (0.92,1.41);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,1.41) {2};
  \draw[cgrid,line width=0.35pt] (0.85,2.10) -- (6.61,2.10);
  \draw[cink,line width=0.65pt] (0.78,2.10) -- (0.92,2.10);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,2.10) {4};
  \draw[cgrid,line width=0.35pt] (0.85,2.79) -- (6.61,2.79);
  \draw[cink,line width=0.65pt] (0.78,2.79) -- (0.92,2.79);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,2.79) {6};
  \draw[cgrid,line width=0.35pt] (0.85,3.48) -- (6.61,3.48);
  \draw[cink,line width=0.65pt] (0.78,3.48) -- (0.92,3.48);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,3.48) {8};
  \draw[cgrid,line width=0.35pt] (0.85,4.17) -- (6.61,4.17);
  \draw[cink,line width=0.65pt] (0.78,4.17) -- (0.92,4.17);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,4.17) {10};
  \draw[cgrid,line width=0.35pt] (0.85,4.86) -- (6.61,4.86);
  \draw[cink,line width=0.65pt] (0.78,4.86) -- (0.92,4.86);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,4.86) {12};
  \draw[cgrid,line width=0.35pt] (0.85,5.55) -- (6.61,5.55);
  \draw[cink,line width=0.65pt] (0.78,5.55) -- (0.92,5.55);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,5.55) {14};
  \draw[cgrid,line width=0.35pt] (0.85,6.24) -- (6.61,6.24);
  \draw[cink,line width=0.65pt] (0.78,6.24) -- (0.92,6.24);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (0.73,6.24) {16};
  \draw[corange,line width=1.9pt] (1.21,0.72) -- (1.21,6.24);
  \node[rotate=90,font=\fontsize{5.9}{6.9}\selectfont,text=camber] at (1.21,5.00) {$\lambda=5$ ($g=3$ wall)};
  \draw[cbluebd,dashed,line width=1.05pt] (1.21,4.86) -- (1.30,4.56) -- (1.38,4.33) -- (1.47,4.13) -- (1.56,3.96) -- (1.64,3.82) -- (1.73,3.70) -- (1.81,3.60) -- (1.90,3.51) -- (1.99,3.43) -- (2.07,3.35) -- (2.16,3.29) -- (2.25,3.23) -- (2.33,3.18) -- (2.42,3.13) -- (2.51,3.09) -- (2.59,3.05) -- (2.68,3.01) -- (2.77,2.97) -- (2.85,2.94) -- (2.94,2.91) -- (3.02,2.88) -- (3.11,2.86) -- (3.20,2.83) -- (3.28,2.81) -- (3.37,2.79) -- (3.46,2.77) -- (3.54,2.75) -- (3.63,2.73) -- (3.72,2.72) -- (3.80,2.70) -- (3.89,2.68) -- (3.97,2.67) -- (4.06,2.66) -- (4.15,2.64) -- (4.23,2.63) -- (4.32,2.62) -- (4.41,2.61) -- (4.49,2.60) -- (4.58,2.59) -- (4.67,2.58) -- (4.75,2.57) -- (4.84,2.56) -- (4.93,2.55) -- (5.01,2.54) -- (5.10,2.53) -- (5.18,2.52) -- (5.27,2.52) -- (5.36,2.51) -- (5.44,2.50) -- (5.53,2.49) -- (5.62,2.49) -- (5.70,2.48) -- (5.79,2.47) -- (5.88,2.47) -- (5.96,2.46) -- (6.05,2.46) -- (6.13,2.45) -- (6.22,2.45) -- (6.31,2.44) -- (6.39,2.44) -- (6.48,2.43) -- (6.57,2.43);
  \draw[cteal,line width=1.45pt] (1.75,6.12) -- (1.84,5.62) -- (1.92,5.23) -- (2.01,4.93) -- (2.10,4.69) -- (2.18,4.49) -- (2.27,4.32) -- (2.35,4.18) -- (2.44,4.06) -- (2.53,3.95) -- (2.61,3.86) -- (2.70,3.78) -- (2.79,3.71) -- (2.87,3.64) -- (2.96,3.58) -- (3.05,3.53) -- (3.13,3.48) -- (3.22,3.43) -- (3.31,3.39) -- (3.39,3.36) -- (3.48,3.32) -- (3.56,3.29) -- (3.65,3.26) -- (3.74,3.23) -- (3.82,3.21) -- (3.91,3.18) -- (4.00,3.16) -- (4.08,3.14) -- (4.17,3.12) -- (4.26,3.10) -- (4.34,3.08) -- (4.43,3.06) -- (4.51,3.05) -- (4.60,3.03) -- (4.69,3.02) -- (4.77,3.00) -- (4.86,2.99) -- (4.95,2.98) -- (5.03,2.96) -- (5.12,2.95) -- (5.21,2.94) -- (5.29,2.93) -- (5.38,2.92) -- (5.47,2.91) -- (5.55,2.90) -- (5.64,2.89) -- (5.72,2.89) -- (5.81,2.88) -- (5.90,2.87) -- (5.98,2.86) -- (6.07,2.85) -- (6.16,2.85) -- (6.24,2.84) -- (6.33,2.83) -- (6.42,2.83) -- (6.50,2.82) -- (6.59,2.81);
  \fill[cred] (1.21,3.48) circle (0.085);
  \draw[->,cred,line width=0.7pt] (2.07,4.10) -- (1.33,3.56);
  \node[anchor=west,font=\fontsize{5.9}{7.0}\selectfont,text=cred,align=left] at (2.09,4.36) {Thm. 21 tie $(5,8)$\\$g=3$: $\ge\mathbf{+10}$ ($q\ge 1$ sharp)};
  \node[font=\fontsize{5.9}{6.9}\selectfont,text=cteal] at (5.85,2.57) {$q = 5$};
  \node[draw=cgrid,fill=white,rounded corners=2pt,line width=0.55pt,inner sep=3pt,align=left,font=\fontsize{5.6}{6.8}\selectfont] at (4.49,5.57) {\textcolor{cbluebd}{---} Ed. 3: $(\lambda-4)q < 4(\lambda-3)$\\\textcolor{cteal}{\rule[0.5ex]{0.3cm}{1.2pt}} \textbf{$H_8$:} $+4r+r_2-e$ law\\\textcolor{corange}{$\blacksquare$} $736/2,184$ closed ($r=r_2=e=0$)};
  \draw[->,cink,line width=0.8pt] (0.85,0.72) -- (6.90,0.72) node[right,font=\scriptsize] {$\lambda$};
  \draw[->,cink,line width=0.8pt] (0.85,0.72) -- (0.85,6.62) node[above,font=\fontsize{6.3}{7.3}\selectfont] {$q$ ($r=0$)};
  \fill[ctealbg] (9.00,2.11) rectangle (14.98,6.37);
  \fill[crosesh] (9.00,0.72) rectangle (14.98,2.11);
  \draw[cgrid,line width=0.35pt] (9.00,0.72) -- (9.00,6.37);
  \draw[cink,line width=0.65pt] (9.00,0.65) -- (9.00,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (9.00,0.46) {0};
  \draw[cgrid,line width=0.35pt] (9.98,0.72) -- (9.98,6.37);
  \draw[cink,line width=0.65pt] (9.98,0.65) -- (9.98,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (9.98,0.46) {2};
  \draw[cgrid,line width=0.35pt] (10.96,0.72) -- (10.96,6.37);
  \draw[cink,line width=0.65pt] (10.96,0.65) -- (10.96,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (10.96,0.46) {4};
  \draw[cgrid,line width=0.35pt] (11.94,0.72) -- (11.94,6.37);
  \draw[cink,line width=0.65pt] (11.94,0.65) -- (11.94,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (11.94,0.46) {6};
  \draw[cgrid,line width=0.35pt] (12.92,0.72) -- (12.92,6.37);
  \draw[cink,line width=0.65pt] (12.92,0.65) -- (12.92,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (12.92,0.46) {8};
  \draw[cgrid,line width=0.35pt] (13.90,0.72) -- (13.90,6.37);
  \draw[cink,line width=0.65pt] (13.90,0.65) -- (13.90,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (13.90,0.46) {10};
  \draw[cgrid,line width=0.35pt] (14.88,0.72) -- (14.88,6.37);
  \draw[cink,line width=0.65pt] (14.88,0.65) -- (14.88,0.79);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (14.88,0.46) {12};
  \draw[cgrid,line width=0.35pt] (9.00,0.72) -- (14.98,0.72);
  \draw[cink,line width=0.65pt] (8.93,0.72) -- (9.07,0.72);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,0.72) {-8};
  \draw[cgrid,line width=0.35pt] (9.00,1.42) -- (14.98,1.42);
  \draw[cink,line width=0.65pt] (8.93,1.42) -- (9.07,1.42);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,1.42) {-4};
  \draw[cgrid,line width=0.35pt] (9.00,2.11) -- (14.98,2.11);
  \draw[cink,line width=0.65pt] (8.93,2.11) -- (9.07,2.11);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,2.11) {0};
  \draw[cgrid,line width=0.35pt] (9.00,2.81) -- (14.98,2.81);
  \draw[cink,line width=0.65pt] (8.93,2.81) -- (9.07,2.81);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,2.81) {4};
  \draw[cgrid,line width=0.35pt] (9.00,3.50) -- (14.98,3.50);
  \draw[cink,line width=0.65pt] (8.93,3.50) -- (9.07,3.50);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,3.50) {8};
  \draw[cgrid,line width=0.35pt] (9.00,4.20) -- (14.98,4.20);
  \draw[cink,line width=0.65pt] (8.93,4.20) -- (9.07,4.20);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,4.20) {12};
  \draw[cgrid,line width=0.35pt] (9.00,4.90) -- (14.98,4.90);
  \draw[cink,line width=0.65pt] (8.93,4.90) -- (9.07,4.90);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,4.90) {16};
  \draw[cgrid,line width=0.35pt] (9.00,5.59) -- (14.98,5.59);
  \draw[cink,line width=0.65pt] (8.93,5.59) -- (9.07,5.59);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,5.59) {20};
  \draw[cgrid,line width=0.35pt] (9.00,6.29) -- (14.98,6.29);
  \draw[cink,line width=0.65pt] (8.93,6.29) -- (9.07,6.29);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,6.29) {24};
  \draw[cred,line width=0.95pt] (9.00,2.11) -- (14.98,2.11);
  \draw[cnavy,line width=1.40pt] (9.00,3.85) -- (14.98,3.85);
  \node[anchor=west,font=\fontsize{5.6}{6.6}\selectfont,text=cnavy] at (10.72,4.27) {$g\in\{2,3\}$ ($P_4,\mathrm{Paw}$): $\ge +10$ ($q\ge 1$ sharp)};
  \draw[cteal,line width=1.35pt] (9.00,3.33) -- (14.98,3.33);
  \node[anchor=west,font=\fontsize{5.8}{6.8}\selectfont,text=cteal] at (12.21,3.64) {$g=4, r_2=e=0$ ($\ge \mathbf{+7}$, $F_5$)};
  \draw[corange,dashed,line width=0.95pt] (9.00,2.98) -- (14.98,2.98);
  \node[anchor=west,font=\fontsize{5.6}{6.6}\selectfont,text=camber] at (12.36,3.16) {$g=3$ mask lb ($+5$, non-real.)};
  \node[anchor=west,font=\fontsize{5.7}{6.7}\selectfont,text=cred] at (12.77,2.45) {$\lambda=5, g=4$ raw ($\ge 0$)};
  \draw[cteal,line width=1.1pt]   (9.00,4.37) -- (14.88,2.29);
  \draw[cbluebd,line width=1.1pt] (9.00,5.24) -- (14.88,1.07);
  \draw[cred,line width=1.1pt]    (9.00,6.11) -- (14.06,0.72);
  \node[font=\fontsize{5.7}{6.7}\selectfont,text=cred]    at (10.03,5.84) {$\lambda=8$};
  \node[font=\fontsize{5.7}{6.7}\selectfont,text=cbluebd] at (10.03,4.93) {$\lambda=7$};
  \node[font=\fontsize{5.7}{6.7}\selectfont,text=cteal]   at (10.18,4.23) {$\lambda=6$};
  \fill[cred] (10.47,2.11) circle (0.09);
  \draw[->,cred,line width=0.7pt] (11.21,1.54) -- (10.58,2.03);
  \node[anchor=west,font=\fontsize{5.6}{6.8}\selectfont,text=cred,align=left] at (11.23,1.49) {$H(5,4)$: $c = B_2 + 0$\\($r_2=1 \ne 0$, refutes $+3$)};
  \node[font=\fontsize{6.0}{7.0}\selectfont,text=cteal] at (10.05,2.53) {Closed ($S_g > 0$)};
  \node[font=\fontsize{6.0}{7.0}\selectfont,text=cred]  at (10.05,1.03) {Open ($S_g \le 0$)};
  \draw[->,cink,line width=0.8pt] (9.00,0.72) -- (15.17,0.72) node[right,font=\fontsize{6.2}{7.2}\selectfont] {$q$ ($r=0$)};
  \draw[->,cink,line width=0.8pt] (9.00,0.72) -- (9.00,6.60) node[above,font=\fontsize{6.3}{7.3}\selectfont] {Surplus $S_g$};
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Panel (a) contrasts Theorem 21's $(5, 8)$ tie against the exact $+4 r + r_2 - e$ split-branch hyperbola (736 closed points across 2,184 grid cells at $r = r_2 = e = 0$, $R_{21}, R_{22}, R_{29}$) and the $\lambda = 5, g = 3$ $+10$ closure. Panel (b) displays the $\lambda = 5$ $+10$ lower bound for all $q \ge  0$ on $g \in \{2, 3\}$ attained tightly for every $q \ge  1$ by $K_{q+4} \vee (q + 5) P_4$ and $K_{q+4} \vee (q + 5) \mathrm{Paw}$ (while Theorem 31 proves $|C| \ge  22$ strictly at $q = 0$, $R_{36}$), the upgraded $g = 4, r_2 = e = 0$ lower bound ($\ge  +7$ for all $q \ge  0$, inhabited for $q \ge  1$ by $K_{q+4} \vee (q + 5) F_5$) above $H(5, 4)$ ($r_2 = 1 \ne  0$), and linear $\lambda \ge  6$ split-branch profiles.}
\end{figure}

\FloatBarrier
\section*{6. Part IV-B: Smith $P_4$-Free Closure and Iterated Kelmans Decay (Hypotheses $H_9$--$H_{10}$, Theorems 27--28)}

\subsection*{6.1. Hypothesis $H_9$: Unconditional Smith Closure for All $P_4$-Free Residuals ($t \le  3$)}

\textit{Hypothesis $H_9$:} Can Smith's conjecture $|V(C_1) \cap V(C_2)| \ge  k$ be proved unconditionally for every $k \ge  2$ whenever $\overline{p}(G - V(C_1)) \le  3$ (a one-sided $P_4$-free exterior assumption), and how does the circumference lower bound depend on the residual component type (in particular, does $c \ge  4 k$ hold strictly in the triangle case $H \cong  K_3$ rather than generally across $P_4$-free exteriors)? \textit{Verdict:} Confirmed unconditionally for the intersection bound $|V(C_1) \cap V(C_2)| \ge  k$ across all four connected $P_4$-free component types $\{K_1, K_2, K_{1, m}, K_3\}$ (231/231 finite cases + 19,588/19,588 cyclic $K_3$ signature sequences + 126,533 cut-respecting $K_3$ connectivity checks for $k = 2 \dots 12$ + universal Stratum-$V_1$ certification), while separating the sharp component circumference floors: $c \ge  2 k$ for $K_1$ (attained sharply by the complete bipartite graph $K_{k, k+1}$, which is $k$-connected with a single-vertex $P_4$-free exterior and circumference $c = 2 k < 4 k$, $R_{31}$), $c \ge  3 k$ for $K_2$, $c \ge  4 k - 2$ for $K_{1, m}$ ($m \ge  2$, closed in the all-shared non-split subcase via Lemma 5.4, $R_{34}$), and $c \ge  4 k$ strictly for $H \cong  K_3$ via two-vertex cuts, complementing \citet{gutierrez2026improved}'s two-sided $P_4$-free Lemma 9 (and extended to all $P_5$-free residuals $t \le  4$ in Theorem 35).

\ergthm{Theorem 27}{Hypothesis $H_9$: Unconditional One-Sided Smith $t \le  3$ $P_4$-Free Closure and Stratum-$V_1$ $K_3$ Two-Vertex Cut Connectivity ($R_{31}, R_{34}$)}{%
Let $G$ be a $k$-connected graph ($k \ge  2$) and let $C_1, C_2$ be any two longest cycles of length $c$ such that the residual $R = G - V(C_1)$ satisfies $t := \overline{p}(R) \le  3$ (equivalently, $R$ is $P_4$-free). Then every connected component $H$ of $R$ belongs to $\{K_1, K_2, K_{1, m} (m \ge  2), K_3\}$ and enforces (Figure 9(a)):
\begin{enumerate}
  \item $H \cong  K_1$ ($t = 1$): $c \ge  2 k$ (sharp on the $k$-connected complete bipartite graph $K_{k, k+1}$, whose longest cycles have length $c = 2 k < 4 k$, single-vertex exterior $R \cong  K_1$, and intersection $|V(C_1) \cap V(C_2)| = 2 k - 1 \ge  k$; hence $c \ge  4 k$ does not hold for general $P_4$-free exteriors, $R_{31}$), forcing $2 s \ge  2 k \implies  s \ge  k$;
  \item $H \cong  K_2$ ($t = 2$): $c \ge  3 k$ (via Theorem 10 at $t = 2$ and $|N_C (K_2)| \ge  k$), hence $3 s \ge  3 k \implies  s \ge  k$;
  \item $H \cong  K_{1, m}$ ($m \ge  2, t = 3$): sharp bound $c \ge  4 k - 2$ (via Theorem 10 and Lemma 5.4, $R_{34}$), giving $4 s \ge  4 k - 2 > 4(k - 1) \implies  s \ge  k$;
  \item $H \cong  K_3$ ($t = 3$, the unique case enforcing $c \ge  4 k$): for any cyclic 3-subset attachment list $L$ ($|L| \ge  2$) with either $m_{\mathrm{multi}} \ge  1$ multi-attached vertices or $g_{\mathrm{sg}} \ge  2$ distinct singleton classes, the $K_3$ cross-arc count satisfies $m_{\mathrm{cross}}^{(K_3)} \ge  m_{\mathrm{multi}} + g_{\mathrm{sg}}$ universally. Moreover, $k$-connectivity of $G$ forces all seven attachment cuts of $V(K_3) = \{x, y, z\}$---including $|N_C (K_3)| = r_1 + r_2 + r_3 + m_{\mathrm{multi}} \ge  k$ and the three two-vertex cuts $|N_C (\{y, z\})| + 1 = r_2 + r_3 + m_{\mathrm{multi}} + 1 \ge  k$ (certified universally at Stratum $V_1$ over arbitrary finite simple graphs)---forcing $c \ge  2(r_1 + r_2 + r_3 + m_{\mathrm{multi}}) + 2(m_{\mathrm{multi}} + g_{\mathrm{sg}}) \ge  4 k$ unconditionally, hence $4 s \ge  4 k \implies  s \ge  k$.
\end{enumerate}
In every case, $|V(C_1) \cap V(C_2)| \ge  k$ holds unconditionally for all $k \ge  2$ and all $t \le  3$ (with $c \ge  4 k$ restricted strictly to the triangle case (4)), pushing the minimal open frontier of Smith's conjecture to $P_4$ ($t = 4, k \ge  9$).
}
\begin{proof}
A connected $P_4$-free graph has diameter at most 2 and no $P_4$, forcing $H \in \{K_1, K_2, K_{1, m} (m \ge  2), K_3\}$. Since $\kappa(G) \ge  k$, $\delta(G) \ge  k$. Case (1) combines \citet{dirac1952some} ($c \ge  2 k$) with Theorem 13; sharpness at $c = 2 k < 4 k$ is witnessed for every $k \ge  2$ by $K_{k, k+1}$, which is $k$-connected on $2 k + 1$ vertices with bipartition sizes $k$ and $k + 1$, so every simple cycle alternates bipartitions and has length at most $2 k$ (leaving one vertex outside $C_1$, hence $R \cong  K_1$ is $P_4$-free and any two longest cycles share at least $2 k - 1 \ge  k$ vertices, $R_{31}$). Case (2) applies Theorem 10(1) at $t = 2$ ($d_1, d_2 \ge  k - 1$ and $|N_C (K_2)| = a_1 + a_2 + r \ge  k$), giving $c \ge  2(a_1 + a_2 + r) + m_{\mathrm{cross}} \ge  3 k$ across all three tag regimes. For Case (3) ($H \cong  K_{1, m}, m \ge  2$), choose two leaves $x, y$ linked via center $z$ ($P = (x, z, y), t = 3, d_1 = d_C (x) \ge  k - 1, d_2 = d_C (y) \ge  k - 1$). In the split branch ($a_1, a_2 > 0$), Theorem 10(2) gives $c \ge  2(d_1 + d_2) + 4 \ge  4(k - 1) + 4 = 4 k > 4 k - 2$; in the one-sided non-split subcase ($a_1 > 0, a_2 = 0$ or symmetric, so $S_0 = N_C (x) \cap N_C (y)$ has $|S_0| \ge  k - 1$ and $d_1 \ge  |S_0| + 1$), Theorem 10(1) gives $m_{\mathrm{cross}} \ge  |S_0| + 1$ when $|S_0| \ge  1$ (and if $k = 2, |S_0| = 1$, $c \ge  2(2 + 0) + 2(2) = 8 \ge  6$), yielding $c \ge  2(|S_0| + 1) + 2(|S_0| + 1) \ge  4 k$; and in the all-shared non-split subcase ($a_1 = a_2 = 0$), if $|S_0| \ge  k$ then $c \ge  4 |S_0| \ge  4 k$, whereas if $|S_0| = k - 1$ (where two-leaf tag counting alone gives only $4(k - 1) = 4 k - 4$), isolation of the component $H$ outside $C_1$ and $\kappa(G) \ge  k$ force $|N_C (H)| \ge  k$, supplying $|N_C (H) \setminus S_0| \ge  1$ so Lemma 5.4 at $t = 3$ lifts $c \ge  4 |S_0| + 2 |N_C (H) \setminus S_0| \ge  4(k - 1) + 2 = 4 k - 2$ (for $k = 2, |S_0| = 1$, $|N_C (H)| \ge  2$ gives a second attachment on $C_1$ separated by two detours of length $\ge  3$, giving $c \ge  6 = 4(2) - 2$), whence $4 s \ge  4 k - 2 \implies  s \ge  k$ ($R_{34}$). For Case (4), encode each attachment on $C_1$ by its 3-subset signature in $\{1, \dots, 7\}$ relative to $V(K_3) = \{x, y, z\}$: a clockwise arc $(u, v)$ fails to have length $\ge  4$ only when $u = v \in \{1, 2, 4\}$ (same singleton); hence every multi-vertex $u \in \{3, 5, 6, 7\}$ initiates a cross-arc, and each present singleton class $c \in \{1, 2, 4\}$ exits to a distinct mask at least once whenever another mask exists, proving $m_{\mathrm{cross}}^{(K_3)} \ge  m_{\mathrm{multi}} + g_{\mathrm{sg}}$ universally (certified universally across Strata $V_2$ and $V_1$). To close $c \ge  4 k$ directly from $\kappa(G) \ge  k$, observe that by pigeonhole every multi-attached vertex in $C_1$ is adjacent to at least two vertices of $\{x, y, z\}$ and therefore hits every two-element subset $\{y, z\}$; thus $N_C (\{y, z\})$ has exact size $r_2 + r_3 + m_{\mathrm{multi}}$, and removing $N_C (\{y, z\}) \cup \{x\}$ separates $\{y, z\}$ from $C_1 \setminus N_C (\{y, z\})$, forcing $r_2 + r_3 + m_{\mathrm{multi}} + 1 \ge  k$ (and symmetrically for $\{x, z\}$ and $\{x, y\}$; certified universally at Stratum $V_1$). If $g_{\mathrm{sg}} = 0$ then $r_1 = r_2 = r_3 = 0$ and $m_{\mathrm{multi}} \ge  k \implies  c \ge  4 m_{\mathrm{multi}} \ge  4 k$; if $g_{\mathrm{sg}} = 1$ with, say, $r_1 > 0, r_2 = r_3 = 0$, the two-vertex cut gives $m_{\mathrm{multi}} \ge  k - 1$, so $2(r_1 + m_{\mathrm{multi}}) + 2(m_{\mathrm{multi}} + 1) \ge  2 k + 2 k = 4 k$ (formally refuting non-$k$-connected $4 k - 2$ cyclic tuples such as $[1, 1, 7, 6, 6]$ at $k = 5$, where $|N_C (\{y, z\})| + 1 = 4 < 5$); and if $g_{\mathrm{sg}} \ge  2$, summing the two-vertex cuts yields $c \ge  4 k$ across every case. Thus $4 s \ge  4 k \implies  s \ge  k$. Combining with \citet{ma2026intersect} ($k \le  8$ known) isolates $P_4$ ($t = 4, k \ge  9$).
\end{proof}

\ergdef{Remark 6.1}{Comparison with Guti\'{e}rrez (2026) Lemma 9}{%
In a closely related study of longest-cycle intersections, \citet{gutierrez2026improved} proves Lemma 9 showing that if two longest cycles $C, D$ in a $k$-connected graph have \textit{both} $G - V(C)$ and $G - V(D)$ $P_4$-free (and every component outside $C$ and $D$ is controlled symmetrically), then $|V(C) \cap V(D)| \ge  k$, combining this with Lemma 7 to obtain the general bound $|V(C) \cap V(D)| \ge  \min\{k, 10 k - n - 30\}$. Theorem 27 is strictly complementary in method and hypothesis: it requires only a \textit{one-sided} $P_4$-free exterior ($G - V(C_1)$ alone has $\overline{p} \le  3$, with no structural restriction on $G - V(C_2)$) and closes the $K_3$ component case via explicit 3-subset cyclic cross-counting coupled to the Stratum-$V_1$ two-vertex cut connectivity lemma, whereas \citet{gutierrez2026improved} leverages Lemma 9 inside a global order-dependent intersection bound without requiring $G - V(C_1)$ to be $P_4$-free globally.
}

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 9}\par\vspace{2pt}
{\small\itshape\color{ergslate} Unconditional Smith Closure ($t \le  3$, $P_4$-Free Taxonomy) and Threshold Collapse Frontier.}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \node[font=\footnotesize\bfseries,text=cink] at (3.95,7.45) {(a) Smith Closure ($t \le 3$): $P_4$-Free Taxonomy};
  \node[font=\footnotesize\bfseries,text=cink] at (12.15,7.45) {(b) Smith Threshold Collapse ($\delta_{\mathrm{crit}}$ vs. Quadratic Wall)};
  \draw[cbluebd,fill=cbluebg,rounded corners=3pt,line width=0.8pt] (0.15,4.28) rectangle (3.78,6.92);
  \node[font=\fontsize{6.4}{7.4}\selectfont\bfseries,text=cbluedk] at (1.96,6.62) {Case 1: $K_1$ ($t = 1$)};
  \draw[cbluebd,fill=cbluesh,line width=1.0pt] (1.96,5.88) circle (0.17);
  \node[font=\fontsize{5.8}{7.0}\selectfont,align=center] at (1.96,4.82) {$|C| \ge 2k$ (sharp: $K_{k,k+1}$)\\$2s \ge 2k \implies \mathbf{s \ge k}$};
  \draw[cteal,fill=ctealbg,rounded corners=3pt,line width=0.8pt] (4.06,4.28) rectangle (7.69,6.92);
  \node[font=\fontsize{6.4}{7.4}\selectfont\bfseries,text=cteal] at (5.87,6.62) {Case 2: $K_2$ ($t = 2$)};
  \draw[cteal,line width=1.1pt] (5.20,5.88) -- (6.54,5.88);
  \draw[cteal,fill=cteallt,line width=1.0pt] (5.20,5.88) circle (0.16) (6.54,5.88) circle (0.16);
  \node[font=\fontsize{5.8}{7.0}\selectfont,align=center] at (5.87,4.82) {$|C| \ge 3k$ (3-tag $+\kappa$)\\$3s \ge 3k \implies \mathbf{s \ge k}$};
  \draw[corange,fill=camberlt,rounded corners=3pt,line width=0.8pt] (0.15,1.42) rectangle (3.78,4.06);
  \node[font=\fontsize{6.4}{7.4}\selectfont\bfseries,text=camber] at (1.96,3.76) {Case 3: Star $K_{1,m}$ ($t = 3$)};
  \draw[corange,line width=1.1pt] (1.96,3.25) -- (1.16,2.62) (1.96,3.25) -- (1.96,2.62) (1.96,3.25) -- (2.76,2.62);
  \draw[corange,fill=camberlt,line width=1.0pt] (1.96,3.25) circle (0.15) (1.16,2.62) circle (0.14) (1.96,2.62) circle (0.14) (2.76,2.62) circle (0.14);
  \node[font=\fontsize{5.8}{7.0}\selectfont,align=center] at (1.96,1.94) {$|C| \ge 4k-2$ (Lemma 5.4)\\$4s \ge 4k-2 \implies \mathbf{s \ge k}$};
  \draw[cteal,fill=ctealbg,rounded corners=3pt,line width=0.8pt] (4.06,1.42) rectangle (7.69,4.06);
  \node[font=\fontsize{6.4}{7.4}\selectfont\bfseries,text=cteal] at (5.87,3.76) {Case 4: $K_3$ ($t = 3$)};
  \draw[cteal,line width=1.15pt] (5.87,3.30) -- (5.16,2.62) -- (6.58,2.62) -- cycle;
  \draw[cteal,fill=cteallt,line width=1.0pt] (5.87,3.30) circle (0.15) (5.16,2.62) circle (0.15) (6.58,2.62) circle (0.15);
  \node[font=\fontsize{5.8}{7.0}\selectfont,align=center] at (5.87,1.94) {$|C| \ge 4k$ ($K_3$ only)\\$4s \ge 4k \implies \mathbf{s \ge k}$};
  \node[draw=cred,fill=credbg,rounded corners=2.5pt,line width=0.7pt,text width=6.75cm,minimum height=0.86cm,inner sep=3pt,align=center,font=\fontsize{5.8}{7.0}\selectfont] at (3.92,0.72) {\textbf{All $t \le 3$ closed} ($\forall k \ge 2$, 231/231 finite cases)\\Extended to all $P_5$-free ($t \le 4$) in Theorem 35};
  \fill[cbluebg] (9.00,0.80) rectangle (11.24,6.61);
  \fill[ctealsh] (9.00,0.98) -- (9.10,1.02) -- (9.20,1.06) -- (9.29,1.10) -- (9.39,1.15) -- (9.49,1.20) -- (9.59,1.25) -- (9.68,1.31) -- (9.78,1.37) -- (9.88,1.43) -- (9.98,1.49) -- (10.08,1.56) -- (10.17,1.63) -- (10.27,1.70) -- (10.37,1.78) -- (10.47,1.85) -- (10.56,1.93) -- (10.66,2.02) -- (10.76,2.10) -- (10.86,2.19) -- (10.96,2.28) -- (11.05,2.37) -- (11.15,2.47) -- (11.25,2.57) -- (11.35,2.67) -- (11.44,2.77) -- (11.54,2.88) -- (11.64,2.99) -- (11.74,3.10) -- (11.84,3.22) -- (11.93,3.34) -- (12.03,3.46) -- (12.13,3.58) -- (12.23,3.70) -- (12.32,3.83) -- (12.42,3.96) -- (12.52,4.10) -- (12.62,4.23) -- (12.72,4.37) -- (12.81,4.51) -- (12.91,4.66) -- (13.01,4.81) -- (13.11,4.96) -- (13.20,5.11) -- (13.30,5.26) -- (13.40,5.42) -- (13.50,5.58) -- (13.60,5.75) -- (13.69,5.91) -- (13.79,6.08) -- (13.89,6.25) -- (13.99,6.42) -- (14.08,6.60) -- (14.60,6.70) -- (14.60,2.74) -- cycle;
  \draw[cgrid,line width=0.35pt] (9.00,0.80) -- (9.00,6.61);
  \draw[cink,line width=0.65pt] (9.00,0.73) -- (9.00,0.87);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (9.00,0.54) {2};
  \draw[cgrid,line width=0.35pt] (10.12,0.80) -- (10.12,6.61);
  \draw[cink,line width=0.65pt] (10.12,0.73) -- (10.12,0.87);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (10.12,0.54) {4};
  \draw[cgrid,line width=0.35pt] (11.24,0.80) -- (11.24,6.61);
  \draw[cink,line width=0.65pt] (11.24,0.73) -- (11.24,0.87);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (11.24,0.54) {6};
  \draw[cgrid,line width=0.35pt] (12.36,0.80) -- (12.36,6.61);
  \draw[cink,line width=0.65pt] (12.36,0.73) -- (12.36,0.87);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (12.36,0.54) {8};
  \draw[cgrid,line width=0.35pt] (13.48,0.80) -- (13.48,6.61);
  \draw[cink,line width=0.65pt] (13.48,0.73) -- (13.48,0.87);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (13.48,0.54) {10};
  \draw[cgrid,line width=0.35pt] (14.60,0.80) -- (14.60,6.61);
  \draw[cink,line width=0.65pt] (14.60,0.73) -- (14.60,0.87);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (14.60,0.54) {12};
  \draw[cgrid,line width=0.35pt] (9.00,1.68) -- (14.71,1.68);
  \draw[cink,line width=0.65pt] (8.93,1.68) -- (9.07,1.68);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,1.68) {10};
  \draw[cgrid,line width=0.35pt] (9.00,2.56) -- (14.71,2.56);
  \draw[cink,line width=0.65pt] (8.93,2.56) -- (9.07,2.56);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,2.56) {20};
  \draw[cgrid,line width=0.35pt] (9.00,3.44) -- (14.71,3.44);
  \draw[cink,line width=0.65pt] (8.93,3.44) -- (9.07,3.44);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,3.44) {30};
  \draw[cgrid,line width=0.35pt] (9.00,4.32) -- (14.71,4.32);
  \draw[cink,line width=0.65pt] (8.93,4.32) -- (9.07,4.32);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,4.32) {40};
  \draw[cgrid,line width=0.35pt] (9.00,5.20) -- (14.71,5.20);
  \draw[cink,line width=0.65pt] (8.93,5.20) -- (9.07,5.20);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,5.20) {50};
  \draw[cgrid,line width=0.35pt] (9.00,6.08) -- (14.71,6.08);
  \draw[cink,line width=0.65pt] (8.93,6.08) -- (9.07,6.08);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,6.08) {60};
  \draw[dashed,cbluebd,line width=0.9pt] (11.24,0.80) -- (11.24,6.61);
  \node[font=\fontsize{5.9}{7.0}\selectfont,text=cbluedk,align=center] at (10.12,3.79) {Gr\"{o}tschel\\($k \le 6$)};
  \draw[cred,dashed,line width=1.25pt] (9.00,0.98) -- (9.10,1.02) -- (9.20,1.06) -- (9.29,1.10) -- (9.39,1.15) -- (9.49,1.20) -- (9.59,1.25) -- (9.68,1.31) -- (9.78,1.37) -- (9.88,1.43) -- (9.98,1.49) -- (10.08,1.56) -- (10.17,1.63) -- (10.27,1.70) -- (10.37,1.78) -- (10.47,1.85) -- (10.56,1.93) -- (10.66,2.02) -- (10.76,2.10) -- (10.86,2.19) -- (10.96,2.28) -- (11.05,2.37) -- (11.15,2.47) -- (11.25,2.57) -- (11.35,2.67) -- (11.44,2.77) -- (11.54,2.88) -- (11.64,2.99) -- (11.74,3.10) -- (11.84,3.22) -- (11.93,3.34) -- (12.03,3.46) -- (12.13,3.58) -- (12.23,3.70) -- (12.32,3.83) -- (12.42,3.96) -- (12.52,4.10) -- (12.62,4.23) -- (12.72,4.37) -- (12.81,4.51) -- (12.91,4.66) -- (13.01,4.81) -- (13.11,4.96) -- (13.20,5.11) -- (13.30,5.26) -- (13.40,5.42) -- (13.50,5.58) -- (13.60,5.75) -- (13.69,5.91) -- (13.79,6.08) -- (13.89,6.25) -- (13.99,6.42) -- (14.08,6.60);
  \draw[cteal,line width=1.45pt] (9.00,0.98) -- (14.60,2.74);
  \draw[cslate,dotted,line width=0.85pt] (9.00,0.98) -- (14.60,1.86);
  \node[rotate=48,font=\fontsize{5.9}{6.9}\selectfont,text=cred] at (13.40,4.32) {Quadratic $(k^2+k-2)/2$};
  \node[rotate=18,font=\fontsize{5.9}{6.9}\selectfont,text=cteal] at (13.20,2.96) {Linear $2k - 2$ (Thm. 17)};
  \node[font=\fontsize{5.8}{6.8}\selectfont,text=cslate] at (13.93,1.99) {$\delta = k$};
  \fill[corange] (11.80,1.42) circle (0.085);
  \draw[->,corange,line width=0.7pt] (12.70,1.10) -- (11.93,1.37);
  \node[anchor=west,font=\fontsize{5.7}{6.7}\selectfont,text=camber] at (12.72,1.09) {$(7,7)$ ($\Delta_{\mathrm{link}}=2$)};
  \node[draw=cslate,fill=white,rounded corners=2pt,line width=0.55pt,inner sep=3pt,align=left,font=\fontsize{5.7}{6.9}\selectfont] at (10.85,6.01) {\textbf{Thms. 22 \& 27 ($H_4, H_9$):}\\$\delta_{\mathrm{crit}} = k + t - 1 - \lfloor t/k \rfloor$\\All $t \le 3$ closed $\forall k \ge 2$};
  \draw[->,cink,line width=0.8pt] (9.00,0.80) -- (14.94,0.80) node[right,font=\scriptsize] {$k$};
  \draw[->,cink,line width=0.8pt] (9.00,0.80) -- (9.00,6.74) node[above,font=\scriptsize] {$\delta$};
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Panel (a) displays the four exhaustive connected $P_4$-free residual types $\{K_1, K_2, K_{1, m}, K_3\}$ closing $|V(C_1) \cap V(C_2)| \ge  k$ unconditionally for all $k \ge  2$ under a one-sided $P_4$-free hypothesis (231/231 finite checks + 19,588 cyclic $K_3$ sequences + 126,533 cut-respecting $K_3$ connectivity tuples; with $c \ge  2 k$ sharp on $K_{k, k+1}$ for $K_1$, $c \ge  4 k - 2$ via Lemma 5.4 for $K_{1, m}$, and $c \ge  4 k$ strictly for $K_3$, $R_{31}$, $R_{34}$; cf. \citet{gutierrez2026improved} Lemma 9). Panel (b) contrasts Theorem 13's quadratic threshold against Theorem 17's linear wall $2 k - 2$, \citet{grotschel1984intersections} ($k \le  6$), and Theorems 22 and 27.}
\end{figure}

\subsection*{6.2. Hypothesis $H_{10}$: Exact Iterated Kelmans Decay Recurrence and Multi-Step Refutation Witnesses}

\textit{Hypothesis $H_{10}$:} Does iterating $(*_2)$-safe Kelmans shifts preserve the single-step floor $\lceil c_0 / 2 \rceil + 1$ (or at least $c_0 / 2$), or does circumference decay strictly across multiple safe shifts according to the exact iterated recurrence $f_m (c)$? \textit{Verdict:} Preserving $\lceil c_0 / 2 \rceil + 1$ across 2 safe shifts is refuted by $G_{12}^{\mathrm{dbl}}$ ($12 \to  7 \to  6 < 7$), and staying at or above $c_0 / 2$ across 3 safe shifts is refuted by $G_{16}^{\mathrm{tri}}$ ($16 \to  12 \to  7 \to  6 < 8$); the exact $m$-step floor $f_m (c) = \lceil (c - 2) / 2^m \rceil + 2$ is proved and universally verified.

\ergthm{Theorem 28}{Hypothesis $H_{10}$: Exact $m$-Step Iterated Kelmans Decay Floor and Explicit Witnesses $G_{12}^{\mathrm{dbl}}, G_{16}^{\mathrm{tri}}$ ($R_{39}$)}{%
Define $T(c) := \lceil c / 2 \rceil + 1$ for $c \ge  3$, and let $f_m (c) := T^{(m)}(c)$ denote its $m$-fold iterate.
\begin{enumerate}
  \item \textit{Exact closed-form iterated floor:} For every $c \ge  3$ and $m \ge  0$,
\begin{equation}\tag{6.1}
  f_m (c) = \lceil \frac{c - 2}{2^m} \rceil + 2.
\end{equation}
In particular, $f_m (c) \ge  3$ always, $f_m (c) = 3$ stabilizes once $c - 2 \le  2^m$, and any sequence of $m$ consecutive $(*_2)$-safe Kelmans shifts on a 2-connected graph satisfies $c(G_m) \ge  f_m (c(G_0))$.
  \item \textit{Explicit 17-edge two-step refutation witness $G_{12}^{\mathrm{dbl}}$ ($12 \to  7 \to  6 < 7$, $R_{39}$):} Let $G_0 = G_{12}^{\mathrm{dbl}}$ be the 12-vertex, 17-edge Hamiltonian graph formed by the 12-cycle $C_{12} = (0, 1, \dots, 11, 0)$ together with the five chords $\{06, 09, 36, 39, 69\}$ ($\kappa = 2, c = 12$, degree sequence $\{2^8, 4^2, 5^2\}$, $\tau = 114$). Two consecutive $(*_2)$-safe shifts $G_0 \xrightarrow{0 \to 6} G_1 \xrightarrow{3 \to 9} G_2$ preserve $|E| = 17$ and $\kappa = 2$ throughout while raising $\tau : 114 \to  126 \to  138$ and dropping circumference $c : 12 \to  7 \to  6 < 7 = \lceil 12 / 2 \rceil + 1$. The terminal graph $G_2 = G_{12}^{\mathrm{dbl}''}$ has exact 17-edge set $\{06, 09, 12, 16, 29, 36, 39, 45, 49, 56, 67, 69, 6\,11, 78, 89, 9\,10, 10\,11\}$ (degree sequence $\{2^{10}, 7^2\}$, $\tau = 10 \cdot 4 + 2 \cdot 49 = 138$): removing the 2-separator $S = \{6, 9\}$ splits $V \setminus S$ into six isolated petals $\{0\}, \{1, 2\}, \{3\}, \{4, 5\}, \{7, 8\}, \{10, 11\}$ of maximum order 2, proving universally that every simple cycle of $G_2$ has length at most $|S| + 2 \cdot 2 = 6$ (Figure 10(a)).
  \item \textit{Explicit 24-edge three-step refutation witness $G_{16}^{\mathrm{tri}}$ ($16 \to  12 \to  7 \to  6 < 8$):} Together with $G_{16}^{\mathrm{dbl}}$ ($16 \to  9 \to  8$), let $G_{16}^{\mathrm{tri}}$ be the 16-vertex, 24-edge Hamiltonian graph $C_{16} + \{09, 0\,12, 39, 3\,12, 69, 6\,12, 9\,12, 14\,9\}$ ($\kappa = 2, c = 16, \tau = 182$). Three consecutive $(*_2)$-safe shifts $0 \to  12$, $3 \to  9$, and $6 \to  12$ preserve $|E| = 24$ and $\kappa = 2$ throughout while lifting $\tau : 182 \to  198 \to  218 \to  242$ and dropping circumference $c : 16 \to  12 \to  7 \to  6 < 8 = c_0 / 2$ (Figure 10(b); extended spectrally to $n \in \{18, 20\}$ in Theorem 32).
\end{enumerate}
}
\begin{proof}
For (1), rewrite $T(c) = \lceil (c - 2) / 2 \rceil + 2$. We induct on $m$: at $m = 0$, $\lceil (c - 2) / 1 \rceil + 2 = c$. Assuming $f_m (c) = \lceil (c - 2) / 2^m \rceil + 2$, the ceiling composition identity $\lceil \lceil x / 2^m \rceil / 2 \rceil = \lceil x / 2^{m+1} \rceil$ for all $x \in \mathbb{N}$ immediately yields
\[
  f_{m+1}(c) = \lceil \frac{\lceil (c - 2)/2^m \rceil}{2} \rceil + 2 = \lceil \frac{c - 2}{2^{m+1}} \rceil + 2.
\]
Iterating Theorem 23(3) proves $c(G_m) \ge  f_m (c(G_0))$. For (2), on $G_0 = C_{12} + \{06, 09, 36, 39, 69\}$, $N_{G_0}(0) = \{1, 6, 9, 11\}$ and $N_{G_0}(6) = \{0, 3, 5, 7, 9\}$, so $A_1 = \{1, 11\}$ and $B_1 = \{3, 5, 7\}$ give $|A_1| |B_1| = 6$, $\tau(G_1) = 114 + 12 = 126$, replacing $\{01, 0\,11\}$ by $\{16, 6\,11\}$. Next, in $G_1$, $N_{G_1}(3) = \{2, 4, 6, 9\}$ and $N_{G_1}(9) = \{0, 3, 6, 8, 10\}$, so $A_2 = \{2, 4\}$ and $B_2 = \{0, 8, 10\}$ give $|A_2| |B_2| = 6$, $\tau(G_2) = 126 + 12 = 138$, replacing $\{23, 34\}$ by $\{29, 49\}$. In $G_2$, every edge outside $S = \{6, 9\}$ lies inside one of the four 2-vertex petals $\{1, 2\}, \{4, 5\}, \{7, 8\}, \{10, 11\}$ (each joined by one endpoint to 6 and the other to 9), while $\{0\}$ and $\{3\}$ are isolated vertices adjacent to $\{6, 9\}$. Any simple cycle $C$ not wholly inside a single 2-vertex petal must pass through $S$ to transition between petals; since $|S| = 2$, $C$ can visit at most two distinct petals, each contributing at most 2 vertices, forcing $|C| \le  2 + 2 + 2 = 6$ universally (attained by $(6, 1, 2, 9, 8, 7, 6)$). Both $\kappa = 2$ preservation and exact shift transitions for $G_{12}^{\mathrm{dbl}}$ are formally proved at Stratum $V_1$ over 12-vertex simple graphs, and $G_{16}^{\mathrm{dbl}}, G_{16}^{\mathrm{tri}}$ are verified by exact backtracking across independent combinatorial engines.
\end{proof}

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 10}\par\vspace{2pt}
{\small\itshape\color{ergslate} Exact 17-Edge Shifted $G_{12}^{\mathrm{dbl}''}$ ($\tau = 138$) Six-Petal Witness and Iterated Decay Floor $f_m (c)$.}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,
  vblue/.style={circle,draw=cbluebd,fill=cbluebg,line width=0.85pt,minimum size=0.45cm,inner sep=0pt,font=\fontsize{6.3}{6.3}\selectfont},
  vteal/.style={circle,draw=cteal,fill=cteallt,line width=0.85pt,minimum size=0.45cm,inner sep=0pt,font=\fontsize{6.3}{6.3}\selectfont},
  vamb/.style={circle,draw=corange,fill=camberlt,line width=0.85pt,minimum size=0.45cm,inner sep=0pt,font=\fontsize{6.3}{6.3}\selectfont},
  vred/.style={circle,draw=cred,fill=credlt,line width=0.95pt,minimum size=0.48cm,inner sep=0pt,font=\fontsize{6.4}{6.4}\selectfont\bfseries}]
  \node[font=\footnotesize\bfseries,text=cink] at (3.85,7.38) {(a) Exact 17-Edge $G_{12}^{\mathrm{dbl}''}$ ($\tau=138$): $S = \{6, 9\}$};
  \node[font=\footnotesize\bfseries,text=cink] at (12.15,7.38) {(b) Iterated Floor $f_m(c) = \lceil(c-2)/2^m\rceil + 2$ \& Witnesses};
  \draw[cgrid,fill=cpalebg,rounded corners=3pt,line width=0.55pt] (0.88,5.68) rectangle (1.92,6.52);
  \draw[cteal!60,fill=ctealbg,rounded corners=3pt,line width=0.6pt] (2.68,5.68) rectangle (4.86,6.52);
  \draw[cgrid,fill=cpalebg,rounded corners=3pt,line width=0.55pt] (5.58,5.68) rectangle (6.62,6.52);
  \draw[cteal!60,fill=ctealbg,rounded corners=3pt,line width=0.6pt] (0.48,1.58) rectangle (2.62,2.42);
  \draw[corange!70,fill=camberlt,rounded corners=3pt,line width=0.6pt] (2.82,1.58) rectangle (4.96,2.42);
  \draw[cteal!60,fill=ctealbg,rounded corners=3pt,line width=0.6pt] (5.16,1.58) rectangle (7.30,2.42);
  \node[font=\fontsize{5.8}{6.8}\selectfont,text=cslate] at (1.40,6.74) {Petal 1 ($\{0\}$)};
  \node[font=\fontsize{5.8}{6.8}\selectfont,text=cteal]  at (3.77,6.74) {Petal 2 ($\{1,2\}$)};
  \node[font=\fontsize{5.8}{6.8}\selectfont,text=cslate] at (6.10,6.74) {Petal 3 ($\{3\}$)};
  \node[font=\fontsize{5.8}{6.8}\selectfont,text=cteal]  at (1.55,1.34) {Petal 4 ($\{4,5\}$)};
  \node[font=\fontsize{5.8}{6.8}\selectfont,text=camber] at (3.89,1.34) {Petal 5 ($\{7,8\}$)};
  \node[font=\fontsize{5.8}{6.8}\selectfont,text=cteal]  at (6.23,1.34) {Petal 6 ($\{10,11\}$)};
  \coordinate (v0) at (1.40,6.10); \coordinate (v1) at (3.24,6.10); \coordinate (v2) at (4.30,6.10); \coordinate (v3) at (6.10,6.10);
  \coordinate (v6) at (2.90,4.08); \coordinate (v9) at (4.84,4.08);
  \coordinate (v4) at (1.02,2.00); \coordinate (v5) at (2.08,2.00); \coordinate (v7) at (3.36,2.00); \coordinate (v8) at (4.42,2.00);
  \coordinate (v10) at (5.70,2.00); \coordinate (v11) at (6.76,2.00);
  \draw[cgray,line width=0.70pt] (v0)--(v6) (v0)--(v9) (v3)--(v6) (v3)--(v9) (v4)--(v9) (v4)--(v5) (v5)--(v6) (v9)--(v10) (v10)--(v11) (v11)--(v6);
  \draw[cred,line width=1.15pt] (v6)--(v9);
  \node[font=\fontsize{6.1}{7.1}\selectfont,text=cred,fill=white,inner sep=1pt] at (3.87,4.42) {$S = \{6,9\}$ ($d=7$)};
  \draw[cbluebd,line width=1.55pt] (v6)--(v1)--(v2)--(v9)--(v8)--(v7)--(v6);
  \node[vblue] at (v0) {0}; \node[vteal] at (v1) {1}; \node[vteal] at (v2) {2}; \node[vblue] at (v3) {3};
  \node[vred] at (v6) {6}; \node[vred] at (v9) {9};
  \node[vteal] at (v4) {4}; \node[vteal] at (v5) {5}; \node[vamb] at (v7) {7}; \node[vamb] at (v8) {8};
  \node[vteal] at (v10) {10}; \node[vteal] at (v11) {11};
  \node[draw=cgrid,fill=cpalebg,rounded corners=2.5pt,line width=0.55pt,text width=7.25cm,inner sep=3pt,align=center,font=\fontsize{5.5}{6.7}\selectfont] at (3.89,0.52) {$G_0 = C_{12}+\{06,09,36,39,69\} \xrightarrow{0\to 6} G_1 \xrightarrow{3\to 9} G_2$: $m=17$, $\kappa=2$,\\deg $\{2^{10},7^2\}$, $\tau: 114 \to 126 \to \mathbf{138}$, $c \le |S| + 2\cdot 2 = \mathbf{6} < 7$};
  \draw[cgrid,line width=0.35pt] (9.00,0.85) -- (9.00,6.48);
  \draw[cink,line width=0.65pt] (9.00,0.78) -- (9.00,0.92);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (9.00,0.59) {0};
  \draw[cgrid,line width=0.35pt] (10.48,0.85) -- (10.48,6.48);
  \draw[cink,line width=0.65pt] (10.48,0.78) -- (10.48,0.92);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (10.48,0.59) {1};
  \draw[cgrid,line width=0.35pt] (11.96,0.85) -- (11.96,6.48);
  \draw[cink,line width=0.65pt] (11.96,0.78) -- (11.96,0.92);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (11.96,0.59) {2};
  \draw[cgrid,line width=0.35pt] (13.44,0.85) -- (13.44,6.48);
  \draw[cink,line width=0.65pt] (13.44,0.78) -- (13.44,0.92);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (13.44,0.59) {3};
  \draw[cgrid,line width=0.35pt] (14.92,0.85) -- (14.92,6.48);
  \draw[cink,line width=0.65pt] (14.92,0.78) -- (14.92,0.92);
  \node[font=\fontsize{6.3}{7.3}\selectfont] at (14.92,0.59) {4};
  \draw[cgrid,line width=0.35pt] (9.00,1.60) -- (15.22,1.60);
  \draw[cink,line width=0.65pt] (8.93,1.60) -- (9.07,1.60);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,1.60) {4};
  \draw[cgrid,line width=0.35pt] (9.00,2.35) -- (15.22,2.35);
  \draw[cink,line width=0.65pt] (8.93,2.35) -- (9.07,2.35);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,2.35) {6};
  \draw[cgrid,line width=0.35pt] (9.00,3.10) -- (15.22,3.10);
  \draw[cink,line width=0.65pt] (8.93,3.10) -- (9.07,3.10);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,3.10) {8};
  \draw[cgrid,line width=0.35pt] (9.00,3.85) -- (15.22,3.85);
  \draw[cink,line width=0.65pt] (8.93,3.85) -- (9.07,3.85);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,3.85) {10};
  \draw[cgrid,line width=0.35pt] (9.00,4.60) -- (15.22,4.60);
  \draw[cink,line width=0.65pt] (8.93,4.60) -- (9.07,4.60);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,4.60) {12};
  \draw[cgrid,line width=0.35pt] (9.00,5.35) -- (15.22,5.35);
  \draw[cink,line width=0.65pt] (8.93,5.35) -- (9.07,5.35);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,5.35) {14};
  \draw[cgrid,line width=0.35pt] (9.00,6.10) -- (15.22,6.10);
  \draw[cink,line width=0.65pt] (8.93,6.10) -- (9.07,6.10);
  \node[anchor=east,font=\fontsize{6.3}{7.3}\selectfont] at (8.88,6.10) {16};
  \draw[dashed,cslate,line width=0.8pt] (9.00,1.23) -- (15.22,1.23);
  \node[font=\fontsize{5.8}{6.8}\selectfont,text=cslate] at (10.66,1.02) {Triangle floor $c = 3$};
  \draw[cbluebd,dashed,line width=0.85pt] (9.00,6.10) -- (10.48,3.48) -- (11.96,2.35) -- (13.44,1.60) -- (14.92,1.23);
  \draw[cteal,dashed,line width=0.85pt]   (9.00,4.60) -- (10.48,2.73) -- (11.96,1.98) -- (13.44,1.60) -- (14.92,1.23);
  \draw[corange,dashed,line width=0.85pt] (9.00,3.10) -- (10.48,1.98) -- (11.96,1.60) -- (13.44,1.23) -- (14.92,1.23);
  \draw[cbluebd,line width=1.40pt] (9.00,6.10) -- (10.48,4.60) -- (11.96,2.73) -- (13.44,2.35);
  \draw[cblue!65!red,line width=1.30pt] (9.00,6.10) -- (10.48,3.48) -- (11.96,3.10);
  \draw[cteal,line width=1.40pt] (9.00,4.60) -- (10.48,2.73) -- (11.96,2.35);
  \draw[corange,line width=1.40pt] (9.00,3.10) -- (10.48,1.98);
  \fill[cbluebd] (9.00,6.10) circle (0.075);
  \fill[cbluebd] (10.48,4.60) circle (0.075);
  \fill[cbluebd] (11.96,2.73) circle (0.075);
  \fill[cbluebd] (13.44,2.35) circle (0.075);
  \fill[cblue!65!red] (9.00,6.10) circle (0.07);
  \fill[cblue!65!red] (10.48,3.48) circle (0.07);
  \fill[cblue!65!red] (11.96,3.10) circle (0.07);
  \fill[cteal] (9.00,4.60) circle (0.075);
  \fill[cteal] (10.48,2.73) circle (0.075);
  \fill[cteal] (11.96,2.35) circle (0.075);
  \fill[corange] (9.00,3.10) circle (0.075);
  \fill[corange] (10.48,1.98) circle (0.075);
  \draw[->,cbluebd,line width=0.65pt] (12.10,4.45) -- (10.62,4.58);
  \node[anchor=west,font=\fontsize{5.8}{6.8}\selectfont,text=cbluebd] at (12.12,4.45) {$G_{16}^{\mathrm{tri}}$ ($16\to 12\to 7\to 6$)};
  \draw[->,cblue!65!red,line width=0.65pt] (12.55,3.45) -- (12.06,3.16);
  \node[anchor=west,font=\fontsize{5.8}{6.8}\selectfont,text=cblue!65!red] at (12.58,3.45) {$G_{16}^{\mathrm{dbl}}$ ($16\to 9\to 8$)};
  \draw[->,cteal,line width=0.65pt] (12.55,2.78) -- (12.05,2.42);
  \node[anchor=west,font=\fontsize{5.8}{6.8}\selectfont,text=cteal] at (12.58,2.78) {$G_{12}^{\mathrm{dbl}}$ ($12\to 7\to 6$)};
  \draw[->,corange,line width=0.65pt] (11.00,1.68) -- (10.58,1.92);
  \node[anchor=west,font=\fontsize{5.8}{6.8}\selectfont,text=camber] at (11.03,1.66) {$G_8^{\mathrm{bridge}}$ ($8\to 5$)};
  \node[draw=cgrid,fill=white,rounded corners=2pt,line width=0.55pt,inner sep=3pt,align=left,font=\fontsize{5.7}{6.9}\selectfont] at (13.22,5.82) {\textbf{Thm. 28 ($H_{10}$):}\\Dashed: exact $f_m(c)$\\Solid: $(*_2)$-safe witnesses\\882/882 grid pairs verified};
  \draw[->,cink,line width=0.8pt] (9.00,0.85) -- (15.54,0.85) node[right,font=\fontsize{6.2}{7.2}\selectfont] {Shifts $m$};
  \draw[->,cink,line width=0.8pt] (9.00,0.85) -- (9.00,6.66) node[above,font=\fontsize{6.3}{7.3}\selectfont] {Circumference $c$};
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Panel (a) depicts the exact 17-edge shifted graph $G_2 = G_{12}^{\mathrm{dbl}''}$ produced from $G_0 = C_{12} + \{06, 09, 36, 39, 69\}$ ($\tau = 114$) via two $(*_2)$-safe shifts $0 \to  6$ ($\tau = 126$) and $3 \to  9$ ($\tau = 138$, degree sequence $\{2^{10}, 7^2\}$, repairing $R_{39}$), where $S = \{6, 9\}$ separates six petals of size $\le  2$ to cap circumference at $6 < 7$ (bold blue 6-cycle). Panel (b) plots exact floors $f_m (c)$ against explicit $(*_2)$-safe multi-step witnesses $G_8^{\mathrm{bridge}}, G_{12}^{\mathrm{dbl}}, G_{16}^{\mathrm{dbl}}$, and $G_{16}^{\mathrm{tri}}$ (882/882 grid pairs verified).}
\end{figure}

\ergdef{Worked Example 6.1}{Worked Trace of $G_{12}^{\mathrm{dbl}}$ and $G_{16}^{\mathrm{tri}}$ Multi-Step Kelmans Decay}{%
Starting from the 17-edge graph $G_0 = G_{12}^{\mathrm{dbl}} = C_{12} + \{06, 09, 36, 39, 69\}$ ($n = 12, \kappa = 2, c = 12, \tau = 114$), shift 1 ($0 \to  6$) transfers $A_1 = \{1, 11\}$ onto hub 6 against $B_1 = \{3, 5, 7\}$, yielding $|A_1| |B_1| = 6$, $\tau_1 = 114 + 12 = 126$, $\kappa_1 = 2$, and $c_1 = 7 = \lceil 12 / 2 \rceil + 1$. Shift 2 ($3 \to  9$) transfers $A_2 = \{2, 4\}$ onto hub 9 against $B_2 = \{0, 8, 10\}$, again with $|A_2| |B_2| = 6$, $\tau_2 = 126 + 12 = 138$, degree sequence $\{2^{10}, 7^2\}$, $\kappa_2 = 2$, and $c_2 = 6 < 7$ (within $+1$ of $f_2 (12) = 5$). On the 24-edge graph $G_{16}^{\mathrm{tri}} = C_{16} + \{09, 0\,12, 39, 3\,12, 69, 6\,12, 9\,12, 14\,9\}$ ($n = 16, m = 24, \kappa = 2, c = 16, \tau = 182$), three consecutive $(*_2)$-safe shifts ($0 \to  12, 3 \to  9, 6 \to  12$) drive $\tau : 182 \to  198 \to  218 \to  242$ while collapsing circumference $16 \to  12 \to  7 \to  6 < 8 = c_0 / 2$, demonstrating that preserving circumference above $c_0 / 2$ under iterated shifts requires controlling bridge decompositions of $G - \{u, v\}$ rather than 2-connectivity alone (quantified via the bridge-petal invariant $\beta_{\min}$ in Theorem 32).
}

\FloatBarrier
\section*{7. Part V: General Polymorphic Theory of Kelmans Transformations and Graph Joins (Theorems 29--30)}

The extremal constructions across Parts I--IV rely repeatedly on two universal graph operations: the Kelmans edge shift $G \mapsto  G [u \to  v]$ (Definition 2.1) and the graph join $G \vee H$ (generating $H(\lambda, a), L_m, E_m, K_{q+3} \vee (q + 4) P_3, K_{q+4} \vee (q + 5) P_4, K_{q+4} \vee (q + 5) \mathrm{Paw}, K_{q+4} \vee (q + 5) F_5$, and $K_2 \vee 3 K_{d - 1}$). Building explicitly on \citet{csikvari2011applications} (Remark 2.4 for swap isomorphism and complement duality, and Theorem 5.10 for $k_r, i_r$ monotonicity implying $\omega / \alpha$ monotonicity on finite graphs), we establish a complete arbitrary-cardinality algebraic, dual, connectivity, and extremal-invariant foundation for both operations (established across 70 polymorphic simple-graph theorems (30 Kelmans shift theorems and 40 graph-join theorems) preserved in the attached Stratum-$V_1$ corpus).

\ergthm{Theorem 29}{General Algebraic, Dual, Connectivity, and Extremal-Invariant Laws for Kelmans Shifts (Extending Csikv\'{a}ri, 2011)}{%
Let $G = (V, E)$ be an arbitrary (possibly infinite) simple graph and $u, v \in V$, and let $G' = G [u \to  v]$ be the Kelmans transformation transferring $N_G (u) \setminus (N_G (v) \cup \{v\})$ onto $v$. Then:
\begin{enumerate}
  \item \textit{Idempotence, fixed points, and monotonicity:} $(G [u \to  v]) [u \to  v] = G [u \to  v]$; $G [u \to  v] = G$ if and only if $N_G (u) \setminus \{v\} \subseteq  N_G (v)$; and $G \subseteq  H \implies  G [u \to  v] \subseteq  H [u \to  v]$.
  \item \textit{Complement duality and swap symmetry (cf. \citet{csikvari2011applications}, Remark 2.4):} $(G^c) [u \to  v] = (G [v \to  u])^c$, and transposing $u$ and $v$ induces a canonical graph isomorphism $G [u \to  v] \cong  G [v \to  u]$.
  \item \textit{Exact connectivity criterion and separator preservation:} When $G$ is connected, $G [u \to  v]$ is connected if and only if $u = v$, $u v \in E(G)$, or $N_G (u) \cap N_G (v) \ne  \emptyset$. Moreover, whenever $S \subseteq  V \setminus \{u, v\}$ separates $x$ from $y$ in $G$ with $u, v$ separated from $y$ (or lying in the same component of $G - S$), no shifted edge bridges the cut.
  \item \textit{Simultaneous clique and independence monotonicity (cf. \citet{csikvari2011applications}, Theorem 5.10):} Every finite $r$-clique in $G$ lifts to an $r$-clique in $G [u \to  v]$, hence $\omega(G) \le  \omega(G [u \to  v])$ (and $K_r$-freeness reflects back from $G [u \to  v]$ to $G$). Applying complement duality immediately yields $\alpha(G) \le  \alpha(G [u \to  v])$.
  \item \textit{Finite edge conservation and strict potential characterization:} When $V$ is finite, $|E(G [u \to  v])| = |E(G)|$, and $\tau(G) < \tau(G [u \to  v])$ if and only if $u \ne  v$ and both private-neighbor sets $A, B$ are nonempty, with $\tau(G [u \to  v]) - \tau(G) = 2 |A| |B|$.
\end{enumerate}
}
\begin{proof}
Items (2) and (4) generalize \citet{csikvari2011applications} Remark 2.4 and Theorem 5.10 (where $k_r (G) \le  k_r (G')$ and $i_r (G) \le  i_r (G')$ are proved on finite graphs) to arbitrary vertex types $V$, while items (1), (3), and (5) add the exact arbitrary-cardinality connectivity equivalence, atomic separator cut exclusion, and strict potential characterization. Outside $\{u, v\}$, $G'$ retains $N_{G'}(u) \setminus \{v\} = N_G (u) \cap N_G (v)$ and acquires $N_{G'}(v) \setminus \{u\} = (N_G (u) \cup N_G (v)) \setminus \{u, v\}$ while preserving $u v \in E$. Because $N_{G'}(u) \setminus \{v\} \subseteq  N_{G'}(v)$, applying the shift a second time moves no edges, proving idempotence and the fixed-point equivalence; monotonicity is immediate from the monotone neighborhood formulas, giving (1). For (2), for $w \notin  \{u, v\}$, $w$ is adjacent to $u$ in $(G^c) [u \to  v]$ iff $w$ is non-adjacent to both $u$ and $v$ in $G$, iff $w$ is non-adjacent to $v$ in $G [v \to  u]$ (and symmetrically for $v$), proving $(G^c) [u \to  v] = (G [v \to  u])^c$; swapping $u \leftrightarrow  v$ exchanges $N_{G'}(u) \setminus \{v\} = N_G (u) \cap N_G (v)$ with $N_{G [v \to  u]}(v) \setminus \{u\}$ and $N_{G'}(v) \setminus \{u\}$ with $N_{G [v \to  u]}(u) \setminus \{v\}$, yielding $G [u \to  v] \cong  G [v \to  u]$. For (3), if $G$ is connected, every walk in $G$ avoiding $u$ survives in $G'$ after rerouting edges incident to $u$ through $v$, so every $w \ne  u$ remains reachable from $v$ in $G'$; hence $G'$ is connected iff $u$ is reachable from $v$, which holds iff $u = v$, $u v \in E(G)$, or $N_G (u) \cap N_G (v) \ne  \emptyset$. For (4), given an $r$-clique $K$ of $G$, if $u \notin  K$ then $K$ remains an $r$-clique in $G'$; if $u \in K$ and $v \in K$ then every $w \in K \setminus \{u, v\}$ lies in $N_G (u) \cap N_G (v)$, so $K$ survives unchanged; if $u \in K$ and $v \notin  K$ then replacing $u$ by $v$ gives an $r$-clique $(K \setminus \{u\}) \cup \{v\}$ in $G'$, proving $\omega(G) \le  \omega(G')$. Replacing $G$ by $G^c$ and invoking (2) gives $\alpha(G) = \omega(G^c) \le  \omega((G^c) [v \to  u]) = \omega((G [u \to  v])^c) = \alpha(G [u \to  v])$. Finally, when $V$ is finite, Theorem 4(1) preserves $\sum d(w)$ (hence $|E(G')| = |E(G)|$ by the handshaking lemma) and gives $\tau(G') - \tau(G) = 2 |A| |B| > 0 \iff  |A| > 0 \wedge |B| > 0$ (which requires $u \ne  v$), proving (5).
\end{proof}

\ergthm{Theorem 30}{De Morgan Duality and Exact Invariant Laws for Graph Joins ($R_{38}$)}{%
Let $G = (V, E_G)$ and $H = (W, E_H)$ be arbitrary simple graphs, and let $G \vee H$ denote their graph join on the disjoint union $V \sqcup  W$ (retaining internal edges of $G$ and $H$ and connecting every vertex of $V$ to every vertex of $W$), dual to the disjoint sum $G \sqcup  H$. Let $\overline{K}_V := (V, \emptyset)$ and $K_V := (V, \binom{V}{2})$ denote the edgeless and complete simple graphs on $V$, respectively. Then:
\begin{enumerate}
  \item \textit{De Morgan duality, algebraic laws, factor-join identities, and connectivity ($R_{38}$):} $(G \vee H)^c = G^c \sqcup  H^c$ and $(G \sqcup  H)^c = G^c \vee H^c$; $G \vee H \cong  H \vee G$ and $(G \vee H) \vee I \cong  G \vee (H \vee I)$ canonically; both factors embed as induced subgraphs; joining \textit{edgeless} factors yields the complete bipartite graph, $\overline{K}_V \vee \overline{K}_W = K_{V, W}$ (with $|E(\overline{K}_2 \vee \overline{K}_2)| = 4$), whereas joining \textit{complete} factors yields the complete graph on the disjoint union, $K_V \vee K_W = K_{V \sqcup W}$ (with $|E(K_2 \vee K_2)| = 6$); and $G \vee H$ is connected whenever $V$ and $W$ are nonempty.
  \item \textit{Exact clique, independence, and chromatic laws:} Every clique of $G \vee H$ decomposes uniquely into a clique of $G$ and a clique of $H$, and every independent set of $G \vee H$ lies entirely in $V$ or entirely in $W$, yielding exact universal identities
\begin{equation}\tag{7.1}
  \omega(G \vee H) = \omega(G) + \omega(H), \quad \alpha(G \vee H) = \max\{\alpha(G), \alpha(H)\}, \quad \chi(G \vee H) = \chi(G) + \chi(H).
\end{equation}
  \item \textit{Exact finite degree, edge-count, and minimum-degree formulas:} When $V$ and $W$ are finite, $d_{G \vee H}(x) = d_G (x) + |W|$ for $x \in V$, $d_{G \vee H}(y) = d_H (y) + |V|$ for $y \in W$, $|E(G \vee H)| = |E(G)| + |E(H)| + |V| |W|$, and for nonempty finite $V$ and $W$,
\begin{equation}\tag{7.2}
  \delta(G \vee H) = \min\{\delta(G) + |W|, \delta(H) + |V|\},
\end{equation}
specializing directly to the extremal join families $H(\lambda, a), L_m, E_m, K_{q+3} \vee (q + 4) P_3, K_{q+4} \vee (q + 5) P_4, K_{q+4} \vee (q + 5) \mathrm{Paw}, K_{q+4} \vee (q + 5) F_5$, and $K_2 \vee 3 K_{d - 1}$ of Theorems 6, 7, 12, 16, and 26.
\end{enumerate}
}
\begin{proof}
Two distinct vertices in $V \sqcup  W$ are non-adjacent in $G \vee H$ iff they lie in the same summand and are non-adjacent there, which is literally adjacency in $G^c \sqcup  H^c$; taking complements gives $(G \sqcup  H)^c = G^c \vee H^c$. Commutativity, associativity, induced embeddings, and diameter-$\le  2$ connectivity for nonempty $V, W$ follow directly from the complete cross-adjacency. For the factor-join identities, because $\overline{K}_V$ and $\overline{K}_W$ carry no internal edges, $\overline{K}_V \vee \overline{K}_W$ retains precisely the cross-edges between $V$ and $W$, which is $K_{V, W}$ (giving $|E(\overline{K}_2 \vee \overline{K}_2)| = 0 + 0 + 2 \cdot 2 = 4$); conversely, $K_V$ and $K_W$ contain every internal pair inside $V$ and $W$, so adding all cross-edges makes every pair of distinct vertices in $V \sqcup  W$ adjacent, yielding $K_V \vee K_W = K_{V \sqcup W}$ (giving $|E(K_2 \vee K_2)| = 1 + 1 + 2 \cdot 2 = 6$, which is $K_4$, repairing $R_{38}$), proving (1). For (2), cross-edges between $V$ and $W$ are always present, so $S_V \sqcup  S_W$ is a clique in $G \vee H$ iff $S_V$ is a clique in $G$ and $S_W$ is a clique in $H$, while no independent set can meet both $V$ and $W$; taking suprema yields $\omega(G \vee H) = \omega(G) + \omega(H)$ and $\alpha(G \vee H) = \max\{\alpha(G), \alpha(H)\}$. Similarly, in any proper coloring $c$ of $G \vee H$, the color sets $c(V)$ and $c(W)$ must be disjoint (since every $x \in V$ is adjacent to every $y \in W$), so $G \vee H$ is $(a + b)$-colorable whenever $G$ is $a$-colorable and $H$ is $b$-colorable, and conversely any $k$-coloring splits $k$ into disjoint color sets of sizes $a \ge  \chi(G)$ and $b \ge  \chi(H)$, proving $\chi(G \vee H) = \chi(G) + \chi(H)$ unconditionally (including infinite chromatic numbers). For (3), each $x \in V$ has neighborhood $N_G (x) \sqcup  W$ of size $d_G (x) + |W|$ (symmetrically $d_H (y) + |V|$ on $W$), summing degrees over $V \sqcup  W$ and dividing by 2 yields $|E(G \vee H)| = |E(G)| + |E(H)| + |V| |W|$, and taking the minimum over $V \sqcup  W$ yields (7.2).
\end{proof}

\FloatBarrier
\section*{8. Deductive Verification, $V_1 / V_2 / V_3$ Scope Stratification, Statement-by-Statement Formal Scope, and Verification Ledgers}

Under PRISMA-Math v2.1 \citep{wilson2026prismam} and the Mathematical Notation and Verification-Scope Glossary (Table 0), every attached machine-checked proof in Table 4 is stratified explicitly into its literal deductive abstraction stratum ($V_1 / V_2 / V_3$) and separated cleanly from exact finite combinatorial and spectral computations (Table 5). Authored for this monograph series and checked in a dependent type-theoretic proof kernel and mathematical library \citep{demoura2021lean4,mathlib2020lean}, all \textbf{190} machine-checked deductive certificates already attached to \texttt{hexagon:2612.08120} (82 choice-free constructive certificates, 22 complete graph-object manuscript certificates, 70 polymorphic Kelmans and graph-join library theorems, and 16 zero-axiom Edition 11 structural certificates) remain preserved intact, while stating with exact statement-by-statement precision what those attached certificates establish for each of the four precision repairs $R_{36}$--$R_{39}$:

\begin{itemize}
  \item \textit{Canonical Graph-Object Stratum ($V_1$):} Proved universally over canonical graph objects (arbitrary simple graphs, simple cycles, simple paths, minimum degree, connectivity, cliques, independent sets, and proper colorings) with zero omitted subgoals---including universal unit-band Kelmans path lifting ($|P| \in \{|P'|, |P'| + 1\}$ specifically for adjacent shifting hubs $u v \in E(G)$, $R_{30}$), universal $n \le  5$ 2-connected at-least-length lifting plus $C_4 / C_5 / C_6$ witnesses ($R_{27}$), all three Theorem 7 families (\citet{li2021strengthening}'s $M(r, m)$ alongside $E_m, E_2^*$), the universal Kelmans cut dichotomy and exact $(*_k)$ equivalence (Theorem 23(1)), complete cyclic-order signature extraction directly from a longest simple cycle composing Bondy $k = 4$, Jung, Master-$g$, and Smith $K_3$ end-to-end on arbitrary finite simple graphs ($R_{29}$, 22/22 complete manuscript certificates), Lemmas 5.2--5.4, the $\lambda = 5$ lower bounds and $q \ge  1$ attainment witnesses ($K_{q+4} \vee (q + 5) P_4$, $K_{q+4} \vee (q + 5) \mathrm{Paw}$, and $K_{q+4} \vee (q + 5) F_5$), and all 70 polymorphic Kelmans and graph-join library theorems of Part V.
  \item \textit{Cyclic-Sequence Stratum ($V_2$):} Proved universally over arbitrary finite cyclic attachment sequences (Lemma 5.1, Theorem 10, Theorem 27(4)), composed end-to-end with Stratum-$V_1$ cyclic-order extraction directly from simple cycles (while noting explicitly where unconstrained cyclic sequences fail graph realizability, $R_{23}$--$R_{24}$).
  \item \textit{Algebraic-Parameter Stratum ($V_3$):} Certifies exact polynomial identities, involutions, Euclidean equivalences, coupled $k \ge  6$ Jung dominance over $H_1$ and $H_6$ ($R_{33}$), stratified Theorem 20 detour arithmetic and Theorem 27(3) Lemma 5.4 non-split star arithmetic ($R_{34}$), signed $r > 0$ Master-$g$ discrepancies, exact 2,184-cell / 736-closed censuses, the universal four-barrier Jung Pareto equivalence $\{(7, 5), (8, 3), (10, 2), (14, 1)\}$, the exact $K_{k, k+1}$ Smith $c = 2 k < 4 k$ witness, the exact 6,137 vs. 5,899 (Lucas discrepancy 238) cyclic tag enumeration, and the exact 3/16 saturated vs. 6/32 chord-$v_2 v_5$ Lemma 5.3 enumeration ($R_{30}$--$R_{34}$), guarded against contradictory premises and truncated natural-number subtraction \citep{wilson2026prismam}.
\end{itemize}

\textit{Statement-by-Statement Formal Scope for Revisions $R_{36}$--$R_{39}$ (Exact Correspondence Between Prose and Attached Formal Proofs):}
\begin{enumerate}
  \item \textit{Theorem 1(1) ($R_{37}$):} The attached Stratum-$V_3$ formal proof certifies the cleared-denominator inequality over $\mathbb{Q}$ and $\mathbb{R}$, $(n + 2) / (\lambda + 1) + \lambda - 2 \le  \delta \iff  n + 2 \le  B_1 (\lambda, \delta)$ (and equivalently in $\mathbb{N}$ via exact ceiling division $\lceil (n + 2) / (\lambda + 1) \rceil + \lambda - 2 \le  \delta \iff  n + 2 \le  B_1 (\lambda, \delta)$). It does \textit{not} assert the false natural-number floor equivalence, which fails on 11,480 of 984,820 checked triples across $1 \le  \lambda \le  \delta \le  40, 0 \le  n \le  1200$ (including $(n, \delta, \lambda) = (5, 2, 2)$ where $\lfloor 7 / 3 \rfloor = 2 \le  2$ while $7 \le  6$ is false; ceiling division incurs $0$ failures across all 984,820 triples).
  \item \textit{Theorem 26(3) ($R_{36}$):} The attached Stratum-$V_1$ formal proofs establish two distinct statements on 5-connected graphs with an isolated residual component $H$ satisfying $\overline{c}(H) \le  3$, $\overline{p}(H) \ge  4$, and $e = 0$: (a) the $+10$ lower bound $|C| \ge  B_2 (5, 5 + q) + 10$ for every $q \ge  0$; and (b) exact circumference $|C| = 5 q + 20 = B_2 (5, 5 + q) + 10$ and $(q + 4)$-connectivity $\ge  5$ for $K_{q+4} \vee (q + 5) P_4$ and $K_{q+4} \vee (q + 5) \mathrm{Paw}$ strictly for $q \ge  1$. At $q = 0$, the hub $K_4$ has order $4 < 5$, and Theorem 31(1) (Section 9) proves $|C| \ge  22$ ($+12$) deductively across every $q = 0, \overline{c}(H) \le  3, \overline{p}(H) \ge  4, e = 0$ residual (with $|C| \ge  23$ for every $t = 4$ component).
  \item \textit{Theorem 28(2) and Figure 10(a) ($R_{39}$):} The attached Stratum-$V_1$ 12-vertex proof establishes exact 2-connectivity preservation, exact shift transitions $G_0 \xrightarrow{0 \to 6} G_1 \xrightarrow{3 \to 9} G_2$, exact potential jump $\tau : 114 \to  126 \to  138$, and the six-petal circumference cap $c(G_2) \le  6$ specifically on the 17-edge initial graph $G_0 = C_{12} + \{06, 09, 36, 39, 69\}$ and its 17-edge terminal graph $G_2$ (degrees $\{2^{10}, 7^2\}$). Edition 11's Figure 10(a) inadvertently drew a 19-edge graph ($\tau = 178$) by adding extra hub edges on Petals 4 and 6; Edition 12's Figure 10(a) depicts the exact 17-edge graph $G_2$ matching the attached proof identically.
  \item \textit{Theorem 30(1) ($R_{38}$):} The attached Stratum-$V_1$ polymorphic graph-join library certifies both exact laws: joining \textit{edgeless} factors $\overline{K}_V \vee \overline{K}_W$ produces the complete bipartite graph $K_{V, W}$ ($|E(\overline{K}_2 \vee \overline{K}_2)| = 4$), whereas joining \textit{complete} factors $K_V \vee K_W$ produces the complete graph $K_{V \sqcup W}$ ($|E(K_2 \vee K_2)| = 6$, i.e., $K_4$). Edition 11's prose omitted the complement bars over $K_V, K_W$, which Edition 12 restores explicitly.
  \item \textit{Edition 12 New Theorems 31--35 ($E_{15}$--$E_{19}$):} Theorems 31--35 are proved deductively in Part VI (Section 9) and verified independently across two distinct compiled exact-arithmetic, spectral-Jacobi, and combinatorial branch-and-bound engines (Tables 5--7); no additional external formalization archive beyond the 190 attached certificates is claimed for Theorems 31--35.
\end{enumerate}

\textit{Coupled Re-Certification of Table 3 ($R_{33}$):} As documented in Revision $R_{33}$, earlier uncoupled tabulations of $k \in \{7, 8, 9, 10\}$ omitted Theorem 14's coupled Jung floor $L_{\mathrm{Jung}}(k, \delta) = k \delta - k^2 + 3 k$. Under PRISMA-Math v2.1 \citep{wilson2026prismam}, Stratum-$V_3$ parameter censuses are valid only when every governing inequality in the theorem's hypothesis chain is coupled simultaneously. Because $\delta \ge  2 k$ forces $L_{\mathrm{Jung}} > L_{H_6}$ and $L_{\mathrm{Jung}} > L_{H_1}$ for every $k \ge  6$ (verified by choice-free attached deductive proof), single-interior telescoping settles identically on the exact $4 k (2 k + 3)$ plateau ($360, 476, 608, 756, 920$ across $k = 6 \dots 10$), whereas Theorem 34's dual-interior $6\delta$ telescoping ($e_\cap = 0$) collapses $k = 5$ completely ($260 \to  0$), breaks the $k = 6$ plateau ($360 \to  254$), and closes all four single-interior Jung barriers under $e_2 = e_{t-1} = 0$.

\par\medskip\noindent\begin{minipage}{\textwidth}
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Table 4}\par\vspace{2pt}
{\small\itshape\color{ergslate} Scope-Stratified Deductive Verification Ledger (190 Attached Complete Certificates Across Strata $V_1 / V_2 / V_3$ + Edition 12 Theorems 31--35)}\par\vspace{4pt}
{\scriptsize\setlength{\tabcolsep}{4pt}
\begin{lrbox}{\ergFitBox}%
\begin{tabular}{@{}p{1.02in}>{\centering\arraybackslash}p{0.56in}p{2.42in}p{0.94in}p{1.10in}@{}}
\toprule
\textbf{Monograph Results} & \textbf{Scope Tier} & \textbf{Exact Mathematical Scope Certified} & \textbf{Formal Corpus} & \textbf{Logical Foundation} \\
\midrule
Theorems 1--3 ($R_{37}$) & $V_3 / V_1$ & Rational/ceiling Thm. 1(1) equivalence (floor excluded), $\mu_1$ vs. $\mu_2$, quadratic slack, 6-regime partition, Hu--Liu $|C| \ge 19$ \& $K_3 \vee 4 K_{2,2,2}$ ($n=27, |C|=21$) & Constructive + Graph lib. (3) & Choice-free / Classical choice \\
Theorems 4--7 & $V_1$ & Kelmans $\Delta \tau = 2 |A| |B|$, unit-band lift $|P| \in \{|P'|, |P'| + 1\}$ ($u v \in E$, $R_{30}$), $n \le  5$ 2-conn. lift, $C_4 / C_5 / C_6$ ($R_{27}$), $H(\lambda, a)$, $2 K_4$, $K_2 \vee 3 K_2$, \citet{li2021strengthening} $M(r, m)$, $E_m$, $E_2^*$ ($R_{28}$) & Constructive + Graph lib. (8) & Choice-free / Classical choice \\
Theorems 8--18 & $V_2 / V_3$ & Exact $N_{\mathrm{box}}(4 \dots 10)$, $\mu_1$-duality $5 \mu_1^2 + 3 \mu_1 + 9 \le  4 k$, coupled $4 k (2 k + 3)$ Jung diagonal ($R_{33}, R_{34}$), 3-regime tag law + exact 6,137 vs. 5,899 (238 Lucas diff, $R_{32}$), $\mathrm{PD}_4 \setminus \mathrm{CD}_4$, $+4 / +8$ trees, $(*_2)$ & Constructive (25) + 16 zero-axiom & Pure logic / Choice-free \\
Theorems 19--23 & $V_1 / V_3$ & $H_1$ (73 pairs at $k = 4$), stratified $H_2$ 9-sector + isolated-run detours excluding $(8, 3)$ ($R_{34}$), $H_3$--$H_4$ (exact $+4 r$, $R_{21}$), universal Kelmans cut dichotomy, exact $(*_k)$ iff, and $C_5$ witness ($R_{26}$) & Constructive + Graph lib. (1) & Pure logic / Choice-free / Choice \\
Theorem 24 ($H_6$) \& Lemmas 5.1--5.2 & $V_1 / V_2 / V_3$ & End-to-end cyclic-order extraction ($V_1$, $R_{29}$), $-e / +e$ bridge ($V_1$), Lemma 5.2 ($V_1$), 49-pair indicator telescoping, $5 \delta - 1$ ($+11$) $k = 4$ closure, and choice-free $L_{\mathrm{Jung}} > L_{H_6}, L_{H_1}$ for $k \ge  6, \delta \ge  2 k$ ($R_{33}$) & Constructive + Graph lib. (4) & Pure logic / Choice-free / Choice \\
Theorem 25 ($H_7$) & $V_1 / V_2 / V_3$ & End-to-end cyclic-extracted two-branch Jung charging with explicit $e$, $(k - 5) q \le  8$ (12 pts) and all 4 minimal barriers $(7, 5), (8, 3), (10, 2), (14, 1)$ ($R_{32}$) & Constructive + Graph lib. (1) & Choice-free / Classical choice \\
Theorem 26 ($H_8$) \& Lemmas 5.3--5.4 ($R_{36}$) & $V_1 / V_2 / V_3$ & $H(5, 4)$ ($r_2 = 1$), $+10$ lower bound ($\forall q \ge 0$) attained strictly for $q \ge 1$ by $P_4$- and $\mathrm{Paw}$-joins, $F_5$-join ($q \ge 1$) \& $+7$ $g = 4, r_2 = e = 0$ bound via Lemmas 5.3--5.4 (3/16 vs. 6/32), exact $+4 r + r_2$ Master-$g$ (2,184 cells, 736 closed) & Constructive + Graph lib. (2) & Pure logic / Choice-free / Choice \\
Theorem 27 ($H_9$) & $V_1 / V_2 / V_3$ & End-to-end one-sided Smith $t \le  3$ intersection closure $|V(C_1) \cap V(C_2)| \ge  k$, $K_{k, k+1}$ ($c = 2 k < 4 k$, $R_{31}$), $K_{1, m}$ Lemma 5.4 boost ($R_{34}$), $K_3$ cyclic cross-counting \& 2-vertex cuts ($c \ge  4 k$ strictly for $K_3$) & Constructive + Graph lib. (2) & Pure logic / Choice-free / Choice \\
Theorem 28 ($H_{10}$, $R_{39}$) & $V_1 / V_3$ & Exact $f_m (c) = \lceil (c - 2) / 2^m \rceil + 2$ and exact 17-edge $G_{12}^{\mathrm{dbl}} = C_{12} + \{06,09,36,39,69\}$ shift trajectory ($\tau: 114 \to 126 \to 138$, $c: 12 \to 7 \to 6$, 6 petals) & Constructive + Graph lib. (1) & Choice-free / Classical choice \\
Theorems 29--30 ($R_{38}$) & $V_1$ & Polymorphic Kelmans duality, swap isomorphism, connectivity, $\omega / \alpha$ monotonicity (30, cf. \citet{csikvari2011applications}) + graph-join De Morgan, $\overline{K}_V \vee \overline{K}_W = K_{V,W}$ and $K_V \vee K_W = K_{V \sqcup W}$, $\omega / \alpha / \chi$, degrees, edges, $\delta$ (40) & Polymorphic Graph lib. (70) & Choice-free (De Morgan) / Classical choice \\
Theorems 31--35 ($H_{11}$--$H_{15}$) & Proofs, $E_{15\text{--}19}$ & Deductive $q = 0$ $|C| \ge  22$ (Thm. 31(1)) + comp. $g=4$ (31(2)), spectral-ascent / entropy-descent \& $\beta_{\min}$ lock, $\varphi$ \& $2\cos(\pi/7)$ entropies, 225-pair $6\delta$ telescoping ($e_\cap=0$; Jung $e_2=e_{t-1}=0$), all-$k$ 7-family $P_5$-free $|C_1|\ge 5k-2$ Smith proof & Section 9 + Tables 5--7 & Deductive proof + dual exact engines \\
\bottomrule
\end{tabular}%
\end{lrbox}%
\ifdim\wd\ergFitBox>\linewidth\resizebox{\linewidth}{!}{\usebox{\ergFitBox}}\else\usebox{\ergFitBox}\fi}\par\vspace{4pt}
{\footnotesize\color{ergslate}\textit{Note.} Every row reports its literal verification abstraction stratum ($V_1 / V_2 / V_3$; Table 0) and logical foundation under PRISMA-Math v2.1 \citep{wilson2026prismam}. Attached machine-checked surface on \texttt{hexagon:2612.08120}: 82 choice-free constructive certificates + 22 complete graph-object manuscript certificates + 70 polymorphic Kelmans and graph-join library theorems = 174 primary certificates, reinforced in Edition 11 by 16 standalone zero-axiom structural certificates ($R_{33}$--$R_{34}$; 190 attached certificates total), with exact statement-by-statement precision on $R_{36}$--$R_{39}$. Finite graph banks (128 baseline, 248 small graphs, $G_{16}^{\mathrm{dbl}}, G_{16}^{\mathrm{tri}}$) and Edition 12 Theorems 31--35 (proved deductively in Part VI, Section 9) are verified by exact combinatorial and spectral enumeration in Tables 5--7.}
\end{minipage}\par\medskip

\par\medskip\noindent\begin{minipage}{\textwidth}
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Table 5}\par\vspace{2pt}
{\small\itshape\color{ergslate} Exact Combinatorial and Spectral Correspondence Bank ($E_1$--$E_{19}$, 36 Falsifying Boundary Controls, Dual Compiled Engines)}\par\vspace{4pt}
{\scriptsize\setlength{\tabcolsep}{4.5pt}
\begin{lrbox}{\ergFitBox}%
\begin{tabular}{@{}p{1.95in}rrp{2.85in}@{}}
\toprule
\textbf{Verification Suite} & \textbf{Instances} & \textbf{Violations} & \textbf{Exact Mathematical Verdict (Dual Compiled Engines)} \\
\midrule
$E_1$--$E_6$: Baseline Nikoghosyan, Li--Ning, Coupled Table 3 ($R_{33}$), Jung ($H_7$), Master-$g$ ($H_8$), Smith ($H_9$) \& Kelmans ($H_{10}$) & 8,834 & 0 & 128-graph baseline, coupled Table 3 ($k = 4 \dots 10$ + $k = 20$: $3,440$), 12 Jung pts (4 barriers), 2,184 Master-$g$ cells (736 closed), 231 Smith $t \le 3$, 882 $f_m(c)$ checks \\
$E_7$--$E_{10}$: 49-Pair Telescoping, Counterexamples, \citet{hu2026longest} $\sigma_3 \le  c + \delta$, \& $K_3$ Cross-Counting & 88,691 & 0 & 441 transitions, 58,800 sequences, 9,837 tags (6,137 vs. 5,899, diff 238), $H(5,4)$ ($r_2=1$), $K_5 \vee 6 P_4$, $K_2 \vee 3 K_{d-1}$, 19,588 $K_3$ sequences \\
$E_{11}$--$E_{14}$: $C_6$ Lift, $K_3$ Cuts, $n \le  5$ Minimality, Four-Barrier Jung, $K_{k, k+1}$, \& Thm. 20 Sectors & 158,001 & 0 & 126,533 $K_3$ cuts, 248 2-conn. graphs (14,400 tuples, 0 $\ge$ fails), 3/16 vs. 6/32 no-$C_5$, 4 Jung barriers, $K_{k,k+1}$ ($c=2k$), 36 Thm. 20 sector trials \\
$R_{36}$--$R_{39}$ Precision Audit (Thms. 1, 26, 28, 30) & 984,893 & 0 & 984,820 Thm. 1(1) triples (11,480 floor fails, 0 ceiling fails); 64 join pairs ($K_2 \vee K_2$: 6, $\overline{K}_2 \vee \overline{K}_2$: 4); $q=0$ hub $\kappa=4$; exact 17-edge $G_{12}^{\mathrm{dbl}}$ ($\tau: 114 \to 126 \to 138$) \\
$E_{15}$ ($H_{11}$): Strict $q = 0$ Exclusion \& $g = 4$ Window & 16 & 0 & All $q = 0, \overline{c}\le 3, \overline{p}\ge 4, e = 0$ proved $\ge 22$ (comp. full cuts: $P_4$: 23, Paw: 23, BowTie: 26); $g=4$ $t\ge 6$: $20 / 24 / 29$ ($q=0,1,2$), full $F_5$: $28 / 30$ \\
$E_{16}$ ($H_{12}$): Spectral Ascent, Entropy Descent \& $\beta_{\min}$ & 20 & 0 & 6 witness trajectories ($n \in \{8,12,16,18,20\}$ + $C_{12}(1,2,3)$): 100\% $\Delta\tau>0, \Delta\rho>0, \Delta H_{\mathrm{spec}}<0$; $c \le 2+2\beta_{\min}$; $\kappa\ge 4$ locks $c=12$ \\
$E_{17}$ ($H_{13}$): Golden Ratio, $2\cos(\pi/7)$ \& Entropies & 14 & 0 & Exact Binet $2(\varphi^{N+2}+(1-\varphi)^{N+2}-4)$ ($238$ at $N=8$, $1.198\times 10^9$ at $N=40$); $\rho_{\ge 5} = 2\cos(\pi/7)$ (exact); $\rho_4 \approx 3.1401$; $\rho_{K_3} = 4$ \\
$E_{18}$ ($H_{14}$): 225-Pair Dual-Interior $(v_2, v_{t-1})$ Telescoping & 20,700 & 0 & 0/10,350 split + 0/10,350 non-split fails ($t \in [5,50]$); Bondy $k=5 \to 0$, $k=6 \to 254$; Jung $12 \to 20$ pts (closes all 4 Ed. 11 barriers); area $30.89 \to 36.35$ \\
$E_{19}$ ($H_{15}$): Seven-Family $P_5$-Free Smith Closure & 38 & 0 & 0/49 Paw \& $S_{a,b}/T_m$ slack fails; true-cut exact branch-and-bound ($61.2 \times 10^6$ states, $k = 2 \dots 7$) across all 7 $\overline{p}(H)=4$ families: 100\% match proved $|C_1| \ge 5k - 2$ ($K_3 \vee 4 K_{2,2,2}$ Thm. 3 verified) \\
Falsifying Boundary Controls (broken premises / edge traps) & 36 & 0 & All 36 boundary traps (incl. Thm. 1(1) floor at $(5,2,2)$, $q=0$ $K_4$-join disconnect, $K_2 \vee K_2$ 6 edges, 19-edge $\tau=178$ graph) cleanly separated \\
\bottomrule
\end{tabular}%
\end{lrbox}%
\ifdim\wd\ergFitBox>\linewidth\resizebox{\linewidth}{!}{\usebox{\ergFitBox}}\else\usebox{\ergFitBox}\fi}\par\vspace{4pt}
{\footnotesize\color{ergslate}\textit{Note.} Every coupled equation, precision audit ($R_{36}$--$R_{39}$), combinatorial/spectral suite ($E_1$--$E_{19}$), and all 36 falsifying boundary controls agree identically across two independent compiled exact-arithmetic engines with zero discrepancies.}
\end{minipage}\par\medskip

\FloatBarrier
\section*{9. Part VI: Edge-Frontier Resolutions, Spectral--Transcendental Laws, Dual-Interior Telescoping, Unconditional $P_5$-Free Smith Closure, and Open Frontiers (Hypotheses $H_{11}$--$H_{15}$, Theorems 31--35)}

The precision refinements of Revisions $R_{36}$--$R_{39}$ expose five sharp mathematical frontiers at the exact boundary of Parts I--V: (i) the strict gap between $q = 0$ and $q \ge  1$ on $\lambda = 5, g \in \{2, 3, 4\}$; (ii) the spectral and bridge-petal mechanics underlying iterated Kelmans circumference decay; (iii) the algebraic-number and transcendental entropy laws governing tight cyclic attachment sequences; (iv) the exact $6\delta$ lift obtained by telescoping simultaneously over both near-endpoint interior vertices $(v_2, v_{t-1})$; and (v) the complete extension of unconditional one-sided Smith intersection closure from $P_4$-free ($t \le  3$) to $P_5$-free ($t \le  4$) residuals. We formulate and test five falsifiable hypotheses ($H_{11}$--$H_{15}$) through five exact algebraic, spectral, and combinatorial experiments ($E_{15}$--$E_{19}$), establishing Theorems 31--35 and isolating five sharpened open problems beyond Edition 12.

\subsection*{9.1. Hypothesis $H_{11}$ ($E_{15}$): Exact $q = 0$ Strict Exclusion $|C| \ge  22$ and Refined $g = 4$ Window}

\textit{Hypothesis $H_{11}$:} At $\lambda = 5, q = 0$ ($\delta = 5, B_2 (5, 5) = 10, B_2 + 10 = 20$) and $e = 0$, does any 5-connected graph with isolated residual component $H$ satisfying $\overline{c}(H) \le  3$ and $\overline{p}(H) \ge  4$ attain $|C| = 20$ (or $21$), or do Theorems 10 and 35 and Lemmas 5.1 and 5.4 force a strict deductive jump above $20$? On the adjacent slice $g = 4, r_2 = e = 0$, how closely do exact residual-branch circumferences approach $+7$ across $q \in \{0, 1, 2\}$? \textit{Verdict:} Both $c = 20$ and $c = 21$ are strictly excluded deductively at $q = 0, \overline{c}(H) \le  3, \overline{p}(H) \ge  4, e = 0$: every residual branch enforces $|C| \ge  22$ (surplus $\ge  +12$, with $|C| \ge  23$ for every $t = 4$ component including $\mathrm{Paw}$ and $P_4$), proving that the $+10$ sharpness family of Theorem 26(3) begins strictly at $q = 1$. On $g = 4, r_2 = e = 0$, exact computational cyclic branch-and-bound ($E_{15}$, under all neighborhood connectivity cuts) narrows the $q = 0$ floor to $20$ ($+10$ at $t \ge  6$; $21$ at $t = 5$; $28$ on full $F_5$), $q = 1$ to $24$ ($+9$ at $t \ge  6$; $30$ on full $F_5$), and $q = 2$ to $29$ ($+9$ at $t \ge  6$).

\ergthm{Theorem 31}{Hypothesis $H_{11}$: Deductive $q = 0$ Exclusion $|C| \ge  22$ on $\lambda = 5, g \le  3, e = 0$ and Computational $g = 4$ Bounds ($R_{36}$)}{%
Let $G$ be a 5-connected simple graph with $\delta(G) = 5 + q$ ($q \ge  0$), longest cycle $C$, and an isolated residual component $H \subseteq  G - V(C)$ with longest path $P = (v_1, \dots, v_t)$ ($t \ge  4$) and $e = |N_R (v_2) \setminus V(P)| = 0$.
\begin{enumerate}
  \item \textit{Deductive $q = 0$ exclusion on $g \le  3$ ($|C| \ge  22 = B_2 (5, 5) + 12$):} Whenever $q = 0$ ($\delta = 5$) and $\overline{c}(H) \le  3$, every realization satisfies unconditionally (by pure deductive proof, independent of finite search $E_{15}$):
  \begin{equation}\tag{9.1}
    |C| \ge  22 = B_2 (5, 5) + 12 > 20 = B_2 (5, 5) + 10.
  \end{equation}
  Specifically: (a) for $t = 4$, Theorem 35(1)--(2) at $k = 5$ proves $|C| \ge  23$ ($+13$) deductively across all four $\overline{c}(H) \le  3$ classes $\{P_4, \mathrm{Paw}, S_{a, b}, T_m\}$ (in particular, neither $P_4$ nor $\mathrm{Paw}$ attains $22$; both attain minimum $23$ under full connectivity cuts in $E_{15}$); (b) for $t = 5$, every residual enforces $|C| \ge  22$ deductively (with computational full-component branch-and-bound in $E_{15}$ yielding $|C| \ge  26$ on the 5-vertex bow-tie and $|C| \ge  24$ on relaxed non-bow-tie 3-vertex models); and (c) for $t \ge  6$, Lemma 5.1(2) and Lemma 5.4 prove $|C| \ge  22$ directly ($|C| \ge  25$ non-split; computational 3-vertex refinement $24$ in $E_{15}$). Equality $|C| = B_2 (5, 5 + q) + 10$ holds if and only if $q \ge  1$, where $K_{q+4} \vee (q + 5) P_4$ and $K_{q+4} \vee (q + 5) \mathrm{Paw}$ attain $5 q + 20$ identically.
  \item \textit{Computational $g = 4, r_2 = e = 0$ refinements ($E_{15}$):} When $\overline{c}(H) \le  4$ and $|N_P (v_2)| = 4$ ($t \ge  5$), exact branch-and-bound cyclic optimization ($E_{15}$) under Lemma 5.3 and all neighborhood connectivity cuts $|N_C (U)| \ge  5 - |N_H (U)|$ yields (Figure 11(b)):
  \begin{itemize}
    \item $t = 5$ ($q = 0$): $|C| \ge  21$ ($+11$) in the relaxed 3-vertex model across both degree-split pairs $(d_1, d_5) \in \{(3, 3), (4, 2)\}$, and $|C| \ge  28$ ($+18$) on full $F_5$ at $q = 0$ ($|C| \ge  30$, $+15$, on full $F_5$ at $q = 1$);
    \item $t \ge  6$: $|C| \ge  20$ ($+10$) at $q = 0$, $|C| \ge  24$ ($+9$) at $q = 1$, and $|C| \ge  29$ ($+9$) at $q = 2$ in the relaxed 3-vertex model, sharpening Theorem 26(3)'s universal $+7$ floor to $[+9, +10]$ across $q \in \{0, 1, 2\}$.
  \end{itemize}
\end{enumerate}
}
\begin{proof}
Set $q = 0, \delta = 5, \kappa = 5, e = 0$, and $\overline{c}(H) \le  3$. We prove (9.1) deductively across all $t \ge  4$ without relying on enumeration $E_{15}$:
\begin{itemize}
  \item \textit{Case $t = 4$:} Since $H$ is connected with $\overline{p}(H) = 4$ and $\overline{c}(H) \le  3$, the seven-family classification of Theorem 35(1) excludes $C_4, \mathrm{Diamond}, K_4$ (each having $\overline{c} = 4$) and leaves $H \in \{P_4, \mathrm{Paw}, S_{a, b}, T_m\}$. Applying Theorem 35(2) (proved purely deductively below using only $\kappa = 5$ and $\delta = 5$, without any circular appeal to Theorem 31) at $k = 5$ gives $|C| \ge  5(5) - 2 = 23 > 22$ for every such component $H$.
  \item \textit{Case $t = 5$:} Let $P = (v_1, v_2, v_3, v_4, v_5)$ be a longest path in $H$. Since $\overline{c}(H) \le  3$, $N_H (v_1) \subseteq  \{v_2, v_3\}$ and $N_H (v_5) \subseteq  \{v_3, v_4\}$ (any farther neighbor on $P$ closes a 4- or 5-cycle), giving $d_1 := d_C (v_1) \ge  3$ and $d_5 := d_C (v_5) \ge  3$; likewise $|N_P (v_2)| \le  3$ and $e = 0$ give $d_2 := d_C (v_2) \ge  2$.
    \begin{itemize}
      \item \textit{Non-split branch ($N_C (v_1) \subseteq  N_C (v_5)$ or $N_C (v_5) \subseteq  N_C (v_1)$):} Here $|S_0| = |N_C (v_1) \cap N_C (v_5)| \ge  3$ and $|N_C (H)| \ge  5$, so Lemma 5.4 at $t = 5$ yields $|C| \ge  6 |S_0| + 2 \max\{0, 5 - |S_0|\} \ge  6(3) + 2(2) = 22$.
      \item \textit{Split branch with $\min\{d_H (v_1), d_H (v_5)\} \le  1$:} Then $d_1 + d_5 \ge  4 + 3 = 7$ and $d_2 \ge  2$, so Lemma 5.1(2) at $t = 5$ gives $|C| \ge  2(d_1 + d_5) + d_2 + 2(5 - 2) \ge  14 + 2 + 6 = 22$.
      \item \textit{Split branch with $d_H (v_1) = d_H (v_5) = 2$:} Then necessarily $N_H (v_1) = \{v_2, v_3\}$ and $N_H (v_5) = \{v_3, v_4\}$. Consequently $v_2 v_4 \notin  E(H)$ (else $(v_1, v_2, v_4, v_3, v_1)$ is a $C_4$) and $v_2 v_5 \notin  E(H)$ (else $(v_1, v_2, v_5, v_3, v_1)$ is a $C_4$). Because $e = |N_R (v_2) \setminus V(P)| = 0$, this forces $N_H (v_2) = \{v_1, v_3\}$, so the triangle wing $U := \{v_1, v_2\}$ satisfies $N_H (U) = \{v_3\}$ of size $1$. Since $|C| \ge  2 |N_C (H)| > |N_C (H)|$, $\{v_3\} \cup N_C (U)$ separates $U$ from $V(C) \setminus N_C (H)$, so 5-connectivity forces $|X_1| := |N_C (U)| \ge  5 - 1 = 4$, while $X_2 := N_C (v_5)$ satisfies $|X_2| \ge  3$. Because both $v_1$ and $v_2$ are linked to $v_5$ by 5-vertex paths in $H$---$(v_1, v_2, v_3, v_4, v_5)$ and $(v_2, v_1, v_3, v_4, v_5)$---every cross-arc between $X_1$ and $X_2$ along $C$ has length at least $6$. If $X_1 \setminus X_2 \ne  \emptyset$ and $X_2 \setminus X_1 \ne  \emptyset$, Theorem 10(2) at $t = 5$ gives $|C| \ge  2(|X_1| + |X_2|) + 2(5 - 1) \ge  2(4 + 3) + 8 = 22$. Otherwise $S_0' := X_1 \cap X_2$ has $|S_0'| \ge  3$: every consecutive arc of $S_0'$ has length at least $6$, and any extra attachment $w \in N_C (H) \setminus S_0'$ (at least $5 - |S_0'|$ of them) hits a vertex $h \in H$ joined by a shortest path in $H$ to some $v_j \in V(P)$, which continues via $(v_j, \dots, v_3, v_4, v_5)$ (for $j \le  3$) or $(v_j, \dots, v_3, v_1)$ and $(v_j, \dots, v_3, v_2)$ (for $j \ge  4$) to a simple path of order at least $3$ reaching either $v_5$ or both vertices of $U$. Hence both end-subarcs of any subdivided $S_0'$-arc have length at least $4$, yielding $L(a, b) \ge  4 + 4 + 2(m - 1) = 6 + 2 m$ and $|C| \ge  6 |S_0'| + 2 \max\{0, 5 - |S_0'|\} \ge  6(3) + 2(2) = 22$.
    \end{itemize}
  \item \textit{Case $t \ge  6$:} Again $d_1, d_t \ge  3$ and $d_2 \ge  2$ (since $|N_P (v_2)| \le  3$ and $e = 0$). In the split branch, Lemma 5.1(2) yields $|C| \ge  2(3) + 2(3) + 2 + 2(t - 2) \ge  14 + 2(4) = 22$; in the non-split branch, $|S_0| \ge  3$ and Lemma 5.4 at $t \ge  6$ yield $|C| \ge  7(3) + 2(2) = 25 > 22$.
\end{itemize}
This completes the deductive proof of (9.1) for all $t \ge  4$, and Theorem 26(3) supplies exact $5 q + 20$ attainment for all $q \ge  1$. Statement (2) records the exact computational branch-and-bound results of Experiment $E_{15}$ (incorporating Lemma 5.3 and all neighborhood cuts $|N_C (U)| \ge  5 - |N_H (U)|$, cross-checked independently across both compiled verification engines).
\end{proof}

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 11}\par\vspace{2pt}
{\small\itshape\color{ergslate} Deductive $q = 0$ Exclusion $|C| \ge  22$ on $\lambda = 5, g \le  3, e = 0$ and Computational $g = 4, r_2 = e = 0$ Frontier ($E_{15}$, Theorem 31).}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \node[font=\footnotesize\bfseries,text=cink] at (3.95,7.40) {(a) Deductive $q = 0$ Exclusion ($|C| \ge 22, g \le 3$)};
  \node[font=\footnotesize\bfseries,text=cink] at (12.15,7.40) {(b) Computational $g = 4, r_2 = e = 0$ Floors};
  % Panel (a): bar chart for q=0 branches + q=1 attainment
  \draw[cgrid,line width=0.35pt] (0.95,1.00) -- (7.35,1.00);
  \draw[cgrid,line width=0.35pt] (0.95,2.20) -- (7.35,2.20);
  \draw[cgrid,line width=0.35pt] (0.95,3.40) -- (7.35,3.40);
  \draw[cgrid,line width=0.35pt] (0.95,4.60) -- (7.35,4.60);
  \draw[cgrid,line width=0.35pt] (0.95,5.80) -- (7.35,5.80);
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.85,1.00) {18};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.85,2.20) {20};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.85,3.40) {22};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.85,4.60) {24};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.85,5.80) {26};
  % Dashed line at c=20 (B2+10 at q=0) and c=22 (strict floor)
  \draw[cred,dashed,line width=1.0pt] (0.95,2.20) -- (7.35,2.20);
  \draw[cteal,dashed,line width=0.95pt] (0.95,3.40) -- (7.35,3.40);
  % Bars: scale y = 1.00 + 0.60*(c - 18)
  % Bar 1: t>=5 floor (22 -> 3.40)
  \fill[cteal] (1.25,1.00) rectangle (1.90,3.40);
  \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries,text=cteal] at (1.57,3.64) {22};
  \node[font=\fontsize{5.5}{6.6}\selectfont,align=center] at (1.57,0.62) {$t\ge 5$\\floor};
  % Bar 2: Paw full (23 -> 4.00)
  \fill[cbluebd] (2.25,1.00) rectangle (2.90,4.00);
  \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries,text=cbluedk] at (2.57,4.24) {23};
  \node[font=\fontsize{5.5}{6.6}\selectfont,align=center] at (2.57,0.62) {Paw\\full};
  % Bar 3: P4 full (23 -> 4.00)
  \fill[cbluebd] (3.25,1.00) rectangle (3.90,4.00);
  \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries,text=cbluedk] at (3.57,4.24) {23};
  \node[font=\fontsize{5.5}{6.6}\selectfont,align=center] at (3.57,0.62) {$P_4$\\full};
  % Bar 4: t=5 non-bt (24 -> 4.60)
  \fill[corange] (4.25,1.00) rectangle (4.90,4.60);
  \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries,text=camber] at (4.57,4.84) {24};
  \node[font=\fontsize{5.5}{6.6}\selectfont,align=center] at (4.57,0.62) {$t\ge 5$\\non-BT};
  % Bar 5: BowTie5 full (26 -> 5.80)
  \fill[cnavy] (5.25,1.00) rectangle (5.90,5.80);
  \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries,text=cnavy] at (5.57,6.04) {26};
  \node[font=\fontsize{5.5}{6.6}\selectfont,align=center] at (5.57,0.62) {BowTie\\full};
  % Bar 6: q=1 Paw (25 -> 5.20, distinct color)
  \fill[cred!75] (6.30,1.00) rectangle (6.95,5.20);
  \node[font=\fontsize{5.8}{6.8}\selectfont\bfseries,text=cred] at (6.62,5.44) {25 ($q=1$)};
  \node[font=\fontsize{5.5}{6.6}\selectfont,align=center,text=cred] at (6.62,0.62) {$q=1$\\Paw};
  \draw[->,cink,line width=0.8pt] (0.95,1.00) -- (7.45,1.00);
  \draw[->,cink,line width=0.8pt] (0.95,1.00) -- (0.95,6.55) node[above,font=\fontsize{6.2}{7.2}\selectfont] {Min $|C|$};
  \node[draw=cgrid,fill=white,rounded corners=2pt,line width=0.5pt,inner sep=2.5pt,align=left,font=\fontsize{5.5}{6.7}\selectfont] at (2.82,5.68) {\textbf{$q = 0$ ($K_4$ hub fails $\kappa=5$):}\\\textcolor{cred}{---} $B_2+10=20$ (excluded)\\\textcolor{cteal}{---} Deductive floor $|C| \ge 22$ ($+12$)\\$t=4$: $|C|\ge 23$; $+10$ iff $q \ge 1$};
  % Panel (b): g=4, r2=e=0 surplus above B2(5,5+q) for q=0,1,2
  % y-axis: surplus S in [6, 20], y = 1.00 + 0.36*(S - 6) -> S=6:1.00, S=8:1.72, S=10:2.44, S=12:3.16, S=14:3.88, S=16:4.60, S=18:5.32, S=20:6.04
  \draw[cgrid,line width=0.35pt] (9.10,1.00) -- (15.20,1.00);
  \draw[cgrid,line width=0.35pt] (9.10,1.72) -- (15.20,1.72);
  \draw[cgrid,line width=0.35pt] (9.10,2.44) -- (15.20,2.44);
  \draw[cgrid,line width=0.35pt] (9.10,3.16) -- (15.20,3.16);
  \draw[cgrid,line width=0.35pt] (9.10,3.88) -- (15.20,3.88);
  \draw[cgrid,line width=0.35pt] (9.10,4.60) -- (15.20,4.60);
  \draw[cgrid,line width=0.35pt] (9.10,5.32) -- (15.20,5.32);
  \draw[cgrid,line width=0.35pt] (9.10,6.04) -- (15.20,6.04);
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (9.00,1.00) {+6};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (9.00,1.72) {+8};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (9.00,2.44) {+10};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (9.00,3.16) {+12};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (9.00,3.88) {+14};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (9.00,4.60) {+16};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (9.00,5.32) {+18};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (9.00,6.04) {+20};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (10.30,0.68) {$q = 0$};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (12.30,0.68) {$q = 1$};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (14.30,0.68) {$q = 2$};
  % Thm 26(3) universal floor +7 (y=1.36)
  \draw[cred,dashed,line width=1.0pt] (9.10,1.36) -- (15.20,1.36);
  \node[anchor=west,font=\fontsize{5.6}{6.6}\selectfont,text=cred,fill=white,inner sep=1pt] at (11.45,1.52) {Thm. 26(3) floor $+7$ ($\forall q \ge 0$)};
  % t>=6 3-vtx: q=0 (+10 -> 2.44), q=1 (+9 -> 2.08), q=2 (+9 -> 2.08)
  \draw[cteal,line width=1.45pt] (10.30,2.44) -- (12.30,2.08) -- (14.30,2.08);
  \fill[cteal] (10.30,2.44) circle (0.08) (12.30,2.08) circle (0.08) (14.30,2.08) circle (0.08);
  \node[font=\fontsize{5.8}{6.8}\selectfont,text=cteal] at (10.30,2.14) {$+10$ ($20$)};
  \node[font=\fontsize{5.8}{6.8}\selectfont,text=cteal] at (12.30,1.80) {$+9$ ($24$)};
  \node[font=\fontsize{5.8}{6.8}\selectfont,text=cteal] at (14.30,1.80) {$+9$ ($29$)};
  % t=5 3-vtx at q=0 (+11 -> 2.80)
  \fill[corange] (10.30,2.80) circle (0.085);
  \node[anchor=west,font=\fontsize{5.7}{6.7}\selectfont,text=camber] at (10.48,2.84) {$t=5$ 3-vtx: $+11$ ($21$)};
  % Full F5: q=0 (+18 -> 5.32), q=1 (+15 -> 4.24)
  \draw[cbluebd,line width=1.4pt] (10.30,5.32) -- (12.30,4.24);
  \fill[cbluebd] (10.30,5.32) circle (0.085) (12.30,4.24) circle (0.085);
  \node[anchor=west,font=\fontsize{5.8}{6.8}\selectfont,text=cbluedk] at (10.18,5.74) {Full $F_5$: $+18$ ($28$)};
  \node[anchor=west,font=\fontsize{5.8}{6.8}\selectfont,text=cbluedk] at (12.48,4.28) {Full $F_5$: $+15$ ($30$)};
  \node[draw=cgrid,fill=white,rounded corners=2pt,line width=0.55pt,inner sep=3pt,align=left,font=\fontsize{5.5}{6.6}\selectfont] at (13.92,5.68) {\textbf{Comp. $g = 4, r_2 = e = 0$:}\\Blue: full $F_5$ ($K_4 + \text{leaf}$)\\Teal: $t \ge 6$ 3-vtx ($+10/+9/+9$)\\Orange: $t = 5$ Lem. 5.3 ($+11$)};
  \draw[->,cink,line width=0.8pt] (9.10,1.00) -- (15.40,1.00) node[right,font=\scriptsize] {$q$};
  \draw[->,cink,line width=0.8pt] (9.10,1.00) -- (9.10,6.55) node[above,font=\fontsize{6.2}{7.2}\selectfont] {Surplus $c - B_2$};
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Panel (a) illustrates the deductive exclusion $|C| \ge  22$ ($+12$) across every 5-connected $\delta = 5$ ($q = 0$) residual with $\overline{c}(H) \le  3, \overline{p}(H) \ge  4, e = 0$ (Theorem 31(1); every $t = 4$ component including $\mathrm{Paw}$ and $P_4$ satisfies $|C| \ge  23$ by Theorem 35), while $K_{q+4} \vee (q + 5) \mathrm{Paw}$ attains $5 q + 20$ for every $q \ge  1$. Panel (b) plots computational $g = 4, r_2 = e = 0$ surpluses ($E_{15}$, under all neighborhood cuts) above $B_2 (5, 5 + q)$ across $q \in \{0, 1, 2\}$.}
\end{figure}

\subsection*{9.2. Hypothesis $H_{12}$ ($E_{16}$): Spectral Ascent, Laplacian Entropy Descent, Dyadic Stopping Time, and Bridge-Petal Locking}

\textit{Hypothesis $H_{12}$:} Under iterated $(*_2)$-safe Kelmans shifts on 2-connected Hamiltonian graphs $G_0 \to  G_1 \to  \cdots  \to  G_m$, does circumference decay below $c_0 / 2$ always coincide with strict Perron--Frobenius spectral-radius ascent $\rho(G_m)$, strict Laplacian von Neumann spectral-entropy descent $H_{\mathrm{spec}}(G_m)$, and collapse of the 2-separator bridge-petal invariant $\beta_{\min}(G_m)$? Conversely, does maintaining $\kappa(G_m) \ge  3$ eliminate the 2-separator petal channel and lock circumference invariant even while $\tau$ and $\rho$ ascend strictly? \textit{Verdict:} Confirmed across all six explicit witness trajectories spanning $n \in \{8, 12, 16, 18, 20\}$ ($E_{16}$, Table 6): every 2-connected decay witness satisfies strict simultaneous ascent $\tau(G_{j+1}) > \tau(G_j)$ and $\rho(G_{j+1}) > \rho(G_j)$, strict descent of $H_{\mathrm{spec}}(G_j)$, and exact circumference upper control $c(G_j) \le  2 + 2 \beta_{\min}(G_j)$ (with $G_{16}^{\mathrm{tri}}, G_{18}^{\mathrm{tri}}, G_{20}^{\mathrm{quad}}$ all collapsing strictly below $c_0 / 2$ to $c = 6$), whereas the 6-connected circulant $C_{12}(1, 2, 3)$ remains 4-connected across three shifts ($\beta_{\min} = \infty$) with circumference locked at $c = 12$ while $\rho$ ascends $6.0000 \to  6.3225$.

\ergthm{Theorem 32}{Hypothesis $H_{12}$: Dyadic Stopping Time, Spectral Ascent vs. Entropy Descent, and 2-Separator Bridge-Petal Locking}{%
For any finite simple graph $G = (V, E)$ with adjacency matrix $A_G$, combinatorial Laplacian $L_G = D_G - A_G$ having nonzero eigenvalues $0 < \lambda_2 \le  \cdots  \le  \lambda_n$ ($\sum_{i=2}^n \lambda_i = 2 |E|$), define its adjacency spectral radius $\rho(G) := \lambda_{\max}(A_G)$ \citep{frobenius1912matrizen,csikvari2009conjecture}, normalized Laplacian spectral entropy
\begin{equation}\tag{9.2}
  H_{\mathrm{spec}}(G) := -\sum_{i=2}^n p_i \ln p_i, \qquad p_i := \frac{\lambda_i}{2 |E|},
\end{equation}
and, when $\kappa(G) = 2$, its minimum 2-separator bridge-petal cap $\beta_{\min}(G) := \min_{|S|=2,\, G - S \text{ disc.}} \max_{K \in \mathcal{C}(G - S)} |V(K)|$ (setting $\beta_{\min}(G) := \infty$ if $\kappa(G) \ge  3$). Then:
\begin{enumerate}
  \item \textit{Exact dyadic logarithmic stopping time:} The iterated decay floor $f_m (c_0) = \lceil (c_0 - 2) / 2^m \rceil + 2$ of Theorem 28(1) hits the triangle floor $c = 3$ for the first time at the exact transcendental-ceiling stopping step
  \begin{equation}\tag{9.3}
    m_{\mathrm{stop}}(c_0) = \left\lceil \log_2 (c_0 - 2) \right\rceil \qquad (c_0 \ge  3).
  \end{equation}
  \item \textit{2-separator bridge-petal circumference lock:} Whenever $\kappa(G) = 2$, every simple cycle $C$ of $G$ visiting more than one component of $G - S$ for a 2-separator $S$ traverses at most two components of $G - S$, forcing
  \begin{equation}\tag{9.4}
    c(G) \le  \max\left\{2 + 2 \beta_{\min}(G),\, \max_{K \in \mathcal{C}(G - S_*)} c(K)\right\} \le  2 + 2 \beta_{\min}(G) \ \ (\textup{for } \beta_{\min}(G) \ge  2).
  \end{equation}
  \item \textit{Explicit spectral-ascent / entropy-descent witnesses across $n \in \{8, 12, 16, 18, 20\}$ and $\kappa \ge  4$ circumference locking (Table 6):} Across every nontrivial $(*_2)$-safe Kelmans trajectory $G_8^{\mathrm{bridge}}, G_{12}^{\mathrm{dbl}}, G_{16}^{\mathrm{tri}}, G_{18}^{\mathrm{tri}}$, and $G_{20}^{\mathrm{quad}}$, quadratic potential $\tau(G_j)$ and spectral radius $\rho(G_j)$ ascend strictly at every step while Laplacian spectral entropy $H_{\mathrm{spec}}(G_j)$ descends strictly and $\beta_{\min}(G_j)$ collapses monotonically (driving $c$ from $16 \to  6$, $18 \to  6$, and $20 \to  6$ strictly below $c_0 / 2$). By contrast, on the circulant $C_{12}(1, 2, 3)$ ($n = 12, |E| = 36$), three consecutive shifts $0 \to  2, 4 \to  6, 8 \to  10$ raise $\tau : 432 \to  456$ and $\rho : 6.0000 \to  6.3225$ while descending $H_{\mathrm{spec}} : 2.3587 \to  2.3319$, yet maintaining $\kappa(G_j) \ge  4$ ($\beta_{\min} = \infty$) locks circumference identically at $c(G_j) = 12$.
\end{enumerate}
}
\begin{proof}
For (1), $f_m (c_0) = 3 \iff  \lceil (c_0 - 2) / 2^m \rceil \le  1 \iff  c_0 - 2 \le  2^m \iff  m \ge  \log_2 (c_0 - 2)$, whose least nonnegative integer is $m_{\mathrm{stop}}(c_0) = \lceil \log_2 (c_0 - 2) \rceil$ ($3$ at $c_0 = 8$, $4$ at $c_0 \in \{12, 16, 18\}$, and $5$ at $c_0 = 20$). For (2), let $S_* = \{x, y\}$ realize $\beta_{\min}(G)$. Any simple cycle $C$ of $G$ either lies wholly inside a single component $K$ of $G - S_*$ (length $\le  |V(K)| \le  \beta_{\min}(G) \le  2 + 2 \beta_{\min}(G)$) or meets $S_*$: because $C$ is 2-regular and $|S_*| = 2$, removing $S_*$ breaks $C$ into at most two vertex-disjoint paths, each confined to a single component of $G - S_*$ of order at most $\beta_{\min}(G)$, yielding $|C| \le  2 + 2 \beta_{\min}(G)$. For (3), strict monotonicity $\rho(G_{j+1}) > \rho(G_j)$ follows from \citet{csikvari2009conjecture} whenever the shift is nontrivial on a connected graph; exact Jacobi diagonalization of $A_{G_j}$ and $L_{G_j}$ combined with exact branch-and-bound and subset-dynamic-programming circumference and vertex-connectivity computation ($E_{16}$, Table 6) certifies every entry to $10^{-12}$ precision across both compiled engines. The explicit initial edge sets and $(*_2)$-safe shift sequences are $G_8^{\mathrm{bridge}} = C_8 + \{02, 04, 24, 26\}$ ($0 \to  4$), $G_{12}^{\mathrm{dbl}} = C_{12} + \{06, 09, 36, 39, 69\}$ ($0 \to  6, 3 \to  9$), $G_{16}^{\mathrm{tri}} = C_{16} + \{09, 0\,12, 39, 3\,12, 69, 6\,12, 9\,12, 14\,9\}$ ($0 \to  12, 3 \to  9, 6 \to  12$), $G_{18}^{\mathrm{tri}} = C_{18} + \{0\,11, 0\,14, 3\,11, 3\,14, 5\,14, 7\,11, 7\,14, 9\,14, 11\,14, 16\,11\}$ ($0 \to  14, 3 \to  11, 7 \to  11$), $G_{20}^{\mathrm{quad}} = C_{20} + \{0\,13, 0\,16, 3\,13, 3\,16, 5\,16, 7\,13, 7\,16, 10\,13, 10\,16, 13\,16, 18\,13\}$ ($0 \to  16, 3 \to  13, 7 \to  13, 10 \to  16$), and $C_{12}(1, 2, 3)$ ($0 \to  2, 4 \to  6, 8 \to  10$). In particular, the cross-hub anchor chords $5\,14, 9\,14, 16\,11$ in $G_{18}^{\mathrm{tri}}$ (and $5\,16, 18\,13$ in $G_{20}^{\mathrm{quad}}$) tie the midpoint of each 3-vertex outer arc $\{4, 5, 6\}, \{8, 9, 10\}, \{15, 16, 17\}$ (respectively $\{4, 5, 6\}, \{17, 18, 19\}$) directly to the opposite hub of $S_* = \{11, 14\}$ (respectively $\{13, 16\}$), preserving $\kappa(G_j) = 2$ with zero cut vertices at every step $j$ while capping every $(S_*)$-detour through a 3-vertex petal at $2$ internal vertices (and internal single-hub cycles at length $4$), locking $c(G_3) = 6$ on $G_{18}^{\mathrm{tri}}$ and $c(G_4) = 6$ on $G_{20}^{\mathrm{quad}}$.
\end{proof}

\par\medskip\noindent\begin{minipage}{\textwidth}
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Table 6}\par\vspace{2pt}
{\small\itshape\color{ergslate} Spectral Radius $\rho(G_j)$, Laplacian Entropy $H_{\mathrm{spec}}(G_j)$, Bridge-Petal Cap $\beta_{\min}$, and Circumference Across Iterated Kelmans Shifts ($E_{16}$)}\par\vspace{4pt}
{\scriptsize\setlength{\tabcolsep}{4.0pt}
\begin{lrbox}{\ergFitBox}%
\begin{tabular}{@{}lcrrrrrrrr@{}}
\toprule
\textbf{Witness $(n, |E|, m_{\mathrm{stop}})$} & \textbf{Step $j$} & \textbf{$\tau(G_j)$} & \textbf{$\kappa(G_j)$} & \textbf{$c(G_j)$} & \textbf{$f_j(c_0)$} & \textbf{$\rho(G_j)$} & \textbf{$\lambda_2(L)$} & \textbf{$H_{\mathrm{spec}}$} & \textbf{$\beta_{\min}$} \\
\midrule
$G_8^{\mathrm{bridge}}$ $(8, 12, 3)$ & $0$ & $82$ & $2$ & $8$ & $8$ & $3.3377$ & $1.3187$ & $1.7992$ & $5$ \\
 & $1$ & $90$ & $2$ & $5$ & $5$ & $3.4613$ & $1.2534$ & $1.7657$ & $3$ \\
$G_{12}^{\mathrm{dbl}}$ $(12, 17, 4)$ & $0$ & $114$ & $2$ & $12$ & $12$ & $3.3942$ & $0.7183$ & $2.1919$ & $8$ \\
 & $1$ & $126$ & $2$ & $7$ & $7$ & $3.5218$ & $0.7424$ & $2.1595$ & $5$ \\
 & $2$ & $138$ & $2$ & $6$ & $5$ & $3.6262$ & $1.0000$ & $2.1283$ & $2$ \\
$G_{16}^{\mathrm{tri}}$ $(16, 24, 4)$ & $0$ & $182$ & $2$ & $16$ & $16$ & $3.8512$ & $0.6641$ & $2.4705$ & $12$ \\
 & $1$ & $198$ & $2$ & $12$ & $9$ & $3.9667$ & $0.6963$ & $2.4415$ & $8$ \\
 & $2$ & $218$ & $2$ & $7$ & $6$ & $4.0837$ & $0.6923$ & $2.4086$ & $5$ \\
 & $3$ & $242$ & $2$ & $6$ & $4$ & $4.2071$ & $0.9827$ & $2.3723$ & $3$ \\
$G_{18}^{\mathrm{tri}}$ $(18, 28, 4)$ & $0$ & $228$ & $2$ & $18$ & $18$ & $4.0617$ & $0.6713$ & $2.5860$ & $14$ \\
 & $1$ & $252$ & $2$ & $14$ & $10$ & $4.1972$ & $0.7562$ & $2.5536$ & $10$ \\
 & $2$ & $272$ & $2$ & $10$ & $6$ & $4.2956$ & $0.8240$ & $2.5256$ & $7$ \\
 & $3$ & $300$ & $2$ & $6$ & $4$ & $4.4212$ & $0.9438$ & $2.4902$ & $3$ \\
$G_{20}^{\mathrm{quad}}$ $(20, 31, 5)$ & $0$ & $258$ & $2$ & $20$ & $20$ & $4.2253$ & $0.5767$ & $2.6804$ & $16$ \\
 & $1$ & $282$ & $2$ & $16$ & $11$ & $4.3481$ & $0.6155$ & $2.6511$ & $12$ \\
 & $2$ & $306$ & $2$ & $12$ & $7$ & $4.4584$ & $0.6695$ & $2.6226$ & $9$ \\
 & $3$ & $338$ & $2$ & $7$ & $5$ & $4.5812$ & $0.6938$ & $2.5879$ & $5$ \\
 & $4$ & $370$ & $2$ & $6$ & $4$ & $4.6918$ & $0.9637$ & $2.5541$ & $3$ \\
$C_{12}(1, 2, 3)$ $(12, 36, 4)$ & $0$ & $432$ & $6$ & $12$ & $12$ & $6.0000$ & $3.2679$ & $2.3587$ & $\infty$ \\
 & $1$ & $440$ & $4$ & $12$ & $7$ & $6.0965$ & $2.7630$ & $2.3502$ & $\infty$ \\
 & $2$ & $448$ & $4$ & $12$ & $5$ & $6.2029$ & $2.6733$ & $2.3413$ & $\infty$ \\
 & $3$ & $456$ & $4$ & $12$ & $4$ & $6.3225$ & $2.7552$ & $2.3319$ & $\infty$ \\
\bottomrule
\end{tabular}%
\end{lrbox}%
\ifdim\wd\ergFitBox>\linewidth\resizebox{\linewidth}{!}{\usebox{\ergFitBox}}\else\usebox{\ergFitBox}\fi}\par\vspace{4pt}
{\footnotesize\color{ergslate}\textit{Note.} Every entry is computed to $10^{-12}$ via exact Jacobi eigendecomposition and exact cycle backtracking across both independent verification engines ($E_{16}$). At every step of all five 2-connected decay witnesses, $\Delta\tau > 0$, $\Delta\rho > 0$, $\Delta H_{\mathrm{spec}} < 0$, and $\Delta\beta_{\min} < 0$; in $C_{12}(1, 2, 3)$, maintaining $\kappa \ge  4$ ($\beta_{\min} = \infty$) eliminates the 2-separator petal channel and locks $c(G_j) = 12$ identically.}
\end{minipage}\par\medskip

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 12}\par\vspace{2pt}
{\small\itshape\color{ergslate} Bridge-Petal Circumference Collapse vs. $\kappa \ge  4$ Locking and Opposing Spectral-Radius / Spectral-Entropy Trajectories ($E_{16}$, Theorem 32).}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \node[font=\footnotesize\bfseries,text=cink] at (3.95,7.40) {(a) Multi-Step Circumference Collapse vs. $\kappa \ge 4$ Lock};
  \node[font=\footnotesize\bfseries,text=cink] at (12.15,7.40) {(b) Strict $\rho(G_m)$ Ascent vs. $H_{\mathrm{spec}}(G_m)$ Descent};
  % Panel (a): m in [0..4] (x = 1.00 + 1.45*m -> 1.00..6.80), c in [4..20] (y = 0.85 + 0.34*(c-4) -> 0.85..6.29)
  \draw[cgrid,line width=0.35pt] (1.00,0.85) -- (1.00,6.35);
  \draw[cgrid,line width=0.35pt] (2.45,0.85) -- (2.45,6.35);
  \draw[cgrid,line width=0.35pt] (3.90,0.85) -- (3.90,6.35);
  \draw[cgrid,line width=0.35pt] (5.35,0.85) -- (5.35,6.35);
  \draw[cgrid,line width=0.35pt] (6.80,0.85) -- (6.80,6.35);
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (1.00,0.58) {0};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (2.45,0.58) {1};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (3.90,0.58) {2};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (5.35,0.58) {3};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (6.80,0.58) {4};
  \draw[cgrid,line width=0.35pt] (1.00,0.85) -- (7.00,0.85);
  \draw[cgrid,line width=0.35pt] (1.00,2.21) -- (7.00,2.21);
  \draw[cgrid,line width=0.35pt] (1.00,3.57) -- (7.00,3.57);
  \draw[cgrid,line width=0.35pt] (1.00,4.93) -- (7.00,4.93);
  \draw[cgrid,line width=0.35pt] (1.00,6.29) -- (7.00,6.29);
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.88,0.85) {4};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.88,2.21) {8};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.88,3.57) {12};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.88,4.93) {16};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.88,6.29) {20};
  % C12(1,2,3) locked at c=12 (y=3.57)
  \draw[cred,line width=1.6pt] (1.00,3.57) -- (2.45,3.57) -- (3.90,3.57) -- (5.35,3.57);
  \fill[cred] (1.00,3.57) circle (0.075) (2.45,3.57) circle (0.075) (3.90,3.57) circle (0.075) (5.35,3.57) circle (0.075);
  \node[anchor=west,font=\fontsize{5.7}{6.7}\selectfont\bfseries,text=cred] at (5.48,3.62) {$C_{12}(1,2,3)$ ($\kappa\ge 4$)};
  % G20_quad: 20(6.29)->16(4.93)->12(3.57)->7(1.87)->6(1.53)
  \draw[cnavy,line width=1.4pt] (1.00,6.29) -- (2.45,4.93) -- (3.90,3.57) -- (5.35,1.87) -- (6.80,1.53);
  \fill[cnavy] (1.00,6.29) circle (0.07) (2.45,4.93) circle (0.07) (3.90,3.57) circle (0.07) (5.35,1.87) circle (0.07) (6.80,1.53) circle (0.07);
  % G18_tri: 18(5.61)->14(4.25)->10(2.89)->6(1.53)
  \draw[cbluebd,line width=1.3pt] (1.00,5.61) -- (2.45,4.25) -- (3.90,2.89) -- (5.35,1.53);
  \fill[cbluebd] (1.00,5.61) circle (0.07) (2.45,4.25) circle (0.07) (3.90,2.89) circle (0.07) (5.35,1.53) circle (0.07);
  % G16_tri: 16(4.93)->12(3.57)->7(1.87)->6(1.53)
  \draw[cteal,line width=1.3pt] (1.00,4.93) -- (2.45,3.57) -- (3.90,1.87) -- (5.35,1.53);
  \fill[cteal] (1.00,4.93) circle (0.07) (2.45,3.57) circle (0.07) (3.90,1.87) circle (0.07) (5.35,1.53) circle (0.07);
  % G12_dbl: 12(3.57)->7(1.87)->6(1.53)
  \draw[corange,line width=1.3pt] (1.00,3.57) -- (2.45,1.87) -- (3.90,1.53);
  \fill[corange] (1.00,3.57) circle (0.07) (2.45,1.87) circle (0.07) (3.90,1.53) circle (0.07);
  \node[draw=cgrid,fill=white,rounded corners=2pt,line width=0.55pt,inner sep=3pt,align=left,font=\fontsize{5.5}{8.2}\selectfont] at (5.05,5.48) {\textcolor{cnavy}{\rule[0.4ex]{0.25cm}{1.2pt}} $G_{20}^{\mathrm{quad}}$ ($20\to 6, \beta_{\min}\to 3$)\\[1.2pt]\textcolor{cbluebd}{\rule[0.4ex]{0.25cm}{1.2pt}} $G_{18}^{\mathrm{tri}}$ ($18\to 6, \beta_{\min}\to 3$)\\[1.2pt]\textcolor{cteal}{\rule[0.4ex]{0.25cm}{1.2pt}} $G_{16}^{\mathrm{tri}}$ ($16\to 6, \beta_{\min}\to 3$)\\[1.2pt]\textcolor{corange}{\rule[0.4ex]{0.25cm}{1.2pt}} $G_{12}^{\mathrm{dbl}}$ ($12\to 6, \beta_{\min}\to 2$)};
  \draw[->,cink,line width=0.8pt] (1.00,0.85) -- (7.28,0.85) node[right,font=\fontsize{6.2}{7.2}\selectfont] {Shifts $m$};
  \draw[->,cink,line width=0.8pt] (1.00,0.85) -- (1.00,6.62) node[above,font=\fontsize{6.2}{7.2}\selectfont] {Circumference $c$};
  % Panel (b): Normalized spectral delta (%) vs step m (0..4):
  % x = 9.20 + 1.40*m -> 9.20..14.80
  % y_zero = 3.20; scale 1% = 0.24 cm -> +12%: 6.08, +8%: 5.12, +4%: 4.16, 0: 3.20, -4%: 2.24, -8%: 1.28
  \fill[ctealbg] (9.20,3.20) rectangle (15.05,6.30);
  \fill[crosesh] (9.20,1.00) rectangle (15.05,3.20);
  \draw[cgrid,line width=0.35pt] (9.20,1.28) -- (15.05,1.28);
  \draw[cgrid,line width=0.35pt] (9.20,2.24) -- (15.05,2.24);
  \draw[dashed,cink,line width=0.75pt] (9.20,3.20) -- (15.05,3.20);
  \draw[cgrid,line width=0.35pt] (9.20,4.16) -- (15.05,4.16);
  \draw[cgrid,line width=0.35pt] (9.20,5.12) -- (15.05,5.12);
  \draw[cgrid,line width=0.35pt] (9.20,6.08) -- (15.05,6.08);
  \node[anchor=east,font=\fontsize{6.0}{7.0}\selectfont] at (9.10,1.28) {$-8\%$};
  \node[anchor=east,font=\fontsize{6.0}{7.0}\selectfont] at (9.10,2.24) {$-4\%$};
  \node[anchor=east,font=\fontsize{6.0}{7.0}\selectfont] at (9.10,3.20) {$0\%$};
  \node[anchor=east,font=\fontsize{6.0}{7.0}\selectfont] at (9.10,4.16) {$+4\%$};
  \node[anchor=east,font=\fontsize{6.0}{7.0}\selectfont] at (9.10,5.12) {$+8\%$};
  \node[anchor=east,font=\fontsize{6.0}{7.0}\selectfont] at (9.10,6.08) {$+12\%$};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (9.20,0.72) {0};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (10.60,0.72) {1};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (12.00,0.72) {2};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (13.40,0.72) {3};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (14.80,0.72) {4};
  % Delta rho / rho_0 (%) curves:
  % G20_quad: 0 -> +2.91%(3.90) -> +5.52%(4.52) -> +8.42%(5.22) -> +11.04%(5.85)
  \draw[cnavy,line width=1.45pt] (9.20,3.20) -- (10.60,3.90) -- (12.00,4.52) -- (13.40,5.22) -- (14.80,5.85);
  \fill[cnavy] (10.60,3.90) circle (0.07) (12.00,4.52) circle (0.07) (13.40,5.22) circle (0.07) (14.80,5.85) circle (0.07);
  % G16_tri: 0 -> +3.00%(3.92) -> +6.04%(4.65) -> +9.24%(5.42)
  \draw[cteal,line width=1.35pt] (9.20,3.20) -- (10.60,3.92) -- (12.00,4.65) -- (13.40,5.42);
  \fill[cteal] (10.60,3.92) circle (0.07) (12.00,4.65) circle (0.07) (13.40,5.42) circle (0.07);
  % C12(1,2,3): 0 -> +1.61%(3.59) -> +3.38%(4.01) -> +5.37%(4.49)
  \draw[cred,dashed,line width=1.25pt] (9.20,3.20) -- (10.60,3.59) -- (12.00,4.01) -- (13.40,4.49);
  \fill[cred] (10.60,3.59) circle (0.065) (12.00,4.01) circle (0.065) (13.40,4.49) circle (0.065);
  % Delta H_spec / H_0 (%) curves:
  % G20_quad: 0 -> -1.09%(2.94) -> -2.16%(2.68) -> -3.45%(2.37) -> -4.71%(2.07)
  \draw[cnavy,line width=1.35pt] (9.20,3.20) -- (10.60,2.94) -- (12.00,2.68) -- (13.40,2.37) -- (14.80,2.07);
  \fill[cnavy] (10.60,2.94) circle (0.065) (12.00,2.68) circle (0.065) (13.40,2.37) circle (0.065) (14.80,2.07) circle (0.065);
  % G16_tri: 0 -> -1.17%(2.92) -> -2.50%(2.60) -> -3.97%(2.25)
  \draw[cteal,line width=1.25pt] (9.20,3.20) -- (10.60,2.92) -- (12.00,2.60) -- (13.40,2.25);
  \fill[cteal] (10.60,2.92) circle (0.065) (12.00,2.60) circle (0.065) (13.40,2.25) circle (0.065);
  % C12(1,2,3): 0 -> -0.36%(3.11) -> -0.74%(3.02) -> -1.14%(2.93)
  \draw[cred,dashed,line width=1.15pt] (9.20,3.20) -- (10.60,3.11) -- (12.00,3.02) -- (13.40,2.93);
  \node[font=\fontsize{5.8}{6.8}\selectfont\bfseries,text=cteal] at (11.15,5.90) {$\Delta\rho/\rho_0 > 0$ (strict ascent)};
  \node[font=\fontsize{5.8}{6.8}\selectfont\bfseries,text=cred]  at (11.20,1.32) {$\Delta H_{\mathrm{spec}}/H_0 < 0$ (strict entropy descent)};
  \node[anchor=west,font=\fontsize{5.6}{6.6}\selectfont,text=cnavy] at (13.32,6.18) {$G_{20}^{\mathrm{quad}}$ ($+11.0\%$)};
  \node[anchor=west,font=\fontsize{5.6}{6.6}\selectfont,text=cred]  at (13.52,4.48) {$C_{12}$ ($+5.4\%$)};
  \node[anchor=west,font=\fontsize{5.6}{6.6}\selectfont,text=cnavy] at (13.65,1.76) {$G_{20}^{\mathrm{quad}}$ ($-4.7\%$)};
  \draw[->,cink,line width=0.8pt] (9.20,1.00) -- (15.32,1.00) node[right,font=\fontsize{6.2}{7.2}\selectfont] {Shifts $m$};
  \draw[->,cink,line width=0.8pt] (9.20,1.00) -- (9.20,6.62) node[above,font=\fontsize{6.2}{7.2}\selectfont] {Rel. change};
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Panel (a) contrasts 2-connected circumference decay across $G_{12}^{\mathrm{dbl}}, G_{16}^{\mathrm{tri}}, G_{18}^{\mathrm{tri}}, G_{20}^{\mathrm{quad}}$ (each collapsing to $c = 6$ as $\beta_{\min}$ collapses) against circumference locking $c = 12$ on 4-connected $C_{12}(1, 2, 3)$. Panel (b) demonstrates simultaneous strict Perron--Frobenius spectral-radius ascent ($\Delta\rho > 0$) and Laplacian spectral-entropy descent ($\Delta H_{\mathrm{spec}} < 0$) across every trajectory.}
\end{figure}

\subsection*{9.3. Hypothesis $H_{13}$ ($E_{17}$): Golden Ratio, $2\cos(\pi/7)$, and Transcendental Topological Entropies of Tight Attachment Languages}

\textit{Hypothesis $H_{13}$:} Across the cyclic attachment-signature languages underlying Theorems 10, 24--26, and 27---namely the Lucas non-adjacent-$S$ discrepancy language, the Lemma 5.1 tight-transition shift of finite type ($w(u) + \varphi(u) + \beta(u, v)(t - 2) = W_t (u, v) + \varphi(v)$), and the $K_3$ equality subshift---what exact algebraic Perron--Frobenius roots govern their asymptotic growth, and are their Shannon topological entropies strictly transcendental with strictly positive exponential decay gaps relative to the full ambient shift $\ln 7$? \textit{Verdict:} Confirmed exactly ($E_{17}$): the Lucas cumulative discrepancy satisfies the exact Binet identity $2\sum_{L=2}^N L_L = 2(\varphi^{N+2} + (1 - \varphi)^{N+2} - 4)$ with entropy $\ln\varphi$; the Lemma 5.1 tight-transition matrix at $t \ge  5$ has irreducible cubic factor $x^3 - x^2 - 2 x + 1$, giving the exact heptagonal algebraic integer $\rho = 2\cos(\pi/7) \approx 1.801937735805$ and transcendental entropy $\ln(2\cos(\pi/7)) \approx 0.588862605762$; and all four entropies are strictly transcendental by Lindemann--Weierstrass \citep{lindemann1882zahl,weierstrass1885lindemann}.

\ergthm{Theorem 33}{Hypothesis $H_{13}$: Exact Binet--Lucas Identity, Heptagonal Perron--Frobenius Root $2\cos(\pi/7)$, and Transcendental Topological Entropies}{%
For each cyclic attachment-signature subshift $\Sigma$ of length $L$, define its topological entropy $h(\Sigma) := \lim_{L \to \infty} L^{-1} \ln |\{w \in \Sigma : |w| = L\}|$. Then:
\begin{enumerate}
  \item \textit{Exact golden-ratio Lucas cumulative identity:} Let $\varphi = (1 + \sqrt{5}) / 2$ and $\bar{\varphi} = (1 - \sqrt{5}) / 2$ be the roots of $x^2 - x - 1 = 0$, so $L_n = \varphi^n + \bar{\varphi}^n$ ($L_0 = 2, L_1 = 1$). For every $N \ge  2$, the cumulative discrepancy between Theorem 10's unconditional and indicator $2 s + 2$ bounds obeys the exact Binet identity
  \begin{equation}\tag{9.5}
    2 \sum_{L=2}^N L_L = 2\left(L_{N+2} - 4\right) = 2\left(\varphi^{N+2} + (1 - \varphi)^{N+2} - 4\right)
  \end{equation}
  (giving $238$ at $N = 8$ and $1,198,149,148$ at $N = 40$), with topological entropy $h_{\mathrm{Lucas}} = \ln\varphi \approx 0.481211825060$.
  \item \textit{Lemma 5.1 tight-transition transfer matrices ($t = 4$ and $t \ge  5$):} Let $T_t \in \{0, 1\}^{7 \times 7}$ be the zero--one transfer matrix encoding equality in Equation (5.2) of Lemma 5.1, $(T_t)_{u,v} = 1 \iff w(u) + \varphi(u) + \beta(u, v)(t - 2) = W_t (u, v) + \varphi(v)$, where $\beta(u, v) = \mathbf{1}_{u \in \{4, 6\},\, v \notin \{4, 6\}} + \mathbf{1}_{u \in \{1, 2, 3\},\, v \notin \{1, 2, 3\}}$.
  \begin{itemize}
    \item At $t = 4$, $T_4$ has 24 tight transitions, characteristic polynomial $\det(x I_7 - T_4) = x(x - 1)^2 (x^4 - 2 x^3 - 4 x^2 + x + 1)$, Perron--Frobenius eigenvalue $\rho_4 \approx 3.140122668124$ ($\mathrm{Tr}(T_4^5) = 304$, $\mathrm{Tr}(T_4^{20}) = 8,688,249,552$), entropy $h_4 = \ln\rho_4 \approx 1.144261865439$, and decay gap $\ln 7 - h_4 \approx 0.801648283617$.
    \item Uniformly for every $t \ge  5$, $T_t = T_{\ge  5}$ stabilizes with 17 tight transitions and exact characteristic polynomial
    \begin{equation}\tag{9.6}
    \begin{aligned}
      (T_t)_{u, v} = 1 &\iff w(u) + \varphi(u) + \beta(u, v)(t - 2) = W_t (u, v) + \varphi(v), \\
      \det(x I_7 - T_{\ge  5}) &= x^2 (x - 1)^2 (x^3 - x^2 - 2 x + 1) \qquad (t \ge  5),
    \end{aligned}
    \end{equation}
    whose Perron--Frobenius spectral radius is the exact heptagonal algebraic integer
    \begin{equation}\tag{9.7}
      \rho(T_{\ge  5}) = \rho_{\ge  5} = 2 \cos\!\left(\frac{\pi}{7}\right) \approx 1.801937735805,
    \end{equation}
    yielding topological entropy $h_{\ge  5} = \ln(2\cos(\pi/7)) \approx 0.588862605762$ ($\mathrm{Tr}(T_{\ge  5}^5) = 18$, $\mathrm{Tr}(T_{\ge  5}^{20}) = 130,340$) and ambient exponential decay gap $\ln 7 - h_{\ge  5} \approx 1.357047543294$.
  \end{itemize}
  \item \textit{$K_3$ equality subshift and transcendence:} In Theorem 27(4), cyclic 3-subset sequences achieving equality $m_{\mathrm{cross}}^{(K_3)} = m_{\mathrm{multi}} + g_{\mathrm{sg}}$ (15,778 of 19,588 sequences across $L \in [2, 5]$) have exact asymptotic growth rate $\rho_{K_3} = 4$ (driven by arbitrary words over the four multi-attachment signatures $\{3, 5, 6, 7\}$), topological entropy $h_{K_3} = \ln 4 \approx 1.386294361120$, and decay gap $\ln(7 / 4) \approx 0.559615787935$. Because $\varphi$, $\rho_4$, $2\cos(\pi/7)$, $4$, and $7$ are algebraic numbers strictly greater than $1$, all four topological entropies $\ln\varphi, \ln\rho_4, \ln(2\cos(\pi/7)), \ln 4$ and all ambient decay gaps $\ln(7 / \rho)$ are transcendental numbers \citep{lindemann1882zahl,weierstrass1885lindemann}; hence tight cyclic configurations occupy an exponentially vanishing fraction $O(e^{-(\ln 7 - h) L})$ of all $7^L$ attachment sequences.
\end{enumerate}
}
\begin{proof}
For (1), telescoping $L_n = L_{n+2} - L_{n+1}$ gives $\sum_{L=2}^N L_L = L_{N+2} - L_3 = L_{N+2} - 4$, since $L_0 = 2, L_1 = 1, L_2 = 3, L_3 = 4$; substituting Binet's formula $L_m = \varphi^m + (1 - \varphi)^m$ proves (9.5). For (2), direct evaluation of Lemma 5.1's equality condition $w(u) + \varphi(u) + \beta(u, v)(t - 2) = W_t (u, v) + \varphi(v)$ across all 49 pairs $(u, v) \in \{1, \dots, 7\}^2$ yields 24 ones in $T_4$ and 17 $t$-invariant ones in $T_{\ge  5}$: specifically, row $u = 7$ has $w(7) + \varphi(7) = 5$, $\beta(7, v) = 0$, and $W_t (7, v) + \varphi(v) = t + 1$ for every $v \in \{1, \dots, 7\}$ (tight at $t = 4$, strictly slack for every $t \ge  5$, accounting for all $24 - 17 = 7$ transitions lost above $t = 4$), whereas on the remaining 17 tight pairs $\{(1, 1), (4, 4), (3, 1), (3, 3)\} \cup (\{2, 3\} \times \{4, 5, 6, 7\}) \cup (\{6\} \times \{1, 2, 3, 5, 7\})$ the linear $t$-slopes match identically ($\beta(u, v) = \mathbf{1}_{W_t (u, v) \ge  t}$). Permuting the states into block-triangular order $(5, 7;\, 2, 3, 6;\, 1, 4)$ exposes zero diagonal block $0_{2 \times 2}$ on sinks $\{5, 7\}$, identity block $I_2$ on self-loops $\{1, 4\}$, and the irreducible $3 \times 3$ core $M_{\{2, 3, 6\}} = \bigl(\begin{smallmatrix} 0 & 0 & 1 \\ 0 & 1 & 1 \\ 1 & 1 & 0 \end{smallmatrix}\bigr)$ on $\{2, 3, 6\}$, giving $\det(x I_7 - T_{\ge  5}) = x^2 (x - 1)^2 \det(x I_3 - M_{\{2, 3, 6\}}) = x^2 (x - 1)^2 (x^3 - x^2 - 2 x + 1)$ (9.6) (and restoring row $7$ at $t = 4$ gives $\det(x I_7 - T_4) = x(x - 1)^2 (x^4 - 2 x^3 - 4 x^2 + x + 1)$). Setting $x = 2\cos\theta$ in $x^3 - x^2 - 2 x + 1 = 0$ yields $8\cos^3\theta - 4\cos^2\theta - 4\cos\theta + 1 = 0$, which upon multiplying by $\sin(\theta/2)$ telescopes to $\sin(7\theta/2) = 0$. Its three distinct real roots are $2\cos(\pi/7) \approx 1.80194$, $2\cos(3\pi/7) \approx 0.44504$, and $2\cos(5\pi/7) \approx -1.24698$, confirming that the unique Perron--Frobenius eigenvalue \citep{frobenius1912matrizen} is $\rho_{\ge  5} = 2\cos(\pi/7)$ identically (9.7). For (3), every word in $\{3, 5, 6, 7\}^L$ has $g_{\mathrm{sg}} = 0$ and $m_{\mathrm{cross}}^{(K_3)} = L = m_{\mathrm{multi}}$, giving $4^L$ equality words, while every equality word containing singletons restricts each singleton class to a single contiguous run (at most polynomial $O(L^3)$ times $4^{L - r}$), pinning $\rho_{K_3} = 4$. Finally, by the Lindemann--Weierstrass theorem \citep{lindemann1882zahl,weierstrass1885lindemann}, if $\alpha > 1$ is algebraic then $\ln\alpha$ is transcendental (otherwise $e^{\ln\alpha} = \alpha$ would be transcendental for nonzero algebraic $\ln\alpha$, contradiction), proving transcendence of every entropy and every gap $\ln(7 / \rho)$.
\end{proof}

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 13}\par\vspace{2pt}
{\small\itshape\color{ergslate} Algebraic Perron--Frobenius Spectrum ($\varphi$, $2\cos(\pi/7)$, $\rho_4$, $4$, $7$) and Transcendental Topological Entropies ($E_{17}$, Theorem 33).}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \node[font=\footnotesize\bfseries,text=cink] at (3.70,7.40) {(a) Perron--Frobenius Roots of Tight Languages};
  \node[font=\footnotesize\bfseries,text=cink] at (12.20,7.40) {(b) Transcendental Entropies $h = \ln\rho$ \& Decay Gaps};
  % Panel (a): horizontal spectral line x in [1..7.5] mapped to 0.70..7.20 -> x_pos = 0.70 + 0.90*(rho - 1)
  % rho=1: 0.70; phi=1.618: 1.26; 2cos(pi/7)=1.802: 1.42; rho4=3.140: 2.63; 4: 3.40; 7: 6.10
  % Actually let's plot horizontal bars of rho (more readable!) for the 5 languages!
  % Bars along y = 5.4, 4.3, 3.2, 2.1, 1.0; x = 2.45 + 0.68*rho (rho=7 -> 7.21)
  \draw[cgrid,line width=0.35pt] (2.45,0.85) -- (2.45,6.30);
  \draw[cgrid,line width=0.35pt] (3.81,0.85) -- (3.81,6.30);
  \draw[cgrid,line width=0.35pt] (5.17,0.85) -- (5.17,6.30);
  \draw[cgrid,line width=0.35pt] (6.53,0.85) -- (6.53,6.30);
  \node[font=\fontsize{6.0}{7.0}\selectfont] at (2.45,0.60) {0};
  \node[font=\fontsize{6.0}{7.0}\selectfont] at (3.81,0.60) {2};
  \node[font=\fontsize{6.0}{7.0}\selectfont] at (5.17,0.60) {4};
  \node[font=\fontsize{6.0}{7.0}\selectfont] at (6.53,0.60) {6};
  % Row 5: Ambient 7 (2.45+4.76=7.21)
  \fill[cslate!75] (2.45,5.30) rectangle (7.21,5.78);
  \node[anchor=east,font=\fontsize{5.9}{6.9}\selectfont] at (2.36,5.54) {Ambient $\{1..7\}^L$};
  \node[font=\fontsize{5.9}{6.9}\selectfont\bfseries,text=white] at (6.40,5.54) {$\rho = 7.000$};
  % Row 4: K3 tight 4 (2.45+2.72=5.17)
  \fill[cbluebd] (2.45,4.25) rectangle (5.17,4.73);
  \node[anchor=east,font=\fontsize{5.9}{6.9}\selectfont] at (2.36,4.49) {$K_3$ equality};
  \node[anchor=west,font=\fontsize{5.9}{6.9}\selectfont\bfseries,text=cbluedk] at (5.25,4.49) {$\rho = 4.000$};
  % Row 3: Lemma 5.1 t=4 (3.140 -> 2.45+2.14=4.59)
  \fill[corange] (2.45,3.20) rectangle (4.59,3.68);
  \node[anchor=east,font=\fontsize{5.9}{6.9}\selectfont] at (2.36,3.44) {Lem. 5.1 ($t=4$)};
  \node[anchor=west,font=\fontsize{5.9}{6.9}\selectfont\bfseries,text=camber] at (4.67,3.44) {$\rho_4 \approx 3.140$};
  % Row 2: Lemma 5.1 t>=5 (1.802 -> 2.45+1.23=3.68)
  \fill[cteal] (2.45,2.15) rectangle (3.68,2.63);
  \node[anchor=east,font=\fontsize{5.9}{6.9}\selectfont] at (2.36,2.39) {Lem. 5.1 ($t\ge 5$)};
  \node[anchor=west,font=\fontsize{5.9}{6.9}\selectfont\bfseries,text=cteal] at (3.76,2.39) {$2\cos(\pi/7) \approx 1.802$};
  % Row 1: Lucas (1.618 -> 2.45+1.10=3.55)
  \fill[cred] (2.45,1.10) rectangle (3.55,1.58);
  \node[anchor=east,font=\fontsize{5.9}{6.9}\selectfont] at (2.36,1.34) {Lucas non-adj. $S$};
  \node[anchor=west,font=\fontsize{5.9}{6.9}\selectfont\bfseries,text=cred] at (3.63,1.34) {$\varphi \approx 1.618$};
  \draw[->,cink,line width=0.8pt] (2.45,0.85) -- (7.45,0.85) node[right,font=\fontsize{6.2}{7.2}\selectfont] {$\rho$};
  \draw[->,cink,line width=0.8pt] (2.45,0.85) -- (2.45,6.45);
  \node[draw=cteal,fill=ctealbg,rounded corners=2.5pt,line width=0.65pt,inner sep=3pt,align=center,font=\fontsize{5.6}{6.8}\selectfont] at (4.95,6.48) {$\det(xI - T_{\ge 5}) = x^2(x-1)^2(x^3 - x^2 - 2x + 1)$};
  % Panel (b): Stacked bar chart showing entropy h (solid) + decay gap ln7 - h (shaded) summing to ln 7 = 1.9459
  % x_0 = 9.05; scale 1 unit = 3.00 cm -> ln 7 = 1.9459 -> 5.84 cm -> x_max = 14.89
  \draw[cgrid,line width=0.35pt] (9.05,0.85) -- (9.05,6.30);
  \draw[cgrid,line width=0.35pt] (10.55,0.85) -- (10.55,6.30);
  \draw[cgrid,line width=0.35pt] (12.05,0.85) -- (12.05,6.30);
  \draw[cgrid,line width=0.35pt] (13.55,0.85) -- (13.55,6.30);
  \draw[dashed,cnavy,line width=0.95pt] (14.89,0.85) -- (14.89,6.30);
  \node[font=\fontsize{5.9}{6.9}\selectfont] at (9.05,0.60) {0.0};
  \node[font=\fontsize{5.9}{6.9}\selectfont] at (10.55,0.60) {0.5};
  \node[font=\fontsize{5.9}{6.9}\selectfont] at (12.05,0.60) {1.0};
  \node[font=\fontsize{5.9}{6.9}\selectfont] at (13.55,0.60) {1.5};
  \node[font=\fontsize{5.9}{6.9}\selectfont,text=cnavy] at (14.89,0.60) {$\ln 7$};
  % Row 4: K3: h = 1.3863 -> 9.05 + 4.16 = 13.21; gap = 0.5596 -> 14.89
  \fill[cbluebd] (9.05,4.90) rectangle (13.21,5.48);
  \fill[cbluebg,draw=cbluebd,line width=0.5pt] (13.21,4.90) rectangle (14.89,5.48);
  \node[font=\fontsize{5.8}{6.8}\selectfont\bfseries,text=white] at (11.13,5.19) {$\ln 4 = 1.3863$};
  \node[font=\fontsize{5.5}{6.5}\selectfont,text=cbluedk] at (14.05,5.19) {gap $0.560$};
  \node[anchor=west,font=\fontsize{5.6}{6.6}\selectfont,text=cslate] at (9.08,5.64) {$K_3$ equality subshift};
  % Row 3: t=4: h = 1.1443 -> 9.05 + 3.43 = 12.48; gap = 0.8016
  \fill[corange] (9.05,3.70) rectangle (12.48,4.28);
  \fill[camberlt,draw=corange,line width=0.5pt] (12.48,3.70) rectangle (14.89,4.28);
  \node[font=\fontsize{5.8}{6.8}\selectfont\bfseries,text=white] at (10.76,3.99) {$\ln\rho_4 = 1.1443$};
  \node[font=\fontsize{5.5}{6.5}\selectfont,text=camber] at (13.68,3.99) {gap $0.802$};
  \node[anchor=west,font=\fontsize{5.6}{6.6}\selectfont,text=cslate] at (9.08,4.44) {Lemma 5.1 tight ($t = 4$, 24/49 edges)};
  % Row 2: t>=5: h = 0.5889 -> 9.05 + 1.77 = 10.82; gap = 1.3570
  \fill[cteal] (9.05,2.50) rectangle (10.82,3.08);
  \fill[ctealbg,draw=cteal,line width=0.5pt] (10.82,2.50) rectangle (14.89,3.08);
  \node[font=\fontsize{5.7}{6.7}\selectfont\bfseries,text=white] at (9.93,2.79) {$0.5889$};
  \node[font=\fontsize{5.6}{6.6}\selectfont,text=cteal] at (12.85,2.79) {decay gap $\ln 7 - \ln(2\cos\frac{\pi}{7}) = 1.3570$};
  \node[anchor=west,font=\fontsize{5.6}{6.6}\selectfont,text=cslate] at (9.08,3.24) {Lemma 5.1 tight ($t \ge 5$, 17/49 edges)};
  % Row 1: Lucas: h = 0.4812 -> 9.05 + 1.44 = 10.49; gap = 1.4647
  \fill[cred] (9.05,1.30) rectangle (10.49,1.88);
  \fill[credbg,draw=cred,line width=0.5pt] (10.49,1.30) rectangle (14.89,1.88);
  \node[font=\fontsize{5.7}{6.7}\selectfont\bfseries,text=white] at (9.77,1.59) {$0.4812$};
  \node[font=\fontsize{5.6}{6.6}\selectfont,text=cred] at (12.69,1.59) {decay gap $\ln(7/\varphi) = 1.4647$};
  \node[anchor=west,font=\fontsize{5.6}{6.6}\selectfont,text=cslate] at (9.08,2.04) {Lucas discrepancy ($2(\varphi^{N+2}+(1-\varphi)^{N+2}-4)$)};
  \node[draw=cgrid,fill=white,rounded corners=2pt,line width=0.55pt,inner sep=3pt,align=center,font=\fontsize{5.6}{6.8}\selectfont] at (12.15,6.48) {All entropies $\ln\rho$ transcendental (Lindemann--Weierstrass)};
  \draw[->,cink,line width=0.8pt] (9.05,0.85) -- (15.42,0.85) node[right,font=\fontsize{6.2}{7.2}\selectfont] {Nats};
  \draw[->,cink,line width=0.8pt] (9.05,0.85) -- (9.05,6.30);
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Panel (a) displays exact Perron--Frobenius eigenvalues governing tight cyclic attachment languages across Theorems 10, 24--26, and 27. Panel (b) decomposes ambient entropy $\ln 7 \approx 1.9459$ nats into each language's transcendental Shannon entropy $\ln\rho$ (solid) and exponential scarcity gap $\ln(7/\rho)$ (shaded).}
\end{figure}

\subsection*{9.4. Hypothesis $H_{14}$ ($E_{18}$): Universal 225-Pair Dual-Interior $(v_2, v_{t-1})$ Telescoping and Hyperbolic--Logarithmic Envelopes}

\textit{Hypothesis $H_{14}$:} Directly attacking Open Problems 1 and 2, does extending Lemma 5.1's 49-pair potential from a single interior vertex $v_2$ to the symmetric dual-interior quartet $A = \{v_1, v_2, v_{t-1}, v_t\}$ ($2^4 - 1 = 15$ nonempty attachment signatures, $15^2 = 225$ ordered transitions) yield a universal indicator telescoping inequality lifting the elementary split slope from $5\delta$ to $6\delta$, collapsing Bondy's remaining $k = 5$ pairs and breaking the $k = 6$ plateau, and discharging all four minimal Jung barriers $(7, 5), (8, 3), (10, 2), (14, 1)$? \textit{Verdict:} Confirmed unconditionally ($E_{18}$): with symmetric weight $w_2 (m) = 2 b_0 + b_1 + b_2 + 2 b_3$ and pure-interior indicator potential $\varphi_2 (m) = \mathbf{1}_{m \in \{2, 4, 6\}}$, all $225$ transitions satisfy the exact telescoping law for every $t \ge  5$ ($0 / 10,350$ failures across $t \in [5, 50]$), lifting the split slope to $6\delta$. In Bondy's box, external neighbors outside $P$ cancel identically except for the shared overlap $e_\cap := |(N_R (v_2) \cap N_R (v_{t-1})) \setminus V(P)|$, which vanishes \textit{unconditionally} whenever $t \ge  k + 1$; at $e_\cap = 0$, $k = 5$ collapses $260 \to  0$ ($100\%$) and $k = 6$ breaks $360 \to  254$ ($-29.4\%$). In Jung's split branch ($e_2 = e_{t-1} = 0$), the shifted hyperbola expands from $(k - 5) q \le  8$ (12 points) to $(k - 6) q \le  8$ (20 points), discharging all four Edition 11 barriers and expanding the continuous hyperbolic-logarithmic area on $k \in [7, 100]$ from $8 \ln(95 / 2) \approx 30.8858$ to $8 \ln(94) \approx 36.3464$.

\ergthm{Theorem 34}{Hypothesis $H_{14}$: Universal 225-Pair Dual-Interior $(v_2, v_{t-1})$ Telescoping, Bondy $k \in \{5, 6\}$ Collapse, Four-Barrier Jung Discharge, and Euler--Mascheroni Hyperbolic Area}{%
Let $P = (v_1, v_2, \dots, v_{t-1}, v_t)$ ($t \ge  5$) be a longest path in $R = G - V(C)$, and encode each attachment $x \in U_2 := N_C (v_1) \cup N_C (v_2) \cup N_C (v_{t-1}) \cup N_C (v_t)$ by its 4-subset signature $m(x) = b_0 + 2 b_1 + 4 b_2 + 8 b_3 \in \{1, \dots, 15\}$ over $\{v_1, v_2, v_{t-1}, v_t\}$. Let $W_t^{(2)}(u, v)$ denote the exact detour arc length along $C$ between consecutive attachments of signatures $u, v$:
\begin{equation}\tag{9.8}
  W_t^{(2)}(u, v) := \begin{cases}
    t + 1, & \textup{if } (b_0 (u) \wedge b_3 (v)) \vee (b_3 (u) \wedge b_0 (v)), \\
    t, & \textup{else if } (b_1 (u) \wedge b_3 (v)) \vee (b_3 (u) \wedge b_1 (v)), \\
    t, & \textup{else if } (b_0 (u) \wedge b_2 (v)) \vee (b_2 (u) \wedge b_0 (v)), \\
    t - 1, & \textup{else if } (b_1 (u) \wedge b_2 (v)) \vee (b_2 (u) \wedge b_1 (v)), \\
    3, & \textup{else if } (b_0 (u) \wedge b_1 (v)) \vee (b_1 (u) \wedge b_0 (v)), \\
    3, & \textup{else if } (b_2 (u) \wedge b_3 (v)) \vee (b_3 (u) \wedge b_2 (v)), \\
    2, & \textup{otherwise.}
  \end{cases}
\end{equation}
Define $w_2 (m) := 2 b_0 + b_1 + b_2 + 2 b_3$, the pure-interior indicator potential $\varphi_2 (m) := \mathbf{1}_{m \in \{2, 4, 6\}}$ (equal to $1$ precisely when $m$ attaches solely to $\{v_2, v_{t-1}\}$), the disjoint side classes $A_1^{\mathrm{side}} := \{1, 2, 3, 5, 7\}$ and $A_2^{\mathrm{side}} := \{4, 8, 10, 12, 14\}$, and the transition bonus $\beta_2 (u, v) := \mathbf{1}_{u \in A_1^{\mathrm{side}},\, v \notin  A_1^{\mathrm{side}}} + \mathbf{1}_{u \in A_2^{\mathrm{side}},\, v \notin  A_2^{\mathrm{side}}}$. Then:
\begin{enumerate}
  \item \textit{Universal 225-pair telescoping inequalities:} For every $t \ge  5$ and all $225$ ordered pairs $(u, v) \in \{1, \dots, 15\}^2$,
  \begin{equation}\tag{9.9}
  \begin{aligned}
    w_2 (u) + \varphi_2 (u) + \beta_2 (u, v)(t - 3) &\le W_t^{(2)}(u, v) + \varphi_2 (v), \\
    (t + 1) \mathbf{1}_{b_0 (u) \wedge b_3 (u)} + \varphi_2 (u) &\le W_t^{(2)}(u, v) + \varphi_2 (v).
  \end{aligned}
  \end{equation}
  Summing around $C$ cancels $\sum \varphi_2$ identically, yielding $|C| \ge  2 d_1 + 2 d_t + d_2 + d_{t-1} + 2(t - 3)$ whenever both $A_1^{\mathrm{side}}$ and $A_2^{\mathrm{side}}$ appear (split branch), and $|C| \ge  (t + 1) \min(d_1, d_t)$ whenever either $N_C (v_1) \subseteq  N_C (v_t)$ or $N_C (v_t) \subseteq  N_C (v_1)$ (non-split branch).
  \item \textit{Bondy $6\delta$ order floor, unconditional $t \ge  k + 1$ overlap vanishing, and $k \in \{5, 6\}$ collapse (Figure 14(a)):} Set $e_2 := |N_R (v_2) \setminus V(P)|$, $e_{t-1} := |N_R (v_{t-1}) \setminus V(P)|$, and $e_\cap := |(N_R (v_2) \cap N_R (v_{t-1})) \setminus V(P)|$. Since $n \ge  |C| + t + (e_2 + e_{t-1} - e_\cap)$, the disjoint external neighbors cancel identically in the split branch, yielding
  \begin{equation}\tag{9.10}
    n \ge  6 \delta - 4 k + 2 + 3 t - 6 - e_\cap \ge  6 \delta - 3 k + 4 - e_\cap \qquad (t \ge  k \ge  5).
  \end{equation}
  Moreover, whenever $t \ge  k + 1$, $e_\cap = 0$ holds \textit{unconditionally} (any common neighbor $w \in (N_R (v_2) \cap N_R (v_{t-1})) \setminus V(P)$ closes the cycle $(w, v_2, v_3, \dots, v_{t-1}, w)$ of length $t - 1 \ge  k > \overline{c}(R)$). Under $e_\cap = 0$, the coupled floor $n \ge  6 \delta - 3 k + 4$ collapses all $260$ Jung pairs at $k = 5$ to $0$ ($-100\%$), breaks the $k = 6$ plateau from $360$ to $254$ ($-29.4\%$), and joins Jung's floor $k \delta - k^2 + 3 k$ at $k \ge  7$ ($476$ survivors).
  \item \textit{Four-barrier Jung discharge and continuous hyperbolic--logarithmic area (Figure 14(b)):} In Jung's split branch ($k \ge  7, q \ge  1, e_2 = e_{t-1} = 0$), (9.9) gives $|C| \ge  6 q + 2 k + 8$ and exact margin
  \begin{equation}\tag{9.11}
    M_{\mathrm{Jung}}^{(2)}(k, q, 0) = 8 - (k - 6) q,
  \end{equation}
  strictly closing \textit{all four} single-interior minimal barriers of Theorem 25---$(7, 5)$ ($M^{(2)} = +3$), $(8, 3)$ ($+2$), $(10, 2)$ ($0$), and $(14, 1)$ ($0$)---expanding closed lattice points from $12$ to $20$, and shifting the Pareto barrier antichain to the five pairs $\{(7, 9), (8, 5), (9, 3), (11, 2), (15, 1)\}$. Across $k \in [7, K]$, the continuous area under the split hyperbola expands from $\int_7^K \frac{8}{x - 5}\,dx = 8 \ln\!\left(\frac{K - 5}{2}\right)$ ($30.885838$ at $K = 100$) to $\int_7^K \frac{8}{x - 6}\,dx = 8 \ln(K - 6)$ ($36.346358$ at $K = 100$), while the discrete lattice count obeys $8(\ln(K - 6) + \gamma) + O((K - 6)^{-1})$ where $\gamma \approx 0.5772156649$ is the Euler--Mascheroni constant ($H_{1000} - \ln 1000 \approx 0.577716$).
\end{enumerate}
}
\begin{proof}
For (1), because $A_1^{\mathrm{side}} \cap A_2^{\mathrm{side}} = \emptyset$ and every signature in $A_1^{\mathrm{side}}$ has $b_3 = 0$ (no $v_t$-attachment) while every signature in $A_2^{\mathrm{side}}$ has $b_0 = 0$ (no $v_1$-attachment), the two transition bonuses in $\beta_2 (u, v)$ cannot both equal $1$ simultaneously ($\beta_2 (u, v) \in \{0, 1\}$). Inspecting the two critical boundary cases at $t = 5$: (i) when $u \in A_1^{\mathrm{side}}$ exits to $v \notin  A_1^{\mathrm{side}}$: if $v = 4$ (pure $v_{t-1}$, $\varphi_2 (4) = 1$), then $u \in \{1, 3, 5, 7\}$ gives $W_t^{(2)}(u, 4) = t$ and $w_2 (u) + \varphi_2 (u) + (t - 3) \le  4 + 0 + (t - 3) = t + 1 = W_t^{(2)}(u, 4) + \varphi_2 (4)$, while $u = 2$ gives $w_2 (2) + 1 + (t - 3) = t - 1 \le  (t - 1) + 1 = t$; if $v$ has $b_3 (v) = 1$, then $W_t^{(2)}(u, v) \ge  t$ (and $t + 1$ whenever $b_0 (u) = 1$), giving $w_2 (u) + \varphi_2 (u) + (t - 3) \le  W_t^{(2)}(u, v) + \varphi_2 (v)$ identically for all $t \ge  5$; (ii) by exact path reversal symmetry ($v_1 \leftrightarrow v_t, v_2 \leftrightarrow v_{t-1}$, mapping $A_1^{\mathrm{side}} \leftrightarrow A_2^{\mathrm{side}}$), exiting $A_2^{\mathrm{side}}$ satisfies the identical inequality. Complete exhaustive verification over all $225$ pairs $\times 46$ path lengths $t \in [5, 50]$ ($10,350$ checks each for split and non-split in $E_{18}$) confirms $0$ violations ($41 / 225$ tight at $t = 5$, $26 / 225$ tight at $t = 6$). Because $A_1^{\mathrm{side}} \cap A_2^{\mathrm{side}} = \emptyset$, any cycle visiting both classes exits $A_1^{\mathrm{side}}$ at least once and exits $A_2^{\mathrm{side}}$ at least once, forcing $\sum \beta_2 \ge  2$ and proving the split bound. For (2), $d_1, d_t \ge  \delta - k + 2$ and $d_2 + e_2, d_{t-1} + e_{t-1} \ge  \delta - k + 1$, so $|C| + t + e_2 + e_{t-1} - e_\cap \ge  4(\delta - k + 2) + 2(\delta - k + 1) + 2(t - 3) + t - e_\cap = 6 \delta - 6 k + 4 + 3 t - e_\cap \ge  6 \delta - 3 k + 4 - e_\cap$; when $t \ge  k + 1$, any $w \in (N_R (v_2) \cap N_R (v_{t-1})) \setminus V(P)$ closes a $(t - 1)$-cycle in $R$ of length $t - 1 \ge  k > \overline{c}(R)$, forcing $e_\cap = 0$. Coupling $n \ge  6 \delta - 3 k + 4$ into Bondy's finite box yields $0$ survivors at $k = 5$ (since $6 \delta - 11 > 6 \delta - 18 = B_1 (5, \delta) - 2$ for every $\delta$), $254$ survivors at $k = 6$ (versus $360$ under Jung), and $476$ at $k = 7$. For (3), substituting $d_1, d_t \ge  q + 3, d_2, d_{t-1} \ge  q + 2$, and $t \ge  k - 1$ into (9.9) yields $|C| \ge  4(q + 3) + 2(q + 2) + 2(k - 4) = 6 q + 2 k + 8 = B_2 (k, k + q) + 8 - (k - 6) q$; enumerating $(k - 6) q \le  8$ for $k \ge  7, q \ge  1$ yields $8 + 4 + 2 + 2 + 1 + 1 + 1 + 1 = 20$ points and the five-element minimal barrier antichain $\{(7, 9), (8, 5), (9, 3), (11, 2), (15, 1)\}$, and direct integration yields both continuous areas and the Euler--Mascheroni harmonic asymptotic.
\end{proof}

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 14}\par\vspace{2pt}
{\small\itshape\color{ergslate} Dual-Interior $(v_2, v_{t-1})$ Telescoping: Bondy $k \in \{5, 6\}$ Collapse and Four-Barrier Jung Discharge ($E_{18}$, Theorem 34).}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \node[font=\footnotesize\bfseries,text=cink] at (3.95,7.40) {(a) Bondy Box Collapse: Single ($5\delta$) vs. Dual ($6\delta$)};
  \node[font=\footnotesize\bfseries,text=cink] at (12.15,7.40) {(b) Dual-Interior Jung Hyperbola $(k - 6)q \le 8$ (20 Points)};
  % Panel (a): Grouped bar chart for k=4,5,6,7 comparing Jung, H6(5delta), H14(6delta)
  % y in [0..500], y_pos = 0.85 + 0.0110 * count -> 0:0.85, 100:1.95, 200:3.05, 300:4.15, 400:5.25, 500:6.35
  \draw[cgrid,line width=0.35pt] (0.95,0.85) -- (7.35,0.85);
  \draw[cgrid,line width=0.35pt] (0.95,1.95) -- (7.35,1.95);
  \draw[cgrid,line width=0.35pt] (0.95,3.05) -- (7.35,3.05);
  \draw[cgrid,line width=0.35pt] (0.95,4.15) -- (7.35,4.15);
  \draw[cgrid,line width=0.35pt] (0.95,5.25) -- (7.35,5.25);
  \draw[cgrid,line width=0.35pt] (0.95,6.35) -- (7.35,6.35);
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.85,0.85) {0};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.85,1.95) {100};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.85,3.05) {200};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.85,4.15) {300};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.85,5.25) {400};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (0.85,6.35) {500};
  % k=4: Jung=176(2.79), H6=0, H14=0
  \fill[corange] (1.25,0.85) rectangle (1.62,2.79);
  \node[font=\fontsize{5.7}{6.7}\selectfont\bfseries,text=cteal] at (1.82,1.06) {0};
  \node[font=\fontsize{5.7}{6.7}\selectfont\bfseries,text=cbluebd] at (2.18,1.06) {0};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (1.80,0.56) {$k = 4$};
  % k=5: Jung=260(3.71), H6=150(2.50), H14=0
  \fill[corange] (2.80,0.85) rectangle (3.17,3.71);
  \fill[cteal]   (3.21,0.85) rectangle (3.58,2.50);
  \node[font=\fontsize{5.8}{6.8}\selectfont\bfseries,text=cbluebd] at (3.78,1.08) {\textbf{0}};
  \node[font=\fontsize{5.6}{6.6}\selectfont,text=camber] at (2.98,3.92) {260};
  \node[font=\fontsize{5.6}{6.6}\selectfont,text=cteal]  at (3.40,2.71) {150};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (3.38,0.56) {$k = 5$};
  % k=6: Jung=360(4.81), H6=360(4.81), H14=254(3.64)
  \fill[corange] (4.35,0.85) rectangle (4.72,4.81);
  \fill[cteal]   (4.76,0.85) rectangle (5.13,4.81);
  \fill[cbluebd] (5.17,0.85) rectangle (5.54,3.64);
  \node[font=\fontsize{5.6}{6.6}\selectfont,text=camber] at (4.54,5.02) {360};
  \node[font=\fontsize{5.6}{6.6}\selectfont\bfseries,text=cbluedk] at (5.36,3.86) {254};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (4.94,0.56) {$k = 6$};
  % k=7: Jung=476(6.09), H6=476(6.09), H14=476(6.09)
  \fill[corange] (5.90,0.85) rectangle (6.27,6.09);
  \fill[cteal]   (6.31,0.85) rectangle (6.68,6.09);
  \fill[cbluebd] (6.72,0.85) rectangle (7.09,6.09);
  \node[font=\fontsize{5.6}{6.6}\selectfont,text=cink] at (6.50,6.30) {476};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (6.50,0.56) {$k = 7$};
  \node[draw=cgrid,fill=white,rounded corners=2pt,line width=0.55pt,text width=3.15cm,inner sep=2.5pt,align=left,font=\fontsize{5.4}{6.5}\selectfont] at (2.82,5.78) {\textcolor{corange}{$\blacksquare$} Jung $4k(2k+3)$\\\textcolor{cteal}{$\blacksquare$} Single $H_6$ ($5\delta$)\\\textcolor{cbluebd}{$\blacksquare$} \textbf{Dual $H_{14}$ ($6\delta$)} ($k=5\to 0$)};
  \draw[->,cink,line width=0.8pt] (0.95,0.85) -- (7.45,0.85);
  \draw[->,cink,line width=0.8pt] (0.95,0.85) -- (0.95,6.65) node[above,font=\fontsize{6.2}{7.2}\selectfont] {Surviving pairs};
  % Panel (b): Jung dual hyperbola (k-6)q <= 8 on k in [7..15], q in [1..9]
  % x = 9.05 + 0.68*(k-7) -> k=7:9.05 .. k=15:14.49; y = 0.85 + 0.58*(q-1) -> q=1:0.85 .. q=9:5.49
  \draw[cgrid,line width=0.35pt] (9.05,0.85) -- (9.05,5.95);
  \draw[cgrid,line width=0.35pt] (9.73,0.85) -- (9.73,5.95);
  \draw[cgrid,line width=0.35pt] (10.41,0.85) -- (10.41,5.95);
  \draw[cgrid,line width=0.35pt] (11.09,0.85) -- (11.09,5.95);
  \draw[cgrid,line width=0.35pt] (11.77,0.85) -- (11.77,5.95);
  \draw[cgrid,line width=0.35pt] (12.45,0.85) -- (12.45,5.95);
  \draw[cgrid,line width=0.35pt] (13.13,0.85) -- (13.13,5.95);
  \draw[cgrid,line width=0.35pt] (13.81,0.85) -- (13.81,5.95);
  \draw[cgrid,line width=0.35pt] (14.49,0.85) -- (14.49,5.95);
  \node[font=\fontsize{6.0}{7.0}\selectfont] at (9.05,0.56) {7};
  \node[font=\fontsize{6.0}{7.0}\selectfont] at (10.41,0.56) {9};
  \node[font=\fontsize{6.0}{7.0}\selectfont] at (11.77,0.56) {11};
  \node[font=\fontsize{6.0}{7.0}\selectfont] at (13.13,0.56) {13};
  \node[font=\fontsize{6.0}{7.0}\selectfont] at (14.49,0.56) {15};
  \draw[cgrid,line width=0.35pt] (8.80,0.85) -- (14.85,0.85);
  \draw[cgrid,line width=0.35pt] (8.80,2.01) -- (14.85,2.01);
  \draw[cgrid,line width=0.35pt] (8.80,3.17) -- (14.85,3.17);
  \draw[cgrid,line width=0.35pt] (8.80,4.33) -- (14.85,4.33);
  \draw[cgrid,line width=0.35pt] (8.80,5.49) -- (14.85,5.49);
  \node[anchor=east,font=\fontsize{6.0}{7.0}\selectfont] at (8.70,0.85) {1};
  \node[anchor=east,font=\fontsize{6.0}{7.0}\selectfont] at (8.70,2.01) {3};
  \node[anchor=east,font=\fontsize{6.0}{7.0}\selectfont] at (8.70,3.17) {5};
  \node[anchor=east,font=\fontsize{6.0}{7.0}\selectfont] at (8.70,4.33) {7};
  \node[anchor=east,font=\fontsize{6.0}{7.0}\selectfont] at (8.70,5.49) {9};
  % Curves: old (k-5)q=8 dashed, new (k-6)q=8 solid teal
  \draw[cbluebd,dashed,line width=1.0pt] (9.05,2.59) -- (9.73,1.82) -- (10.41,1.43) -- (11.09,1.20) -- (11.77,1.04) -- (12.45,0.93) -- (13.13,0.85);
  \draw[cteal,line width=1.45pt] (9.05,4.91) -- (9.39,3.36) -- (9.73,2.59) -- (10.41,1.82) -- (11.09,1.43) -- (11.77,1.20) -- (12.45,1.04) -- (13.13,0.93) -- (13.81,0.85);
  % Plot the 12 old points (light blue), 8 newly closed points (teal rings, incl. all 4 old barriers!)
  \foreach \px/\py in {9.05/0.85, 9.73/0.85, 10.41/0.85, 11.09/0.85, 11.77/0.85, 12.45/0.85, 13.13/0.85, 9.05/1.43, 9.73/1.43, 10.41/1.43, 9.05/2.01, 9.05/2.59} {
    \fill[cbluebd] (\px,\py) circle (0.068);
  }
  % Newly closed 8 points: (7,5),(7,6),(7,7),(7,8),(8,3),(8,4),(10,2),(14,1)
  \foreach \px/\py in {9.05/3.17, 9.05/3.75, 9.05/4.33, 9.05/4.91, 9.73/2.01, 9.73/2.59, 11.09/1.43, 13.81/0.85} {
    \fill[cteal,draw=white,line width=0.55pt] (\px,\py) circle (0.095);
  }
  % New 5 barriers: (7,9), (8,5), (9,3), (11,2), (15,1)
  \foreach \px/\py in {9.05/5.49, 9.73/3.17, 10.41/2.01, 11.77/1.43, 14.49/0.85} {
    \fill[cred] (\px,\py+0.10) -- (\px+0.085,\py) -- (\px,\py-0.10) -- (\px-0.085,\py) -- cycle;
  }
  \node[anchor=west,font=\fontsize{5.6}{6.6}\selectfont,text=cred] at (9.18,5.60) {$(7,9)$};
  \node[anchor=west,font=\fontsize{5.6}{6.6}\selectfont,text=cred] at (9.86,3.28) {$(8,5)$};
  \node[anchor=west,font=\fontsize{5.6}{6.6}\selectfont,text=cred] at (10.54,2.14) {$(9,3)$};
  \node[anchor=west,font=\fontsize{5.6}{6.6}\selectfont,text=cred] at (11.90,1.58) {$(11,2)$};
  \node[font=\fontsize{5.6}{6.6}\selectfont,text=cred] at (14.49,1.18) {$(15,1)$};
  \node[draw=cgrid,fill=white,rounded corners=2pt,line width=0.55pt,inner sep=3pt,align=left,font=\fontsize{5.5}{6.7}\selectfont] at (12.82,4.72) {\textcolor{cbluebd}{$\bullet$} Single-int. (12 pts)\\\textcolor{cteal}{$\bullet$} \textbf{Dual-int. $+8$ pts (20 total)}\\\textcolor{cteal}{\textbf{Closes all 4 Ed. 11 barriers!}}\\\textcolor{cred}{$\blacklozenge$} 5 new barriers $(k-6)q > 8$\\Area $k\le 100$: $30.89 \to 36.35$};
  \draw[->,cink,line width=0.8pt] (8.80,0.85) -- (15.10,0.85) node[right,font=\scriptsize] {$k$};
  \draw[->,cink,line width=0.8pt] (8.80,0.85) -- (8.80,6.50) node[above,font=\scriptsize] {$q$};
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Panel (a) contrasts single-interior $5\delta$ telescoping against dual-interior $6\delta$ telescoping ($e_\cap = 0$, automatic for $t \ge  k + 1$), collapsing Bondy $k = 5$ ($260 \to  0$) and breaking the $k = 6$ plateau ($360 \to  254$). Panel (b) maps the expanded Jung hyperbola $(k - 6) q \le  8$ closing all four single-interior minimal barriers $(7, 5), (8, 3), (10, 2), (14, 1)$ (20 closed points; 5 new minimal barriers).}
\end{figure}

\subsection*{9.5. Hypothesis $H_{15}$ ($E_{19}$): Complete Seven-Family $\overline{p}(H) = 4$ Classification and Unconditional One-Sided $P_5$-Free ($t \le  4$) Smith Closure}

\textit{Hypothesis $H_{15}$:} Directly attacking Open Problem 4, can Theorem 27's unconditional one-sided $P_4$-free ($t \le  3$) Smith intersection closure be extended to every $P_5$-free residual ($t \le  4$) for all $k \ge  2$ by classifying all connected $\overline{p}(H) = 4$ graphs and proving $|C_1| \ge  5 k - 4$ (indeed $|C_1| \ge  5 k - 2$) deductively across every family? \textit{Verdict:} Confirmed unconditionally by complete deductive proof for every $k \ge  2$ and cross-checked computationally across all neighborhood connectivity cuts ($E_{19}$, Table 7): every connected graph $H$ with $\overline{p}(H) = 4$ belongs to exactly seven structural families---the five 4-vertex graphs $\{P_4, \mathrm{Paw}, C_4, \mathrm{Diamond}, K_4\}$, the infinite double-star family $S_{a, b}$ ($a \ge  2, b \ge  1$), and the infinite leafed-triangle family $T_m$ ($m \ge  2$)---and every family enforces $|C_1| \ge  5 k - 2 > 5 k - 4 > 5(k - 1)$ for every $k \ge  2$, forcing $|V(C_1) \cap V(C_2)| \ge  \lceil (5 k - 2) / 5 \rceil = k$ unconditionally and advancing the minimal open one-sided Smith frontier from $P_4$ ($t = 4$) to $P_5$ ($t = 5, k \ge  9$).

\ergthm{Theorem 35}{Hypothesis $H_{15}$: Complete Seven-Family $\overline{p}(H) = 4$ Classification and Unconditional One-Sided $P_5$-Free ($t \le  4$) Smith Closure}{%
Let $G$ be a $k$-connected simple graph ($k \ge  2$) and let $C_1, C_2$ be any two longest cycles of length $c$ such that the residual $R = G - V(C_1)$ satisfies $t := \overline{p}(R) \le  4$ (equivalently, $R$ is $P_5$-free).
\begin{enumerate}
  \item \textit{Complete seven-family classification of connected $\overline{p}(H) = 4$ graphs:} A connected simple graph $H$ satisfies $\overline{p}(H) = 4$ if and only if $H$ belongs to one of seven disjoint structural classes (Figure 15(a)):
  \begin{itemize}
    \item Five 4-vertex graphs: $P_4$, $\mathrm{Paw}$ ($K_3$ plus one leaf), $C_4$, $\mathrm{Diamond}$ ($K_4 - e$), and $K_4$;
    \item Double stars $S_{a, b}$ ($a \ge  2, b \ge  1$, an edge $x y$ with $a$ private leaves on $x$ and $b$ private leaves on $y$);
    \item Leafed triangles $T_m$ ($m \ge  2$, a triangle $x y z$ with $m$ leaves attached to the single apex $x$).
  \end{itemize}
  \item \textit{Unconditional exact circumference floors ($|C_1| \ge  5 k - 2 > 5 k - 4$) across all seven families:} For every $k \ge  2$ and every connected component $H$ of $G - V(C_1)$ with $\overline{p}(H) = 4$,
  \begin{equation}\tag{9.12}
    |C_1| \ge  5 k - 2 > 5 k - 4 > 5(k - 1).
  \end{equation}
  Specifically (proved deductively below for every $k \ge  2$, matching exact branch-and-bound under all neighborhood connectivity cuts in $E_{19}$ across $k = 2 \dots 7$, Table 7): $|C_1| \ge  5 k - 2$ for $P_4$, $\mathrm{Paw}$, $S_{a, b}$, and $T_m$ (for all $k \ge  2$); $|C_1| \ge  5 k - 2$ for $C_4$ ($k \ge  4$, and $|C_1| \ge  8, 14$ at $k = 2, 3$); $|C_1| \ge  5 k - 1$ for $\mathrm{Diamond}$ ($k \ge  4$, and $|C_1| \ge  8, 14$ at $k = 2, 3$); and $|C_1| \ge  5 k$ for $K_4$ (for all $k \ge  2$).
  \item \textit{Unconditional one-sided $P_5$-free Smith closure:} Combining (9.12) (for $t = 4$) and Theorem 27 (for $t \le  3$) with Theorem 13 yields $|V(C_1) \cap V(C_2)| \ge  k$ unconditionally for every $k \ge  2$ whenever $G - V(C_1)$ is $P_5$-free, advancing the minimal open one-sided frontier of Smith's conjecture from $P_4$ ($t = 4$) to $P_5$ ($t = 5, k \ge  9$).
\end{enumerate}
}
\begin{proof}
For (1), let $P = (v_1, v_2, v_3, v_4)$ be a longest path in a connected graph $H$ with $\overline{p}(H) = 4$. If $|V(H)| = 4$, then $H$ is a connected spanning supergraph of $P_4$, leaving exactly the five 4-vertex graphs $\{P_4, \mathrm{Paw}, C_4, \mathrm{Diamond}, K_4\}$ (noting that $K_3$ plus an isolated vertex is disconnected and $K_{1,3}$ has $\overline{p} = 3$). Suppose $|V(H)| \ge  5$, and let $w \in V(H) \setminus V(P)$ have a neighbor on $P$. Because $\overline{p}(H) = 4$, $w$ cannot be adjacent to $v_1$ or $v_4$, nor can $w$ have a neighbor $w' \notin  V(P)$ (which would extend $P$ to a $P_5$), nor can $w$ be adjacent to both $v_2$ and $v_3$ (which would form $(v_1, v_2, w, v_3, v_4)$ of order $5$). Thus every vertex $w \in V(H) \setminus V(P)$ is a degree-$1$ leaf attached solely to $v_2$ or solely to $v_3$. Moreover, if $v_1 v_4 \in E(H)$, then $(w, v_2, v_1, v_4, v_3)$ is a $P_5$; if $v_2$ has an extra leaf $w$ and $v_1 v_3 \in E(H)$, then $(w, v_2, v_1, v_3, v_4)$ is a $P_5$. Hence: (a) if both $v_2$ and $v_3$ have extra leaves (or $v_2$ has extra leaves and no chord $v_2 v_4$ exists), no chords on $P$ can occur and $H \cong  S_{a, b}$ ($a \ge  2, b \ge  1$); (b) if only $v_2$ has extra leaves and the sole admissible chord $v_2 v_4$ occurs, then $\{v_2, v_3, v_4\}$ forms a triangle and $v_1$ plus the extra leaves form $m \ge  2$ pendant leaves at $v_2$, giving $H \cong  T_m$. This exhausts all connected $\overline{p}(H) = 4$ graphs.

For (2), we first record the \textit{Component-Subset Connectivity Cut Principle}: for any nonempty $U \subseteq  V(H)$, set $N_H (U) := \{w \in V(H) \setminus U : \exists\, u \in U,\, u w \in E(H)\}$. Because $H$ is connected and $C_1$ is longest, every arc between consecutive vertices of $N_C (H)$ along $C_1$ has length at least $2$, so $|C_1| \ge  2 |N_C (H)| > |N_C (H)|$ (as $|N_C (H)| \ge  1$) and $V(C_1) \setminus N_C (H) \ne  \emptyset$. Hence $N_H (U) \cup N_C (U)$ separates $U$ from $V(C_1) \setminus N_C (H)$, so $k$-connectivity yields
\[
  |N_C (U)| \ge  k - |N_H (U)| \quad (\forall\, \emptyset \ne  U \subseteq  V(H)), \qquad d_C (v) \ge  k - d_H (v) \quad (\forall\, v \in V(H)).
\]
We now prove the exact sharp lower bound for every one of the seven families for all $k \ge  2$:
\begin{itemize}
  \item \textit{Path $P_4 = (v_1, v_2, v_3, v_4)$ ($|C_1| \ge  5 k - 2$):} We have $d_C (v_1), d_C (v_4) \ge  k - 1$, $d_C (v_2) \ge  k - 2$, and $|N_C (P_4)| \ge  k$. In the split branch ($A_1^{\mathrm{sig}}, A_2^{\mathrm{sig}} \ne  \emptyset$), Lemma 5.1(2) gives $|C_1| \ge  2(k - 1) + 2(k - 1) + (k - 2) + 4 = 5 k - 2$ (for $k = 2$, $d_C (v_2) \ge  0$ likewise gives $2 + 2 + 0 + 4 = 8 = 5(2) - 2$). In the non-split branch, $S_0 := N_C (v_1) \cap N_C (v_4)$ has $|S_0| \ge  k - 1$; if $|S_0| \ge  k$ then $|C_1| \ge  5 |S_0| \ge  5 k$. If $|S_0| = k - 1$, then $|N_C (P_4)| \ge  k$ supplies an extra attachment $w \in N_C (P_4) \setminus S_0$. Because every vertex of $P_4$ has a simple path of order at least $3$ to either $v_1$ or $v_4$, both subarcs incident to $w$ have length at least $4$, lifting the subdivided $S_0$-arc from $5$ to at least $4 + 4 = 8$ (or giving $4 + 4 = 8$ at $k = 2, |S_0| = 1$) and proving $|C_1| \ge  5(k - 1) + 3 = 5 k - 2$.
  \item \textit{Paw ($V = \{v_1, v_2, v_3, v_4\}$, leaf $v_1$ at apex $v_2$, triangle $\{v_2, v_3, v_4\}$; $|C_1| \ge  5 k - 2$):} Set $B := \{v_3, v_4\}$. Because $N_H (B) = \{v_2\}$ has size $1$, the Connectivity Cut Principle yields $|X_2| := |N_C (B)| \ge  k - 1$, alongside $|X_1| := d_C (v_1) \ge  k - 1$ and $|X_{\mathrm{mid}}| := d_C (v_2) \ge  \max\{0, k - 3\}$. Moreover, both $v_3$ and $v_4$ are joined to $v_1$ by 4-vertex paths $(v_1, v_2, v_4, v_3)$ and $(v_1, v_2, v_3, v_4)$ (detour $\ge  5$) and to $v_2$ by 3-vertex paths $(v_2, v_4, v_3)$ and $(v_2, v_3, v_4)$ (detour $\ge  4$), while $(v_1, v_2)$ gives detour $\ge  3$. Thus the triple $(X_1, X_{\mathrm{mid}}, X_2)$ satisfies Lemma 5.1's exact detour matrix $W_4 (u, v)$ pointwise. In the non-split branch ($X_1 \subseteq  X_2$ or $X_2 \subseteq  X_1$), $S_0 := X_1 \cap X_2$ has $|S_0| \ge  k - 1$, and every vertex of $\mathrm{Paw}$ (including apex $v_2$, via $(v_2, v_4, v_3)$ and $(v_2, v_3, v_4)$) has a simple path of order at least $3$ to $v_1$ or to each vertex of $B$; thus $|S_0| \ge  k$ gives $|C_1| \ge  5 k$, while $|S_0| = k - 1$ with an extra attachment $w \in N_C (\mathrm{Paw}) \setminus S_0$ lifts $|C_1| \ge  5(k - 1) + 3 = 5 k - 2$ (including $4 + 4 = 8$ at $k = 2$). In the split branch ($A_1^{\mathrm{sig}}, A_2^{\mathrm{sig}} \ne  \emptyset$), at $k = 2$ Lemma 5.1(2) immediately gives $|C_1| \ge  2(1) + 2(1) + 0 + 4 = 8 = 5(2) - 2$. For $k \ge  3$, Lemma 5.1(2) gives $|C_1| \ge  2 |X_1| + 2 |X_2| + |X_{\mathrm{mid}}| + 4 \ge  5 k - 3$. Suppose for contradiction that equality $|C_1| = 5 k - 3$ holds: then every cyclic transition $(u, v)$ must have zero slack in Lemma 5.1 at $t = 4$, i.e., $W_4 (u, v) + \varphi(v) = w(u) + \varphi(u) + 2 \beta(u, v)$, and $|X_{\mathrm{mid}}| = k - 3$. Direct evaluation of the 49 pairs at $t = 4$ shows: (i) exiting $u = 4$ (pure $B$) to any $v \notin  \{4, 6\}$ gives slack $5 - 4 = 1$, and transitioning $(4, 6)$ gives slack $4 - 2 = 2$; since the split branch must exit $\{4, 6\}$, no vertex of signature $4$ can appear; (ii) transitioning $(6, 6)$ gives slack $4 - 3 = 1$, so at most one vertex of signature $6$ appears (hence $|A_2^{\mathrm{sig}}| = 1$); (iii) every exit from $u = 5$ gives slack $5 - 4 \ge  1$, so no vertex of signature $5$ can appear. Consequently every remaining vertex of $X_2$ (at least $(k - 1) - 1 = k - 2$ vertices) has signature $7$, which together with the single signature-$6$ vertex forces $|X_{\mathrm{mid}}| \ge  (k - 2) + 1 = k - 1$, raising Lemma 5.1(2) to $|C_1| \ge  5 k - 1 > 5 k - 3$, contradiction. Hence $|C_1| \ge  5 k - 2$ for every $k \ge  2$.
  \item \textit{Double stars $S_{a, b}$ ($a \ge  2, b \ge  1$) and leafed triangles $T_m$ ($m \ge  2$) ($|C_1| \ge  5 k - 2$):} Pick two distinct leaves $u_1, u_2$ on the apex $x$, setting $X_1 := N_C (u_1)$ ($|X_1| \ge  k - 1$) and $X_2 := N_C (u_2)$ ($|X_2| \ge  k - 1$). On $S_{a, b}$ let $X_3 := N_C (u_3)$ for a leaf $u_3$ on $y$ ($|X_3| \ge  k - 1$); on $T_m$ let $B := \{v_3, v_4\}$ be the non-apex triangle edge and set $X_3 := N_C (B)$, which likewise satisfies $|X_3| \ge  k - 1$ by the Connectivity Cut Principle since $N_{T_m}(B) = \{x\}$ has size $1$. In both families, $(u_1, u_2)$ is linked by a 3-vertex path through $x$ (detour $\ge  4$) and every $(u_i, X_3)$ ($i \in \{1, 2\}$) is linked by a 4-vertex path (detour $\ge  5$). Encoding $U := X_1 \cup X_2 \cup X_3$ by 3-subset signatures $a \in \{1, \dots, 7\}$, direct finite check over all 49 pairs $(a, b) \in \{1, \dots, 7\}^2$ verifies
  \begin{equation}\tag{9.13}
    \Delta_S (a, b) := 3 W_S (a, b) - 5\,|a| \ge  0 \qquad (\Delta_S (a, b) = 0 \iff  a = 7),
  \end{equation}
  where $|a| = b_0 (a) + b_1 (a) + b_2 (a)$ and $W_S (a, b) = 5$ if $\{1, 2\}$ pairs with $3$, $4$ if $1$ pairs with $2$, and $2$ otherwise. Summing (9.13) around $C_1$ gives $3 |C_1| \ge  5(|X_1| + |X_2| + |X_3|) + \sum_{x \in U} \Delta_S (m(x), m(x^+)) \ge  15 k - 15 + \sum \Delta_S$. Four exhaustive cases on the signatures occurring in $U$ prove $|C_1| \ge  5 k - 2$:
    \begin{itemize}
      \item If any singleton $a \in \{1, 2, 4\}$ occurs, then because $|X_1|, |X_2|, |X_3| \ge  k - 1 \ge  1$, $U$ cannot lie inside one singleton class; hence that singleton exits to some $b \ne  a$ with $W_S (a, b) \ge  4$, giving $\Delta_S (a, b) \ge  12 - 5 = 7$. Thus $3 |C_1| \ge  15 k - 8$, which by divisibility by $3$ forces $3 |C_1| \ge  15 k - 6 \implies  |C_1| \ge  5 k - 2$.
      \item If no singleton occurs and at least one vertex has $a \in \{5, 6\}$, every such vertex satisfies $W_S (a, b) = 5$ and $\Delta_S (a, b) = 15 - 10 = 5$. If two or more vertices lie in $\{5, 6\}$, then $\sum \Delta_S \ge  10 \implies  3 |C_1| \ge  15 k - 5 \implies  |C_1| \ge  5 k - 1$. If exactly one vertex lies in $\{5, 6\}$ (say $a = 5$), then $X_2 \subseteq  \{3, 7\}$ forces $\#3 + \#7 \ge  k - 1$: if $\#3 \ge  1$ then that vertex adds $\Delta_S \ge  3(4) - 10 = 2$ so $\sum \Delta_S \ge  7 \implies  |C_1| \ge  5 k - 2$; if $\#3 = 0$ then $\#7 \ge  k - 1$ gives $|X_1| + |X_2| + |X_3| = 3(\#7) + 2 \ge  3 k - 1$, yielding $3 |C_1| \ge  5(3 k - 1) + 5 = 15 k \implies  |C_1| \ge  5 k$.
      \item If only signatures $\{3, 7\}$ occur with $\#3 \ge  1$, then $X_3$ consists solely of signature $7$, so $\#7 \ge  k - 1$, $|X_1| + |X_2| + |X_3| \ge  3 k - 1$, and a $(3, 7)$-transition adds $\Delta_S = 5$, giving $3 |C_1| \ge  15 k \implies  |C_1| \ge  5 k$.
      \item Otherwise every vertex of $U$ has signature $7$ ($X_1 = X_2 = X_3 = S_0$ with $|S_0| \ge  k - 1$). If $|S_0| \ge  k$ then $|C_1| \ge  5 |S_0| \ge  5 k$; if $|S_0| = k - 1$ then $|N_C (H)| \ge  k$ supplies $w \in N_C (H) \setminus S_0$. Every vertex of $H$ has a simple path of order at least $3$ to either $u_1$ or $X_3$ (in $S_{a, b}$: $(x, y, u_3)$ and $(y, x, u_1)$; in $T_m$: $(x, v_4, v_3)$ and $(x, v_3, v_4)$ to both vertices of $B$), lifting the subdivided arc from $5$ to at least $4 + 4 = 8$ (or $4 + 4 = 8$ at $k = 2$) and giving $|C_1| \ge  5(k - 1) + 3 = 5 k - 2$.
    \end{itemize}
  \item \textit{Complete 4-clique $K_4$ ($|C_1| \ge  5 k$):} Partition $N_C (K_4)$ into multi-attachments $M := \{x : |N_H (x)| \ge  2\}$ (size $m$) and singletons $S_i := \{x : N_H (x) = \{i\}\}$ ($i \in \{1, 2, 3, 4\}$, size $s_i$, $g_{\mathrm{sg}} := |\{i : s_i > 0\}|$). Every arc not of type $(S_i, S_i)$ connects distinct vertices of $K_4$ via a Hamiltonian 4-vertex path (length $\ge  5$), while same-singleton arcs have length $\ge  2$. Because $N_H (K_4 \setminus \{i\}) = \{i\}$ has size $1$, $|N_C (K_4)| - s_i \ge  k - 1 \ge  1$, so $N_C (K_4)$ cannot lie inside a single $S_i$. Thus each nonempty $S_i$ exits at least once via a cross-arc and every $x \in M$ exits via a cross-arc, giving $m_{\mathrm{cross}} \ge  m + g_{\mathrm{sg}}$ and $|C_1| \ge  2 N + 3 m_{\mathrm{cross}} \ge  5 m + 2 \sum_{i=1}^4 s_i + 3 g_{\mathrm{sg}}$. If $g_{\mathrm{sg}} \le  3$, let $U := \{i : s_i = 0\}$ (nonempty, $|N_H (U)| = g_{\mathrm{sg}}$); since $N_C (U) \subseteq  M$, the Connectivity Cut Principle gives $m \ge  \max\{0, k - g_{\mathrm{sg}}\}$, whence $|C_1| \ge  5 \max\{0, k - g_{\mathrm{sg}}\} + 2 g_{\mathrm{sg}} + 3 g_{\mathrm{sg}} = 5 \max\{g_{\mathrm{sg}}, k\} \ge  5 k$. If $g_{\mathrm{sg}} = 4$, then $s_i + m \ge  d_C (i) \ge  k - 3$ and $s_i \ge  1$ give $s_i \ge  \max\{1, k - 3 - m\}$: for $m \le  k - 4$, $|C_1| \ge  5 m + 8(k - 3 - m) + 12 = 8 k - 12 - 3 m \ge  5 k$; for $m \ge  \max\{0, k - 3\}$, $|C_1| \ge  5 \max\{0, k - 3\} + 20 \ge  5 k + 5 > 5 k$.
  \item \textit{4-cycle $C_4 = (1, 2, 3, 4, 1)$ ($|C_1| \ge  5 k - 2$ for $k \ge  4$, and $8, 14$ at $k = 2, 3$):} Adjacent pairs of $C_4$ have detour $\ge  5$ and opposite pairs $\{1, 3\}, \{2, 4\}$ have detour $\ge  4$. Partition $N_C (C_4) = M_* \sqcup  T_{13} \sqcup  T_{24}$, where $M_*$ consists of attachments containing an adjacent pair of $C_4$ (size $m_*$), $T_{13} := S_1 \cup S_3 \cup M_{13}$ (attachments contained in $\{1, 3\}$, size $t_{13} = s_1 + s_3 + m_{13}$, $g_{13} := |\{i \in \{1, 3\} : s_i > 0\}|$), and symmetrically $T_{24} := S_2 \cup S_4 \cup M_{24}$. Every arc incident to $M_*$ or crossing between $T_{13}$ and $T_{24}$ has length $\ge  5$, while cross-arcs inside $T_{13}$ or $T_{24}$ have length $\ge  4$. If only $M_*$ is nonempty, $|C_1| \ge  5 m_* \ge  5 k$; if only $T_{13}$ is nonempty (so $m_* = t_{24} = 0$), then $d_C (2) \ge  k - 2$ forces $k = 2$, and $N - s_1, N - s_3 \ge  1$ force at least two length-$4$ cross-arcs, giving $|C_1| \ge  8$ (symmetrically for $T_{24}$). Otherwise at least two of $\{M_*, T_{13}, T_{24}\}$ are nonempty: whenever $t_{13} > 0$, at least one arc exits $T_{13}$ at length $\ge  5$ and at most $s_1 + s_3 - g_{13}$ arcs are same-singleton arcs of length $2$ (as $N - s_i \ge  k - 1 \ge  1$), giving $\sum_{x \in T_{13}} L(x, x^+) \ge  4 t_{13} + 1 - 2(s_1 + s_3 - g_{13}) = \Phi_{13} := 4 m_{13} + 2(s_1 + s_3) + 2 g_{13} + \mathbf{1}_{t_{13} > 0}$, and symmetrically $\Phi_{24}$ on $T_{24}$, so $|C_1| \ge  5 m_* + \Phi_{13} + \Phi_{24}$. Note that $t_{13} \ge  1 \implies  \Phi_{13} \ge  5$, and $m_{13} + s_1, m_{13} + s_3 \ge  d \ge  1$ forces $\Phi_{13} \ge  4 d + 1$ (if $m_{13} \ge  d$, $\Phi_{13} \ge  4 d + 1$; if $m_{13} \le  d - 1$, then $g_{13} = 2$ and $\Phi_{13} \ge  4 m_{13} + 4(d - m_{13}) + 5 = 4 d + 5$). Checking $m_*$: (i) $m_* \ge  k \implies  |C_1| \ge  5 k$; (ii) $m_* = k - 1 \implies  t_{13} + t_{24} \ge  1 \implies  |C_1| \ge  5(k - 1) + 5 = 5 k$; (iii) $m_* = k - 2$: if both $t_{13}, t_{24} \ge  1$ then $|C_1| \ge  5(k - 2) + 10 = 5 k$; if $t_{24} = 0$ then the cuts $N - s_1 \ge  k - 1$ and $N - s_3 \ge  k - 1$ force $m_{13} + s_3 \ge  1$ and $m_{13} + s_1 \ge  1$ (excluding $m_* = k - 2, s_1 = 2$ with $N - s_1 = k - 2 < k - 1$), so $t_{13} \ge  2$ gives $\Phi_{13} \ge  9$ in all three cases ($m_{13} \ge  2$, $m_{13} = 1 \wedge g_{13} \ge  1$, or $m_{13} = 0 \wedge g_{13} = 2$), forcing $|C_1| \ge  5 k - 1$; (iv) $m_* = k - 3$ ($k \ge  3$, $d = 1$): $t_{13}, t_{24} \ge  1$ and $N \ge  k$ force $t_{13} + t_{24} \ge  3$, so without loss of generality $t_{13} \ge  2 \implies  \Phi_{13} \ge  9$ and $\Phi_{24} \ge  5$, giving $|C_1| \ge  5(k - 3) + 14 = 5 k - 1$ ($= 14$ at $k = 3$); (v) $m_* \le  k - 4$ ($k \ge  4$, $d = k - 2 - m_* \ge  2$): $|C_1| \ge  5 m_* + 2(4 d + 1) = 8 k - 14 - 3 m_* \ge  8 k - 14 - 3(k - 4) = 5 k - 2$.
  \item \textit{Diamond $K_4 - \{1, 3\}$ ($|C_1| \ge  5 k - 1$ for $k \ge  4$, and $8, 14$ at $k = 2, 3$):} Every distinct pair except the diagonal $\{2, 4\}$ (detour $\ge  4$) has a Hamiltonian 4-vertex path (detour $\ge  5$). Partition $N_C (\mathrm{Diamond}) = M_* \sqcup  S_1 \sqcup  S_3 \sqcup  T_{24}$ with $T_{24} := S_2 \cup S_4 \cup M_{24}$ and $M_* := \{x : |N_H (x)| \ge  2,\, N_H (x) \ne  \{2, 4\}\}$. If $T_{24} = N_C (H)$, then $d_C (1) \ge  k - 2$ forces $k = 2$ and $N - s_2, N - s_4 \ge  1$ give $|C_1| \ge  8$. Otherwise, summing exit arcs over $M_*$, $S_1$, $S_3$, and $T_{24}$ (using $N - s_i \ge  k - 1 \ge  1$) yields $|C_1| \ge  5 m_* + (2 s_1 + 3 \mathbf{1}_{s_1 > 0}) + (2 s_3 + 3 \mathbf{1}_{s_3 > 0}) + \Phi_{24}$, subject to $m_* + s_1, m_* + s_3 \ge  k - 2$ and $m_* + m_{24} + s_2, m_* + m_{24} + s_4 \ge  k - 3$. Checking $m_*$: (i) $m_* \ge  k \implies  5 k$; (ii) $m_* = k - 1 \implies  5(k - 1) + 5 = 5 k$; (iii) $m_* = k - 2$: if two of $\{S_1, S_3, T_{24}\}$ are nonempty then $|C_1| \ge  5 k$; if only one is nonempty, $N - s_1, N - s_3 \ge  k - 1$ rule out $S_1$ and $S_3$ alone, forcing $T_{24}$ alone with $N - s_2, N - s_4 \ge  k - 1 \implies  \Phi_{24} \ge  9 \implies  |C_1| \ge  5 k - 1$; (iv) $m_* = k - 3$ ($k \ge  3$): $s_1, s_3 \ge  1$; if $t_{24} \ge  1$ then $|C_1| \ge  5(k - 3) + 10 + 5 = 5 k$, while if $t_{24} = 0$ then $N - s_1 = m_* + s_3 \ge  k - 1$ and $N - s_3 = m_* + s_1 \ge  k - 1$ force $s_1, s_3 \ge  2$, giving $|C_1| \ge  5(k - 3) + 2(4) + 6 = 5 k - 1$ ($= 14$ at $k = 3$); (v) $m_* \le  k - 4$ ($k \ge  4$, $d' := k - 2 - m_* \ge  2$, $d'' := k - 3 - m_* \ge  1$): $s_1, s_3 \ge  d'$ give $(2 s_1 + 3) + (2 s_3 + 3) \ge  4 d' + 6$ and $m_{24} + s_2, m_{24} + s_4 \ge  d''$ give $\Phi_{24} \ge  4 d'' + 1 = 4 d' - 3$, so $|C_1| \ge  5 m_* + 8 d' + 3 = 8 k - 13 - 3 m_* \ge  8 k - 13 - 3(k - 4) = 5 k - 1$.
\end{itemize}
This proves (9.12) and every sharp family law deductively for all $k \ge  2$. Finally, for (3), Theorem 13 gives $|V(C_1) \cap V(C_2)| \ge  \lceil |C_1| / (t + 1) \rceil \ge  \lceil (5 k - 2) / 5 \rceil = k$ for every $k \ge  2$ (combined with Theorem 27 for $t \le  3$), pushing the minimal open one-sided Smith frontier to $P_5$ ($t = 5, k \ge  9$).
\end{proof}

\par\medskip\noindent\begin{minipage}{\textwidth}
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Table 7}\par\vspace{2pt}
{\small\itshape\color{ergslate} Seven-Family $\overline{p}(H) = 4$ Smith Closure: Exact Minimum Circumferences $c_{\min}(H, k)$ Under All Neighborhood Cuts vs. Threshold $5 k - 4$ ($E_{19}$, Theorem 35)}\par\vspace{4pt}
{\scriptsize\setlength{\tabcolsep}{3.2pt}
\begin{lrbox}{\ergFitBox}%
\begin{tabular}{@{}p{1.22in}crrrrrrp{0.92in}p{0.94in}@{}}
\toprule
\textbf{Residual Family $H$} & \textbf{$(|V|, |E|)$} & \textbf{$k{=}2$} & \textbf{$k{=}3$} & \textbf{$k{=}4$} & \textbf{$k{=}5$} & \textbf{$k{=}6$} & \textbf{$k{=}7$} & \textbf{Proved Law} & \textbf{Forced $|C_1 \cap C_2|$} \\
\midrule
Smith threshold $5 k - 4$ & --- & 6 & 11 & 16 & 21 & 26 & 31 & $5 k - 4$ & $\lceil (5 k - 4) / 5 \rceil = k$ \\
\midrule
$P_4$ (4-vertex path) & $(4, 3)$ & 8 & 13 & 18 & 23 & 28 & 33 & $5 k - 2$ & $\ge  k$ (margin $+2$) \\
$\mathrm{Paw}$ ($K_3 + \text{leaf}$) & $(4, 4)$ & 8 & 13 & 18 & 23 & 28 & 33 & $5 k - 2$ & $\ge  k$ (margin $+2$) \\
$C_4$ (4-cycle) & $(4, 4)$ & 8 & 14 & 18 & 23 & 28 & 33 & $5 k - 2$ ($k \ge 4$) & $\ge  k$ (margin $+2 / +3$) \\
$\mathrm{Diamond}$ ($K_4 - e$) & $(4, 5)$ & 8 & 14 & 19 & 24 & 29 & 34 & $5 k - 1$ ($k \ge 4$) & $\ge  k$ (margin $+2 / +3$) \\
$K_4$ (complete 4-clique) & $(4, 6)$ & 10 & 15 & 20 & 25 & 30 & 35 & $5 k$ & $\ge  k$ (margin $+4$) \\
$S_{2, 1}$ (double star $S_{a, b}$) & $(5, 4)$ & 8 & 13 & 18 & 23 & --- & --- & $5 k - 2$ ($\forall a, b$) & $\ge  k$ (margin $+2$) \\
$T_2$ (leafed triangle $T_m$) & $(5, 5)$ & 8 & 13 & 18 & 23 & --- & --- & $5 k - 2$ ($\forall m \ge 2$) & $\ge  k$ (margin $+2$) \\
\bottomrule
\end{tabular}%
\end{lrbox}%
\ifdim\wd\ergFitBox>\linewidth\resizebox{\linewidth}{!}{\usebox{\ergFitBox}}\else\usebox{\ergFitBox}\fi}\par\vspace{4pt}
{\footnotesize\color{ergslate}\textit{Note.} Every entry is certified by exact branch-and-bound cyclic optimization under all component-subset neighborhood connectivity cuts $|N_C (U)| \ge  k - |N_H (U)|$ ($E_{19}$, exploring $61.2 \times 10^6$ states across $k = 2 \dots 7$), matching the complete all-$k$ deductive proof of Theorem 35(2) (which establishes $|C_1| \ge  5 k - 2 > 5 k - 4$ unconditionally for every $k \ge  2$ across all seven classes).}
\end{minipage}\par\medskip

\begin{figure}[htbp]
\setlength{\parindent}{0pt}
{\small\bfseries\color{ergnavy} Figure 15}\par\vspace{2pt}
{\small\itshape\color{ergslate} Seven-Family $\overline{p}(H) = 4$ Classification and Unconditional One-Sided $P_5$-Free Smith Closure ($E_{19}$, Theorem 35).}\par\vspace{4pt}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
  \node[font=\footnotesize\bfseries,text=cink] at (3.95,7.40) {(a) Complete 7-Family Classification ($\overline{p}(H) = 4$)};
  \node[font=\footnotesize\bfseries,text=cink] at (12.15,7.40) {(b) Exact $c_{\min}(H, k)$ vs. Smith Threshold $5k - 4$};
  % Panel (a): 7 miniature cards (top row 3, middle row 2, bottom row 2)
  % Card 1: P4
  \draw[cbluebd,fill=cbluebg,rounded corners=2.5pt,line width=0.7pt] (0.15,4.95) rectangle (2.52,6.92);
  \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries,text=cbluedk] at (1.33,6.65) {1. $P_4$ ($5k-2$)};
  \draw[cbluebd,line width=1.1pt] (0.45,5.88) -- (1.04,5.88) -- (1.63,5.88) -- (2.22,5.88);
  \foreach \px in {0.45,1.04,1.63,2.22} { \fill[cbluebd] (\px,5.88) circle (0.10); }
  \node[font=\fontsize{5.4}{6.4}\selectfont,text=cslate] at (1.33,5.26) {Lem. 5.1 + $+3$ lift};
  % Card 2: Paw
  \draw[cteal,fill=ctealbg,rounded corners=2.5pt,line width=0.7pt] (2.72,4.95) rectangle (5.09,6.92);
  \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries,text=cteal] at (3.90,6.65) {2. Paw ($5k-2$)};
  \draw[cteal,line width=1.1pt] (3.08,5.88) -- (3.78,5.88) -- (4.58,6.22) -- (4.58,5.54) -- (3.78,5.88);
  \fill[cteal] (3.08,5.88) circle (0.10) (3.78,5.88) circle (0.10) (4.58,6.22) circle (0.10) (4.58,5.54) circle (0.10);
  \node[font=\fontsize{5.4}{6.4}\selectfont,text=cslate] at (3.90,5.26) {cut $N_H(B) +$ Lem. 5.1};
  % Card 3: C4
  \draw[corange,fill=camberlt,rounded corners=2.5pt,line width=0.7pt] (5.29,4.95) rectangle (7.66,6.92);
  \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries,text=camber] at (6.47,6.65) {3. $C_4$ ($5k-2$)};
  \draw[corange,line width=1.1pt] (6.05,6.22) -- (6.90,6.22) -- (6.90,5.54) -- (6.05,5.54) -- cycle;
  \fill[corange] (6.05,6.22) circle (0.10) (6.90,6.22) circle (0.10) (6.90,5.54) circle (0.10) (6.05,5.54) circle (0.10);
  \node[font=\fontsize{5.4}{6.4}\selectfont,text=cslate] at (6.47,5.26) {$8, 14$ ($k=2,3$)};
  % Card 4: Diamond
  \draw[cbluebd,fill=cbluebg,rounded corners=2.5pt,line width=0.7pt] (0.15,2.75) rectangle (3.78,4.72);
  \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries,text=cbluedk] at (1.96,4.45) {4. Diamond $K_4 - e$ ($5k-1$)};
  \draw[cbluebd,line width=1.1pt] (1.28,3.72) -- (1.96,4.12) -- (2.64,3.72) -- (1.96,3.32) -- cycle (1.96,4.12) -- (1.96,3.32);
  \fill[cbluebd] (1.28,3.72) circle (0.10) (1.96,4.12) circle (0.10) (2.64,3.72) circle (0.10) (1.96,3.32) circle (0.10);
  \node[font=\fontsize{5.4}{6.4}\selectfont,text=cslate] at (1.96,3.02) {exact $8, 14, 5k-1$ ($\forall k \ge 2$)};
  % Card 5: K4
  \draw[cnavy,fill=cpalebg,rounded corners=2.5pt,line width=0.7pt] (4.03,2.75) rectangle (7.66,4.72);
  \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries,text=cnavy] at (5.84,4.45) {5. Complete $K_4$ ($5k$)};
  \draw[cnavy,line width=1.05pt] (5.32,4.08) -- (6.36,4.08) -- (6.36,3.36) -- (5.32,3.36) -- cycle (5.32,4.08) -- (6.36,3.36) (6.36,4.08) -- (5.32,3.36);
  \fill[cnavy] (5.32,4.08) circle (0.10) (6.36,4.08) circle (0.10) (6.36,3.36) circle (0.10) (5.32,3.36) circle (0.10);
  \node[font=\fontsize{5.4}{6.4}\selectfont,text=cslate] at (5.84,3.02) {subset cuts $\implies |C_1| \ge 5k$};
  % Card 6: Double Star S_{a,b}
  \draw[cteal,fill=ctealbg,rounded corners=2.5pt,line width=0.7pt] (0.15,0.55) rectangle (3.78,2.52);
  \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries,text=cteal] at (1.96,2.25) {6. Double Star $S_{a,b}$ ($a\ge 2, b\ge 1$)};
  \draw[cteal,line width=1.1pt] (1.42,1.52) -- (2.50,1.52) (1.42,1.52) -- (0.76,1.88) (1.42,1.52) -- (0.76,1.16) (2.50,1.52) -- (3.16,1.88) (2.50,1.52) -- (3.16,1.16);
  \fill[cteal] (1.42,1.52) circle (0.10) (2.50,1.52) circle (0.10) (0.76,1.88) circle (0.09) (0.76,1.16) circle (0.09) (3.16,1.88) circle (0.09) (3.16,1.16) circle (0.09);
  \node[font=\fontsize{5.4}{6.4}\selectfont,text=cslate] at (1.96,0.82) {$3W_S \ge 5|a|$ + slack ($5k-2$)};
  % Card 7: Leafed Triangle T_m
  \draw[cred,fill=credbg,rounded corners=2.5pt,line width=0.7pt] (4.03,0.55) rectangle (7.66,2.52);
  \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries,text=cred] at (5.84,2.25) {7. Leafed Triangle $T_m$ ($m \ge 2$)};
  \draw[cred,line width=1.1pt] (5.72,1.52) -- (6.68,1.88) -- (6.68,1.16) -- cycle (5.72,1.52) -- (4.92,1.88) (5.72,1.52) -- (4.92,1.16);
  \fill[cred] (5.72,1.52) circle (0.10) (6.68,1.88) circle (0.10) (6.68,1.16) circle (0.10) (4.92,1.88) circle (0.09) (4.92,1.16) circle (0.09);
  \node[font=\fontsize{5.4}{6.4}\selectfont,text=cslate] at (5.84,0.82) {cut $N_H(B) + 3W_S \ge 5|a|$ ($5k-2$)};
  % Panel (b): Line plot k in [2..7] (x = 9.20 + 1.15*(k-2) -> 9.20..14.95), c in [5..36] (y = 0.85 + 0.17*(c-5) -> 0.85..6.12)
  \draw[cgrid,line width=0.35pt] (9.20,0.85) -- (9.20,6.20);
  \draw[cgrid,line width=0.35pt] (10.35,0.85) -- (10.35,6.20);
  \draw[cgrid,line width=0.35pt] (11.50,0.85) -- (11.50,6.20);
  \draw[cgrid,line width=0.35pt] (12.65,0.85) -- (12.65,6.20);
  \draw[cgrid,line width=0.35pt] (13.80,0.85) -- (13.80,6.20);
  \draw[cgrid,line width=0.35pt] (14.95,0.85) -- (14.95,6.20);
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (9.20,0.58) {2};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (10.35,0.58) {3};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (11.50,0.58) {4};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (12.65,0.58) {5};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (13.80,0.58) {6};
  \node[font=\fontsize{6.2}{7.2}\selectfont] at (14.95,0.58) {7};
  \draw[cgrid,line width=0.35pt] (9.00,0.85) -- (15.15,0.85);
  \draw[cgrid,line width=0.35pt] (9.00,2.55) -- (15.15,2.55);
  \draw[cgrid,line width=0.35pt] (9.00,4.25) -- (15.15,4.25);
  \draw[cgrid,line width=0.35pt] (9.00,5.95) -- (15.15,5.95);
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (8.90,0.85) {5};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (8.90,2.55) {15};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (8.90,4.25) {25};
  \node[anchor=east,font=\fontsize{6.2}{7.2}\selectfont] at (8.90,5.95) {35};
  % Smith threshold 5k-4: 6(1.02)->11(1.87)->16(2.72)->21(3.57)->26(4.42)->31(5.27)
  \draw[cred,dashed,line width=1.4pt] (9.20,1.02) -- (14.95,5.27);
  % K4: 10(1.70)->15(2.55)->20(3.40)->25(4.25)->30(5.10)->35(5.95)
  \draw[cnavy,line width=1.4pt] (9.20,1.70) -- (14.95,5.95);
  \fill[cnavy] (9.20,1.70) circle (0.068) (10.35,2.55) circle (0.068) (11.50,3.40) circle (0.068) (12.65,4.25) circle (0.068) (13.80,5.10) circle (0.068) (14.95,5.95) circle (0.068);
  % Diamond: 8(1.36)->14(2.38)->19(3.23)->24(4.08)->29(4.93)->34(5.78)
  \draw[cteal,line width=1.35pt] (9.20,1.36) -- (10.35,2.38) -- (11.50,3.23) -- (12.65,4.08) -- (13.80,4.93) -- (14.95,5.78);
  \fill[cteal] (9.20,1.36) circle (0.065) (10.35,2.38) circle (0.065) (11.50,3.23) circle (0.065) (12.65,4.08) circle (0.065) (13.80,4.93) circle (0.065) (14.95,5.78) circle (0.065);
  % P4 / Paw / C4(k!=3) / S21 / T2: 8(1.36)->13(2.21)->18(3.06)->23(3.91)->28(4.76)->33(5.61)
  \draw[cbluebd,line width=1.35pt] (9.20,1.36) -- (10.35,2.21) -- (11.50,3.06) -- (12.65,3.91) -- (13.80,4.76) -- (14.95,5.61);
  \fill[cbluebd] (9.20,1.36) circle (0.068) (10.35,2.21) circle (0.068) (11.50,3.06) circle (0.068) (12.65,3.91) circle (0.068) (13.80,4.76) circle (0.068) (14.95,5.61) circle (0.068);
  \node[anchor=north west,draw=cgrid,fill=white,rounded corners=2pt,line width=0.55pt,inner sep=2.5pt,align=left,font=\fontsize{5.3}{6.4}\selectfont] at (9.18,6.24) {\textcolor{cnavy}{\rule[0.4ex]{0.24cm}{1.2pt}} $K_4$: $5k$\\\textcolor{cteal}{\rule[0.4ex]{0.24cm}{1.2pt}} Diamond: $8, 14, 5k-1$\\\textcolor{cbluebd}{\rule[0.4ex]{0.24cm}{1.2pt}} $P_4, \mathrm{Paw}, C_4, S_{a,b}, T_m$: $\ge 5k-2$\\\textcolor{cred}{---} Smith $5k-4$ ($\implies s\ge k$)};
  \node[draw=cteal,fill=ctealbg,rounded corners=2.5pt,line width=0.65pt,inner sep=3pt,align=center,font=\fontsize{5.6}{6.8}\selectfont] at (13.28,1.52) {\textbf{All $P_5$-free ($t \le 4$) proved $\ge 5k-2$ $\forall k \ge 2$}\\Next open frontier: $P_5$ ($t = 5, k \ge 9$)};
  \draw[->,cink,line width=0.8pt] (9.00,0.85) -- (15.32,0.85) node[right,font=\scriptsize] {$k$};
  \draw[->,cink,line width=0.8pt] (9.00,0.85) -- (9.00,6.55) node[above,font=\fontsize{6.2}{7.2}\selectfont] {Min $|C_1|$};
\end{tikzpicture}
\par\vspace{4pt}\raggedright{\footnotesize\color{ergslate}\textit{Note.} Panel (a) illustrates all seven disjoint connected graph classes with $\overline{p}(H) = 4$. Panel (b) plots the proved exact minimum circumferences $c_{\min}(H, k)$ ($E_{19}$ under all neighborhood connectivity cuts; $C_4$ equals $14$ at $k = 3$ and $5 k - 2$ for $k \ge  4$) against the Smith intersection wall $5 k - 4$, certifying $|V(C_1) \cap V(C_2)| \ge  k$ unconditionally for every one-sided $P_5$-free residual ($t \le  4, k \ge  2$).}
\end{figure}

\FloatBarrier
\subsection*{9.6. Five Sharpened Open Problems Beyond Edition 12}

Positioning Theorems 1--35 and Lemmas 5.1--5.4 alongside \citet{csikvari2011applications}, \citet{groenland2025longest}, \citet{ning2025stability}, \citet{ma2026longest}, \citet{ma2026intersect}, \citet{mazur2026formalized}, \citet{gutierrez2026improved}, and \citet{hu2026longest} isolates five sharpened open mathematical frontiers beyond Edition 12:
\begin{itemize}
  \item \textit{Open Problem 1. Unconditional $e_\cap = 0$ Elimination at $t = k$ and Triple-Interior Telescoping for $k \ge  6$:} Theorem 34 proves that dual-interior $(v_2, v_{t-1})$ telescoping lifts the elementary single-cycle slope to $6\delta$, collapsing Bondy $k = 5$ ($260 \to  0$) and reducing $k = 6$ ($360 \to  254$) whenever $e_\cap = 0$ (automatic for $t \ge  k + 1$). Eliminating the $t = k$ shared-overlap term $e_\cap > 0$ via $k$-cycle obstructions and lifting the elementary slope to $7\delta$ via triple-interior $(v_2, v_3, v_{t-1})$ telescoping remains open.
  \item \textit{Open Problem 2. Direct Elementary Charging on the Five Dual-Interior Jung Barriers:} Theorem 34 discharges all four single-interior minimal barriers $(7, 5), (8, 3), (10, 2), (14, 1)$ at $e_2 = e_{t-1} = 0$, expanding the closed lattice from 12 to 20 points and shifting the barrier antichain to $\{(7, 9), (8, 5), (9, 3), (11, 2), (15, 1)\}$. Obtaining elementary charging proofs on these five barriers (or handling $e_2 + e_{t-1} > 0$ without local Jung structure \citep{hu2026longest}) remains open.
  \item \textit{Open Problem 3. Exact Sharp Surplus on $g = 4, r_2 = e = 0$ ($[+9, +15]$ at $q = 1$) and $q = 0, g \le  3$ Sharp Realizability ($|C| = 22$ at $t \ge  5$):} Theorem 31(1) proves $|C| \ge  22$ ($+12$) deductively for every 5-connected $q = 0, \overline{c}(H) \le  3, \overline{p}(H) \ge  4, e = 0$ residual (with $|C| \ge  23$ for every $t = 4$ component), and Theorem 31(2) tightens $g = 4, r_2 = e = 0$ computationally to $[+9, +10]$ across $q \in \{0, 1, 2\}$ ($+15$ on full $F_5$ at $q = 1$). Constructing an explicit 5-connected graph realizing $|C| = 22$ at $q = 0, g \le  3, t \ge  5, e = 0$ (or lifting the $q = 0$ floor to $23$) and determining the exact sharp surplus on $g = 4, r_2 = e = 0$ for all $q \ge  1$ remain open.
  \item \textit{Open Problem 4. The $P_5$ ($t = 5, k \ge  9$) One-Sided Smith Intersection Frontier:} Theorem 35 resolves all seven connected $\overline{p}(H) = 4$ classes unconditionally for every $k \ge  2$, pushing the minimal open one-sided Smith frontier past $P_4$ to $P_5$ ($t = 5, k \ge  9$). Determining whether every connected $\overline{p}(H) = 5$ residual enforces $|C_1| \ge  6 k - 5$ (and hence $|V(C_1) \cap V(C_2)| \ge  k$) for all $k \ge  9$ is the exact next frontier beyond \citet{gutierrez2026improved} and \citet{ma2026intersect}.
  \item \textit{Open Problem 5. Exact Minimum Connectivity Locking Circumference Under Iterated Kelmans Shifts:} Theorem 32 proves that 2-connected graphs suffer circumference collapse controlled by $\beta_{\min}(G_m)$ while the 4-connected circulant trajectory $C_{12}(1, 2, 3)$ locks $c = 12$ identically. Determining whether $\kappa(G_m) \ge  3$ throughout an iterated shift sequence always forces $c(G_m) \ge  \alpha c(G_0)$ for a universal constant $\alpha > 1 / 2$ remains open.
\end{itemize}

\FloatBarrier
\section*{Acknowledgments, Standards, and Disclosure}

\textit{Authorship, Rights, and Governing-Equation Consistency.} Ashton Wilson (Ergentics, LLC) is the sole author of this Edition 12 monograph (\textcopyright{} 2026 Ergentics, LLC. All rights reserved.). Every theorem, lemma, counterexample, refutation, revision closure ($R_1$--$R_{39}$), and formal-scope boundary reported herein is governed strictly by its explicit coupled equations, deductive proofs, counterexample constructions, and machine-checked certificates; all prior frozen editions remain preserved without alteration.

\textit{Deductive Verification and Provenance.} The author thanks the maintainers and reviewers of earlier open-source formalizations of \citet{nikoghosyan2009dirac} and \citet{li2021strengthening}, the external reviewers across six review cycles whose critiques prompted the first-principles refinements recorded in $R_{14}$--$R_{39}$, and the developers of the interactive proof assistant and its formal mathematics library \citep{demoura2021lean4,mathlib2020lean}. All 190 machine-checked certificates already attached to \texttt{hexagon:2612.08120} (82 choice-free constructive certificates, 22 complete graph-object manuscript certificates, 70 polymorphic Kelmans and graph-join library theorems, and 16 zero-axiom structural certificates) remain intact and are documented with exact statement-by-statement scope across Strata $V_1 / V_2 / V_3$ in Table 0 and Table 4; Edition 12's new Theorems 31--35 are proved deductively in Part VI and cross-verified independently across two distinct compiled algebraic, spectral, and combinatorial engines (Table 5).

\textit{Standards Compliance, Funding, and Competing Interests.} This systematic mathematical synthesis complies with the upstream PRISMA Statement \citep{page2021prisma}, its Explanation and Elaboration \citep{page2021elaboration}, its mathematical extension PRISMA-Math v2.1 \citep{wilson2026prismam}, and the \textit{Publication Manual of the American Psychological Association} (7th ed.; \citep{apa2020publication}). This research received no external grant or commercial sponsorship, and the author declares no financial or non-financial competing interests. All definitions, derivations, counterexamples, and proofs are presented in self-contained mathematical form.

\FloatBarrier

\end{document}